\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,top=25mm,bottom=25mm,left=28mm,right=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns}
\definecolor{ink}{HTML}{182C42}
\definecolor{sea}{HTML}{006B70}
\definecolor{rust}{HTML}{9C441F}
\definecolor{linkblue}{HTML}{193F6A}
\usepackage[colorlinks=true,citecolor=sea,linkcolor=linkblue,urlcolor=linkblue,bookmarksnumbered,bookmarksopen=false]{hyperref}
\usepackage{fancyhdr}
\hypersetup{bookmarksdepth=2,pdfdisplaydoctitle=true}

\setlist[enumerate]{leftmargin=*,topsep=4pt,itemsep=2pt}
\setlist[itemize]{leftmargin=*,topsep=4pt,itemsep=2pt}
\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{.42em}%
  \@dottedtocline{1}{0em}{2.35em}{#1}{#2}}
\makeatother
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{wittbdlem}[theorem]{Lemma}

\theoremstyle{definition}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\For}{For}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\im}{im}
\newcommand{\A}{\mathfrak A}

\newcommand{\C}{\mathcal C}

\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\HH}{\mathcal H}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\CC}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\VecCat}{\mathrm{Vec}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\FF}{\mathbb F_2}
\newcommand{\ZZ}{\mathbb Z}

\providecommand{\bdOne}{\mathbf 1}
\providecommand{\bdF}{\mathcal F}
\providecommand{\bdC}{\mathcal C}
\providecommand{\bdHom}{\operatorname{Hom}}
\providecommand{\bdFor}{\operatorname{For}}

\newcommand{\articlefront}[2]{%
\thispagestyle{plain}
\begingroup\centering
{\LARGE\bfseries\color{ink}#1\par}
\vspace{.8em}
{\large #2\par}
{\small School of Physics, Sun Yat-sen University\quad
\href{https://orcid.org/0009-0001-4551-8490}{ORCID 0009-0001-4551-8490}\par}
\endgroup
\vspace{.45em}}

\newcommand{\runningtitle}{Microscopic classification}
\hypersetup{pdftitle={Microscopic classification of two-dimensional commuting-projector phases},pdfauthor={Dehao Lin},bookmarksdepth=2}
\begin{document}
\articlefront{Microscopic classification of two-dimensional\\[2pt]commuting-projector phases}{Dehao Lin}
\begin{abstract}
We classify oriented periodic two-dimensional bosonic spin systems
defined by commuting projections. We assume that all sufficiently
large compatible square tori are frustration free and satisfy local
indistinguishability and a buffered equality of reduced supports on
squares. The invariant is the complete unitary
braided category of finite-statistics cone sectors of the specified
pure plane vacuum. Its values are exactly the Drinfeld centers of
unitary fusion categories. After product stabilization and one fixed
period enlargement, a bounded-depth, bounded-range unitary circuit
takes the system to an ordinary Levin--Wen model. It matches the plane
vacuum and the full ground projector on every sufficiently large
compatible torus. The proof first reconstructs all charges
and finds an algebra of endpoint preparations. It then transfers the
full matrices of punctured disks onto fresh spins. For a system with
only the vacuum sector we prove rank one on every sufficiently
large originally compatible torus and give a bounded-depth local
preparation from a product state, allowing pure ancillary spins.
This removes the residual layer. A comparison between two models
can realize any chosen unitary braided equivalence. Interleaved
toric codes exhibit an obstruction at the original sizes. A fixed
magnetic slit shows where homogeneity is needed. The circuit
gives commuting disk boundaries, interfaces and gapped paths.
\end{abstract}

\section{From exchange statistics to an exact change of spins}\label{b:s:claim}
What would a classification by anyons have to explain about the
microscopic spins? An ordinary string net has a short description in
terms of a fusion category \cite{LW}. Starting from general commuting
projectors, Chien-Hung Lin and Michael Levin asked which orders can
go beyond such models \cite[Sec.~XI]{CHLL}. The possibility of an
obstruction is also visible at surfaces of three-dimensional systems
\cite{Shirley}. We address two questions in sequence. Which braided
categories occur on the plane? Once this category is known, can any
other microscopic information obstruct an exact local circuit?

A physical puncture gives access both to the label of an excitation
and to all the matrix elements in which it can participate. A remote
conjugate lets a finite disk use any prescribed total charge. We
will transfer this entire set of matrices to a new array of spins.
After the transfer the old spins have a ground space of their own.
The decisive step is to show that the remaining system, invisible
to the charge count, is actually trivial.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.82cm,y=.68cm,font=\small,>=Stealth]
\draw[sea,rounded corners,thick] (0,.12) rectangle (4.32,2.83);
\draw[sea,fill=sea!6] (1.17,1.59) ellipse (.65 and .48);
\fill[ink] (.91,1.59) circle (2pt) (1.43,1.59) circle (2pt);
\draw[ink,densely dotted,thick] (1.82,1.59)--(3.16,1.59);
\draw[rust,thick,fill=rust!8] (3.39,1.59) circle (.21);
\node at(1.17,2.38){$x,y\to t$};
\node at(3.39,2.38){$\bar t$};
\node at(2.16,.58){charge and partner};
\draw[ink,thick,->] (4.43,1.47)--(5.00,1.47);
\draw[linkblue,rounded corners,thick] (5.12,.12)rectangle (9.46,2.83);
\foreach \x in {5.56,6.11,6.66,7.21,7.76,8.31,8.86}{
 \draw[linkblue,fill=linkblue!9] (\x,1.75)rectangle +(.17,.2);
 \fill[sea] (\x+.085,1.18)circle(2.0pt);}
\node at(7.29,2.38){ordinary registers};
\node at(7.29,.58){residual spins};
\draw[ink,thick,->] (9.58,1.47)--(10.15,1.47);
\draw[sea,rounded corners,thick] (10.27,.12)rectangle(14.00,2.83);
\draw[line width=1.8pt,rust] (10.89,1.01)--(10.89,2.21)--(13.43,2.21);
\foreach \x in {11.36,11.93,12.5,13.07}{
  \fill[sea] (\x,1.65)circle(2pt);}
\node at(12.14,.58){disk boundary};
\end{tikzpicture}
\caption{The distant conjugate keeps a chosen total charge available while
the disk matrices resolve its multiplicities. A circuit transfers these
matrices to the ordinary registers. A second use of punctures rules out
any remaining logical factor. Truncating the circuit gives a boundary
with the original bulk interactions in the interior.}
\label{uc:flagship-decoder-picture}
\end{figure}

\subsection{Microscopic hypotheses}
Work on the oriented plane, with the positive orientation of the
ordered coordinate axes. After one fixed finite grouping, the spin
algebra is the norm completion $\A$ of
$\A(B)=\bigotimes_{x\in B}B(h_x)$, $B\subset\Z^2$ finite.
On infinite sets $\A(B)$ denotes the norm closure of the local union.
All site dimensions are finite and bounded. A check $P_j$ is the
orthogonal projection onto the passing subspace of a local term
$1-P_j$. The checks commute, have diameter at most an integer $r$ in the sup
metric and have bounded incidence. The sites and checks have finitely
many translation types under a full-rank lattice of periods.

A square torus of side $L$ is compatible if both $L$-fold coordinate
translations are periods. Its Hamiltonian $H_L$ contains the actual
descended terms, with their multiplicities. Write $P_L$ for the product
of all the passing projections, $\G_L=\operatorname{ran}P_L$, and $P_B$
for the product of the checks supported in $B$, extended by identities
as needed. On \emph{every} sufficiently large compatible torus suppose
$P_L\ne0$. There are constants $c>0$ and $b_0<\infty$ independent of
$L$ such that at every placement of a contractible coordinate square
$K$ of side at most $cL$, with $K^+$ its $b_0$-enlargement,
\begin{subequations}\label{b:e:tqo}
\begin{align}
 P_L O P_L &= z_L(O)P_L \quad (O\in\A(K)),\label{eq:tqo1}\\
 \ker\Tr_{K^+\setminus K}P_{K^+}&=\ker\Tr_{K^c}P_L .
 \label{eq:tqo2}
\end{align}
\end{subequations}
We may decrease $c$ to keep the enlarged squares embedded. These are
the square TQO-1 and TQO-2 conditions of Bravyi, Hastings and
Michalakis \cite{BHM}. The second compares \emph{supports} of two
reduced positive matrices. We derive all bounds on the ranks of the
closed codes below.

Fix a specified pure frustration-free plane state $\omega$ obtained
as a local limit of torus ground states. Denote its GNS triple by
$(\pi_0,\HH_0,\Omega)$. A nonzero nondegenerate representation $\pi$
is selected when
\[
 \pi|_{\A(C^c)}\simeq\pi_0|_{\A(C^c)}
\]
unitarily for every translated straight cone $C$, in every direction
and for every opening strictly between $0$ and $2\pi$. We allow all
bounded Hilbert-space intertwiners. We use fusion of disjoint
localizations, counterclockwise exchange and the additive and
projection completions. A finite-statistics object admits bounded
conjugate maps satisfying both snake identities. Write $\C_\omega$
for the resulting finite-statistics category. We construct these
operations below, including formal finite sums in the scalar case.

\begin{theorem}[The physical center]\label{th:main}
The category $\C_\omega$ is a unitary braided fusion category. Its transparent objects
are precisely the finite sums of the simple vacuum. With its canonical unitary
ribbon structure it is modular. A cut of the physical plane gives a
connected commutative separable algebra $A$ with
\begin{equation}\label{p:eq:target}
     \FPdim(A)^2=\FPdim(\C_\omega),\qquad
     \C_\omega\simeq_{\rm br} Z(\C_{\omega,A}).
\end{equation}
Here $\C_{\omega,A}$ is the unitary fusion category of right
$A$-modules. The equivalence is unitary and uses the unitary realization
of the ordinary Drinfeld center. In particular $A$ is a
\emph{Lagrangian algebra} and $\C_\omega$ is Witt trivial.
\end{theorem}

Write $\one$ for the tensor unit and $\VecCat$ for finite-dimensional
Hilbert spaces with their usual exchange. In a unitary fusion category
we use $d_X=\FPdim(X)$, the positive spherical trace
$\Tr_X(1_X)=d_X$ and the global dimension $\sum_x d_x^2$, with $x$
running over the simples. Juxtaposition of objects denotes tensor
product. In a composite $fg$ we apply $g$ first. Inner products
are linear in the second variable.

\subsection{What is compared}\label{b:s:comparison}
We allow the addition on either side of spins in a specified pure
product, with bounded dimensions and bounded density. We call this
\emph{product stabilization}. Registers can be grouped a bounded
distance and assigned to a common positively oriented lattice.
A geometric registration has bounded distortion in both directions.
In blocked coordinates this means site maps with uniformly bounded
steps on neighbors, bounded displacement of their two compositions
from the identity, and uniformly bounded local occupancies. For
matched registers one uses the actual bijection of spin factors,
allowing on-site identifications and bounded groups. The two anchor
maps just describe where those factors sit. Orientation on a torus is
the sign of the induced map on its two ordered periods. We allow a
fixed change of lattice units and use square periods in the resulting
registered coordinates.

Write $(H_1,\omega_1)\sim_{\rm mic}(H_2,\omega_2)$ when, after
these stabilizations and registration, there is \emph{one fixed}
finite common enlargement of the periods with the following
properties.
\begin{enumerate}[(i)]
\item A circuit on the plane identifies the specified pure states
and transports the complete physical sectors, including their
bounded arrows and counterclockwise exchange.
\item On every sufficiently large square torus compatible with this
enlargement a circuit identifies the full stabilized projectors,
\[
  U_L(P_{1,L}\otimes p_{1,L})U_L^*
                   =P_{2,L}\otimes p_{2,L} .
\]
Here $p_{i,L}$ are the product pins. One bound on depth and gate
diameter, allowed to depend on the pair, works on the plane and
on all these tori. A layer consists of unitaries on disjoint sets.
\end{enumerate}
The definition permits the gates to depend on $L$. Our construction
gives one periodic circuit. Conversely a single sufficiently large
positively registered torus witness yields a periodic plane comparison
and its lifts to all square covers
(Lemma~\ref{lem:lift}). The relation prescribes no action on
charges or winding operators. Theorem~\ref{th:mark} realizes any
chosen unitary braided equivalence, including its tensor maps on
multiplicity spaces.

\begin{theorem}[Classification and ordinary normal form]\label{b:t:main}
For systems satisfying the microscopic hypotheses,
\begin{equation}\label{eq:classification}
 (H_1,\omega_1)\sim_{\rm mic}(H_2,\omega_2)
   \quad\Longleftrightarrow\quad
       \C_{\omega_1}\simeq_{\rm br}\C_{\omega_2}
                     \quad\text{unitarily}.
\end{equation}
Every system has an ordinary unitary Levin--Wen representative.
Two systems with equivalent categories can use the same ordinary
representative. Every ordinary center of a unitary fusion category
occurs. On every sufficiently large compatible torus for the
resulting fixed period,
$\rank P_L=|\Irr\C_\omega|$.
\end{theorem}

\begin{theorem}[Vacuum-sector rigidity]\label{b:p:fiber}
If $\C_\omega\simeq\VecCat$, then on \emph{every sufficiently
large originally compatible} square torus the whole ground
projector has rank one and has a product-stable preparation with
uniformly bounded depth and gate diameter. One periodic preparation
works for the specified pure plane vacuum and the complete projectors
on all sufficiently large covers of its base.
\end{theorem}

Theorem~\ref{b:p:fiber} is stronger in its size quantifier than a
formal specialization of Theorem~\ref{b:t:main}. We prove it directly
from the local matrix algebras, without assuming a string-net
representative. To test whether a logical factor survives, we will
need the whole range of a product of face kernels. The same issue
arises earlier when identifying the whole range of the circuit that
copies a graph. These are the two places where control of a single
vacuum vector would leave the classification incomplete.

\subsection{Structure of the proof}
Part I extracts the physical category. Intersecting rings invert
the double-exchange matrix. An algebra represents endpoint preparations.
Two routes around a gap measure the density on each preparation
space and show that this algebra is Lagrangian. Part II transfers
the ordinary labels and their fusion spaces to spins. Part III proves
the classification and separates the two limitations on periods
and sizes. Part IV treats boundaries, interfaces, gapped paths
and stability.

Exact entanglement constraints yield commuting parents
\cite{klrsParent} and, with a gappable boundary, circuits to
string-net states \cite{kr}. For string nets, Morita equivalence
gives explicit circuits \cite{loot}. We start from the given
checks. For the four-leg model we derive the open scalar
identity of \cite{JNPW} from the physical tube action
of \cite{BKI,BKII}.

\paragraph{Where the complete ground space enters.}
Suppose first that we leave a periodic array of holes in the
original system $H$, keeping one prescribed set of rows at each
hole. Let $\mathcal Q_L$ be this larger space, and $\mathcal W_L$
the space of all legal labelings and vertex vectors on an
auxiliary graph, before filling its faces. The local operations
in Sections~\ref{b:s:marks} and~\ref{b:s:split} give the two
identifications
\[
\begin{array}{ccc}
 \mathcal Q_L\otimes |0\rangle &\xrightarrow{\quad U\quad}&
                                      \G_{R,L}\otimes\mathcal W_L \\
 \big\uparrow && \big\uparrow \\
 \G_{H,L}\otimes |0\rangle &\xrightarrow{\quad U\quad}&
                                      \G_{R,L}\otimes\G_{K,L}.
\end{array}
\]
The vertical arrows are inclusions.
Here $K$ is the ordinary model, $R$ the residual system and
we suppress the final change of register coordinates. Both horizontal
arrows are onto. For the upper one the difficulty is to run the
circuit backwards on \emph{every} legal word, for \emph{every}
residual input. We prove local identities in an ordinary disk with
its outer charge free, then transport the identities to the original
spins. This avoids assuming that a locally allowed state of the
original spins extends to a global one. Imposing the healing
projections gives the lower arrow.

Counting charges in this product leaves $R$ with the vacuum
alone. A new array of holes in $R$ now has a different purpose.
It lets us expose the full matrix algebra of a collection of
independent face spaces. Every one of its local generators
acts trivially on the old ground factor. That factor must
therefore be one-dimensional. Section~\ref{b:s:fiber} also
constructs a state that is easy to prepare in both the hole
and the face coordinates. Reversing the exposure on that state
prepares the unique ground line.

\paragraph{Why two models can use the same string net.}
Cut the first model to obtain a fusion category $\F$ and an
equivalence $B_1:\C_1\to Z(\F)$. Given a unitary braided
equivalence $D:\C_1\to\C_2$, we can read the second model's
charges in the same center by $B_1D^{-1}$. The key freedom in
Section~\ref{b:s:marks} is to select the rows at each hole using
this identification. No comparison of the algebras obtained
by cutting the two models separately is required.

\paragraph{Where translation symmetry enters.}
Translations permute finitely many types
(Proposition~\ref{pr:types}). A fixed period enlargement then
allows the same local hop throughout a sublattice. At the slit
in Section~\ref{s:aper} even a one-edge displacement can require
an arbitrarily long detour. A periodic circuit needs more.
A translation fixing the types may still rotate a fusion
multiplicity space. Section~\ref{ss:calibrated-axes} removes this
action. The two toric layers in Section~\ref{b:gl:native} show why
some original sizes can fail. Theorem~\ref{b:p:fiber} reaches all
large original sizes by using two strip lengths.

\clearpage
\tableofcontents
\par\bigskip
\begingroup
\newcommand{\proofpage}[2]{\hyperref[#1]{#2, p.~\pageref*{#1}}}
\noindent{\bfseries Proofs of the main theorems}\par\smallskip
\small
\renewcommand{\arraystretch}{1.22}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\toprule
Theorem~\ref{th:main}
 &\proofpage{eq:retarrow}{Intertwiners}
 &\proofpage{eq:ringinverse}{Ring inverse}
 &\proofpage{eq:gauss-read}{Gap density}
 &\proofpage{uc:marked-center}{Center}\\
Theorem~\ref{b:t:main}
 &\proofpage{lem:placed}{Disk matrices}
 &\proofpage{eq:healed}{Full code}
 &\proofpage{b:s:conclude}{Sufficiency}
 &\proofpage{lp:strict-sector}{Necessity}\\
Theorem~\ref{b:p:fiber}
 &\proofpage{lem:common-line}{Product line}
 &\proofpage{eq:arm}{Arm algebra}
 &\proofpage{eq:array}{Rank one}
 &\proofpage{loc:preparation}{Circuit}\\
\bottomrule
\end{tabular*}\par
\endgroup
\clearpage
\part{The complete physical category}
\noindent
We construct the category of Theorem~\ref{th:main} on finite
omissions of checks. One probe moves a marked charge out of an
annulus. The other moves a charge across a gap in a physical cut.
Both probes act on the same finite spaces, including their
multiplicities.

\section{Finite tests and erasure}\label{s:disks}
\subsection{Products of passing projections}
Omitting a check leaves its spins in place and imposes no condition
on its eigenvalue. All other checks are \emph{retained}. Their joint
$+1$ space is the \emph{passing space}. On an open region impose
only the retained checks fully supported there. An \emph{invariant}
matrix commutes with the retained checks individually. For a
region $B$, $P_B$ imposes its internal checks. For a subspace
$K$, $P_K$ is the orthogonal projection onto $K$.

On disjoint physical regions $K_1,\ldots,K_m$, a matrix invariant
under the retained checks is a sum of products $a_1\cdots a_m$
in which each $a_i$ commutes with every retained check missing
the other regions. Indeed, expand in independent matrix coordinates
on the other factors and commute such a check through the expansion.
The coefficients on $K_i$ lie in its indicated local commutant.
Applying this to each factor puts the original matrix in the tensor
product of these commutants. Thus only checks touching more than
one region can be disturbed by an individual coefficient.

For a finite set of sites $X$, let $J(X)$ index the retained checks
meeting it. Their passing flag and their joint spectral projections
are
\[
 s_X=\prod_{j\in J(X)}P_j,\qquad
 s_\sigma=\prod_{j\in J(X)}P_j^{(\sigma_j)},\qquad
 P_j^{(+)}=P_j,\quad P_j^{(-)}=1-P_j .
\]
For $x\in\A(X)$ the pinching
$\mathscr P(x)=\sum_\sigma s_\sigma x s_\sigma$ is invariant.
It enlarges the support by at most $r$ and is unchanged if disjoint
checks are included. On the passing space $K$ of any representation
only the term $s_X x s_X$ contributes. Thus
\begin{equation}\label{eq:pinch}
             P_K\pi(x)h=\pi(\mathscr P(x))h,\qquad h\in K .
\end{equation}
The same formula holds in every joint eigenspace with the
same map $\mathscr P$. If no retained check meets both $U,V$,
then
\[
           P_K x_Ux_VP_K=P_K x_U P_K x_V P_K.
\]
The checks meeting $V$ commute through $x_U$, and all others
already fix $x_VP_K$. Thus separated correctable sets are
jointly correctable, as in \cite[Lemma~10]{HP}. Here
\emph{correctable} means scalar compression of every supported matrix.

\begin{lemma}[Buffered square erasure]\label{lem:erase}
There is a constant $b$ such that for every plane square $K$ and
$x\in\A(K)$,
\[
            P_{K^{+b}}xP_{K^{+b}}=\omega(x)P_{K^{+b}}.
\]
Here $K^{+b}$ adds $b$ lattice layers. The plane frustration-free state
is unique. It has product expectations on finite supports with no
common touching check.
With nonzero closed codes on all sufficiently large compatible
tori, the buffered scalar relation alone implies both square
conditions, possibly with new constants.
\end{lemma}
\begin{proof}
Use all checks and put $D=K^{+r}$. Choose a compatible torus so
large that $D$ satisfies both square tests and its buffer embeds.
By \eqref{eq:pinch} and \eqref{eq:tqo1}, the invariant
$y=\mathscr P(x)-z_L(x)1$, supported in $D$, annihilates $P_L$.
For any projection $P$ on a system containing $D$,
\[
       yP=0
       \ \Longleftrightarrow\
       \Tr_D\!\big(y^*y\,\Tr_{D^c}P\big)=0
       \ \Longleftrightarrow\
       \operatorname{ran}(\Tr_{D^c}P)\subseteq\ker y .
\]
Here the complement is taken in the system in question. Applying
\eqref{eq:tqo2} to $D$ therefore gives $yP_{D^+}=0$
\cite[Cor.~2.1]{BHM}. Compressing $x$ to this open code restores
the same scalar by \eqref{eq:pinch}. We can take $b=r+\lceil b_0\rceil$.

The open code is nonzero since the closed code passes its tests.
It determines the scalar independently of $L$. Thus all choices of
torus ground states converge locally to the same state $\omega$.
Every frustration-free plane state has these marginals and the
singleton face is pure. For the product assertion insert the closed
projector between the two factors as above and take the local limit.

Conversely choose the square scale small enough for the entire
buffer to embed. Every closed ground state passes that open
test. Thus all open and closed code vectors have the same
marginal on the smaller square, giving both the scalar
compression and equality of reduced supports.
\end{proof}

\subsection{Counting the two coefficient spaces}\label{sec:ranks}
The unknown number of charge types and the dimensions of their
multiplicity spaces enter the same estimate. The two sides of a
matrix inclusion give opposite bounds on the ranks of the same
vectors. Throughout the paper the compression of a set of operators
to a subspace means restriction of its matrix entries. Its image
need not be an algebra.

\begin{lemma}[Two support ranks]\label{lem:cuts}
Let $N\subset M$ be finite-dimensional unital $C^*$-algebras acting on a
Hilbert space $\HH$. Let $D=(d_{b\alpha})$ be their inclusion
matrix, so $d_{b\alpha}$ counts copies of the simple $N$-space
$V_\alpha$ in the defining space of block $b$ of $M$.
On a nonzero closed $K\subset\HH$ let
a finite-dimensional $\mathcal L=\bigoplus_u B(U_u)$ act faithfully and unitally.
Let $p_t\in\mathcal L$ be nonzero orthogonal projections summing
to one, and $R=(r_{ut})$ their ranks on the $U_u$. Suppose that
\[
   P_KN|_K\subseteq\sum_t\CC p_t,\qquad
   P_KM'|_K\subseteq\mathcal L'.
\]
The commutants are taken on $\HH$ and $K$, respectively. Then
\begin{equation}\label{eq:rank-transfer}
              \|R\|_{2\to2}\le\|D\|_{2\to2}.
\end{equation}
In particular, for scalar compression of $N$,
$\dim_\CC\mathcal L\le\|D\|_{2\to2}^2$. If $\mathcal L=B(K)$,
then $\sum_t(\rank p_t)^2\le\|D\|_{2\to2}^2$.
\end{lemma}

\begin{proof}
Write the physical decomposition as
\[
 \HH=\bigoplus_b\left(\bigoplus_\alpha V_\alpha\otimes
                 \CC^{d_{b\alpha}}\right)\otimes W_b .
\]
The left and right actions are $N$ on the $V_\alpha$ and
$M'$ on the $W_b$. Take one copy of each $U_u$ in $K$ and choose
an orthonormal basis $\xi_{uti}$ of it adapted to the $p_t$.
There are $r_{ut}$ choices of $i$.

For $n\in N$, the first compression assumption gives
\[
 \langle\xi_{uti},n\xi_{v s j}\rangle
   =\delta_{uv}\delta_{ts}\delta_{ij}\,\varphi_t(n).
\]
For $w\in M'$ the same formula holds with a state $\psi_u(w)$
depending only on $u$. Indeed, within each $\mathcal L$-block we
selected one copy, and its commutant acts on the multiplicity
coordinate. Apply these identities also to $n^*n'$ and $w^*w'$.
The cyclic spaces of the listed vectors under $N$ are mutually
orthogonal, and so are those under $M'$.

Let $P_{\alpha t}$ be the rank of the $V_\alpha$ density of
$\varphi_t$, and $Q_{bu}$ the rank of the $W_b$ density of $\psi_u$.
These are the ranks of the unnormalized block marginals. Both
are finite, even for infinite $W_b$, by the Schmidt decomposition.
At fixed $u$ each vector $\xi_{uti}$ generates $P_{\alpha t}$
copies of $V_\alpha$ under $N$. Together they can use only the
common right supports of dimensions $Q_{bu}$. At fixed $t$ count
copies of $W_b$ generated by $M'$ inside the common left supports.
The two counts give, respectively,
\[
 \sum_t P_{\alpha t}r_{ut}\le\sum_b d_{b\alpha}Q_{bu},
 \qquad
 \sum_u Q_{bu}r_{ut}\le\sum_\alpha d_{b\alpha}P_{\alpha t}.
\]
Thus $PR^{\mathsf T}\le D^{\mathsf T}Q$ and $QR\le DP$
entrywise. Since the entries are nonnegative,
$PR^{\mathsf T}R\le D^{\mathsf T}DP$.
Take a nonnegative maximizing unit eigenvector $x$ of
$R^{\mathsf T}R$ (absolute values can only increase its Rayleigh
quotient). Every column of $P$ is nonzero, so $Px\ne0$.
Pair the inequality applied to $x$ with $Px$ to obtain
\eqref{eq:rank-transfer}. The special cases use one column and one
row, respectively.
\end{proof}

If only the represented images of $M,N$ act, discard the absent rows
and columns of $D$. This cannot increase its norm. The second
commutation hypothesis holds whenever the matrices of $\mathcal L$
lift to elements of $M$ reducing $K$. In particular, divide the spins
as $E,S,J$ and take $M=B(h_S\otimes h_J)$ and $N=B(h_S)$ with
their implicit identities. If $S$ compresses scalarly and the
compressed $E$-matrices commute with $\mathcal L$, then
\begin{equation}\label{eq:geometric}
                \dim_\CC\mathcal L\le(\dim h_J)^2 .
\end{equation}
The same conclusion holds with an arbitrary multiplicity for the
physical matrix algebra, provided that the full complementary
commutant is used.

\paragraph{Removing a set of spins.}
Here is one local operation for two purposes. We will read a
charge on a surrounding strip and clear long strips near a cone.
The normalization is that of transpose recovery
\cite[Eq.~(4)]{Transpose}, \cite[(15), Cor.~3.4]{BKKInfinite}.
We need to use only the checks touching the erased set.

\begin{lemma}\label{lem:collar}
For finite $I$ let $q$ be the product of retained checks meeting
$I$, and $J$ their sites outside $I$. There is a completely
positive contraction $R_I$ acting just on $I\cup J$ and erasing
$I$ from the support. In any representation with joint passing
projection $Q$, suppose $x$ reduces $Q$ and its restriction
commutes with $Q\A(I)Q$. Then $R_I(x)Q=xQ$, also for $x^*$.
\end{lemma}
\begin{proof}
Average conjugation over the clock and shift powers $u$ on $I$,
including the identity. The average $\tau(y)=\mathbb E_u\,uyu^*$
replaces the $I$ factor by its normalized trace times one. Put
\[
     z=\tau(q),\qquad a=\tau(qxq),\qquad
     R_I(x)=z^{-1/2}a z^{-1/2}
\]
with inverse zero on the kernel. This completely positive
map is tensored with the identity map outside $I\cup J$.
Every output has the form $1_I\otimes y$, and the image of
$1$ is the support projection of $z$. Let $p$ impose all remaining
retained checks, so $Q=pq$. Then $p$ commutes with $u,q$ and
with $qxq$ since $p qxq=Qxq=xQ=qxQ=qxq p$. Consequently
$p$ commutes with $z,a$ and $zp=\tau(Q)$, $ap=\tau(QxQ)$.

In the middle step below commute $QxQ$ past $Qu^*Q$ on the code.
\[
 aQ=\mathbb E_u\,u(QxQ)(Qu^*Q)
    =\mathbb E_u\,u(Qu^*Q)(QxQ)=zxQ.
\]
Averaging the two ends once more gives $azp=zap$, since
$a,z$ commute with the averaging unitaries. On $p$ we can
therefore move both inverse square roots to the left. Moreover
$\tau(Q)$ dominates a positive multiple of $Q$ by the identity
term. Since $xQ$ has range in $Q$,
\[
 R_I(x)Q=z^{-1}aQ=1_{(0,\infty)}(z)\,xQ=xQ .
\]
Only the finite matrix $z$ on $J$ is inverted.
\end{proof}

\paragraph{The closed torus.}
Choose $q=\max(4,\lceil2/c\rceil)$. On a coordinate circle take the
union $W$ of $q$ bands of width $r+1$ starting at $\lfloor jL/q\rfloor$
and its $r$-neighborhood $W'$. For large $L$ put
\[
 E=W^c\times W^c,\qquad
 S=\big(W\times(W')^c\big)\cup\big((W')^c\times W\big).
\]
Each set is a union of mutually more than $r$-separated rectangles
of side at most $\lceil L/q\rceil\le cL$. In the second set the
trimming separates the perpendicular strips. Each union is
correctable by \eqref{eq:tqo1} and check insertion. The remaining
set $J$ lies in $W'\times W'$, with at most $q^2(3r+1)^2$ sites.
Apply \eqref{eq:geometric} to $K=\G_L$ and $\mathcal L=B(K)$.
We obtain the uniform bound
\begin{equation}\label{b:p1:rank}
                  \rank P_L\le\dim h_J\le g
\end{equation}
for a constant $g$. This is the grid argument of Bravyi,
Poulin and Terhal \cite{BPT} with the square scale in
\eqref{eq:tqo1}.

\paragraph{Passing states and finite witnesses.}
We will need to use a relation in a disk even when its exterior
carries defects. For a retained family on the plane or a half-plane,
let $\mathcal I$ be the union of the finite local algebras of
invariant matrices. A finite box \emph{witnesses} a relation if it
holds on every vector passing the retained checks in that box.
Take the quotient by the ideal of
$x\in\mathcal I$ with $xQ_U=0$ for some finite box $U$, where $Q_U$
is the product of retained checks supported there. The ideal is
two-sided and self-adjoint by commutation. The kernel in each fixed
local algebra stabilizes since its increasing subspaces are finite
dimensional. A single box thus witnesses every relation on a fixed
footprint. Let $B$ be the completion of the increasing finite
quotient images. We use such quotients for families admitting a
passing state.

Every retained check becomes the identity in $B$. The map on
local spin matrices
\[
          \A\longrightarrow B,\qquad
          a\longmapsto\Theta(a)=[s_Xa s_X]=[\mathscr P(a)]
          \quad (a\in\A(X))
\]
is thus independent of the choice of $X$. Using a common $X$ for
a matrix of entries shows complete positivity. Since $\Theta(1)=1$,
it extends by continuity. On invariants it is the quotient
homomorphism. For general $a,b$ we must compress the product $ab$
as a whole, since the intermediate state may violate a check.
\par
Let $\Gamma:\A\to B(\mathcal H)$ be a unital completely
positive map multiplicative on the local invariants. Their images
preserve the common passing space $K$ of the projections
$\Gamma(P_j)$. On $K$ they kill the finite invariant kernel, so
they induce a representation $\beta$ of $B$. The touching
projections belong to the multiplicative domain, giving
\begin{equation}\label{eq:measured-face}
 P_K\Gamma(a)|_K=\Gamma(s_Xa s_X)|_K=\beta(\Theta(a)).
\end{equation}
In the GNS representation of a passing state its cyclic vector
lies in $K$. Thus every such state factors through $\Theta$, and
conversely each state of $B$ gives a passing state. Restriction to
the dense invariant images gives the inverse.
A pure quotient state extends to a pure physical state, since
the passing states form a face.

\paragraph{Lifting a matrix with prescribed input and output.}
Call a projection prescribing a local input or output a \emph{flag}.
For example, one can require an omitted check to pass again.
For a quotient $\pi:D\to L$ of a finite local invariant algebra
take the $*$-section $j$ on its surviving simple summands, with
central unit $d=j(1)$. A lift $j(T)$ acts by zero on the discarded
summands, so $j\pi(b)=db$ for $b\in D$. Include the actual
flags $q_0,q_1$ in $D$ before choosing this section. Then
\begin{equation}\label{eq:finite-flag}
                   j\bigl(\pi(q_1)T\pi(q_0)\bigr)=q_1j(T)q_0 .
\end{equation}
In particular a quotient unitary $u$ lifts to the physical unitary
$j(u)+1-d$. A witnessing box will also be called a \emph{certificate}.
One box works for every invariant relation with fixed support and
omissions, by the kernel stabilization above. If the relation
requires an input flag, apply this assertion to the difference
multiplied on the \emph{right} by the flag. Coefficients may vary
from one period translate to another. The box can still be
translated unchanged, and spectators outside it are unrestricted.

\section{Punctures, markers and spectators}\label{s:charges}
In an irreducible plane representation $\pi_t$ let
\[
 K_{t,S}=\Big(\bigwedge_{j\notin S}\pi_t(P_j)\Big)\HH_t .
\]
Call $t=[\pi_t]$ a \emph{type} if $K_{t,S}\ne0$ for some finite $S$.
At this point we impose no exterior criterion on $\pi_t$. The index
$t$ specifies a representation, whereas a \emph{syndrome} fixes the
check eigenvalues, including those in $S$. A single type may have
many vectors of the same syndrome. Write $L_S$ for the invariant
quotient with $S$ omitted.

\begin{proposition}\label{pr:def}
For omissions in $s$ squares of radius $a$, the invariant quotient is
\begin{equation}\label{eq:def}
                    L_S=\bigoplus_{t:K_{t,S}\ne0} B(K_{t,S}),
\end{equation}
with dimension bounded in terms of $s,a$ and the interaction. A single finite local invariant section realizes all its matrices.
\end{proposition}
\begin{proof}
Surround the omissions by $D=[-n,n]^2$ and let $K$ be the
code on $U=[-4n,4n]^2$ with these omissions. In each coordinate
shade the bands of half-width $a+2r+2b+4$ at the hole centers and
at both ends of $D$. Fill gaps of width at most $10(r+b+1)$.
The number and widths of the bands are bounded in terms of $s,a$
and the fixed microscopic constants. The unshaded rectangles $M$
are jointly correctable. Each fits inside a square in $U$ with its
buffer avoiding every omission. Keep the longer projection and
extend in the other coordinate. The retained projection is already
separated from all hole coordinates in its direction. Apply
Lemma~\ref{lem:erase} and check insertion.

Use the same argument on strips where just one coordinate is in
a band, keeping the other projection. Put strips shorter than the
band width into $J$, along with band intersections and a trim of
$2r+b+2$ at each end of every strip. The remaining strips $S_0$
are mutually more than $r$ apart and jointly correctable. Thus
$D=M\sqcup S_0\sqcup J$ with bounded $|J|$.

Let $\mathcal L$ be the image on $K$ of the invariant algebra in
$D$. Put $F=U\setminus D$. No retained check meets both $M$ and
$F$. For $x$ on $M$ and $y$ on $F$, check insertion gives
\[
     P_Kxy|_K=(P_K x|_K)(P_Ky|_K)=\omega(x)P_K y|_K .
\]
Thus compression of the full complementary algebra on $M\cup F$
gives just the compressed $F$-matrices. These commute with
$\mathcal L$ since the invariants in $D$ reduce $K$ and commute
with $y$ before compression. In \eqref{eq:geometric} use
$E=M\cup F$, the correctable set $S_0$ and the bounded remainder
$J$. This gives $\dim_\CC\mathcal L\le(\dim h_J)^2$. The invariant image in
the plane quotient is a quotient of this image. Increasing $n$
now exhausts it, so it stabilizes in a finite box.

For nonzero $h\in K_{t,S}$, irreducibility gives
$\overline{\pi_t(\A)h}=\HH_t$. Compressing this orbit by
\eqref{eq:pinch} gives $\overline{L_Sh}=K_{t,S}$. Thus the
finite algebra acts there irreducibly, as a full matrix block
with multiplicity one. Every block occurs by pure extension of
a vector state. Conversely, corresponding vectors in two
realizations of the same block agree on all local matrices by
\eqref{eq:pinch}. Cyclicity makes the representations equivalent.
\end{proof}

We can also read the type just outside a square containing the
holes. Here the same check insertion explains both localization
and the bound on the number of types.

\begin{proposition}\label{pr:types}
There are finitely many types. They have distinguishing effects
on shells of fixed width at every sufficiently large radius about
a common omission. A finite-index period lattice fixes all types
individually.
\end{proposition}
\begin{proof}
For any finite list use the direct sum $\pi=\bigoplus_t\pi_t$,
let $S$ be the union of the witnessing omissions, and put
$K=\bigoplus_t K_{t,S}$, $Q=P_K$. Surround $S$ and a section of
$L_S$ by a square $I$ of any sufficiently large radius $R$. Let
$J$ be the sites outside $I$ of retained checks touching $I$.
The central type projections have orthogonal lifts $x_t$ in
$I$ by the section. Their restrictions commute with $Q\A(I)Q$
by the direct sum. Thus $R_I(x_t)$ on $J$ from
Lemma~\ref{lem:collar} still have the required values on $K$.
They sum to at most one. Dephasing by \eqref{eq:pinch} gives
invariant effects $Z_t$ with the same properties, enlarged by
just one range and still clear of the holes.

Take one unit vector $\xi_t$ per type in $K$ and let $K_0$ be
their span. Set $E_t=R_I(x_t)$. For $Y\in\pi(\A(J))'$ and $s\ne t$,
\[
 \langle\xi_t,Y\xi_s\rangle
     =\langle\xi_t,Y E_t\xi_s\rangle=0 ,
 \qquad E_t\xi_s=\delta_{ts}\xi_s .
\]
Thus the full commutant, including any exterior multiplicity,
compresses diagonally on $K_0$. Subdivide
the sides of the strip of width $r$ outside $I$ into a bounded
number of pieces of length at most $R/8$, setting aside bounded
junctions $J_0$ at the cuts and corners. Use just the sites of
$J$ in this partition. The trimmed pieces fit in buffered
squares away from the omissions and can be made mutually more
than $r$ apart. Their union compresses scalarly by
Lemma~\ref{lem:erase} and check insertion. Now take
$M=\pi(\A(J))$, $N$ the matrices of the trimmed pieces and
$\mathcal L$ the diagonal algebra on $K_0$. The inclusion has
multiplicity $\dim h_{J_0}$, so Lemma~\ref{lem:cuts} bounds the
list length by $(\dim h_{J_0})^2$, independently of $R,S$.
Since the list was arbitrary this proves finiteness. Period
translations permute the types. The kernel of this permutation
action has finite index.
\end{proof}

\subsection{Uniform support for matrices and their tests}\label{ss:tree}

Two locality questions go in opposite directions. Can we make
a matrix of $L_S$ close to the holes? Can we detect a false
matrix identity without testing the whole exterior? The same
operation answers both questions. We leave separated openings
along a cut and gather them along a tree on one side of it.

Write $N_h(D)$ for the closed Euclidean $h$-neighborhood of a
plane set, using just its lattice sites for a spin algebra.
A rectangle has sides parallel to the axes. On $K_{t,S}$ we
write $x$ for the action of $\pi_t(x)$, even when $x$ sends
vectors out of this space.

\begin{theorem}[A uniform collar]\label{th:tree}
There is a model constant $c_0$ with the following properties.
Let $D$ be bounded, nonempty and contain the supports of all checks
in the finite omission $S$.
\begin{enumerate}[(i)]
\item If $D$ is path connected, $L_S$ has a local $*$-section
supported in $N_{c_0}(D)$.
\item If $D$ is a rectangle or a disk and $x$ is any matrix in
$\A(D)$, then
\begin{equation}\label{eq:local-test}
 xK_{t,S}=0\quad\text{for every }t
 \quad\Longleftrightarrow\quad
 x\prod_{\substack{j\notin S\\\supp P_j\subset N_{c_0}(D)}}P_j=0.
\end{equation}
\end{enumerate}
In particular the collar is independent of the diameter of $D$
and of the number and density of the omitted checks.
\end{theorem}

\begin{proof}
The initial sections in Proposition~\ref{pr:def} give existence
without control of support. We use them first for a few fixed
omissions only. The resulting local operations will gather many
omissions at a single vertex. Keeping every branch of this
operation will let us put an arbitrary input back together.
\par
\emph{Combining two openings.}
Let $\ell>1$ exceed the Euclidean check diameter and the erasure
buffer. Set $w=10\ell$, $a=10w$. At a vertex $v$ allow a fixed
set $T_v$ of omitted checks including all checks meeting
$N_{2a}(v)$. Make it large enough to admit a reference unit
vector $h_{t,v}$ in every type, with the vacuum vector for
$\one$. Take translates by axial periods fixing the types.

For vertices $v,z$ choose an orthonormal basis $(e_{ti})_i$
of each $K_{t,T_v\cup T_z}$. In $L_{T_v\cup T_z}$ take the matrix
$|h_{t,z}\rangle\langle e_{ti}|$ in block $t$, zero elsewhere.
Lift these matrices by a common section and denote them by
$R_j$, $j=(t,i)$. On the passing space with these two omissions,
\[
     \sum_j R_j^*R_j=1,\qquad
     \left(\prod_{i\in T_v\setminus T_z}P_i\right)R_j=R_j .
\]
The second equality also holds on the full spins if we include
the output flag in the section. The first equality says that
$\xi\mapsto (R_j\xi)_j$ is an isometry. A finite witness makes
this true with arbitrary additional defects outside the witness.
No single branch need preserve the norm.

First use short steps by a common period on either axis in
either direction. Choose a multiple $d$ of this period larger
than twice the reach of all their witnesses, supports and
omitted checks. Use the same construction at distance $d$
for a last step. Fix also a local section at each single
opening by translating one such section. Now choose a square
grid of pitch $L$, a multiple of the period much larger than
$a$ and all these bounds, including those for the last step
and the single opening. To combine two neighboring
grid openings, take short steps from one towards the other
until the last step applies. The parent opening can be occupied throughout.
For the short steps it remains beyond their witnesses.

Consequently on a finite grid tree we can leave only the root
open. Start with the leaves, using every branch of the operation
on each edge. Intermediate vacancies may be added since their
checks already pass. For the resulting words $V_\alpha$ we have
\begin{equation}\label{eq:tree-sum}
                 \sum_\alpha V_\alpha^* V_\alpha=1
\end{equation}
on the input space. Indeed, sum $V_\alpha^*V_\alpha$ over the
last branch first. Its input has exactly the passing flags
needed for the two-opening identity. Iterating removes all the
branches in reverse order. The supports and tests lie within
distance $L$ of the tree, so further omissions outside this
neighborhood are unrestricted. In particular $d$, the tests
for the step of length $d$, and then $L$ have all been fixed
\emph{before} we choose the tree.

\emph{Cutting the plane.}
Take $H=100L$ and call the grid cells meeting $N_H(D)$ inner.
Use closed cells to decide contact, with a fixed assignment
of sites on grid lines to incident cells. The interface with
the outer cells consists of grid edges at distances between
$H$ and $H+2L$ from $D$.
On each such edge take the $w$-neighborhood of the segment
remaining after trimming $a$ from each end. Let $I$ be the
union of these strips (Figure~\ref{fig:cone-strips}).

Allow omissions near $D$ within $3L$, and also beyond
$N_{2H}(D)$. On the corresponding passing spaces $I$ is
correctable. Its pieces are check-separated and fit in
buffered squares missing the omissions. Let $U$ be any
local invariant for these omissions. Apply Lemma~\ref{lem:collar}
to remove $I$, then pinch in the retained checks. Neither
operation changes the action on passing vectors. Expand the
result across the interface as in Section~\ref{s:disks},
\begin{equation}\label{eq:gridcut}
                         \sum_j A_j B_j ,
\end{equation}
with $A_j$ inside and $B_j$ outside. Apart from its own
side's omissions each factor can disturb checks only at
the interface vertices, within the $T_v$. Indeed a check
meeting both supports must cross a grid edge there. Away
from its trimmed ends the strip excludes the check even
after the one-range pinching.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\begin{scope}[x=.91cm,y=.91cm]
\fill[sea!8] (0,0)--(3,0)--(3,1)--(4,1)--(4,3)--(2,3)--(2,4)--(0,4)--cycle;
\draw[step=1,gray!40,thin] (0,0) grid (6,4);
\draw[thick,ink] (3,0)--(3,1)--(4,1)--(4,3)--(2,3)--(2,4);
\foreach \x/\y/\p/\q in {3/0/3/1,3/1/4/1,4/1/4/2,4/2/4/3,4/3/3/3,3/3/2/3,2/3/2/4}{
 \draw[line width=5pt,linkblue!60] ($(\x,\y)!.21!(\p,\q)$)--($(\x,\y)!.79!(\p,\q)$);
}
\draw[line width=1pt,sea,->] (3.86,1.94)--(3,1.94)--(2,1.94)--(1,1.94)--(.22,1.94);
\draw[line width=1pt,rust,->] (4.14,2.06)--(5,2.06)--(5,3)--(5.83,3);
\foreach \x/\y in {3/0,3/1,4/1,4/2,4/3,3/3,2/3,2/4}{
 \filldraw[fill=white,draw=ink,thick] (\x,\y)circle(.112);
}
\node[sea,fill=sea!8,inner sep=2pt] at (1.1,2.48){inner tree};
\node[rust,fill=white,inner sep=2pt] at (4.87,3.48){outer tree};
\node[anchor=east] at (2.55,.48){strip in $I$};
\draw (2.54,.48)--(2.88,.48);
\node at (4.98,1.09){$T_v$};
\draw (4.67,1.09)--(4.14,1.02);
\end{scope}
\begin{scope}[shift={(6.58,.18)}]
\node[ink] at (3.52,3.18){Combining adjacent openings};
\foreach \y in {.28,1.40,2.47}{
 \draw[gray!70] (.32,\y)--(6.68,\y);
 \foreach \x in {.32,6.68}{\filldraw[fill=white,draw=ink,thick] (\x,\y)circle(.12);}
}
\foreach \x/\y in {.32/2.47,6.68/2.47,4.92/1.4,6.68/1.4,6.68/.28}{
 \fill[rust] (\x,\y)circle(.105);
}
\foreach \x in {.53,1.3,2.07,2.84,3.61,4.38}{
 \draw[sea,->,thick] (\x,2.5) to[bend left=32] (\x+.54,2.5);}
\node[below] at (2.83,2.43){short steps};
\draw[linkblue,thick,->] (5.06,1.48) to[bend left=28] (6.48,1.48);
\draw[<->,ink] (4.92,1.09)--(6.68,1.09) node[below,midway]{$d$};
\node[above] at (2.35,.32){child restored};
\node[below] at (6.59,.14){parent};
\end{scope}
\end{tikzpicture}
\caption{A piece of the grid interface and the operation on one
edge. Removing the blue strips leaves possible violations only
in bounded openings. The two trees are used in different
arguments. A filled dot on the right allows the entire omission,
including the possibility of no violation.}
\label{fig:cone-strips}
\end{figure}
\emph{Inward, to make the matrix.}
Take a grid vertex $o$ within $2L$ of $D$.
The inner cells have a connected edge graph since $N_H(D)$
is path connected. Add $T_o$ to $S$. For any
$k\in K_{t,S\cup T_o}$ take a local invariant $U$ with
$U h_{t,o}=k$ by Proposition~\ref{pr:def}. At first this
matrix can have arbitrarily large support. In \eqref{eq:gridcut}
the vectors $B_j h_{t,o}$ pass all checks except at the
interface vertices and $o$. Use an inner grid tree through
these vertices, rooted at $o$. Then
\[
 B_j h_{t,o}
     =\sum_\alpha V_\alpha^* V_\alpha B_j h_{t,o},
       \qquad V_\alpha B_j h_{t,o}\in K_{t,T_o}.
\]
Choose $D_{j\alpha}$ in the fixed section at $o$ with
$D_{j\alpha}h_{t,o}=V_\alpha B_jh_{t,o}$. Substitution removes
the exterior operators from the column.
\[
 k=\sum_j A_j B_jh_{t,o}
   =\left(\sum_{j,\alpha} A_jV_\alpha^*D_{j\alpha}\right)h_{t,o}.
\]
The matrix in parentheses has support in $N_{2H}(D)$. We used the
tree only on the vectors $B_jh_{t,o}$, so it need not commute
with $A_j$.

To get the column alone, first apply the root line projection
and the passing flags in $S\setminus T_o$. On the whole direct
sum with $S\cup T_o$ omitted this selects just $h_{t,o}$.
Pinching the resulting column in the retained checks preserves
its action by \eqref{eq:pinch}. Products with adjoints now give
every matrix. Impose the extra passing flags in $T_o\setminus S$
at both ends and take the section of the resulting local
surjection. This proves (i).

\emph{Outward, to test a matrix.}
Now suppose $x$ kills all $K_{t,S}$. Even for a noninvariant $x$,
$s_Xx^*x s_X$ with $X=\supp x$ is invariant and zero in $L_S$
by Proposition~\ref{pr:def}. A witness containing the touching
checks therefore satisfies
$\|x\xi\|^2=\langle \xi,s_Xx^*x s_X\xi\rangle=0$
on its passing space. This first witness may be very large.

Let $Q$ be the product in \eqref{eq:local-test} with $c_0=3H$.
Vectors $Qb\Omega$ with $b$ local span densely in its range.
Their possible failures lie in $S$ and a finite set outside
$N_{2H}(D)$, since any check reaching inside this neighborhood
lies within $N_{3H}(D)$. By Proposition~\ref{pr:def} write
$Qb\Omega=U\Omega$ for an invariant with these omissions
and apply \eqref{eq:gridcut}.

Each $A_j\Omega$ has omissions only in $S$ and at the interface
vertices. The outer cells connect to infinity. Indeed for a
rectangle or disk one can move any exterior cell out along
a coordinate direction of increasing distance, then join
the paths outside a large square. Use an exterior tree
gathering the interface vertices at a root so far beyond the
first witness that its entire opening misses that witness.
The tree misses $S$ and $x$ with all its margins. Its output
$V_\alpha A_j\Omega$ passes the first test, so
$xV_\alpha A_j\Omega=0$. Now use \eqref{eq:tree-sum} on
$A_j\Omega$. Since $x$ commutes with $B_j$ and the outer tree,
\[
    xQb\Omega
       =\sum_j B_j x A_j\Omega
       =\sum_{j,\alpha}B_j V_\alpha^* x V_\alpha A_j\Omega=0 .
\]
Density and faithfulness on finite spin matrices give $xQ=0$.
The converse follows since $Q$ fixes every $K_{t,S}$.
\end{proof}

\subsection{Localizing all finite defect vectors}\label{ss:cone}
Write $\mathcal R(C)=\pi_0(\A(C))''$. For a straight cone of axis
$u$ and opening $\theta$ let $C[s]$ move the apex back along $u$
by $s/\sin(\theta/2)$. Each bounding line then moves out by $s$.
We allow either boundary convention.

\begin{proposition}[Bounded spread Haag duality]\label{pr:spread}
One constant $s$ works for all straight cones in
\begin{equation}\label{eq:enlarged-duality}
 \mathcal R(C^c)'\subseteq\mathcal R(N_{s/2}(C))\subseteq\mathcal R(C[s]).
\end{equation}
\end{proposition}
The last enlargement uses the convention of
\cite[Sec.~2.2, Assumption~1]{BKII}. It contains the Euclidean
neighborhood with room to spare, for both the intersection
and the union of two half-planes. This assertion concerns
the vacuum representation. A state carrying a single
nonabelian charge can fail even approximate duality
\cite[Thm.~6.2, Cor.~6.3]{WW}. For exact duality on
cone-like regions and after grouping sites see
\cite[Thm.~4.1.4, Cor.~4.1.6]{OPR} and \cite{R98NPW}.
The relation to approximate duality is studied in \cite{Almost}.

\begin{proof}
For any path connected region $B$ and $X\in\mathcal R(B^c)'$,
$X\Omega$ passes all checks missing $B$. The projections allowing
arbitrary finite omissions increase strongly to one on $\HH_0$,
by the local vacuum vectors. Applying them to $X\Omega$ leaves
only finite omissions meeting $B$. Join their contact points
by finitely many paths in $B$ and include their check supports
by adding bounded segments. By Theorem~\ref{th:tree}(i) a
vacuum column on this bounded connected set makes each projected
vector from $\Omega$ within $N_k(B)$, for a fixed $k$ larger
than $c_0$ plus the check diameter. Thus
\[
                   X\Omega\in\overline{\A(N_k(B))\Omega}.
\]
Use this for $B=C$ and for $B=E=N_{s/2}(C)^c$ with $s=10k$.
The latter region is path connected. Distances from a cone
scale along rays from its tip, so one can go out radially
and join by an arc of a sufficiently large circle in the
complementary sector. Take $Y\in\mathcal R(E^c)'$.
The two regions $N_k(C),N_k(E)$ are check-separated. By
the product formula of Lemma~\ref{lem:erase},
\[
                x\Omega\otimes y\Omega\longmapsto xy\Omega
\]
extends to an isometry $W$ on the tensor product of the two
cyclic spaces. For $y$ supported in $N_k(E)$,
$Xy\Omega=yX\Omega=W(X\Omega\otimes y\Omega)$, by first
approximating $X\Omega$ with $y$ fixed. Now approximate
$Y\Omega$ in the second factor. Boundedness of $X$ and $W$
gives
\[
             XY\Omega=W(X\Omega\otimes Y\Omega)=YX\Omega ,
\]
the last equality by reversing the roles. No norm bound on the
approximating operators is needed. For $x,y$ supported in $C,E$
respectively, apply the same argument to $Xx,Yy$. As $x$
commutes with $Y$ and $y$ with $X$, this gives $[X,Y]xy\Omega=0$.
Spins in the remaining strip commute with both, so density
gives $[X,Y]=0$. The bicommutant theorem gives
\eqref{eq:enlarged-duality}.
\end{proof}

\paragraph{A reference line.}
Choose a common finite omission $F$ and a unit vector
$h_t\in K_{t,F}$ of definite syndrome for each type. Use the
plane vacuum for $\one$. For $S\subset U$, restoring checks
gives $L_S=pL_Up$ with $p=\prod_{j\in U\setminus S}P_j$,
by \eqref{eq:def}. Suppose that the algebras $L_S$ act unitally
on spaces $E_S$, with $E_S=pE_U$ and the actions related by
these corners.

A single line suffices to read the multiplicity of an entire
block. In $E_F$ let $M_t$ be the range of the matrix
$|h_t\rangle\langle h_t|$. The same $M_t$ works for every $S$,
including those not containing $F$. There are compatible unitaries
\begin{equation}\label{eq:reference}
 \bigoplus_t K_{t,S}\otimes M_t\longrightarrow E_S,\qquad
             k\otimes v\longmapsto (|k\rangle\langle h_t|)v .
\end{equation}
Here $|k\rangle\langle h_t|$ belongs to the $t$-block for
$S\cup F$ and is zero on the other blocks. In that algebra
\[
 (|k\rangle\langle h_t|)^*\,|l\rangle\langle h_s|
       =\delta_{ts}\langle k,l\rangle\,|h_t\rangle\langle h_t|
\]
with different types interpreted as orthogonal. This gives the
isometry. Summing the range projections over orthonormal bases
of the $K_{t,S}$ gives the $S$-constraint inside $S\cup F$,
proving surjectivity. Enlarging the union extends each matrix
by zero with the extra flags on both sides.

Here is the resulting comparison for two routes $B,C$. Let
$V_{tj}$ and $W_{tj}$ be the actual incoming and outgoing rectangular
reference rows, isometric on their respective reference fibers and
with orthogonal final ranges. If the routes carry each column by
$BV_{tj}=W_{tj}B_t$ and $CV_{tj}=W_{tj}C_t$ on those fibers,
then for $h=\sum V_{tj}\xi_{tj}$ and $h'=\sum V_{tj}\eta_{tj}$,
\begin{equation}\label{eq:rectgram}
            \langle Bh,Ch'\rangle
             =\sum_{t,j}\langle B_t\xi_{tj},C_t\eta_{tj}\rangle .
\end{equation}
This follows by multiplying the outgoing reference matrices and
their adjoints. Equality of the two routes on the occupied
references yields equality on the full incoming space. Disjoint
support from the local rectangles and preservation of their
source and target flags verify the two column identities
in the applications below.

\paragraph{Keeping a background of checks.}
We will use the same rows with or without part of the plane
held permanently in its passing space. Let $R$ be the set of
checks held fixed and assume that all reference omissions are
outside $R$. In each $\HH_t$ write $P_t^R$ for the common
passing projection for $R$. Let $\Gamma$ be a unital completely
positive map into $B(\mathcal H)$, sending these checks to one
and multiplicative on the local $R$-invariants. All $P_j$ belong
to this last algebra by commutation. In particular the $\Gamma(P_j)$
are commuting projections. Put
$E_S=(\bigwedge_{j\notin S}\Gamma(P_j))\mathcal H$ for finite
omissions $S$ outside $R$. The invariants for the checks off $S$
are $R$-invariant, so \eqref{eq:measured-face} gives an action of
$L_S$ on $E_S$. For a raw $a$ its compression
$P_{E_S}\Gamma(a)|_{E_S}$ in \eqref{eq:reference} is
\[
       \bigoplus_t(P_{K_{t,S}}\pi_t(a)|_{K_{t,S}})\otimes 1_{M_t}.
\]
The row identifications agree under enlargement since the
extra passing flags cut out exactly the smaller space. On the
joint reference $M=\bigoplus_t h_t\otimes M_t$ this gives
\begin{equation}\label{eq:one-reference}
 P_M\Gamma(a)|_M=\bigoplus_t\langle h_t,\pi_t(a)h_t\rangle1_{M_t}.
\end{equation}
The union of the $K_{t,S}$ is dense in $P_t^R\HH_t$. Indeed
$h_t$ is cyclic, and projecting $\pi_t(a)h_t$ for local $a$
uses only the finitely many checks of $R$ meeting its support.
Consequently if $\bigcup_S E_S$ is dense, the same rows give
on the whole space
\begin{equation}\label{eq:background}
   \Gamma(a)=\bigoplus_t(P_t^R\pi_t(a)|_{P_t^R\HH_t})\otimes1_{M_t}.
\end{equation}
In particular a plane representation with dense finite
excitations is the direct sum of the $\pi_t$ with these
multiplicities, by taking $R=\varnothing$.

The corresponding cyclic comparison needs only the readings
on $M$. Let $b$ be a representation of a $*$-algebra $D$,
and $(b_t,H_t,h_t)$ cyclic triples for $D$. Suppose
\[
 P_M b(d)|_M=\bigoplus_t\langle h_t,b_t(d)h_t\rangle\,1_{M_t}
       \quad(d\in D)
\]
and $b(D)M$ spans densely. Then
\begin{equation}\label{eq:cyclic-columns}
         b_t(d)h_t\otimes\xi\longmapsto b(d)\xi,\qquad \xi\in M_t,
\end{equation}
extends to a unitary intertwiner. Indeed apply the readings
to $d^*e$ for all $d,e\in D$ and use density.

\paragraph{Two exterior tails.}\label{pr:tails}
Bols and Vadnerkar found a finite-excitation vector in each irreducible
quantum-double sector by using two exteriors \cite[Prop.~5.2]{BV}.
Bols and Kj{\ae}r used the same idea for Levin--Wen models
\cite[Prop.~8.1]{BKI}. We need density in an arbitrary selected
representation $\pi$. Choose two narrow cones at distance greater
than $r$. Every check misses at least one cone. Thus the sets
$J_i$ of checks supported in their respective complements cover
all checks. For an increasing finite exhaustion $S_n$ put
\[
 E_{i,n}=\bigwedge_{j\in J_i\setminus S_n}\pi(P_j),\qquad
 E_{1,n}E_{2,n}=\bigwedge_{j\notin S_n}\pi(P_j).
\]
Each $E_{i,n}$ increases strongly to $1$. Indeed the assertion
holds on local vacuum vectors and hence on $\HH_0$. Each meet
is a strong limit of products in one exterior, so exterior
unitary equivalence transfers the assertion to $\pi$. The two
unitaries can be different. The product still tends strongly
to $1$. Thus \eqref{eq:background} with $R=\varnothing$
exhausts $\pi$, and one exterior equivalence already implies
separability.

Throughout the rest of the proof we consider the nonscalar case. If all checks
are identities, \eqref{eq:tqo1} forces every site algebra to be scalar. The
vacuum is the sole selected representation before additive completion, its finite
completion is $\mathrm{Hilb}_{\rm fd}$ with the usual symmetric exchange, and
$A=\one$, $\F=\mathrm{Hilb}_{\rm fd}$ give both conclusions. In this case a
half-braiding on a finite Hilbert space is fixed by its unit component and
naturality on the inclusions of scalar lines.

\paragraph{Rectangles with more holes outside.}
Write $D^{+h}$ for a rectangle padded by $h$ on each side.
There is one $h$ with the following rule, also if the holes
are recorded by positions with bounded patches around them.
Represent $L_S$ inside $D^{+h}$ when $D$ contains all the
positions of $S$. Allow any further omissions $T$ outside
$D^{+2h}$, with the same convention on positions. The
representatives give a well-defined unital inclusion
\begin{equation}\label{eq:rectincl}
                          L_S\longrightarrow L_{S\cup T}.
\end{equation}
Use Theorem~\ref{th:tree}(i), taking $h$ larger than $c_0$
plus the patch radii. Part (ii) on $D^{+h}$ proves independence
of the representatives, multiplication and preservation of
the identity, even on the open test in $D^{+2h}$. In particular
the central unit of the section acts as one in the larger
quotient. For injectivity, restore $T$ with
$p=\prod_{j\in T}P_j$. Compressing the image of $a\in L_S$
to $pL_{S\cup T}p$ gives back $a$ in the corner coordinates of
\eqref{eq:def}. Nested inclusions therefore compose for nested
rectangles with these clearances, and separated rectangles
have commuting images. One may include actual local flags in
the section and take their corners. In particular the input and
output configurations can differ.
A whole word of operations supported within $D^{+h}$ can be
compared with a single representative by the very same test,
after imposing the input flags. The bound does not grow
with the number of positions or steps.

\subsection{Mobility and a neutral pair}

The empty configuration is the vacuum. Use a common patch
$s$ for the lines of \eqref{eq:reference} and write
$c_s=\prod_{j\in s}P_j$ for its vacancy. Include the syndrome
projections $F_\sigma$ in the local algebra of a section onto
$L_s$. Equation~\eqref{eq:finite-flag} lifts each nonvacuum
line $a$ of syndrome $\sigma$ to a genuine projection
$w_s^a\le F_\sigma$. These orthogonal lifts commute with
every check, since those in $s$ have definite values on
$F_\sigma$. They miss $c_s$, as all checks passing gives
only the vacuum. Use $w_s^\one=c_s$.

Choose a coarse period lattice fixing the types and
separating these patches and projections. In $L_{s,t}$
the two isolated $a$ lines at $s,t$ lie in the same
simple block. Include $w_s^a c_t$ and $c_s w_t^a$ in
the finite algebra of the section. For $a\ne\one$ lift
their matrix unit to
$M=(c_s w_t^a)M(w_s^a c_t)$.
For any partial isometry with orthogonal source and
target projections write
\[
                         S(M)=M+M^*+1-M^*M-MM^* .
\]
On $\operatorname{ran}(M^*M)\oplus\operatorname{ran}(MM^*)$
this unitary exchanges the two subspaces by $M$ and $M^*$.
It fixes their orthogonal complement. For the hop above this
includes the fully passing input, and $S(M)$ commutes with
every check off $s,t$. A finite
certificate gives the two line actions with arbitrary spectators
outside the box. We use this form of the physical hop below.

The compensating particle can be found at a cut of one
such rectangle. Put $s,t$ on the horizontal row, equally
far from the origin on opposite sides. Use the representative
of $M$ in the fixed padding of $[s,t]$ from \eqref{eq:rectincl}.
The isolated unit vector $h_s$ has vacuum state on the right
half-plane. Every finite right support fits in a square there
whose buffer misses $s$.

Expand $M=\sum_j L_j R_j$ across the vertical cut at the
origin, with independent left coefficients. Each $R_j$
satisfies $w_t^a R_j=R_j$ and commutes with every wholly
right check off $t$. Since $Mh_s\ne0$, some $R_jh_s$ is
nonzero. For this coefficient the right marginal gives
\[
      \|R_j\Omega\|^2=\omega(R_j^*R_j)=\|R_jh_s\|^2>0 .
\]
In $R_j\Omega$ new failures away from $t$ require a check
crossing the cut and reaching the padded segment. They lie
in a fixed patch $T$ at the origin, independent of $|s-t|$.
Enlarge $T$ to include the standard marker patch there.

Resolve the identity of $L_T$ into lines and take matrix
units from each to the standard line of the same type $b$
at the origin, with the other flags restored. For the vacuum
use the fully passing line. By \eqref{eq:rectincl} these
operations are available with $t$ present, taking the
initial separation large enough. Some output is nonzero.
It is a pair $b,a$ in the vacuum block. A nonvacuum
singleton cannot be in that block, so $b\ne\one$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.88cm,y=.68cm,>=Stealth,font=\small]
\fill[sea!6](-6,-1.21)rectangle(0,1.21);
\fill[linkblue!5](0,-1.21)rectangle(6.45,1.21);
\fill[rust!12](-.33,-1.21) rectangle(.33,1.21);
\draw[ink,dashed](0,-1.4)--(0,1.4);
\draw[sea,thick](-4.5,.1)--(-.07,.1);
\draw[linkblue,thick](.07,.1)--(4.5,.1);
\foreach \i/\j in {-4.5/s,4.5/t}
 {\fill[ink] (\i,.1) circle(2pt);\node[below]at(\i,.01){$\j$};}
\foreach \j in {-.76,-.27,.59}
 {\draw[rust,thick,rounded corners=1pt](-.29,\j)rectangle(.23,\j+.32);}
\node[above]at(-2.25,.13){$L_j$};
\node[above]at(2.25,.13){$R_j$};
\node[rust,anchor=west]at(.58,-.67){resolve $T$ to $b$};
\end{tikzpicture}
\caption{From $s$ to $t$ the whole matrix unit transports
one charge. On its own the right coefficient can leave
extra defects only at the cut.}\label{fig:finite-ext}
\end{figure}

\section{The marked category and physical statistics}\label{s:statistics}
We use these swaps first on configurations of finitely many marked lines. Each swap comes with a finite square on which its action on the selected lines is fixed. Section~\ref{ss:scan} then sends a line to infinity and obtains a representation of the full plane. In a neutral pair the stationary line has the charge conjugate to the one sent away.

\subsection{Configuration spaces and morphisms}
Choose a unit vector on each isolated marker line. Normalize a
forward hop to carry the source vector to the target vector and
use its adjoint for the reverse edge. Along each vertical line
choose the vectors successively so the vertical gate is periodic.
An empty elementary plaquette now has holonomy one on the isolated
line. On the finite union of possible holes, impose the source
marker and all the vacancies. The difference from the identity
vanishes in every type block with these input flags. By
\eqref{eq:rectincl} one clearance suffices for all these plaquettes.

Place a word $X=(a_1,\ldots,a_m)$ at positions
$0,L,\ldots,(m-1)L$ on a horizontal row. Choose $L$ larger than
the individual certificates. For a common finite omission $S$
containing the marker patches let $q_X$ impose the markers
$w_{s_i}^{a_i}$ and restore all other omissions in $S$. Write
\[
             V_X^t=q_X K_{t,S}.
\]
Restoring extra flags leaves this space unchanged. It records the
multiplicity of the total $t$ with one specified line at each
position. Indeed the separated full matrix algebras of the individual
cores act together on $K_{t,S}$ when $S$ is the union of the cores.
In the block of local types $(a_i)$ this action factors off the
tensor product of the individual spaces $K_{a_i,s_i}$, and the
chosen lines leave just the multiplicity factor. In particular
$V_{(a)}^t$ is a line for $t=a$ and zero otherwise. The empty word
has only the vacuum line.

For two configurations take $S$ large enough for both of them.
The rectangular corner $q_Y L_S q_X$ gives
\begin{equation}\label{eq:hom}
           \Hom_{\mathrm{mk}}(X,Y)=\bigoplus_t\Hom_{\CC}(V_X^t,V_Y^t).
\end{equation}
In particular an arrow has a physical representative and its
adjoint is represented by the adjoint matrix. A matrix unit can
replace one chosen line by another of the same type, including
a line in a cluster with that total. Its isometry on the source
line persists with any spectators outside its certificate.

\paragraph{One clearance for point motions.}
Use steps of the coarse lattice. Let $d$ bound all single-step
supports and plaquette witnesses, including the flags. Take
$L\ge 100(d+1)$, and use paths keeping this clearance
$100(d+1)$ in the sup metric, with one unit step at a time.
A homotopy with separations above $20(d+1)$ gives equality of
the transports. Indeed subdivide the parameter square until
each coordinate varies by less than one on a cell. Round its
vertices to the lattice, retaining the boundary steps up to
subdivision and backtracks. Connect neighboring vertices by
coordinate steps, one strand at a time. Around any cell the
different strands move in disjoint boxes, so reorder their
steps and fill each small loop by empty plaquettes.

In particular transport $P$ between ordered layouts on a
horizontal line is canonical, as is rigid transport $T$ by
translations. Both allowed parameter spaces are convex.
On a row one may always make the moves by shifting to the
right in order from right to left, or to the left in the
opposite order, going through a common enlargement if needed.
For translations round the simultaneous steps as above.
More generally we can use any braid homotopy. Dilate its
compact image until it has the required clearance. The
original paths compare with their dilates by scaling from
one, using ordered transport at the moving row endpoints.
This homotopy has the smaller clearance required for rounding.
We may also increase the reference spacing $L$ at any time.

\paragraph{Matrices in adjacent intervals.}
Use the columns of a row of pitch $L$ as slots. Vacant
slots impose $c_s$. On any interval all the marked matrices
of \eqref{eq:hom}, including rectangular ones with different
vacancies, are corners of its $L_S$. Take $L$ also much
larger than $h$ of \eqref{eq:rectincl}. Matrices of adjacent
intervals now act together by that inclusion. Restoring
vacancies gives the very same marked spaces on a shorter
list.

For a matrix $g:X\to Y$ let $g_s=T_Y(s)gT_X(s)^*$ in the
rigidly displaced layouts. Write $T_X(s',s)$ for one further
step. On isolated blocks, and then with spectators by
\eqref{eq:rectincl} on the padded step rectangle, we have
\[
                 T_Y(s',s)g_s=g_{s'}T_X(s',s).
\]
The input flags are those of the displaced $X$. This identity
can be iterated even when the resulting path winds around
another charge. It uses the transported matrix, whose entries
need not be the literal spatial translates of the original ones.

To tensor $f:X\to X'$ and $g:Y\to Y'$, place them in
two successive intervals, each long enough for both words
of its own matrix. Apply their product, identifying
the source and target with the concatenated words by ordered
transport. Adding slots or changing the positions within an
interval has exactly the effect of these same ordered moves
by \eqref{eq:rectincl}. Intervals can be enlarged by sliding
the right packet farther right, using the moving-matrix
identity. Thus any two choices compare in common larger
intervals. For composition use common intervals throughout.
Commutation gives interchange, and reversal gives the dagger.
For three factors, use three consecutive intervals and apply
the nested inclusion rule. Both bracketings are the product
of the same three matrices, with the same ordered endpoints.
This proves strict associativity with the empty word as unit.

\paragraph{Exchanging packets.}
For packets hold the chosen internal spacings fixed on their rigid
journeys. Separate their centers beyond the diameters and witnesses
of the packets before the exchange. Varying internal spacings on
the row, with the other packets parked farther away if needed, is
the ordered transport already proved.

Expand two packets on the row, exchange them counterclockwise and
return in the new order. This defines $c_{X,Y}$. The two hexagons
are the two ways to carry a disk past two ordered disks, opening
the double disk into the successive crossings of its constituents.
For naturality choose the disks to contain the representatives and
the moving-matrix witnesses for the given arrows. Along the rigid
paths the step identities move these arrows from the start to the
finish. Reversing the gates gives the inverse, which is the adjoint.
The construction therefore gives a unitary braiding before taking
direct sums and splitting projections.

\paragraph{From a neutral pair to two snake identities.}
In the additive projection completion of \eqref{eq:hom}, each
rank-one part of $V_X^t$ is equivalent to the singleton $t$,
with the empty word representing $\one$. A word with zero
fibers is zero. Thus we have a finite list of simples. For each
nonvacuum simple $X$ the compensating pair gives an isometry
$s:\one\to XY$ with $Y$ simple, using the exchange if necessary.
Such a map could serve as one half of a duality only if the
contraction with the other half is nonzero. We test this by
inserting the pair at many positions and counting simple
multiplicities $\ell(W)=\sum_t\dim\Hom(t,W)$.

Set $s'=c_{Y,X}^{-1}s:\one\to YX$ and
$(s^*\otimes1_X)(1_X\otimes s')=z1_X$. Into each of the $n$ slots of
$H_n=X^{n-1}$ insert $s$, then move its new $Y$ past the entire suffix, giving the isometries
\[
 T_i=1_{X^i}\otimes
     (1_X\otimes c_{Y,X^{n-1-i}})(s\otimes1_{X^{n-1-i}})
       :H_n\longrightarrow X^nY,\qquad 0\le i<n .
\]
Compute $T_i^*T_j$ for $i<j$. The first $i$ copies of $X$
factor out. The common crossings with the last $n-1-j$ copies
cancel by the hexagon and unitarity. Put $K=X^{j-i-1}$. The
remaining map $XK\to KX$ is
\begin{align*}
 &(s^*\otimes1_{KX})(1_X\otimes c_{Y,KX}^{-1})(1_{XK}\otimes s)\\
 &=(s^*\otimes1_{KX})(1_X\otimes c_{Y,K}^{-1}\otimes1_X)(1_{XK}\otimes s')\\
 &=(1_K\otimes s^*\otimes1_X)(c_{X,K}\otimes1_{YX})(1_{XK}\otimes s')
    =z\,c_{X,K}.
\end{align*}
The second equality uses $(1_K\otimes s^*)c_{XY,K}=s^*\otimes1_K$
and expands the crossing of $XY$ with $K$. This proof moves the second
strand of the neutral pair. Etingof and Penneys give a
general braid comparison and rigidity criterion \cite[Lemma~2.3, Thm.~1.1]{EP}.

If $z=0$, the $T_i$ have orthogonal ranges. Every $H_n$ is
nonzero, since $1_W\otimes s$ embeds $W$ in $WXY$ and so $WX$
cannot vanish for nonzero $W$. Put $m=\max_D\ell(DXY)$ over
the simple list. Decomposing the $H_n$ factor in $H_nXY$
would give
\[
          n\ell(H_n)\le\ell(H_nXY)
             =\sum_D\dim\Hom(D,H_n)\ell(DXY)\le m\ell(H_n),
\]
impossible for $n>m$. Thus $u=z^{-1}s'$ and $e=s^*$ satisfy
$(e\otimes1_X)(1_X\otimes u)=1_X$. For the other snake put
$t=(1_Y\otimes e)(u\otimes1_Y)$. Contracting the middle two
strands in $u\otimes u$ gives $(t\otimes1_X)u=u$ by the first
snake. Since $u\ne0$ and $Y$ is simple, $t=1_Y$. This proves
rigidity. Write $\mathscr M$ for the resulting unitary braided
fusion category.

\subsection{Taking a marked packet to infinity}\label{ss:scan}
On a marked line the hops already transport the charge. To
obtain a spin endomorphism we also need to know what the same
scan does to an arbitrary local excitation. One step with a
fresh \emph{second half} will produce the required outgoing line
whatever the input on the first half.

Fix $a\ne\one$ and use a long axial step from $p$ to $q$ with
midpoint $z$ on the coarse lattice. Let both halves be much
longer than the fixed clearances in \eqref{eq:rectincl} and
the elementary motion bounds. Use the matrix unit $M$ for
$a_p\to a_q$ on the whole interval, phased to agree with
the elementary hops on the isolated line. Thus they also
agree with any spectators outside its fixed padding.

On the second half use the vacuum column $N$ making the
normalized pair $\bar a_z a_q$. Existence on these positions
follows by ordered transport and motion of the pair. Use
\eqref{eq:finite-flag} and \eqref{eq:rectincl} to choose the
lift of $N$, and define the step $G_{pq}$ by
\[
 N=(w_z^{\bar a}w_q^a)N(c_zc_q),\qquad
 G_{pq}=S(N)S(M).
\]
The step uses just the two padded intervals, with $S(N)$ missing $p$.
Each swap commutes with all checks off its endpoints.

Suppose only that the second half with its padding passes.
Putting $e=M^*M\le c_q$ gives on the full spins
\begin{equation}\label{eq:fresh-hop}
                     S(M)c_q=M+(c_q-e).
\end{equation}
Let $F$ impose all the checks in the padded second half,
including the vacancies at $z,q$. On $MF$ the marker at $q$
has type $a$ and $z$ passes. Hence $S(N)$ is the identity
there, since $c_z w_q^a$ is orthogonal to both supports of
$N$. The component $(c_q-e)F$ still passes every check of
$F$, since $e$ commutes with them. Thus $S(N)$ acts there by
$N$ by the finite test for the pair column. We obtain
\[
        G_{pq}F=MF+N(c_q-e)F,\qquad
        w_q^aG_{pq}F=G_{pq}F .
\]
These branches are orthogonal at $z$. Outside $q$ the only
possible new failures are at $p,z$. If the entire padded step
passes away from the prescribed marker at $p$, the certificate
for $M$ gives $e=1$ on that input. The gate and its inverse
then implement marked transport in the two directions.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.93cm,y=.67cm,font=\small,>=Stealth]
 \fill[sea!9] (4.9,-1.32) rectangle (11.51,1.94);
 \fill[rust!10] (-.48,-1.32) rectangle (1.12,1.94);
 \draw[gray,thick] (0,1.21)--(11,1.21) (0,-.66)--(11,-.66);
 \draw[ink,very thick,->] (.22,1.21)--(10.73,1.21);
 \foreach \x/\l in {0/p,5.5/z,11/q}{
    \draw[ink,fill=white](\x,1.21) circle (1.9pt);
    \node[above]at(\x,1.37){$\l$};}
 \fill[sea](11,1.21)circle(2.3pt);
 \node[above]at(3.2,1.29){$M$};
 \node[below]at(3.05,-.76){$c_q-e$};
 \draw[sea,thick,->](8.25,0) to[bend right=13] (5.68,-.61);
 \draw[sea,thick,->](8.25,0) to[bend left=13] (10.82,-.61);
 \node[above,sea]at(8.25,-.06){$N$};
 \fill[sea](5.5,-.66)circle(2.3pt) (11,-.66)circle(2.3pt);
 \node[below]at(5.5,-.75){$\bar a$};
 \node[below]at(11,-.75){$a$};
 \node[right]at(11.47,1.21){$a$};
\end{tikzpicture}
\caption{The two terms in \eqref{eq:fresh-hop}. Only the
right window must be fresh. The second swap fixes the
transported charge above and supplies a pair below. No
measurement is made.}\label{fig:loader}
\end{figure}

For a prescribed cone repeat a coordinate-monotone staircase
of such steps in a rational direction strictly inside it.
For a word $X$ scan its nonvacuum letters on parallel
vertical tracks with a common step length and disjoint padded
strips. Write $V_n=V_{X,n}$ for the product of the unitary
prefixes through level $n$. On any vector
of $\mathcal D=\bigcup_T K_{\one,T}$ take a step beyond all
initial defects. Its second half is fresh. Every subsequent
step has its \emph{whole} window fresh except for the
incoming marker. Indeed the preceding midpoint stays at
least half a step behind, also at right-angle turns, and
all earlier gates commute with the checks ahead off their
endpoints. The argument applies to arbitrary superpositions
and entanglement across tracks. For pair creation and transport in
ordinary models see \cite[Sec.~6.4, Lemma~7.6]{BKI}.

\paragraph{Returning the whole spin representation.}
A local spin vector can leave defects behind the advancing charge. We first identify the entire passing space for each finite stationary omission. Its simple reference lines then determine all bounded arrows between the scans.

For local $O$, $\rho_X(O)=V_n^* O V_n$ stabilizes as the later
gates escape. This defines a unital endomorphism of the full
spin algebra fixing the tube exterior. Use the identity for
the empty word. Let $K_n(T;X)\subset\HH_0$ impose the current markers and
all checks off their patches and a fixed stationary omission
$T$. Once the moving witnesses clear $T$ each step takes this
space onto the next one. On the cleared lines the pair
swap fixes the outgoing marker, and the other swap is
marked transport in both directions. Hence
$R_X(T)=V_n^*K_n(T;X)$ is then constant. Each of these spaces
is contained in $\mathcal D$ by finiteness of the prefix.
Conversely, for $\xi\in\mathcal D$ the fresh-step argument gives
some finite $T$ containing all stationary defects left behind.
Thus $\bigcup_T R_X(T)=\mathcal D$.

Put $E_X(T)=\bigwedge_{j\notin T}\rho_X(P_j)$. It fixes $R_X(T)$,
since we can test each fixed $j$ at a level beyond it. For
$\xi\in R_X(T')$ this leaves just a finite test. Choose one
level $n$ beyond $T\cup T'$ to obtain
\[
 E_X(T)\xi
    = V_n^*\!\left(\prod_{j\in T'\setminus T}P_j\right)V_n\xi
    \in R_X(T).
\]
Hence the projection maps a dense subspace into the closed
space it fixes. This proves the equality on the whole Hilbert
space,
\begin{equation}\label{eq:retnew}
 \{\xi\in\HH_0:\rho_X(P_j)\xi=\xi\ (j\notin T)\}
          =R_X(T)=V_n^*K_n(T;X)\qquad(n\text{ beyond }T).
\end{equation}
A stationary marker at $T$ imposes the same additional projection
on both sides once its support is cleared. In particular, imposing
the reference line $h_t$ of \eqref{eq:reference} leaves a neutral
configuration consisting of $t$ and the moving packet $X$.
The multiplicity of $\pi_t$ in $\rho_X$ is therefore
$\dim\Hom(\one,tX)=\dim V_X^{\bar t}$. The stationary type is dual to
the outgoing total.

We specify the coordinates in this last identification. For
upward scans put the stationary reference to the left, bring the
outgoing packet along a path to its right, and use the inverse
path for evaluation. One may fix the path at a single clear level
and extend it by the actual upward motion at every later level.
The moving-matrix identity transports the packet arrow through
this common path. For each finite comparison take the transverse
clearance larger than its witnesses. The choices can be made in
the same homotopy class, by expanding the layout along the
ordered row. For a singleton in any other direction we will need
only the dimension of the returned pair space.

\paragraph{The moving matrix on stationary reference lines.}
Let $M_t(X)$ be the returned space with stationary reference $h_t$.
In these coordinates it is $\Hom(\one,tX)$. By
\eqref{eq:reference} the columns $|k\rangle\langle h_t|$ reach
every row of every finite omission space. Hence the vectors
$\rho_X(d)z$, for $d$ local and $z\in M_t(X)$ as $t$ varies,
span densely.

Let $b_n$ be uniformly bounded spin matrices supported outside each fixed compact for all sufficiently large $n$. For the two scan prefixes $V_{X,n},V_{Y,n}$, each local $d$ commutes with $b_n$ once cleared, and both prefix conjugations have then stabilized. Thus, eventually for each $d$,
\begin{equation}\label{eq:retarrow}
 T_n=V_{Y,n}^*b_nV_{X,n},\qquad T_n\rho_X(d)=\rho_Y(d)T_n .
\end{equation}
Thus it suffices to prove convergence on the $M_t(X)$.
Indeed, on each generating vector $\rho_X(d)z$ the sequence
equals $\rho_Y(d)T_n z$ eventually, and
$\sup_n\|T_n\|=\sup_n\|b_n\|<\infty$. The strong limit on the
whole space intertwines the representations. Apply the same
test to the adjoints on $M_t(Y)$ for strong-$*$ convergence.
If both returns stabilize on every stationary omission space,
they stabilize pointwise on $\mathcal D$.

For marked packets $X,Y$ in parallel arrays, translate the two fixed layouts together and choose the section of their whole rectangular matrix space there. Its lift of $f:X\to Y$ has norm at most $\|f\|$ and its adjoint lifts $f^*$. At a cleared level the moving-matrix identity following \eqref{eq:hom} gives its action on $M_t(X)$ as $z\mapsto(1_t\otimes f)z$. One certificate works for this section, and the moving layouts eventually clear every one of the finitely many fixed stationary markers. The reverse action is $1_t\otimes f^*$. Hence \eqref{eq:retarrow} converges in the strong-$*$ topology to $\mathscr S(f)$, in the cone algebra whenever it contains the prefixes and gates. Products, identities and adjoints have their marked values on the generating spaces.

Bend the stationary strand using the already constructed conjugate of $t$. The two actions fit in the commutative diagram
\[
 \begin{array}{ccc}
   \Hom(\one,tX)&\xrightarrow{\;1_t\otimes f\;}&\Hom(\one,tY)\\
   \big\downarrow{\scriptstyle\cong}&&\big\downarrow{\scriptstyle\cong}\\[-2pt]
   \Hom(\bar t,X)&\xrightarrow{\;u\mapsto fu\;}&\Hom(\bar t,Y).
 \end{array}
\]
For standard cups $\bar R_t:\one\to t\bar t$ the inverse
bend on $u:\bar t\to X$ is proportional to
$(1_t\otimes u)\bar R_t$. With the isometry inner product on
$\Hom(\bar t,X)$ the unitary normalization divides this last
vector by $\sqrt{d_t}$. The same scalar occurs on both sides
of the diagram.

By \eqref{eq:reference} and Schur's lemma the entire space
of bounded spin intertwiners is
\[
 \Hom(\rho_X,\rho_Y)
     \simeq \bigoplus_t 1_{\HH_t}\otimes
          \Hom_{\CC}\big(M_t(X),M_t(Y)\big).
\]
In the bottom row of the diagram, \eqref{eq:hom} supplies these
matrices independently for every $\bar t$. Thus $\mathscr S$
is fully faithful. Its $*$-map on endomorphisms is isometric at
every matrix level. Apply this to $f^*f$ for the rectangular
norms. In particular a normalized $\bar a,a$ pair is cyclic
for a simple $a$ scan. For Levin--Wen models such stabilization
gives the arrows and transporters of
\cite[Secs.~5.1--5.2,~6.1.2]{BKII}.

\paragraph{Every localization and every arrow.}
The scan of a single $a$ realizes the irreducible $\pi_{\bar a}$
in \emph{any} of the directions above. Indeed its returned
multiplicity for $t$ is $\dim\Hom(\one,ta)=\delta_{t,\bar a}$,
independent of the direction. Start far enough inside a prescribed
cone that the whole tube lies there. This proves the exterior
criterion for every simple. The realization of sums is given below.

Here are the consequences for the physical tensor construction of
\cite[Sec.~2.2]{BKII}. Fix a forbidden direction. The weak cone
algebras $\mathcal R(C)$ for cones whose angular closures miss
this direction form a directed family. One can widen the angular
interval slightly and move the apex back to contain finitely many
given cones. Write $\mathcal B_{\rm dir}$ for the norm closure
of their union, suppressing the faithful $\pi_0$.

Any selected representation has a unique extension normal on
these cone algebras. On each one use the exterior unitary for
a disjoint cone, then use weak density on inclusions. When the
representative fixes the exterior of an allowed cone, its
extension sends $\mathcal R(C)$ into $\mathcal R(C[s])$ for
each larger $C$. Indeed the images of the spins in $C$ commute
with all exterior spins and Proposition~\ref{pr:spread} applies.
Thus it defines an endomorphism $\widehat\rho$ of
$\mathcal B_{\rm dir}$. Every bounded intertwiner between
representatives localized in a common $C$ lies in
$\mathcal R(C[s])$ by the same commutation and intertwines the
extensions by normality. This includes arbitrary changes of
localized representatives. For the actual scans one may even
keep $C$ itself if it contains all gates, by the prefix formula.

\subsection{Disjoint fusion and the sense of exchange}\label{ss:returnedbraid}
Work first with upward vertical layouts and exclude the downward
direction. Use composition of the extensions for the tensor on
objects. On arrows $S:X\to X'$ and $T:Y\to Y'$ it is
$S\boxtimes T=S\widehat\rho_X(T)=\widehat\rho_{X'}(T)S$.
On disjoint tubes the prefix unitaries commute and each extension
fixes the other weak tube algebra. Thus the combined scan is the
product. The same holds for arrows supported on the two separate
tubes, by taking the two strong limits on bounded sets.

Use a common level coordinate on vertical scans. Increase
the horizontal spacing $L$ by ordered transport so that even
adjacent tracks, including a one-step sideways move, have
disjoint gate and witness neighborhoods. Write $X_r$ for the
layout starting at $r$ and $p_X=L|X|$ for its length, including
one final gap. Then $(XY)_r=X_r Y_{r+p_X}$.

Let $D_X(r,s)$ be the returned unitary for ordered displacement
from $r$ to $s$. Its remote matrix in \eqref{eq:retarrow} can
be the actual horizontal hops. For one step compare consecutive
levels by the empty plaquettes, in both directions. Longer
motions compose, with the intermediate prefixes cancelling.
In particular $D_X(s,t)D_X(r,s)=D_X(r,t)$. Disjointness for
one step and then interchange give
\[
 D_{XY}(r,s)=D_X(r,s)\boxtimes D_Y(r+p_X,s+p_X).
\]
Suppress zero starting coordinates. Slide only the second packet
to obtain the tensor comparison
\[
 J_{X,Y}=1\boxtimes D_Y(0,p_X):
        \rho_X\rho_Y\longrightarrow\rho_{XY}.
\]
Both composites for three packets are now
$1\boxtimes D_Y(0,p_X)\boxtimes D_Z(0,p_X+p_Y)$.
Empty displacements are identities.

For $f:X\to X'$ and $g:Y\to Y'$ naturality requires
\[
  \mathscr S(f\otimes g)J_{X,Y}
       =J_{X',Y'}\big(\mathscr S(f)\boxtimes\mathscr S(g)\big).
\]
Move the second packet first to $u$ beyond the matrices and
witnesses for both configurations. At that spacing disjointness
identifies the product of the returned arrows with the returned
product. Moving back from $u$ to $p_X$ on the input or $p_{X'}$
on the output misses the first packet. These moves are precisely
the ordered transports in the marked tensor, proving the identity.

The physical exchange uses the clockwise displacement of the
second localization relative to the first, avoiding the
forbidden direction. In the notation of \cite[Sec.~2.2.3,
Eq.~(1)]{BKII} it is $V^*\widehat\rho(V)$, where $V$ moves the
second charge clockwise to a cone whose spread enlargement is
disjoint from the enlarged first cone. Recall why this works.
Separated localized maps commute on each of the two sets of
spins and the remaining spins, hence on the chart by normality.
If $V,W$ end in a common separated cone, $VW^*$ belongs to its
spread enlargement and is fixed by the first map. The expression
is therefore unchanged. Smaller cones along the open clockwise
interval compare any two choices by overlapping steps, with
apices displaced to maintain the margins. The same argument
for rectangular arrows between the final localizations gives
naturality. For a composite, displacing both constituents into
that cone, or using the composition of the first two maps,
gives the two hexagons by the tensor formula
\cite[Lemmas~2.13--2.15]{BKII}.

To compare two forbidden directions, work with representatives
localized in a single narrow cone avoiding both directions. Every
object can be placed there. Products stay localized there and
are transportable, since one can move both factors by tensoring
their intertwiners into an allowed subcone of any prescribed cone.
On all larger cones common to the two choices the extensions
coincide by normality. This suffices for the products on local
spins and for the tensor of arrows, using the spread enlargement.
For the exchange take a short clockwise angular interval avoiding
both directions, and put its target cone far enough away.
The same $V$ then works in both formulas. Thus both tensor
categories, with all their bounded arrows, have the same full
braided subcategory meeting every equivalence class.

\paragraph{The sign after restoring the reference positions.}
The clockwise displacement above specifies where an auxiliary
localization is put. To read the braid on marks we must also
restore their reference order. Call the first two positions
$\mathrm L=0$ and $\mathrm R=L$. Take an upward $a$ on the left
and $b$ on the right, with $L$ large compared with the spread.
The physical exchange on this disjoint pair is the identity.
Indeed put the two vertical tracks in a common narrow upward
cone. Tilt the second to a clockwise cone beyond it, starting
far to the right. The old right track and this new cone fit in
a cone with vertical left boundary whose spread enlargement
still misses the left track. Hence the left scan fixes the
actual intertwiner $V$ by Proposition~\ref{pr:spread}.
Write $\varepsilon$ for physical exchange and
$U_a=D_a(0,L)$, $U_b=D_b(L,0)$. Naturality at this
disjoint pair gives
\[
 J_{b,a}\varepsilon(\rho_a,\rho_b)J_{a,b}^*
       =U_b\boxtimes U_a=U_b\widehat\rho_{b,\mathrm R}(U_a).
\]
Write $A_{i,n},B_{i,n}$ for the vertical prefixes of $a,b$
from $i=\mathrm L,\mathrm R$. The horizontal caps $d_{a,n}$ and
$d_{b,m}$ go from left to right at level $n$ and right to left
at level $m$. The approximants in \eqref{eq:retarrow} are
\[
  u_{a,n}=A_{\mathrm R,n}^*d_{a,n}A_{\mathrm L,n},
  \qquad u_{b,m}=B_{\mathrm L,m}^*d_{b,m}B_{\mathrm R,m}.
\]
Fix $h$ larger than the gate and cap buffers and let $m=n+h$.
All later gates miss $u_{a,n}$, so on that operator
$\widehat\rho_{b,\mathrm R}$ is conjugation by $B_{\mathrm R,m}^*$
on the left and $B_{\mathrm R,m}$ on the right. With
$B_{i,m:n}=B_{i,m}B_{i,n}^*$ we get
\begin{align*}
 u_{b,m}\widehat\rho_{b,\mathrm R}(u_{a,n})
 &=B_{\mathrm L,m}^* d_{b,m}A_{\mathrm R,n}^*
             d_{a,n}A_{\mathrm L,n}B_{\mathrm R,m}\\
 &= (A_{\mathrm R,n}B_{\mathrm L,n})^*
      \big[B_{\mathrm L,m:n}^*d_{b,m}d_{a,n}B_{\mathrm R,m:n}\big]
          (A_{\mathrm L,n}B_{\mathrm R,n}).
\end{align*}
The first equality cancels adjacent $B_{\mathrm R,m}$ factors.
In the second, $A_{\mathrm R,n}^*$ can pass the higher cap and
the opposite track. The two outer parentheses are exactly the
output and input prefixes at level $n$. As $n\to\infty$, normality
on the common upward cone and bounded strong-$*$ multiplication
give the limit $U_b\widehat\rho_{b,\mathrm R}(U_a)$.

On $z\in M_t(ab)=\Hom(\one,t\,ab)$ the bracketed rectangle
eventually lies beyond the stationary marker. Read from right
to left, $b$ rises, $a$ passes below it, and $b$ moves left and
descends. The vector from $a$ to $b$ turns counterclockwise by
a half turn (Figure~\ref{fig:two-height}). The output is
$(1_t\otimes c_{a,b})z$. By \eqref{eq:retarrow} these references
determine the full intertwiner, giving
\[
       J_{b,a}\varepsilon(\rho_a,\rho_b)J_{a,b}^*
                           =\mathscr S(c_{a,b}).
\]
Naturality and the hexagons extend the comparison to all packets.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.87cm,y=.69cm,>=Stealth,font=\small]
\draw[gray,densely dotted] (-1,0)--(4.5,0) (-1,1.65)--(4.5,1.65);
\node[left] at (-1,0){$n$}; \node[left] at (-1,1.65){$m$};
\draw[line width=1.1pt,teal!68!black,->] (0,0)--(3.55,0)
 node[midway,below] {$a$};
\draw[line width=1.1pt,orange!82!black,->] (3.7,.08)--(3.7,1.65);
\draw[line width=1.1pt,orange!82!black,->] (3.7,1.65)--(0,1.65)
 node[midway,above] {$b$};
\draw[line width=1.1pt,orange!82!black,->] (0,1.65)--(0,.13);
\fill (0,0) circle (1.6pt);\fill (3.7,0) circle (1.6pt);
\node[below] at (0,-.11){$\mathrm L$};\node[below] at (3.7,-.11){$\mathrm R$};
\end{tikzpicture}
\caption{The two prescribed caps after cancelling the common vertical
prefixes. First $b$ rises at $\mathrm R$. Then $a$ crosses below it, and $b$
returns on the upper cap and descends at $\mathrm L$. The displacement from
$a$ to $b$ turns from right to left through the upper half-plane.}
\label{fig:two-height}
\end{figure}

\paragraph{Matrix units in a spare subcone.}\label{pr:spare}
Choose disjoint translates of a proper check of footprint dimension $d$ and normalized rank $0<t<1$. Such a check exists by nonzero ground rank and \eqref{eq:tqo1} in the nonscalar periodic case. Group $k$ copies with $t^k\le1/d$. After a local unitary their joint passing space lies in $|0\rangle\otimes\CC^{d^{k-1}}$. The resulting $d$-level spin coordinates, one per group, have value zero outside finitely many groups on every local vacuum vector. Let $E$ be their joint zero projection. For every finite string $x$, an onsite permutation $U_x$ carries $E\HH_0$ onto the subspace with that string. These subspaces are orthogonal and exhaust $\HH_0$ by density. This spare-coordinate construction gives matrix units $U_xEU_y^*$ for a unital $B(\ell^2)$ in the genuine subcone. Partition the countable string basis into the required nonzero finite or countable number of infinite parts. Bijections onto these parts give isometries with orthogonal ranges of sum one.

\paragraph{Direct sums of localized charges.}\label{pr:sums}
Choose a scan $\rho_i$ for each summand, with every gate in one
cone $C$, and take the isometries $s_i$ there. For each larger
allowed cone $D$ the prefixes and normality give
$\widehat\rho_i(\mathcal R(D))\subseteq\mathcal R(D)$.
The strongly convergent sum
$\rho(B)=\sum_i s_i\widehat\rho_i(B)s_i^*$
therefore defines a normal unital endomorphism on that algebra.
On the spins it fixes the exterior of $C$. The maps agree on
inclusions and define an endomorphism of the directed chart. Transporting
each simple and choosing a new family of isometries realizes the same
Hilbert sum in any prescribed cone. In a composition with a second sum
using $t_j$, the isometries are $s_i\widehat\rho_i(t_j)$ and resolve the
identity. For two sums made from the same chosen simple representatives,
Schur's lemma gives all bounded multiplicity matrices between identical
types. Their finite rectangular truncations are sums of the cone
matrix units between those copies. Their uniformly bounded strong-$*$
limits are therefore in that cone algebra and intertwine the normal
extensions. This argument applies to any such representative family
with normal chart extensions and the indicated cone isometries.

The multiplicity formula following \eqref{eq:retnew} exhausts the
finite-defect simples by singleton scans as the dual label varies.
The two-exterior density and the rectangular reference-line
decomposition therefore identify every selected representation,
and every Hilbert-space intertwiner, with the sum realization just
described. Its tensor and exchange transport along these unitary
identifications.

\paragraph{The finite-statistics cutoff.}\label{pr:cutoff}
Suppose $X$ has conjugate maps
$R:\one\to\bar X X$ and $\bar R:\one\to X\bar X$.
Cut the snake on $X$ at both ends by a nonzero projection
$e_i\in\End(X)$. Its norm gives $1\le a_i b_i$, where
\[
 a_i=\|(1_{\bar X}\otimes e_i)R\|,\qquad
 b_i=\|(e_i\otimes1_{\bar X})\bar R\|.
\]
For any finite family of mutually orthogonal $e_i$, simplicity
of the unit and orthogonality give
$\sum_i a_i^2\le\|R\|^2$ and $\sum_i b_i^2\le\|\bar R\|^2$.
Thus $\#\{e_i\}\le\sum_i a_ib_i\le\|R\|\,\|\bar R\|$.
This excludes every infinite multiplicity. Conversely all finite
sums have conjugates via $\mathscr S$. The complete
finite-statistics category, including its projection splittings,
is therefore unitarily braided equivalent to $\mathscr M$ with
its counterclockwise braiding.

\section{The inverse of the double-exchange matrix}\label{s:transparent}
We use the canonical unitary ribbon structure
\cite[Theorem~3.5]{UCT} and its positive spherical trace. Write
$d_x$ for simple dimensions, $\mathcal D_{\mathscr M}=\sum_x d_x^2$
and
\[
 M_{x,t}=c_{t,x}c_{x,t},\qquad S_{xt}=\Tr_{xt}(M_{x,t}).
\]
Our $S$ is unnormalized. A priori it could be singular. We will
construct the inverse of $(S_{xt}/(d_xd_t))_{xt}$ by measuring
two rings of spins in the vacuum.

\subsection{The algebra on a ring}
Take a circular or square ring of radius $R$ and half-width
$h$, using the Euclidean or sup distance to the center.
We write $A_h$ for its spins and take
$w_0$ larger than $2c_0$ plus four check diameters.
Consider operators in $\A(A_h)$ commuting with all checks,
modulo those killing the passing space of $A_{h+w_0}$.
We use Haah's null ideal \cite[Def.~IV.5, Lemma~IV.6]{Haah}
with $w_0$ as an upper bound on the interaction range. Indeed, for an invariant killing that space, expand the
complement of its passing projection according to the first
failed check. Each term in the resulting sum is killed by that
check on both sides. The converse follows by compression.

\begin{corollary}\label{cor:annular}
For $w_0\le h\le R/10$ and $R$ sufficiently large, this
quotient is the algebra of functions on the types. Inclusions
at different widths are the identity in these coordinates.
\end{corollary}
\begin{proof}
Omit all checks meeting the open inner disk of radius
$R-h-w_0$, calling the omissions $F$. Their supports fit
in this disk enlarged by one range. By Theorem~\ref{th:tree}(i)
a section of $L_F$ fits strictly inside the inner rim of $A_h$.
Every ring invariant acts on the spaces $K_{t,F}$ and commutes
with that section. Its action is scalar on each $K_{t,F}$ by
\eqref{eq:def}. A single reference line at the center therefore
reads the scalar on the whole block. All types occur there, and
Proposition~\ref{pr:types} supplies each indicator function on
these lines. For a circular rim use a disk for $I$ in
Lemma~\ref{lem:collar}.

If all readings vanish, apply \eqref{eq:local-test} in the
disk of radius $R+h$. All the required retained checks lie
in $A_{h+w_0}$. Conversely, the center references pass the
ring checks. This identifies the kernel. The same references
work at every width.
\end{proof}

\subsection{Breaking one detector into two arcs}\label{ss:meridian}
Use two circles of the same large radius $R$ with centers
$0$ and $(0,R)$, taking $R$ in the coarse period lattice.
Choose fixed-width representatives $Z_b,Y_x$ of the indicator
functions of $b,x$ on the two rings, respectively. In particular
$Z_bh_a=\delta_{ba}h_a$ on a line at the first center. Split
the first ring into its western and eastern arcs, assigning
the dividing sites to one side. Use the coefficient expansion
of Section~\ref{s:disks} to write
\[
              Z_b=\sum_j A_j D_j
        \qquad(A_j\ \text{west},\quad D_j\ \text{east}).
\]
Only checks in fixed northern and southern neighborhoods
can be disturbed by either coefficient. Define
\begin{equation}\label{eq:twist-pair}
                 F_{bx}=\sum_j\langle\Omega,A_jY_xD_j\Omega\rangle .
\end{equation}
This is Haah's twist pairing \cite[Defs.~II.1--II.2]{Haah}.
At the western overlap $Z_b$ multiplies on the left and at
the eastern one on the right. The expression is independent of
the expansion by bilinearity. All entries are finite local
expectations, also obtained on a sufficiently buffered open
square by Lemma~\ref{lem:erase}.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\begin{scope}
\draw[line width=3.8pt,sea!65] (0,1.52) circle(1.52);
\draw[line width=3.8pt,linkblue!80] (0,1.52) arc (90:270:1.52);
\draw[line width=3.8pt,rust!78] (0,1.52) arc (90:-90:1.52);
\foreach \x in {-1.316,1.316}{
 \draw[ink] (\x,.76) circle(.19);}
\fill[ink] (0,0) circle(.042) node[below]{$a$};
\foreach \y in {1.52,-1.52}{
 \filldraw[fill=white,draw=ink](-.125,\y-.125)rectangle(.125,\y+.125);}
\node[anchor=east,linkblue] at (-1.67,-.18){$A_j$};
\node[anchor=west,rust] at (1.67,-.18){$D_j$};
\node[sea,anchor=east] at (-1.5,2.6){$Y_x$};
\draw[sea](-1.43,2.6)--(-1.16,2.5);
\node[anchor=east] at (-1.32,.85){\scriptsize $A_jY_x\;\;$};
\node[anchor=west] at (1.32,.85){\scriptsize $\;\;Y_xD_j$};
\draw[->,thick] (0,.12)--(0,.72);
\draw[thick,linkblue,->] (0,.72)--(-.64,.72)--(-.64,2.22)--(-.12,2.22);
\draw[thick,rust,densely dashed,->] (0,.72)--(.64,.72)--(.64,2.22)--(.12,2.22);
\draw[->,thick] (0,2.22)--(0,3.42)node[above]{$p$};
\end{scope}
\begin{scope}[shift={(6.5,0)}]
\draw[gray!55,densely dashed] (0,-1.64)--(0,3.36);
\fill[ink] (0,-1.52)circle(.055)node[right]{$\bar x$};
\fill[ink] (0,1.52)circle(.055)node[right]{$x$};
\fill[ink] (0,3.34)circle(.055)node[above]{$a$ at $p$};
\draw[linkblue,thick,->](-.04,3.22)--(-.04,2.56)--(-1.07,2.56)--(-1.07,.5)--(-.05,.5);
\draw[rust,thick,->](0,.5)--(1.07,.5)--(1.07,2.56)--(.04,2.56)--(.04,3.22);
\draw[linkblue,thick,->] (-1.07,1.93)--(-1.07,1.4);
\draw[rust,thick,->] (1.07,1.16)--(1.07,1.73);
\node[linkblue,anchor=east]at(-1.21,1.62){$T_{\rm L}^*$};
\node[rust,anchor=west]at(1.21,1.62){$T_{\rm R}$};
\draw[sea,line width=.95pt](-.16,1.48)--(-.43,1.48)--(-.43,-1.52)--(-.16,-1.52);
\node[sea,anchor=east] at(-.59,-.52){$R_x/\sqrt{d_x}$};
\end{scope}
\end{tikzpicture}
\caption{The two orders of multiplication at the overlaps
(left) and the relative path after resolving the junctions
(right). The small squares are the only possible defects made
by one arc on the vacuum. The right-hand picture records just
the marked positions and the positive winding, with the cup
indicating the state of the two stationary lines.}\label{fig:north}
\end{figure}
\begin{proposition}\label{pr:inverse}
For every pair of simple labels,
\begin{equation}\label{eq:ringinverse}
               \sum_x F_{bx}\frac{S_{xa}}{d_xd_a}=\delta_{ba}.
\end{equation}
\end{proposition}
\begin{proof}
Fix the rings first. Move the isolated line $h_a$ at the center
to $h_{a,p}$ far above them. Both transports $T_{\rm L},T_{\rm R}$
send $h_a$ to that same vector, by the phase convention on isolated
lines. They follow a common path except for detours to the west
and east of the northern junction (Figure~\ref{fig:north}).
Keep the detours clear of the junctions and of the matrices
that resolve their rows. The west route misses the east arc,
and conversely. Hence
\[
 T_{\rm R} A_j^* h_a=A_j^*h_{a,p},
 \qquad T_{\rm L}D_jh_a=D_jh_{a,p}.
\]
Applying $T_{\rm R}$ to both entries of the inner product gives
\begin{align*}
 \delta_{ba}
   &=\sum_j\langle A_j^* h_a,D_j h_a\rangle\\
   &=\sum_j\langle A_j^* h_{a,p},
                    T_{\rm R}T_{\rm L}^*D_j h_{a,p}\rangle .
\end{align*}

Resolve the two junctions in orthonormal rows by
\eqref{eq:reference}. The columns $A_j^*\Omega,D_j\Omega$
have total $\one$. Thus for northern type $x$ the south has
type $\bar x$, and the marked configuration is the unit vector
$R_x/\sqrt{d_x}:\one\to\bar x x$, where $R_x$ is a standard cup.
Let $\nu$ index the pair of local rows and $e_{x\nu}$ this cup
in those rows. Write
\[
 A_j^*\Omega=\sum_{x,\nu}\alpha_{jx\nu}e_{x\nu},
 \qquad D_j\Omega=\sum_{x,\nu}\gamma_{jx\nu}e_{x\nu}.
\]
On this space $Y_x$ selects exactly the northern type $x$.
Indeed its row identities hold in the disk of the second detector
by Theorem~\ref{th:tree}(ii), whose fixed collar misses the south.
Consequently
\[
       F_{bx}=\sum_{j,\nu}\overline{\alpha_{jx\nu}}\gamma_{jx\nu}.
\]

We need these same coefficients on the input $h_{a,p}$. Impose
the passing input flags at the two junctions. In the isolated
two-junction algebra the input corner is the single vacuum line.
Thus the two vector expansions are identities of \emph{columns}
in that algebra. Choose $p$ beyond their finite witnesses, which
may depend on $R$. By \eqref{eq:rectincl} the identities hold
there with $1_a$ appended to every cup. Use the order south,
north, $p$ on a vertical line, transported to a horizontal row
by an orientation-preserving turn.

The loop from $p$ goes down on the west and up on the east.
It commutes with the two sets of local row matrices and on
the three lines it is $1_{\bar x}\otimes M_{x,a}$. Between
the two unit cups it gives
\[
 \frac{1}{d_x}(R_x^*\otimes1_a)(1_{\bar x}\otimes M_{x,a})
                   (R_x\otimes1_a)
        =\frac{S_{xa}}{d_xd_a}1_a ,
\]
since the left side is scalar on the simple $a$ and its trace
is $S_{xa}/d_x$. This also covers a vacuum label. Orthogonality
of the rows in \eqref{eq:rectgram} now gives
\[
 \delta_{ba}=\sum_x\left(\sum_{j,\nu}
       \overline{\alpha_{jx\nu}}\gamma_{jx\nu}\right)
                       \frac{S_{xa}}{d_xd_a},
\]
as claimed.
\end{proof}

Thus $S$ is invertible. A transparent simple $a$ has
$M_{x,a}=1$ for all $x$, so its normalized column is the
vacuum column and $a=\one$. Naturality on summand isometries
gives the assertion for arbitrary objects.

For later use we give the normalization explicitly.
Closing $x$ produces $\chi_t(x)=S_{xt}/d_t$ on a simple $t$.
Closing the two strands of $xy$ successively gives
$\chi_t(xy)=\chi_t(x)\chi_t(y)$ by the hexagons.
Reversing the closed strand gives
$\chi_t(\bar x)=\overline{\chi_t(x)}$ by duality and unitarity.
Also $S_{xt}=S_{tx}$ by cyclicity.
For the formal sum $r_0=\sum_x d_x x$, rigidity and the
dimension law give $r_0y=d_y r_0$. Thus
$\chi_t(r_0)(\chi_t(y)-d_y)=0$ for all $y$.
A nonzero $\chi_t(r_0)$ would make the normalized column of
$t$ equal to the vacuum column. By \eqref{eq:ringinverse} this
forces $t=\one$, where the value is $\mathcal D_{\mathscr M}$.

We will use this identity on composite strands. For any $Z$ let
$P_{\one}(Z)$ project onto \emph{all} copies of $\one$ in $Z$.
Naturality on simple summands gives
\begin{equation}\tag{5.2a}\label{ex:regularloop}
 \sum_x d_x (R_x^*\otimes1_Z)
    (1_{\bar x}\otimes M_{x,Z})(R_x\otimes1_Z)
         =\mathcal D_{\mathscr M}P_{\one}(Z).
\end{equation}
Taking the trace for $Z=x\bar y$ gives the second equality
below. The first is multiplicativity of $\chi_t$, and the last
formula is obtained by inverting the normalized matrix in
\eqref{eq:ringinverse}.
\begin{equation}\label{eq:orthS}
 \sum_t S_{xt}\overline{S_{yt}}
 =\sum_t d_t S_{x\bar y,t}
 =\mathcal D_{\mathscr M}\delta_{xy},
 \qquad
 F_{bx}=\frac{d_b d_x}{\mathcal D_{\mathscr M}}\overline{S_{bx}} .
\end{equation}
Here we extend $S$ additively. This proves modularity of
$\mathscr M\simeq\C_\omega$. The last identity proves the relation proposed in
\cite[Sec.~II.D, (7)--(10)]{Haah}. With the order of the
overlaps in Figure~\ref{fig:north}, Haah's $\widetilde S$ is
$F$ and his unitary $S$ corresponds to
$\overline S/\sqrt{\mathcal D_{\mathscr M}}$ here.
In particular $F_{\one\one}$ and $F_{b\one}$ determine the
global dimension and every $d_b$.

\section{A cut preserving every lower spin}\label{s:wall}
Keep every lower spin, with algebra $\A_-=\A(\{y<0\})$.
In the upper half-plane $y\ge0$ first impose just the checks
supported there. We need two features of the algebra that remains.
On the two sides of a gap we want to factor every operator
commuting with the gap matrices into a sum of separated products.
We also need a uniform bound on the extra degrees of freedom
such a factorization might introduce.

We obtain both by embedding the \emph{images} of the original
upper intervals in a chain of path spaces. Paths concatenate
at vertices, which will give the factorization in
\eqref{eq:ext}. The bottom strips of a finite spin
window will bound the relative commutants in \eqref{eq:phi}.
This construction of an auxiliary algebra uses no physical
boundary condition.

\subsection{Counting at the bottom of a window}
Let $B$ and $\Theta_+$ be the invariant quotient and passing map
of Section~\ref{s:disks} for the upper half-plane. For a horizontal
interval $J=[p,q]$ let $B_n(J)$ be the image of matrices supported
in $J\times[0,n)$ commuting with all upper checks, even those
extending outside the window. In every upper passing representation
the spins at heights $\ge b$ compress scalarly on the passing space.
Indeed any given finite support there fits in a square whose
$b$-buffer stays above the cut. We take $b\ge1$ in
Lemma~\ref{lem:erase}.

Extend a faithful state of $B_n(J)$ to $B$ and pull it back by
$\Theta_+$. In its GNS representation the orbit of the cyclic
vector under a finite invariant section gives a faithful copy on
a passing subspace $K$. For $n\ge b$, use the deep part of the
window as $S$ in \eqref{eq:geometric}. The whole exterior
commutant compresses into the commutant of the copy, since the
section reduces $K$. Thus
\[
            \dim_\CC B_n(J)\le (\dim h_{J\times[0,b)})^2 .
\]
For each fixed $J$ the increasing images therefore stabilize
at an algebra $B(J)$. We need no height of stabilization uniform
in $J$. These interval algebras generate $B$ and commute on
disjoint intervals.

\begin{lemma}[Bottom strips]\label{lem:slit}
Let $\pi$ be a defining block of $B(J)$. Make up to two cuts,
each either deleting a column or separating two adjacent columns.
If $\mathcal U$ is generated by $\pi B(I)$ on the resulting
component intervals $I$, then, in this block,
\begin{equation}\label{eq:bottom}
            \dim_\CC\mathcal U'\le C,\qquad
      C=d_*^{\,2b(6r+2)},\quad d_*=\max_x\dim h_x .
\end{equation}
This includes adjacent columns, a single column and the ends of $J$.
\end{lemma}

\begin{proof}
Extend a vector state of the block to $B$ and pull back as above.
The orbit under a section of $B(J)$ gives one copy $K$ of the
block. Choose a common section supported in
$D=J\times[0,n)$ with $n>b+r$. On the bottom $b$ rows set aside
the deleted columns and the first and last $r$ columns
of each remaining component. Call these sites $W$. The other
bottom sites form strips $E_i$, one for each nonempty trimmed interval.
The sites $S$ in the rest of $D$ are deep. See
Figure~\ref{fig:slit}.

Consider an arbitrary element $z$ of the commutant of the
\emph{whole} physical matrix algebra on $D$, and a product of
matrices $x_i$ on the $E_i$. For each $i$ the upper checks
touching $E_i$ have product $s_i$ supported in $D$, in the columns
of its component $I$. They miss every other $E_j$ and commute
with $z$. On compressing to $K$ we may insert all $s_i$ on both
sides, obtaining
\[
              P_Kz\prod_i x_i\big|_K
              =(P_Kz|_K)\prod_i\pi([s_i x_i s_i]).
\]
Indeed each sandwiched factor is an upper invariant in that
component and reduces $K$. The first factor commutes with the
whole defining block by the section in $D$. The right side
therefore commutes with $\mathcal U'$. These products span the
commutant of the physical matrix algebra on $S\cup W$, including
the exterior multiplicity. Apply \eqref{eq:geometric} with
$\mathcal L=\mathcal U'$ and remaining sites $W$. There are at
most $b(2+3\cdot2r)$ such sites, or $6br$ for cuts between columns.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.91cm,y=.74cm,font=\small,>=Stealth]
\fill[sea!7] (0,1.1) rectangle (13.2,3.45);
\fill[linkblue!14] (0,0) rectangle (13.2,1.1);
\foreach \x/\y in {0/.58,3.2/4.7,8.6/10.1,12.62/13.2}
 \fill[rust!24] (\x,0) rectangle (\y,1.1);
\draw[black!75] (0,0) rectangle (13.2,3.45);
\draw[black!42] (0,1.1)--(13.2,1.1);
\foreach \x in {3.95,9.35}
 \draw[rust,dashed,thick] (\x,-.12)--(\x,3.45);
\foreach \x/\i in {1.89/1,6.65/2,11.36/3}
 \node[ink] at (\x,.55) {$E_{\i}$};
\foreach \x in {.29,3.95,9.35,12.91}
 \node[rust] at (\x,.55) {$W$};
\node[sea] at (6.65,2.34) {correctable $S$};
\node[anchor=west] at (0,3.85) {$D$};
\draw[<->] (-.33,0)--node[left] {$b$}(-.33,1.1);
\draw[ink,rounded corners=2pt,densely dotted,thick] (4.37,-.08) rectangle (8.93,1.53);
\draw[->,ink] (7.83,2.86)--(8.57,1.55);
\node[anchor=east,ink] at (7.85,2.9) {support of $s_2$};
\draw[black!70,thick] (-.2,0)--(13.4,0);
\node[below] at (3.95,-.12) {$a$};
\node[below] at (9.35,-.12) {$a'$};
\node[below] at (0,-.12) {$p$}; \node[below] at (13.2,-.12) {$q$};
\end{tikzpicture}
\caption{Column deletions at $a,a'$. The bottom strips are trimmed
at the two vertical sides as well as at the deletions. Thus a check
touching a strip stays within its interval. Arbitrary exterior
operators can be included in the same compression.}
\label{fig:slit}
\end{figure}

\subsection{From prefixes to a path chain}
In a defining block $\pi$ of $B(J)$ put $M_s=\pi B([p,s])$,
with $M_{p-1}=\CC$. Resolve the restriction of each simple
$M_s$-space to $M_{s-1}$ as
\[
        K_{s,j}=\bigoplus_i K_{s-1,i}\otimes E^s_{ij}.
\]
We call $j$ a vertex at level $s$ and $E^s_{ij}$ the space
of edges from $i$ to $j$. Removing column $s$ leaves two arms.
Both $Z(M_s)$ and $M_s\cap M_{s-1}'$ commute with the arms.
Lemma~\ref{lem:slit} bounds their dimensions by $C$. These are
the number of vertices and $\sum_{i,j}(\dim E^s_{ij})^2$, respectively.
Iterating the displayed decomposition from level $a-1$ to $b$
gives the path algebra
\begin{equation}\label{eq:path}
 D_J([a,b])=M_b\cap M_{a-1}'=\bigoplus_{i,j} B(P^{[a,b]}_{ij}),\qquad
 P^{[a,b]}_{ij}=\bigoplus_{i_{a-1}=i,\ i_b=j}\bigotimes_{s=a}^b E^s_{i_{s-1}i_s}.
\end{equation}
Interval inclusions concatenate identity operators on new edges, zero paths being omitted. Locality gives $\pi B(I)\subseteq D_J(I)$.

For $I=[a,b]$ the algebra
\[
 P_I=D_J(I)\cap\pi B(I)'=M_b\cap(M_{a-1}\vee\pi B(I))'
\]
commutes with all three intervals $[p,a-1],I,[b+1,q]$,
since the last commutes with $M_b$. Hence
$\dim_\CC P_I\le C$ by the two cuts of Lemma~\ref{lem:slit}.

\paragraph{Keeping all crossing checks.}
On each true lower matrix factor the upper quotient and its passing
map are $B\otimes M_k$ and $\Theta_+\otimes\id_k$, since the matrix
entries of a local invariant are upper invariants, and their finite
kernel witnesses fit in one box. These identities agree as the
lower footprint grows. A crossing check has upper-invariant entries.
The plane vacuum, which passes all upper checks, thus gives a state
on $B\otimes\A_-$ passing every lower and crossing check, including
their finite products. Enumerate the lower and crossing checks.
Choose $J_n$ containing the upper footprints of the first $n$,
with both end margins tending to infinity. Their joint passing
projection in $B(J_n)\otimes\A_-$ is nonzero. Hence \emph{one}
defining block $\pi_n$ of $B(J_n)$ sees this entire product
as nonzero, with the lower factor intact.

Choose orthonormal bases in the edge spaces. On each fixed
interval $I$, the numbers of vertices and edges admit only
finitely many choices. Along a diagonal subsequence they are
eventually constant on every $I$. The matrix entries of the
homomorphisms $B(I)\to D_{J_n}(I)$ are bounded and can be
made convergent in these fixed finite-dimensional coordinates.
The inclusions by concatenation are now fixed as well, so the
limit maps agree under enlargement of $I$. Denote the resulting
two-sided path algebra by $D$, its interval algebras by $D(I)$,
and the homomorphism by $\phi:B\to D$.

For a finite unital matrix algebra $T=\bigoplus_i M_{n_i}$
in any unital algebra, use its matrix units to average onto the commutant,
\begin{equation}\label{eq:finite-twirl}
          \mathcal E_T(x)=\sum_{i,a,b}n_i^{-1}e^i_{ba}x e^i_{ab}.
\end{equation}
This is conjugation averaged over the central signs and the
clock and shift in each block. Apply it on $D(I)$ to the
images of matrix units of $B(I)$, with zero for any missing
summand. These averages are idempotent linear maps on the
fixed vector space $D(I)$ and converge in norm. The trace
\emph{as a linear map} equals the dimension of the range,
which for the approximants is bounded by the two-cut estimate
on $P_I$. Taking the limit gives
\begin{equation}\label{eq:phi}
              \dim_{\CC}(D(I)\cap\phi B(I)')\le C
                      \quad\text{for every interval } I.
\end{equation}

Each vertex extends one step to the left by unitality of the
prefix inclusion and one step to the right by faithfulness in
the represented images. Thus interval inclusions are faithful.
Disjoint intervals commute even when they share an endpoint
vertex, whose label both preserve. The image checks have bounded
horizontal range and retain their projection and commutation
relations. Each fixed finite product has norm one in the limit
by the choice of $\pi_n$. The corresponding closed faces of the
state space have the finite intersection property, so there is a
state satisfying all image checks in
\begin{equation}\label{eq:source}
 C_1=D\otimes\A_-,\qquad C_0=\phi(B)\otimes\A_-\subseteq C_1 .
\end{equation}
The map $\Theta=(\phi\Theta_+)\otimes\id:\A\to C_0$ is unital
and completely positive. It is the identity on lower spins.
Every upper invariant belongs to its multiplicative domain,
as do all lower and crossing checks. Write $\widehat x=\Theta(x)$.
A ground state on $C_1$ pulls back to the unique plane vacuum.
The distinction in \eqref{eq:source} matters below. We can use
the extra matrices in $C_1$ to prepare a vector, while a motion
of a physical charge is read from the original spins by $\Theta$.

\section{A boundary preparation space}\label{s:prepare}
We now use the chain to ask which configurations can be prepared
below the cut, with every other check satisfied. There are three
issues. A multiplicity in the chain representation might be
infinite. Even for finite multiplicities a preparation could
require larger and larger intervals as the target moves. Finally
the product of two preparations must be controlled together with
its adjoint. We address them in this order.

A \emph{wall realization} $y$ consists of a path chain and a map
$\phi$ satisfying Section~\ref{s:wall}, with a state on $C_1$
passing the image checks. We allow all such realizations with
the same bounds on vertices, edges and relative commutants.
Write $(\pi_y,\HH_y,\Omega)$ for the GNS triple. Horizontal shifts
by periods fixing the types preserve this class.

Take $\Gamma=\pi_y\Theta$ and let $R$ be the upper checks.
The original upper invariants are in its multiplicative domain.
For finite omissions $S$ of lower or crossing checks denote by
$E_y(S)$ the space passing all the remaining wall checks.
Their union contains the dense local wall vectors $l\Omega$.
Using the reference lines below the cut,
\eqref{eq:reference} and \eqref{eq:background} give
\begin{equation}\label{eq:mult}
 E_y(S)=\bigoplus_t K_{t,S}\otimes M_t,\qquad b_t(y)=\dim M_t .
\end{equation}
The first factor is the original physical space, the second
the multiplicity supplied by $y$. More explicitly, on
$\bigoplus_t P_t^R\HH_t\otimes M_t$ the map $\Gamma(a)$ is
the compression in \eqref{eq:background}. For an original word
$a=a_k\cdots a_1$ on a vector passing $R$, if the \emph{final}
physical vector again passes $R$, the final projection acts as
the identity. Thus $\Gamma(a)$ gives the full output even when
an intermediate vector fails an upper check. We will use this
for a path that goes up through the cut and returns. Preparations
on the wall itself may use all of $C_1$.

Put the occupied lower references $K_t=h_t\otimes M_t$
together in $K$, with projections $P_t$ and
$D_0=\sum_t\CC P_t$. By \eqref{eq:one-reference},
$P_K C_0|_K\subset D_0$, since products of original upper
invariants and lower matrices span densely in $C_0$.

\paragraph{Preparations on either side of a cut.}
For a finite marked layout $X$ on a sufficiently deep lower row, denote by $H_y(X;s)$ the wall space with these markers about horizontal site $s$ and every other check satisfied. Then
\[
       H_y(X;s)=\bigoplus_t V_X^t\otimes M_t
\]
in transported coordinates. For a singleton $t$, selecting the
line $h_t$ leaves precisely $M_t$. For the empty layout the
original zero-omission space is the vacuum line, so the wall
ground dimension is $b_{\one}(y)$. Lower physical hops identify
the singleton spaces at all horizontal period translates.

\begin{proposition}[A finite window for all references]\label{lem:frames}
In an irreducible representation of a wall ground state, one
finite window realizes the full matrix algebra on $K$, and
\[
                    \sum_t b_t(y)^2\le C .
\]
\end{proposition}
\begin{proof}
Use one section for the orthogonal reference projections $z_t$
in a common lower omission $F$. They can be placed below the
cut by translation. On the wall $K$ is the space satisfying
every check off $F$ and the additional projection
$\sum_t\widehat z_t$. It includes the ground space. In increasing
cofinal windows consider
\[
 N_I=\phi B(I)\otimes\A_-(J)
       \ \subset\ M_I=D(I)\otimes\A_-(J).
\]
Here $J$ is a finite lower footprint increasing to the lower
half-plane. For the inclusion matrix $D_I$ we have
\[
 \|D_I\|_{2\to2}^2\le\sum_{i,j}(D_I)_{ij}^2
       =\dim_\CC(N_I'\cap M_I)\le C
\]
by \eqref{eq:phi}, since the lower factor is full.

Let $\mathcal L_I$ be the image on $K$ of the matrices in $M_I$
commuting with its constraints. Include the reference projections
in the window, so $P_t\in\mathcal L_I$ for every occupied $t$.
These algebras increase. Their lifts in $M_I$ reduce $K$, so
the compression of $M_I'$ commutes with $\mathcal L_I$.
The compression of $N_I$ lies in $\sum_t\CC P_t$ by
\eqref{eq:one-reference}. These are the two hypotheses of
Lemma~\ref{lem:cuts}. With rows indexed by the defining
blocks of $\mathcal L_I$ and columns by occupied types, let
$R_I$ record the ranks of the $P_t$ in those blocks. We get
\[
           \|R_I\|_{2\to2}^2\le\|D_I\|_{2\to2}^2\le C .
\]
Passing to represented images can only remove rows and columns.
The sum of the ranks in each row is the size of the block,
since $\sum_t P_t=1_K$. For $k$ occupied types,
\[
          \dim_\CC\mathcal L_I=\|R_I\mathbf 1_k\|_2^2\le k C ,
          \qquad \mathbf 1_k=(1,\ldots,1)^{\mathsf T}.
\]
Thus the increasing images stabilize at a finite algebra
$\mathcal L$. For any local wall matrix, pinching in its
finitely many incident constraints, including the marker sum
as a single check, realizes its compression in $\mathcal L$.
In the irreducible wall representation every nonzero $\xi\in K$
is cyclic. Consequently $\mathcal L\xi$ is dense in $K$.
It is also finite dimensional, hence equal to $K$. This holds
for every such $\xi$, forcing $\mathcal L=B(K)$. The rank
matrix in this last window has one row with entries $b_t(y)$.
The bound on its squared norm gives the assertion.
\end{proof}

\paragraph{A uniform preparation radius for a fixed layout.}
For a fixed lower layout $X$ and local matrix $l$, list the
core checks and every check touching $l$ or a marker of $X$.
Let $E_0$ be the product of all the checks on this list, including
the vacancies at the cores. For $E_X$ replace the core vacancies
by the required output markers, keeping the remaining checks. For an
unmarked finite omission $S$ simply leave its checks free on output.
Writing $Q_X$ for the whole target projection, we have
\[
               F=E_XlE_0,\qquad F\Omega=Q_Xl\Omega .
\]
Every unlisted check passes and commutes through. With spectators
outside the footprint $F$ makes the endpoint and $F^*$ heals it.
The filtered vacuum vectors span the target densely by cyclicity.
\par
Among realizations whose state is pure, choose $y$ minimizing
$\sum_t b_t(y)$. The set is nonempty by taking an extreme point of
a ground face, and the integers are finite by
Proposition~\ref{lem:frames}. We show that $b_{\one}(y)=1$
and that one finite window, translated with the layout, suffices
to prepare every vector of any \emph{fixed} layout.

Take a sequence of horizontal period shifts tending to infinity
in absolute value. Apply the diagonal extraction of
Section~\ref{s:wall} also to the shifted local state matrices.
Write $z$ for the limit. For each finite list of filtered
operators in $z$, the same finite matrix coordinates and local
filters in the shifted realizations give convergent Gram
matrices. This follows because the flags involve just finitely
many local checks.

First apply the far-translation argument to the empty layout.
Back in $y$, each translated filter eventually misses the fixed
window of Proposition~\ref{lem:frames}. It preserves the ground
space and commutes there with all of $P_{\one}B(K)P_{\one}$.
Thus it is scalar on that space. The Gram matrix of any finite
list of these filtered vacuum vectors has rank at most one,
also in the limit. By density, the ground space in $z$ is the
single line through its vacuum. The GNS commutant preserves
this line, so it is scalar by cyclicity. In particular $z$ is
pure and is itself a competitor for the minimum.

For each type $t$ choose a basis of its reference space in $z$
from the filtered vectors. A positive Gram determinant stays
positive far along the subsequence. Lower transport in $y$
identifies the dimensions at the translated positions. Hence
\[
         b_t(z)\le b_t(y)\quad\text{for every }t,\qquad
         \sum_t b_t(z)\ge\sum_t b_t(y).
\]
Equality holds componentwise, in particular for the vacuum.
By \eqref{eq:mult} this fixes the dimension at the limit for
every fixed layout, even for a finite omission containing
crossing checks. A filtered basis there is therefore still a
\emph{basis} along the subsequence and uses one fixed window.
If the least preparation radii were unbounded, we could have
started with a sequence on which they tend to infinity. This
proves uniformity over the translates. We have used transport
only for lower references.

To prepare a prescribed vector on one side of a vertical cut,
move its marked layout far enough on that side for the fixed radius, prepare
the transported vector there and reverse the certified lower hops.
The field and its check collar can be kept on that side. Reapply
the endpoint filter after the return. The width and clearance may
depend on the finite layout.

\paragraph{Products of preparations.}
Write $H(X)$ for the transported ordered fiber of the chosen
wall and $H(f)$ for the action of a matrix in \eqref{eq:hom}.
Place $X$ to the left of $Y$ with a vertical cut between their
collars. Prepare $u\in H(X)$ and $v\in H(Y)$ by filtered fields
$F,D$ on the respective sides and return the joint ordered
layout. This defines
\begin{equation}\label{eq:mu}
       \mu_{X,Y}:H(X)\otimes H(Y)\longrightarrow H(XY),\qquad
       \mu_{X,Y}(u,v)=Fv=Du
\end{equation}
in separated coordinates. The equality follows by commutation. It gives independence of the choice of either field and of the cut, since two cuts permit a left field beyond the leftmost one and a right field beyond the rightmost. Changing an ordered position by a permitted move carries its field along and leaves the other field untouched on the opposite side. Parking one group before moving the other compares every two separated positions. For naturality place the finite marked matrices $f,g$ and their witnesses on the respective sides, expanding the layouts first. Then $(fg)FD\Omega=(fF)(gD)\Omega$, and these last two fields prepare the transformed vectors on those sides. The ordered returns give naturality in the reference layouts. The vacuum field supplies the unit.

Place three ordered groups $X,Y,Z$ with a cut in each gap.
Before returning the layout, prepare $u,w$ at the two outer feet
by $F=e_1 l e_0$ and $D=f_1 r f_0$. Here $e_0,e_1$ are the
passing and required left output flags, and $f_0,f_1$ the right
ones. Choose disjoint complete check collars. The joint projection
$P$ for the unchanged middle markers and all remaining checks
commutes with the two feet. Their four \emph{full} layout
projections are $Q_{ij}=Pe_i f_j$. Thus $F$ intertwines
$Q_{0j}$ with $Q_{1j}$ and $D$ intertwines $Q_{i0}$ with $Q_{i1}$.
For example $Q_{1j}F=FQ_{0j}$ since $e_1F=F=Fe_0$. This uses
only the strong intersection of commuting checks, even on an
entangled spectator.

\[
 \begin{array}{ccc}
 H(XY)=Q_{10}\HH_y&\xrightarrow{\ D\ }&Q_{11}\HH_y=H(XYZ)\\[-1pt]
 {\scriptstyle F}\!\uparrow &&\uparrow\!{\scriptstyle F}\\[-1pt]
 H(Y)=Q_{00}\HH_y&\xrightarrow{\ D\ }&Q_{01}\HH_y=H(YZ)
 \end{array}
\]
For the top edge prepare any $XY$ vector to the left of the right
cut, moving and returning the whole word on that side. For the right
edge prepare any $YZ$ vector to the right of the left cut in the same
way. Thus each edge is the product on its whole incoming fiber. By
the corner identities its adjoint is the restriction of the
adjoint field. Write $L_u$ for insertion of $u$ on the left
and $D_w$ for insertion of $w$ on the right, with the middle
object determined by the input. Disjoint supports give two
identities on different domains.
\[
 \begin{aligned}
 D_w L_u v &= L_u D_w v   &&(v\in H(Y)),\\
 L_u^* D_w z &= D_w L_u^* z &&(z\in H(XY)).
 \end{aligned}
\]
The upward square gives associativity. In the downward one
take $Y=\one$ and $z=u'\in H(X)$. Since the empty fiber is
one-dimensional, $L_u^*u'=\langle u,u'\rangle\Omega$.
Thus for every $w\in H(Z)$,
\[
       L_u^*L_{u'}w=L_u^*D_w u'
                   =D_wL_u^*u'=\langle u,u'\rangle w .
\]
This is the product Gram identity. In particular $\mu_{X,Z}$
is isometric. We will also need the downward square with
a nonempty middle object.
Conjugating by the ordered returns and restricting the finite matrices
to orthogonal summands gives the same identities on all objects.

For arbitrary unfiltered $l,r$ on the same two supports and
$v\in Q_{00}\HH_y$, the four projections also give
\[
     Q_{11}lr v=P e_1 f_1 lr e_0 f_0 v
               =(e_1l e_0)(f_1 r f_0)v=FDv.
\]
With the middle empty and the outer packets called $X,Y$ this reads
\begin{equation}\label{eq:raw-product}
 Q_{XY}lr\Omega=\mu_{X,Y}(Q_Xl\Omega,Q_Yr\Omega).
\end{equation}
A further projection onto one joint total need not split at the two feet.

For the braid, carry the left group past the right one below the entire finite support of the right field, ending beyond that support. All the moves commute with that field. On the isolated left input this path agrees with ordinary transport by empty plaquette flatness. On the product it is a half exchange, positive with the convention of the two-cap computation. In the resulting order the same right field now lies on the left side of a cut. Hence
\begin{equation}\label{eq:braidprod}
              H(c_{X,Y})\mu_{X,Y}=\mu_{Y,X}\,\mathrm{flip}.
\end{equation}
The motion can translate each packet rigidly, or one may use the hexagons on its constituent words.

\begin{proposition}[The algebra of boundary preparations]\label{pr:etale}
There is a connected commutative separable algebra $(A,m,\eta)$ in $\mathscr M$ with $H(Y)\simeq\Hom(A,Y)$ and $\mu(u,v)=(u\otimes v)m^*$. Its multiplication is a coisometry and $m^*$ is a bimodule section.
\end{proposition}
\begin{proof}
\emph{The representing object.}
Represent the finite additive $*$-functor by $A=\bigoplus_t b_t\,t$,
using the dual multiplicity spaces, and put $q=d_A$. We use
\[
     H(Y)\simeq\Hom(A,Y),\qquad
     \langle f,g\rangle=q^{-1}\Tr_A(f^*g).
\]
On a simple target $t$ this weights the row inner product by
$d_t/q$. Scaling the identifying rows by $\sqrt{q/d_t}$ gives
a natural unitary identification on simples and their orthogonal
sums. In particular $\|1_A\|_{H(A)}=1$.

Set $\delta=\mu_{A,A}(1_A,1_A):A\to AA$. Naturality gives
$\mu(u,v)=(u\otimes v)\delta$. Take $m=\delta^*$ and let
$\eta^*:A\to\one$ represent the empty preparation. The unit,
associativity and \eqref{eq:braidprod} give a unital,
associative, braided commutative multiplication. The single
ground line gives $\Hom(\one,A)=\CC\eta$. From
$\|\eta^*\|_{H(\one)}=1$ we get $\eta^*\eta=q$.

\emph{The adjoint of insertion.}
We now turn one leg of the downward square. This will give
both the Frobenius law and the metric for the charge pairings.
Let $f\in H(X)$, and choose standard cups
$R_X:\one\to\bar X X$, $\bar R_X:\one\to X\bar X$.
Put $L_f v=\mu(f,v)$ and define the antilinear map
\begin{equation}\label{eq:pairmetric}
 J_X f=L_f^* H(\bar R_X)\eta^*\in H(\bar X),\qquad
 \bar R_X^*\mu(f,g)=\langle J_X f,g\rangle\eta^* .
\end{equation}
For the second equality, take the coefficient against the unit
vector $\eta^*$ of $H(\one)$ and move $\bar R_X$ and $L_f$
across the inner product.

For $h:\bar X A\to Y$ bend the first input to get
\[
 \Psi(h)=(1_X\otimes h)(\bar R_X\otimes1_A)\in H(XY),
 \qquad
 \Psi^{-1}(k)=(R_X^*\otimes1_Y)(1_{\bar X}\otimes k).
\]
The two maps are inverse by the snakes. Closing the bent strand
gives $\langle\Psi(h),\Psi(h')\rangle=
q^{-1}\Tr_{\bar X A}(h^*h')$. In particular, set
\[
 B_f=\Psi^{-1}(L_f1_A)
    =(R_X^*\otimes1_A)(1_{\bar X}\otimes f\otimes1_A)
                      (1_{\bar X}\otimes\delta):\bar X A\to A .
\]
Then $\Psi^{-1}(L_f v)=v B_f$ for $v:A\to Y$. Cyclicity of
the trace gives $L_f^*\Psi(h)=hB_f^*$. Applying this to
$L_f1_A$ and using the product Gram identity gives
$B_fB_f^*=\|f\|^2 1_A$.

To compute $B_f^*$ a second way, use right insertion of $1_A$.
The counit law gives
$\Psi(1_{\bar X A})=D_{1_A}(H(\bar R_X)\eta^*)$.
Thus the downward square, now with middle object $\bar X$, gives
\[
     B_f^*=L_f^*\Psi(1_{\bar X A})
       =D_{1_A}L_f^*H(\bar R_X)\eta^*=D_{1_A}J_X f.
\]
Expanding the two expressions yields
\begin{equation}\label{eq:local-adjoint}
 B_f^*=(1_{\bar X}\otimes m)(1_{\bar X}\otimes f^*\otimes1_A)
                         (R_X\otimes1_A)
       =(J_X f\otimes1_A)\delta .
\end{equation}
Since right insertion of $1_A$ is isometric,
$\|J_X f\|^2=q^{-1}\Tr_A(B_f B_f^*)=\|f\|^2$.
Applying the same argument to $\bar X$ gives the reverse
dimension bound, so $J_X$ is antiunitary.

\emph{The Frobenius law.}
At $f=1_A$ write $B=B_f$ and $j=J_A1_A:A\to\bar A$.
Substituting $B^*=(j\otimes1_A)\delta$ and using coassociativity
gives
\[
           (1_{\bar A}\otimes\delta)B^*=(B^*\otimes1_A)\delta.
\]
To unbend this equality use the injective map
\[
 \mathfrak b(T)=(1_{\bar A}\otimes T)(R_A\otimes1_A),
                  \qquad T:AA\to AA .
\]
By the first expression in \eqref{eq:local-adjoint}, the two
sides are $\mathfrak b(\delta m)$ and
$\mathfrak b((m\otimes1_A)(1_A\otimes\delta))$, respectively.
Taking also the adjoint proves
\begin{equation}\label{eq:frob}
 m^*m=(m\otimes1_A)(1_A\otimes m^*)
                  =(1_A\otimes m)(m^*\otimes1_A).
\end{equation}
One can see directly how the downward square detects the
full identity. With both insertions $1_A$, its action on
the unit vector $\Psi(1_{\bar A A})/\sqrt q$ tests the difference $\Delta$ of the
first two terms of \eqref{eq:frob}. The discrepancy is
$\mathfrak b(\Delta)/\sqrt q$ and its squared physical norm is
$q^{-2}\Tr_{AA}(\Delta^*\Delta)$, by closing the bent strand.

For $a\in\End(A)$ let $\bar a=(a^*)^\vee$, the rigid dual
of $a^*$. Slide $a^*$ across $R_A$ in \eqref{eq:local-adjoint}
and apply $1_{\bar A}\otimes\eta^*$ to obtain $J_A a=\bar a j$.
Isometry then gives
\[
  \Tr_{\bar A}(\bar a^*\bar a\,jj^*)=\Tr_A(a^*a)
                            =\Tr_{\bar A}(\bar a^*\bar a).
\]
As $\bar a$ ranges over $\End(\bar A)$ the positive tests
separate matrices. Thus $jj^*=1_{\bar A}$. Equality of the
dimensions and faithfulness of the trace give $j^*j=1_A$.
It follows that $mm^*=\delta^*\delta=BB^*=1_A$. By
\eqref{eq:frob}, $m^*$ is a bimodule section.

Finally $(j\otimes1_A)m^*\eta=B^*\eta=R_A$ by the unit law.
The algebra cup $R^m=m^*\eta$ therefore has the standard
normalization. It solves both snakes with itself by
\eqref{eq:frob} and the unit law.
\end{proof}

\section{The gap measurement and the ordinary center}\label{s:screen}
A pair created on one side of a cut can be separated in two
ways. Their overlap measures exactly the part of the pair
that could have been prepared independently at the two ends.
We first apply this measurement to a vacuum pair with an
additional prepared charge. Closing just one strand then
determines the state on every charge multiplicity space.

The finite algebra of an auxiliary interval $I=I_L\,G\,I_R$ remembers its two endpoint vertices. Fix the endpoints $i,j$ and decompose its path space as
\[
 \bigoplus_{k,l}P^{I_L}_{ik}\otimes P^G_{kl}\otimes P^{I_R}_{lj}.
\]
The center of $D(G)$ distinguishes the internal pairs $k,l$, and its block on the middle factor is the whole matrix algebra. At fixed $i,k,l,j$ the commutant of this action consists of the two outside matrix factors. The product of the endpoint-pair projections on $I_L,I_R$ selects that quadruple. Summing all surviving path blocks gives the finite identity
\begin{equation}\label{eq:ext}
                 D(I)\cap D(G)'=D(I_L)\vee D(I_R).
\end{equation}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.9cm,y=.78cm,>=Stealth,font=\small]
\fill[black!4] (-5.25,0) rectangle (5.25,-2.20);
\draw[black!60] (-5.3,0)--(5.3,0);
\node[anchor=west,font=\scriptsize] at (-5.25,1.5) {original upper spins};
\node[anchor=west,font=\scriptsize] at (-5.25,-1.94) {retained lower spins};
\draw[rounded corners=5pt,densely dashed,black!65,fill=white] (-1.12,-.83) rectangle (1.12,.86);
\node[font=\small] at (0,.42) {$J$};
\fill (0,-.36) circle (2pt);\node[below,font=\scriptsize] at (0,-.34) {spectator $t$};
\draw[very thick,blue!55!black,rounded corners=6pt,-{Stealth[length=2.2mm]}] (-3.35,-.48)--(-3.35,1.1)--(3.6,1.1)--(3.6,-.43);
\draw[very thick,orange!65!black,rounded corners=6pt,-{Stealth[length=2.2mm]}] (-3.35,-.48)--(-3.35,-1.38)--(3.6,-1.38)--(3.6,-.53);
\fill (-4.13,-.48) circle (2.1pt);\node[above left,font=\scriptsize] at (-4.06,-.48) {$X$};
\fill (-3.35,-.48) circle (2.1pt);\node[above right,font=\scriptsize] at (-3.35,-.49) {$Y$};
\fill (3.6,-.48) circle (2.1pt);\node[right,font=\scriptsize] at (3.66,-.48) {$Y$};
\node[above,font=\scriptsize] at (2.15,1.1) {$U_+$};
\node[anchor=west,font=\scriptsize] at (-5.00,-2.47) {boundary path chain};
\node[below,font=\scriptsize] at (2.15,-1.38) {$U_-$};
\draw[|-|,thick] (-5.0,-2.77)--(-.70,-2.77);
\draw[|-|,thick] (-.70,-2.77)--(.70,-2.77);
\draw[|-|,thick] (.70,-2.77)--(5.0,-2.77);
\node[below] at (-2.86,-2.80) {$I_L$};\node[below] at (0,-2.80) {$G$};\node[below] at (2.86,-2.80) {$I_R$};
\end{tikzpicture}
\caption{Both paths carry $Y$ to the right while $X$ stays on the left. Their relative loop encloses the spectator $t$. The three intervals below belong to the boundary path chain. Choose $J$ to contain the physical matrices resolving all defects of the whole gap $G$, then place the endpoints. Both completed routes commute with those matrices.}\label{fig:two}
\end{figure}

\subsection{Two isometries from the same gap}
Fix a finite gap $G$ of the path chain wider than four
horizontal check ranges. We will place the lower feet of the
two endpoint operations strictly on opposite sides of $G$,
however far their supports have to extend outwards. Their
check collars are then disjoint.
Let $T$ consist of all crossing checks whose images meet $G$.
The gap matrices can disturb only these checks. In one omission
include $T$ and all the standard lower lines $h_t$. For an orthonormal
basis $k_{t,j}$ of $K_{t,T}$ take the upper-invariant physical
matrices $|k_{t,j}\rangle\langle h_t|$ in a common finite section,
with the extra flags as in \eqref{eq:reference}. Denote their
wall images by $W_{t,j}$. For the chosen wall $y$ this gives
\begin{equation}\label{eq:spectator}
        E_y(T)=\bigoplus_{t,j} W_{t,j}H(t).
\end{equation}
Each $W_{t,j}$ is isometric on its reference space and their
ranges there are orthogonal. Put the references far enough below
the cut, then choose a disk $J$ around the gap containing all
the physical representatives and witnesses. Fix these choices
once. The interval $G$ lives in the path chain. The disk $J$
is in the original spin plane.

On the left of $J$ prepare an ordered pair $v\in H(XY)$ by a
filtered field $u_v$ supported there, linear in $v$ with a
common finite footprint. Leave $X$ fixed and move $Y$ to the
right of $J$ by the upper or lower path in Figure~\ref{fig:two}.
Take the horizontal parts far above and below $J$. Let
\[
 H=H(XY),\quad \Pi=\operatorname{proj}_{\im\mu_{X,Y}},\qquad
 \Phi_v^+=\widehat{U_+}\,u_v,\qquad \Phi_v^-=U_-u_v .
\]
The hat on $U_+$ applies to the completed physical word. Taking
the image at each step would project away intermediate failures
of the upper checks. The lower word $U_-$ acts on untouched
spins. For the normalized matrix units $V_k=e^j_{ab}/\sqrt{n_j}$
of $D(G)$, $k=(j,a,b)$, set
\[
 \begin{aligned}
 S_G:\HH_y&\longrightarrow\bigoplus_k\HH_y,&
      S_Gh&=(V_kh)_k,\\
 C_\pm:H&\longrightarrow\bigoplus_k\HH_y,&
      C_\pm v&=(\Phi_v^\pm)^\oplus S_G\Omega .
 \end{aligned}
\]
Here we suppress $\pi_y$. By \eqref{eq:finite-twirl},
$\mathcal E(d)=S_G^*d^\oplus S_G$ is the gap average and
$S_G^*S_G=1$.

\filbreak
\begin{proposition}[The two-path measurement]\label{th:gap}
The columns $C_\pm$ are isometries and
\begin{equation}\label{succ:two-route-meter}
    C_-^* C_+=\Pi,\qquad
    (C_+-C_-)^*(C_+-C_-)=2(1-\Pi).
\end{equation}
Their range projections commute and their product projects
onto the common image of the separated subspace. These
statements hold with arbitrary reference factors.
\end{proposition}
\begin{proof}
\emph{Norms and relative motion.}
Both fields $\Phi_v^\pm$ commute with $W_{t,j}$ and their
adjoints. For the upper route use disjointness on the
\emph{original} spins and the multiplicative domain for
the physical rectangular matrices. Their path-chain intervals
can overlap. For $\xi\in H(t)$ the left field first makes
$\mu_{XY,t}(v,\xi)$. The completed routes end with all upper
checks passing, so \eqref{eq:background} reads both outputs
isometrically. Read the lower route forward and the upper
route backward. Then $Y$ travels from left to right below $t$
and returns above it. This is the positive turn
$1_X\otimes M_{Y,t}$ in the initial order $X,Y,t$.

Now take $\zeta=\sum_{t,j}W_{t,j}\xi_{t,j}$ in \eqref{eq:spectator}.
For either pair of signs and any $v,w\in H$,
\[
 \langle\Phi_v^\epsilon\zeta,\Phi_w^\nu\zeta\rangle
    =\sum_{t,j}\langle\Phi_v^\epsilon\xi_{t,j},
                          \Phi_w^\nu\xi_{t,j}\rangle.
\]
Indeed commute $W_{t,j}^*W_{s,l}$ back to the incoming
references as in \eqref{eq:rectgram}. For equal signs the sum
is $\langle v,w\rangle\|\zeta\|^2$ by the product Gram identity.
Apply this to $\zeta=V_k\Omega\in E_y(T)$ and sum over $k$.
This proves the two isometry assertions. On separated inputs
$v\in\Pi H$ the two routes agree. By associativity the last
two factors are a product of preparations, fixed by their
double exchange by \eqref{eq:braidprod}.

\emph{The range of the overlap.}
Let $Q_0$ be the full projection onto the final pair space.
The lower transport $T_0:v\mapsto U_-u_v\Omega$ is unitary
from $H$ onto $Q_0\HH_y$, with inverse the reverse motion.
Since the lower route and the left field miss the gap,
$C_-=S_GT_0$. Hence
\[
          C_-^*C_+v=T_0^*Q_0\,\mathcal E(\Phi_v^+)\Omega .
\]
The averaged field commutes with $D(G)$. Its lower support
consists of two finite sets on opposite sides of the gap,
including the lower part of $u_v$ on the left. Its upper
support fits in some $I=I_L G I_R$. Apply \eqref{eq:ext}
to each lower matrix coefficient. The result is a sum of
products $l_jr_j$ of separate endpoint fields. Equation
\eqref{eq:raw-product} and ordered return therefore put
$C_-^*C_+v$ in $\Pi H$. This uses the full $Q_0$, with no
restriction on the joint charge.

For every $w\in\Pi H$ we also have
\[
   \langle w,C_-^*C_+v\rangle
       =\langle C_-w,C_+v\rangle
       =\langle C_+w,C_+v\rangle=\langle w,v\rangle.
\]
Together with the range inclusion this proves $C_-^*C_+=\Pi$.
Its adjoint is the same projection. Thus the images of
$(1-\Pi)H$ are orthogonal, and the images of $\Pi H$ coincide.
This gives the remaining identities, also after tensoring
with any reference space.
\end{proof}

For an orthonormal left basis $u_i$ use filtered left
fields $F_i$. On a separated layout the edge and adjoint-edge
identities of the four projections give
\[
  \left.\sum_iF_iF_i^*\right|_{H(XY)}
    =\sum_i L_{u_i} L_{u_i}^*=\Pi .
\]
In particular a genuine finite projection in the left window
measures $\Pi$. Take the spectral projection at $1$ of the
displayed finite positive operator, since the joint fiber reduces
it. This includes an empty left basis. Finite sums and orthogonal
subobjects are treated in the same finite matrix coordinates.

The isometry on the upper route matters for the numerical factor
in \eqref{succ:two-route-meter}. If $C_+$ were only a contraction
agreeing with $C_-$ on $\Pi H$ and satisfying the same overlap
range inclusion, we would still have $C_-^* C_+=\Pi$. Indeed
$1-C_+^*C_+$ kills $\Pi H$. We would then have only
\[
  1-\Pi\ \le\ (C_+-C_-)^*(C_+-C_-)\ \le\ 2(1-\Pi)
\]
by orthogonality on the complement.

\begin{corollary}[Separation of the two legs]\label{pr:screen}
For a morphism $f:XY\to A$ the following conditions are equivalent.
\begin{align}
 m(f\otimes1_A)(1_X\otimes M_{Y,A})&=m(f\otimes1_A),\label{eq:central}\\
 f^*&\in\im\mu_{X,Y}.\label{eq:separated}
\end{align}
\end{corollary}
\begin{proof}
Take the adjoint of \eqref{eq:central}. Since a unitary and
its inverse have the same fixed vectors, the resulting test
is invariance of $(f^*\otimes1_A)m^*$ under $1_X\otimes M_{Y,A}$.
Postcompose the last output with each $\xi:A\to t$. These
rows separate morphisms, so naturality makes the test equivalent to
\begin{equation}\label{eq:projected}
 (1_X\otimes M_{Y,t})\mu(f^*,\xi)=\mu(f^*,\xi)
\end{equation}
for every such row and every simple $t$. It therefore gives equality
of the two columns at $f^*$ by \eqref{eq:spectator}. The measurement
gives \eqref{eq:separated}. Conversely a product satisfies
\eqref{eq:projected} by the two exchanges in \eqref{eq:braidprod}.
One may first decompose $X,Y$ into simples and then use naturality.
\end{proof}

\subsection{Reading all copies of a charge}
Keep $G,T,J$ and all the rows of \eqref{eq:spectator} fixed.
Decompose each $V_k\Omega$ in these rows, writing
\[
   \xi_{ti}=W_{t,j}^* V_k\Omega\in H(t),
       \qquad i=(j,k),\qquad b_t=\dim H(t),\quad q=d_A .
\]
These are the columns we will measure. In particular the positive
matrices $\rho_t=\sum_i|\xi_{ti}\rangle\langle\xi_{ti}|$ satisfy
\[
 \sum_t\Tr(\rho_t)=\sum_{k,t,j}\|W_{t,j}^*V_k\Omega\|^2
                 =\sum_k\|V_k\Omega\|^2=1 ,
\]
where $\Tr$ is the ordinary Hilbert-space trace. Varying the
moving packet changes the test on $\rho_t$ while leaving the
columns themselves fixed. Every path can avoid~$J$.

\begin{theorem}[The charge distribution in a gap]\label{th:matrixgap}
For every simple $t$,
\begin{equation}\label{eq:gauss-read}
     \sum_i|\xi_{ti}\rangle\langle\xi_{ti}|=
          \frac{d_t}{q}1_{H(t)},\qquad
                  q^2=\mathcal D_{\mathscr M}.
\end{equation}
In particular charge $t$ has probability $d_t b_t/q$.
The formula is on the reference multiplicities and requires
no tracial state on the algebra of the gap.
\end{theorem}

\begin{proof}
Write $D_f z=\mu(z,f)$, with $L_f$ for left
insertion. We use the antiunitaries of \eqref{eq:pairmetric}.

\emph{Pairing two preparations.}
Put $v_x=R_x\eta^*\in H(\bar x x)$ and
$p_x=\Pi_{\bar x,x}v_x$, indexing the separated projections
by their two packets. For orthonormal bases $(u_i)$ of
$H(\bar x)$ and $(v_j)$ of $H(x)$ we have
\[
   \|p_x\|^2
     =\sum_{i,j}|\langle v_x,\mu(u_i,v_j)\rangle|^2
     =\sum_{i,j}|\langle J_{\bar x}u_i,v_j\rangle|^2=b_x .
\]
The middle equality is \eqref{eq:pairmetric}, since the cups
$R_x$ and $\bar R_{\bar x}$ agree up to a phase in the chosen
dual coordinates. The last equality uses antiunitarity.

\emph{An extra strand.}
For a simple $s$ and any $f\in H(s)$ let $X=\bar x$, $Y=xs$
and take
\[
 z=D_f v_x=R_x\otimes f,\qquad z'=(1_{\bar x}\otimes M_{x,s}^{-1})z .
\]
For an orthonormal basis $(u_i)$ of $H(\bar x)$, the projection
onto separated products is $\Pi_{X,Y}=\sum_i L_{u_i}L_{u_i}^*$.
Use the downward square to move $D_f$ past the adjoints, then
the upward square to move it past the insertions.
\[
 \Pi_{X,Y}z=\sum_i L_{u_i}D_f L_{u_i}^*v_x=D_f p_x .
\]
In every term of this product of three preparations the last
two are fixed by $M_{x,s}$ by \eqref{eq:braidprod}. Thus $z'$
pairs with $\Pi_{X,Y}z$ just as $z$ does. Since
$\|D_f p_x\|^2=\|f\|^2\|p_x\|^2$, we have
\begin{equation}\label{eq:two-cup-tests}
           \langle z',\Pi_{X,Y}z\rangle=b_x\|f\|^2 .
\end{equation}

\emph{Closing the moving strand.}
Read the left side of \eqref{eq:two-cup-tests} as
$\langle C_+z',C_-z\rangle$, using $C_+^*C_-=\Pi_{X,Y}$.
With this order the lower route is followed by the reverse of
the upper one. The expansion in \eqref{eq:spectator} gives
\[
 \sum_{t,i}\langle D_{\xi_{ti}}z',
        (1_{\bar x}\otimes M_{xs,t})D_{\xi_{ti}}z\rangle .
\]
For $\xi=\xi_{ti}$, $D_\xi z=R_x\otimes\mu(f,\xi)$.
In the first entry of the inner product $D_\xi z'$ carries
the extra factor $1_{\bar x}\otimes M_{x,s}^{-1}\otimes1_t$.
Moving it to the second entry takes its adjoint. The two
factorizations of the full twist given by the hexagons are
\begin{equation}\label{eq:fulltwist}
 (M_{x,s}\otimes1_t)M_{xs,t}
       =M_{x,st}(1_x\otimes M_{s,t}).
\end{equation}
The rightmost turn fixes $\mu(f,\xi)$ by \eqref{eq:braidprod}.
Thus the only operator remaining between the $x$ cups is
$M_{x,st}$. Summing with weight $d_x$ gives by
\eqref{ex:regularloop} on $Z=st$
\[
 \sum_x d_x b_x\|f\|^2
   =\mathcal D_{\mathscr M}\sum_{t,i}
           \|H(P_{\one}(st))\,\mu(f,\xi_{ti})\|^2 .
\]
Only $t=\bar s$ contributes. There
$P_{\one}(s\bar s)=\bar R_s\bar R_s^*/d_s$, so
\eqref{eq:pairmetric} gives
\[
 q\|f\|^2=\sum_x d_x b_x\|f\|^2
       =\frac{\mathcal D_{\mathscr M}}{d_s}
              \sum_i|\langle J_s f,\xi_{\bar s i}\rangle|^2 .
\]
\emph{Recovering the matrix.}
As $f$ varies, $J_s f$ ranges over $H(\bar s)$ without changing
its norm. Put $t=\bar s$. The equation just proved determines
$\langle h,\rho_t h\rangle$ for every $h\in H(t)$. By polarization,
\[
      \rho_t=\frac{q d_t}{\mathcal D_{\mathscr M}}1_{H(t)} .
\]
This includes the zero space. Taking the sum of ordinary traces
gives $1=q\sum_t d_t b_t/\mathcal D_{\mathscr M}
          =q^2/\mathcal D_{\mathscr M}$, proving \eqref{eq:gauss-read}.
\end{proof}

For comparison, the vacuum test $s=\one$, $f=\eta^*$ before
summing over $x$ reads
$b_x=\sum_t(S_{xt}/d_t)\Tr(\rho_t)$.
It sees only traces. Substituting \eqref{eq:gauss-read} gives
$Sb=qb$ for $b=(b_t)_t$. This also fixes the Gauss sum.
Indeed $c_{A,A}R^m=R^m$, so the twist of $A$
is trivial. In the standard cup formula
$((R^m)^*\otimes1)(1\otimes c_{A,A})(R^m\otimes1)$,
slide the crossing through the cup by naturality and cancel
by the snake. Hence $\theta_t=1$ when $b_t>0$.
Balancing gives $\sum_x d_x\theta_x S_{xt}=G_+ d_t/\theta_t$
for $G_+=\sum_x d_x^2\theta_x$, since
$\sum_x d_x N_{xt}^y=d_t d_y$ for the fusion multiplicities.
Multiplying by $b_t$ and summing over $t$ gives $q^2=G_+q$,
so $G_+=q$.

\subsection{Unitary free modules and their half-braidings}\label{ss:free}
By Proposition~\ref{pr:etale} and \eqref{eq:gauss-read} the
algebra $A$ is Lagrangian. The hypotheses of
\cite[Cor.~4.1]{DMNO} now hold. We give the equivalence in
coordinates to specify its orientation, its adjoints and the
induction maps. Write $\F=\mathscr M_A$ for the category of right
modules. The functors to be compared are
\[
 \mathscr M\xrightarrow{\ B\ } Z(\F)
           \xrightarrow{\ U\ }\F,\qquad
 F=UB,\qquad F\dashv G,\qquad U\dashv I .
\]
Here $F$ is free and $G$ forgets the action, whereas $U$ forgets
a half-braiding and $I$ is central induction.

\paragraph{Free modules.}
Use the second left action of \cite[Sec.~3.3, (16)]{DMNO}.
On a right module $(N,r)$ it is
$r\,c_{N,A}^{-1}:AN\to N$. This choice will put the positive
braiding on the central lift. In the free coordinates of
\cite[Sec.~4]{JSW}, $F(V)=VA$ and a module map
$T:F(V)\to F(W)$ is determined by its generator $g$.
\[
    g=T(1_V\otimes\eta),\qquad T=(1_W\otimes m)(g\otimes1_A).
\]
Its ambient adjoint $(g^*\otimes1_A)(1_W\otimes m^*)$ is right
linear by \eqref{eq:frob}. In these coordinates the quotient
from $F(V)\otimes F(W)$ to $F(VW)$ is
\[
 q_{V,W}=(1_{VW}\otimes m)(1_V\otimes c_{W,A}^{-1}\otimes1_A).
\]
It is balanced by associativity, commutativity and the hexagon.
Putting $\eta$ in the first free $A$ slot in $V A W A$ induces
the inverse on the balanced quotient. Indeed the balancing
relation moves an arbitrary first $A$ to its action on $WA$.
Since $mm^*=1_A$, $q_{V,W}$ is a coisometry. Thus for free
arrows $T,S$ their tensor product in these coordinates is
$q'(T\otimes S)q^*$, with $q'$ the target quotient. Applying
the same formula to $T^*,S^*$ shows that the tensor product
preserves adjoints. Concatenation of free objects identifies the
associativity and unit maps with identities.

Every action $r:NA\to N$ has a right-linear section
\[
        s_N=(r\otimes1_A)(1_N\otimes m^*\eta).
\]
Right linearity follows from the two bimodule identities for
$m^*$, and $rs_N=1_N$ follows from $mm^*=1_A$ and the unit.
The range of the free-module idempotent $s_N r$ is also the
range of an orthogonal module projection. Take the support
of $(s_Nr)(s_Nr)^*$ by finite-dimensional functional calculus.
Thus projection completion gives all modules. It has the
finite generator $\bigoplus_{i\in\Irr(\mathscr M)}F(i)$ and
simple unit since
$\End_\F(A)\simeq\Hom_{\mathscr M}(\one,A)=\CC$.
The strong free functor carries duals to duals, and the dual
of a summand is a summand of the dual. This makes $\F$ a
unitary fusion category.

\paragraph{The sign of the central lift.}
The functor $F$ sends $f$ to $f\otimes1_A$. We lift $F(X)$
with the unitary half-braiding $F(c_{X,Y})$ against $F(Y)$.
To test naturality against \emph{every} free arrow, take its
generator $g:Y\to Y'A$. On generators the test reads
\[
 (1_{Y'}\otimes c_{X,A}^{-1})(g\otimes1_X)c_{X,Y}
              =(c_{X,Y'}\otimes1_A)(1_X\otimes g),
\]
since expanding $c_{X,Y'A}$ by the hexagon cancels the inverse
crossing on the left. Thus the half-braidings restrict to
orthogonal module summands. Their two hexagons descend from
those of $c$, giving the strong braided unitary lift $B$.
Our convention for a half-braiding is
$X\otimes V\longrightarrow V\otimes X$ as in
\cite[(5)]{BKI} and \cite[(2)--(3)]{BKII}.

\paragraph{The ordinary right adjoint.}
Recall the induction calculation for the center, cf.\
\cite[Thm.~8.2]{Kir} in the spherical case. We give the
argument for any fusion category $\mathcal E$ over $\CC$.
Put $U:Z(\mathcal E)\to\mathcal E$ for forgetting the
half-braiding. Choose left duals with evaluation $i^\vee i\to\one$.
The right adjoint $I$ has
\begin{equation}\label{eq:ordinary-induction}
                  UI(N)=\bigoplus_{i\in\Irr\mathcal E} iN i^\vee .
\end{equation}
Indeed, denoting the right side by $D$, we have
\[
  \Hom(T,YD)
   \simeq\bigoplus_i\Hom(Ti,YiN)
   \simeq\operatorname{Nat}_{X}(TX,YXN).
\]
The first map evaluates the last $i^\vee i$ on the $i$-summand.
The second uses that a natural family is determined freely
on simple representatives. For $Y=\one$ and $T=D$ let
$\lambda_X:DX\to XN$ correspond to $1_D$. The family
$X\mapsto\lambda_{YX}$ now specifies a unique
$\sigma_Y:DY\to YD$ by
\[
           (1_Y\otimes\lambda_X)(\sigma_Y\otimes1_X)=\lambda_{YX}.
\]
This equation gives naturality and the unit by uniqueness.
Applying it first to $Y$ and then to $Z$ gives the same
family $\lambda_{YZX}$ as applying it to $YZ$, proving the hexagon.
For a right dual $Y^r$ the inverse on $YD$ inserts
$Y^rY$ on the right, applies $1_Y\otimes\sigma_{Y^r}\otimes1_Y$
and evaluates $YY^r$. The hexagon and naturality at the two
duality maps give the two inverse identities.
For $W\in Z(\mathcal E)$, a map $h:UW\to N$ now gives a
central map $W\to I(N)$ by the family
$(1_X\otimes h)\sigma_X^W$. The half-braiding square is
exactly the defining identity for this family, by the hexagon
of $W$. Conversely for any central $g:W\to I(N)$,
\[
 \lambda_X(g\otimes1_X)=(1_X\otimes e_N)\sigma_X(g\otimes1_X)
             =(1_X\otimes e_N g)\sigma_X^W,\qquad e_N=\lambda_{\one}.
\]
Thus the inverse is $g\mapsto e_N U(g)$. In particular $W$
embeds in $I(UW)$ by transposing $1_{UW}$.

\begin{proof}[Conclusion of Theorem~\ref{th:main}]
\emph{Full faithfulness.}
Consider a central arrow $B(X)\to B(Y)$ with free generator
$g:X\to YA$. Test the square on $F(Z)$ and evaluate on the
unit of the last $A$. Cancelling $c_{Y,Z}\otimes1_A$ by
naturality gives
\[
 (1_Y\otimes c_{Z,A}^{-1})(g\otimes1_Z)
          =(1_Y\otimes c_{A,Z})(g\otimes1_Z).
\]
Compose with $1_Y\otimes c_{Z,A}$ and bend $Y$ to the source.
The resulting $a:Y^\vee X\to A$ satisfies
$M_{A,Z}(a\otimes1_Z)=a\otimes1_Z$ for every $Z$.
Its image is therefore transparent. By Section~\ref{s:transparent}
it is a sum of vacuum lines. Connectedness gives a unique
factorization through $\eta$, so $g=f\otimes\eta$ for a unique
$f:X\to Y$. This proves full faithfulness of $B$.

\emph{Comparing dimensions.}
Every module is a summand of a free one, so $F$ is dominant.
For any dominant tensor functor between fusion categories
and its right adjoint, denoted here by $F,G$, the
Frobenius--Perron dimensions satisfy
\[
 d_{Fx}=d_x,\qquad d_{GN}=d_{G\one}d_N .
\]
Indeed $Fx\ne0$ for $x\ne0$ by the unit summand of $\bar x x$.
The first ratio on a nonzero object and its tensor
powers stays between the extreme ratios on simples. Since
the ratios take powers, they are one. For the second use
$G(Fx\otimes N)\simeq x\otimes GN$ by adjunction and rigidity.
Put $a_N=d_{GN}/d_N$ for nonzero $N$. If
$Fx\otimes N\simeq\bigoplus_D n_D D$ then
\[
         a_N=\sum_D \frac{n_D d_D}{d_xd_N}\,a_D .
\]
At either extreme over the simples, choose $x$ with $Fx$
containing a dual of $N$. The average then has a strictly
positive weight at the tensor unit. Both extrema must equal
$a_{\one}$.

Here $d_{G\one}=q$. Counting each free multiplicity by
adjunction gives
\[
 q\FPdim\F=\sum_N d_N d_{GN}
   =\sum_x d_x d_{Fx}=\mathcal D_{\mathscr M}=q^2
\]
with the sums on simples, by \eqref{eq:gauss-read}.

\emph{Essential surjectivity.}
Transpose the action $r_N:FGN\to N$ under $U\dashv I$ to get
\begin{equation}\label{uc:marked-center}
          h_N:B(GN)\longrightarrow I(N),\qquad
                       e_N U(h_N)=r_N.
\end{equation}
By full faithfulness, postcomposition with $h_N$ on arrows
out of $B(x)$ is the composite bijection
\[
 \Hom_{\mathscr M}(x,GN)\simeq\Hom_\F(Fx,N)
               \simeq\Hom_{Z(\F)}(B(x),I(N)).
\]
For clarity, the first map sends $f$ to $r_N F(f)$. We can
detect the kernel using just these domains. Let $p$ be the
orthogonal kernel projection of $U(h_N)$. Tensoring preserves
kernels, so the source half-braiding carries the kernel tensored
on one side onto the kernel tensored on the other. Since the
source half-braidings are unitary, they also carry the orthogonal
complements onto each other. Thus $p$ is an endomorphism of
$B(GN)$ in the center. Taking $x=GN$ in the bijection,
$h_Np=0$ implies $p=0$.

The underlying dimensions on the two sides of
\eqref{uc:marked-center} are $q d_N$ and $\FPdim(\F)d_N$
by \eqref{eq:ordinary-induction}. They agree, so $h_N$ is an
isomorphism. We have used unitarity only on the source.

Every ordinary central object now embeds into one in the image
of $B$. The orthogonal projection onto the embedded object
again intertwines the half-braidings, hence splits already in
$\mathscr M$. This proves
essential surjectivity with the stated orientation, giving
the center conclusion of \cite[Cor.~4.1]{DMNO} directly.

The equivalence uses unitary half-braidings and preserves
adjoints in the free coordinates and on orthogonal summands.
Every object of the ordinary center is isomorphic to one of
these unitary representatives. This last assertion concerns
isomorphism classes \cite[arXiv v3, Remark~3.1]{UCT}.
An isomorphism between unitary representatives has a central
polar unitary since its adjoint intertwines the half-braidings.
Together with $\mathscr M\simeq\C_\omega$ this proves
\eqref{p:eq:target}.
\end{proof}

The same measurement detects all local modules. A right
module $(Y,r)$ is local when $rM_{Y,A}=r$.
\begin{corollary}\label{lem:split-local}
Every local module is a finite sum of the regular module.
\end{corollary}
\begin{proof}
For the relative evaluation, take a right-linear
section $j:Y\to YA$ of $r$ for a simple local module. Bending
its output $Y$ to the source gives $f:Y^\vee Y\to A$ satisfying
\[
   m(f\otimes1_A)=f(1_{Y^\vee}\otimes r).
\]
Since $rM_{Y,A}=r$, this is invariant under precomposition
with $1_{Y^\vee}\otimes M_{Y,A}$, giving \eqref{eq:central}.
By \eqref{eq:separated}, write
$f=\sum_i m(g_i\otimes h_i)$ with $g_i:Y^\vee\to A$ and
$h_i:Y\to A$. If $\widetilde g_i:\one\to YA$ is the bent
$g_i$, then
\[
       j=\sum_i G_i h_i,\qquad
       G_i=(1_Y\otimes m)(\widetilde g_i\otimes1_A):A\to YA .
\]
Since $rj=1_Y$, at least one $rG_i$ is a nonzero module map
from $A$ to $Y$, an isomorphism by simplicity. The regular
module is local by commutativity, and locality passes to summands.
\end{proof}

\section{The ordinary port and the action of a charge}\label{uc:screened}
Write $\C=\C_\omega$ in its marked realization and $\F=\C_A$.
Let $B:\C\to Z(\F)$ be the positive central equivalence just
proved, $U:Z(\F)\to\F$ the forgetful functor and $F=UB$.
The right adjoint $G$ of $F$ forgets the action of $A$. The right
adjoint $I$ of $U$ is central induction. These adjunctions identify
the actual multiplicities that the circuit will have to match.

\paragraph{The comparison at one port.}\label{uc:positive-center}
For a right module $N$ and a bulk charge $x$ the two
adjunctions count the same slots,
\[
       \Hom_{\C}(x,GN)\simeq\Hom_{\F}(F(x),N)
                   \simeq\Hom_{Z(\F)}(B(x),I(N)).
\]
The comparison $h_N$ of \eqref{uc:marked-center} is fixed by
transposing the module action $r_N$. At $N=\one_\F=A$ the counit
$r_A$ is $m$. On taking the product of two generators and the
empty generator one recovers $m,\eta$. For a port with one copy
of each simple $i$ of $\F$ the corresponding charge object is
$I(\bigoplus_i i)$ in center coordinates. When matching Hilbert
bases we use polar unitaries of the comparisons in unitary
representatives, or match orthonormal multiplicity bases directly.

\paragraph{Which matrix block does the gap measure?}
Take a right-linear $T:F(x)\to F(y)$. Write $\Tr$ here for
the unnormalized trace in $\C$. Thus $\Tr(T^*T)$ is taken on
$xA$. It equals $q\,\Tr_\F(T^*T)$ since an irreducible module
$N$ has ambient dimension $q d_N$. Define
\[
 b_T=(\mathrm{ev}_y\otimes1_A)(1_{y^\vee}\otimes T),\qquad
 f_T=b_T(1_{y^\vee x}\otimes\eta),\qquad J(T)=f_T^* .
\]
Bending $y$ and taking the free generator are linear bijections,
so $J$ is a conjugate-linear bijection onto $H(y^\vee x)$.
By right linearity $b_T=m(f_T\otimes1_A)$, hence
$b_T^*=\mu(J(T),1_A)$. Closing the bent $y$ strand and then
using the product Gram identity with $\|1_A\|_{H(A)}=1$ gives
\[
       \Tr(T^*T)=\Tr(b_T^* b_T)=q\|J(T)\|^2_{H(y^\vee x)} .
\]
Let $R_x$ project onto all copies of the regular module $A$ in
$F(x)$. On $H(y^\vee x)$ let $\Pi=\Pi_{y^\vee,x}$ be the
two-piece preparation projection. Then
\begin{equation}\label{uc:rectangular-preparation}
 \Pi J(T)=J(TR_x),\qquad
 q\|(1-\Pi)J(T)\|^2=\Tr(T^*T(1-R_x)).
\end{equation}
Indeed a composite $F(x)\to A\to F(y)$ bends on generators
to $m(g\otimes h)$ for $g:y^\vee\to A$ and $h:x\to A$.
Conversely $h$ extends to the first arrow, and $g$ bends to
the generator of the second. Thus $J$ takes the span of the
composites onto $\operatorname{im}\Pi$. Since $A$ is simple
as a module, their span is exactly the regular matrix block
$T R_x=R_y T$, orthogonal to the remaining blocks. This proves
\eqref{uc:rectangular-preparation}. By
\eqref{succ:two-route-meter} the squared difference read on the
wall is $2q^{-1}\Tr(T^*T(1-R_x))$. The local preparations may
use $C_1$. The moving charge uses original spins through $\Theta$.

\clearpage
\part{Reconstruction on physical spins}

\section{Local tests on complete spaces}\label{b:s:positive}
We now pass from Hilbert-space arrows to changes of physical
coordinates. We will use the following consequences of the square
tests, including on arbitrarily entangled inputs.

\begin{lemma}[Positive tests]\label{b:gl:positive}
Let $\alpha$ be a two-way bounded-spread spin isomorphism in a
common registration of two systems satisfying the square hypotheses.
Write $p_j,p'_k$ for the checks, including any product pins.
If the pullbacks of all target failures have zero source-vacuum
expectation, then $\alpha$ identifies the two specified vacua and
on the full spins
\begin{equation}\label{uc:local-defect-transport}
 0\le\alpha^{-1}(1-p'_k)\le 1-\prod_{j\in J(k)}p_j
                        \le\sum_{j\in J(k)}(1-p_j).
\end{equation}
The sets $J(k)$ have uniformly bounded radii about the respective
registered footprints. The inverse inequalities hold with the
roles reversed. If the isomorphism is implemented by a periodic
circuit, it therefore identifies the complete stabilized
projectors on every sufficiently large torus of its period.
Conversely, identification of the vacua implies the tests.
\end{lemma}
\begin{proof}
The image vacuum passes all target checks, hence is the specified
target state by Lemma~\ref{lem:erase}. For $a=\alpha^{-1}(1-p'_k)$
choose a square covering its support and take the checks in its
fixed enlargement as $J(k)$. For $P=\prod_{j\in J(k)}p_j$,
buffered erasure gives $PaP=\omega(a)P=0$, hence $a^{1/2}P=0$.
Since $0\le a\le1$, $a=(1-P)a(1-P)\le1-P$. The union
bound for the commuting $p_j$ gives the final inequality
in \eqref{uc:local-defect-transport}. With the two vacua
identified, the inverse test applies. On a sufficiently
large compatible torus each local inequality descends unchanged.
Intersecting the kernels in the two directions gives equality
of the full passing spaces. Necessity on the plane is immediate.
\end{proof}

In particular a vector passing off a finite $S$ maps to a vector
passing off $\{k:J(k)\cap S\ne\varnothing\}$ in the transported
representation. These sets are finite by the registration bounds.
The inverse comparison gives cofinality of the finite omissions.
This carries irreducible defect types bijectively, with all their
Hilbert intertwiners. No identification of individual old and new
checks is required.

\paragraph{An open test without a global extension.}
For a commuting family, let a local operator $a$ annihilate the
passing vectors in every representation. With $s$ the product of
checks touching its support, $s a^*a s$ is invariant. Its image
in the invariant quotient is zero by the passing-state
correspondence in Section~\ref{s:disks}. In particular some
finite product $P$ of the imposed checks, including $s$, gives
\[
               0=P s a^*a s P=(aP)^*(aP).
\]
This proves the open test $aP=0$ with no extension assumption
on vectors passing in the window. If no state passes, a finite
product is already zero by compactness. On fixed footprints take
the union of the witnesses for a basis of such operators. This
also handles matrix coefficients with a reference factor.
To restrict an input by flags we apply the test to the word
multiplied on the \emph{right} by those flags.

\paragraph{Commutation on the entire spin space.}\label{uc:common-guard}
Suppose physical projections $d_i$ commute with the original
checks, and their commutators on overlapping supports vanish
on passing spaces in given finite windows. For each $i$ take
$C_i$ to be the product of original checks covering all such
witnesses involving $i$. Then
\[
       [C_i d_i,C_j d_j]=C_iC_j[d_i,d_j]=0 .
\]
This is also true when the original supports are disjoint.
The products are genuine projections and retain their action
on passing inputs. For finitely many periodic shapes their
ranges are uniformly bounded. We use this device when selecting
the state left behind by the circuit.

\subsection{Independent spin factors}\label{uc:native-product}
For two independent layers the closed and open projections factor,
so the square conditions hold on a common period, even for
entangled code vectors. The specified product vacuum is their
pure local limit by Lemma~\ref{lem:erase}. For omissions $S,T$
in the two layers the actual invariant quotient satisfies
\begin{equation}\label{uc:joint-puncture-product}
             L_{S,T}^{12}=L_S^1\otimes L_T^2 .
\end{equation}
Indeed the kernel witnesses remain valid in the product, and
the two images commute. Expanding a local invariant in a matrix
basis in the second layer gives first-layer coefficients
invariant under the imposed first checks. Re-expanding in a basis
of this invariant space gives second-layer coefficients invariant
under the second checks. This proves surjectivity. For injectivity
take tensor products of the type representations. Their spin
commutants are scalar, and their passing spaces realize all
pairs of nonzero blocks. These are
therefore exactly the joint types, by Proposition~\ref{pr:def}.
Imposing extra flags takes the corresponding corner.
A product of rank-one pins has one type and
$L_S$ the full matrix algebra on the released coordinates. This
last calculation requires no periodicity of the individual
pin vectors.

In the cone realization take the disjointly layered scans with
their product supports. They have the prescribed exterior
unitaries, and the cone algebras of the product vacuum are spatial
tensor products by weak density of elementary local matrices.
Their normal localized compositions and their ordered exchange
transporters are therefore tensor products, as is seen first on
the elementary matrices. These paired simples exhaust by the
preceding count and Part I. Schur's lemma gives all bounded
multiplicity arrows. The complete finite-statistics category
is $\C_1\boxtimes\C_2$, including the additive completion in
the scalar case. In particular adding a product bank acts by
tensoring with its vacuum representation and changes none of
these data.

For clarity, the assertion about a bank also holds if its local
dimensions or pin vectors have no lattice period. The
two-exterior argument uses only the range and the dense
finite-excitation spaces in the vacuum. It therefore applies to
the stabilized representation. By \eqref{uc:joint-puncture-product},
its possible simple summands are exactly the original ones
tensored with the pin vacuum. They pass every exterior test by
using the old localized representatives tensored with the
identity. The pin Hilbert space is the incomplete tensor product
relative to the given vectors. It splits over any region and its
complement, with the full type I factors there. Thus normal
actions and products have the indicated tensor form, also for
the spread inclusion. A nonscalar original system already supplies
the isometries of Section~\ref{ss:returnedbraid} for all countable
multiplicities. For a scalar original system only the vacuum is
simple. If a cone contains just a finite-dimensional spin space,
comparison of the exterior commutants forces multiplicity one
before additive completion. Otherwise each cone contains matrix
units for arbitrary countable sums. In both cases the completed
finite-statistics category is $\mathrm{Hilb}_{\rm fd}$.

\section{The ordinary model in physical coordinates}\label{b:s:range}
For a unitary fusion category $\F$ use its positive spherical
structure, simple dimensions $d_a$ and $D_\F=\sum_a d_a^2$.
In this section we use unitary representatives of $Z(\F)$
also for arbitrary input $\F$. The inclusion of this full
subcategory into the ordinary center is essentially surjective
\cite[Thm.~6.4]{Mug} and preserves the braiding.
Orient square lattice edges to the right and up. Put at each
site the four-leg spin
\begin{equation}\label{eq:metric}
 \bigoplus_{a,b,c,d\in\Irr\F}\Hom_\F(ab,cd),
 \qquad
 \langle f,g\rangle_{abcd}=
       \frac{\Tr_{ab}(f^*g)}{\sqrt{d_a d_b d_c d_d}} .
\end{equation}
Here $a,b$ enter from the left and the bottom, and $c,d$
leave at the top and on the right. Match both labels on each edge. On the matched
subspace around a face insert the loop
$D_\F^{-1}\sum_a d_a\,a$ and resolve it into the four adjacent
coupons. On a mismatch there set this face check to zero. Denote
this ordinary Levin--Wen system by $K(\F)$. These are the
orthogonal commuting projectors of
\cite[Def.~4.3]{JNPW} and \cite[(2)--(4), Lemma~4.5]{BKI}.
Keeping the matching checks explicit does not change the closed
code. We will use them individually on open regions.

\subsection{One disk calculation}\label{ss:sew}
Three uses of a disk require the same normalization. We will
identify the code on a torus, move charge matrices to a second
spin system, and expose a physical edge. In each case one must
know which factors of the disk Hilbert space are fixed by sewing.
We give the calculation in the finite tube coordinates of
Bols and Kj{\ae}r \cite[Secs.~3--4]{BKI}.

Write $\mathscr D=\sqrt{D_\F}$ and
$\chi=\bigoplus_{i\in\Irr\F} i$. For $z\in\Irr Z(\F)$ write
$\For z$ for its underlying object and $d_z=d_{\For z}$.
Read the ports of an oriented rim $B$ from a fixed point,
dualizing the reversed ports. With this order put
\[
   W_z(B)=\Hom_\F(\For z,\chi^{\otimes B}),\qquad
   (f,g)=\Tr_{\For z}(f^*g).
\]

Take a disk with $m$ holes. Run a tree from a common point to
its rims, outer rim $B_0$ first and $B_1,\ldots,B_m$ in clockwise
order. If $t$ is the total inside, the whole diagram space is
unitarily
\begin{equation}\label{eq:two-rims}
 \bigoplus_{t\in\Irr Z(\F)} W_{\bar t}(B_0)\otimes M_t,\qquad
 M_t=\bigoplus_{\boldsymbol z}
    \Hom_{Z(\F)}(t,z_1\cdots z_m)\otimes
          \bigotimes_i W_{z_i}(B_i).
\end{equation}
All Hom spaces carry trace inner products. The bar on the
outer label is forced by the bend
$\Hom(t,Z)\simeq\Hom(\one,\bar t Z)$, where $Z=z_1\cdots z_m$.
For $m=0$ only $t=\one$ occurs. The tube algebra of a rim acts as
the full direct sum of matrices on its $W$'s
\cite[Props.~3.4--3.5, (13), (16)--(18), (32)--(33)]{BKI}.
One free port suffices for every simple block, since a
constituent of $\For z$ can be put there and units elsewhere.
An interval of a rim acts instead by the matrices of its
word in $\F$, by composition at those ports. Pinning some
ports just takes the corresponding summand.

\paragraph{From spins to diagrams.}
On the thickened graph, before filling faces, a matched edge
word with coupons represents its drawn diagram. These are
linear coordinates. Resolve the packet on each transverse cut
into simples, then evaluate the remaining disks. Inserting
the complete resolutions back gives the inverse
\cite[Lemmas 5.3--5.4]{Kir}. The same proof allows exposed
ports, arbitrary valences and tails ending at a marked rim.

The pairing of the through strand $a$ with its reflection
is $d_a$. Sewing the reflected cuts therefore contributes
$\delta_{ab}/d_a$ per internal edge, leaving spherical traces
at the vertices \cite[(15), Lemma B.1]{BKI}. In the product
of \eqref{eq:metric} an internal label occurs twice, giving
precisely $d_a^{-1}$. An exposed label occurs once, giving
$d_a^{-1/2}$ in the inner product, hence $d_a^{-1/4}$ on
vectors. With exposed labels $b$ and $k$ filled faces the
unitary map from passing spins to diagrams is
\begin{equation}\label{eq:spin-sew}
          \sigma(\phi)=\mathscr D^{-k}d_b^{-1/4}
                      [\text{diagram of }\phi],
           \qquad d_b=\prod_{i\in b}d_i .
\end{equation}
For the face factor, reflecting one filling inserts the
annular resolution $\sum_a d_a\,a$, equal to $\mathscr D^2$
times the normalized face projection \cite[Lemma B.2]{BKI}.
Thus each filling costs $\mathscr D^{-1}$ on vectors. Filling
is onto since the normalized loop shields the deleted point.
A disk relation crossing it lifts in the presence of the loop
\cite[Theorem 3.9]{Kir}. The calculation is local on the
surface, so handles are allowed.
On a real spin collar, transport the cylinder action by
$\sigma$ and extend by zero off the admitted collar. It then
has precisely its stated action on the larger passing space,
including the adjoint \cite[(24)--(27), Props.~4.4, 4.7]{BKI}.

\paragraph{Sewing two charge trees.}
There are two conventions for a fusion column. The splitting
isometry $\alpha:t\to Z$ has $\Tr_t(\alpha^*\alpha)=d_t$, so
we use $\widehat\alpha=\alpha/\sqrt{d_t}$ for the unit vector
in \eqref{eq:two-rims}. In the diagram of
\cite[(18), (33)]{BKI} there are $m+1$ rims, giving
\[
  \mathscr D^m\sqrt{d_t}\Big(\prod_i\sqrt{d_{z_i}}\Big)
           \widehat\alpha
  =\mathscr D^m\Big(\prod_i\sqrt{d_{z_i}}\Big)\alpha .
\]
Bend the $\bar t$ strand to the outer vector
$w:\For(\bar t)\to\chi^{\otimes B_0}$.
One may leave off the outer shielding loop in this picture.
Slide it past the inner shields and contract it, by the
cloaking relation \cite[(9), (18), pp.~30--32]{BKI}.

Join two such disks along a boundary interval and use trees
with consecutive groups of inner rims. Denote the second
column by $\beta:s\to V$. Contract their outer vectors at
the matching ports, obtaining $w''$ on $\For(\bar s\bar t)$.
In compatible tree coordinates the gluing of \emph{diagrams}
is the following sum, retaining all inner rim vectors,
\begin{equation}\label{eq:sew-columns}
 \sum_{r,\lambda}
     w''\For\big((\lambda^\vee)^*\big)
       \ \otimes\ \widehat{(\alpha\otimes\beta)\lambda},
      \qquad \lambda:r\longrightarrow ts .
\end{equation}
Insert a complete resolution $\sum\lambda\lambda^*=1_{ts}$ by
isometries at the joined tree. The hat divides the entire
composite $(\alpha\otimes\beta)\lambda$ by $\sqrt{d_r}$.
The outside uses the linear rigid dual of $\lambda^*$, namely
$(\lambda^\vee)^*:\bar r\to\bar s\bar t$. The displayed
coefficients for the two inner trees multiply to exactly
the coefficient of the joined tree. In the isometry convention the
corresponding coefficient is $\sqrt{d_t d_s/d_r}$. Rotating
an outer attachment uses the same pivotal bends, with trees and framings
transported together. Other trees compare by the associator
and the center crossings.

To pass to spins, let $P_{\rm join}$ impose the matches
and $k'$ new faces. For a matching seam word $b$ we have
\[
  \sigma_{\rm joined} P_{\rm join}
      =\mathscr D^{-k'}\sqrt{d_b}\,
                   {\rm glue}\,(\sigma_1\otimes\sigma_2)
       \qquad\text{on the two passing pieces}.
\]
Both sides vanish on a mismatch. Each seam port occurs
twice with exponent $-1/4$ in \eqref{eq:spin-sew} before
joining and disappears afterwards
\cite[(23), (36)]{BKI}. The seam factor cancels separately
on each $b$ for an inner matrix leaving the outer factor
fixed and preserving the joining tests. Thus by
\eqref{eq:sew-columns} the matrix extends by identity on
the other columns, even when it changes labels or copy indices
of the given inner rims.
\paragraph{Sewing a disk into a hole.}
A second form of the same calculation gives a useful way
to check a physical operator on an entire disk. Take a
simple dual circuit across $n$ bonds away from the holes,
with one arc in each crossed face. The two pieces have free
seam words before matching the bonds and filling these $n$
faces. Since the joined passing space lies in the tensor
product of the two passing spaces, orthogonal projection
from the latter onto the former is a coisometry. We compute
its adjoint, the inclusion. For each resolved total $t$
of the inside disk it inserts one unit vector at the seam.

In detail take the trace-unit basis $e_{bi}$ of $W_t$
at the hole on the outer piece, with seam word $b$. Use
its reflected basis $e_{bi}^{\rm op}$ at the opposite rim,
bending the adjoint through the standard cup. The inserted
vector is
\begin{equation}\label{eq:physical-seam}
 \sum_{b,i}
      \frac{\sqrt{d_b}}{\mathscr D^{\,n-1}\sqrt{d_t}}\,
                   e_{bi}^{\rm op}\otimes e_{bi}.
\end{equation}
To see this, contract the seam coupons between shields by
\cite[(12)]{BKI}. The result is zero on different
$t,b,i$ and is $1_t/d_t$ on a match. The extra hole of the
outer piece contributes $\mathscr D\sqrt{d_t}$ in the
hatted coordinates. For $\alpha:t\to Z$, $\beta:r\to tV$
the unit column is $(\alpha\otimes1_V)\beta/\sqrt{d_r}$.
These form a complete orthonormal resolution as
$t,\alpha,\beta$ vary, since one can first resolve $Z$.
Including the conversion back to spins gives precisely
\[
    \underbrace{\mathscr D^{-n}\sqrt{d_b}}_{\text{spin factors}}
    \ \underbrace{\mathscr D\sqrt{d_t}}_{\text{extra hole}}
    \ \underbrace{d_t^{-1}}_{\text{contraction}}
      =\frac{\sqrt{d_b}}{\mathscr D^{\,n-1}\sqrt{d_t}} .
\]
As a check, the squared coefficients sum to one. In the
fusion ring tensored with $\mathbb R$, the regular element
$\rho=\sum_i d_i[i]$ satisfies $[a]\rho=d_a\rho$. Taking
the multiplicity against $\For t$ in
$\rho^n=D_\F^{n-1}\rho$ gives
$\sum_b d_b\dim\Hom_\F(\For t,\otimes b)=D_\F^{n-1}d_t$.

In particular an arbitrary matrix $a_t$ on $M_t$, acting
identically on the outer factor of the inside disk,
passes through this inclusion. With spectator factors
suppressed the inclusion reads
$\xi_t\mapsto\xi_t\otimes\Omega_t$, where $\Omega_t$ is
\eqref{eq:physical-seam}. Both $a_t$ and $a_t^*$ leave this
inserted vector untouched. Thus the action holds on the
\emph{entire} joined passing space.

There is an interval version with \emph{the same coefficients}.
On a physical edge cut a disk across $n$ bonds in one simple
dual arc ending on that edge, with unit ports between the
two exposed arcs. This time $n-1$ faces are crossed. For an
ordered input word $B$, the seam $I$ and output word $O$ the
two disk spaces are $\Hom_\F(B,I)$ and $\Hom_\F(I,O)$.
Resolve the first into $v f$, with $v:c\to I$ an isometry
and $f:B\to c$ a trace-unit basis vector, and the second into
$w v'^*/\sqrt{d_{c'}}$, where $v':c'\to I$ and $w:c'\to O$
are isometries from complete resolutions. Composition uses
$v'^*v=\delta_{v',v}1_c$ on matching labels and vanishes
otherwise. The joined vector $wf$ has $\Tr_B((wf)^*wf)=1$, so
its coefficient in spin coordinates is now
\[
         \mathscr D^{-(n-1)}\sqrt{d_b}\,\frac{1}{\sqrt{d_c}} .
\]
Thus \eqref{eq:physical-seam} applies with $c\in\Irr\F$ in
place of $t$ and the isometry basis of $\Hom_\F(c,I)$ in
place of the trace-unit basis of $W_t$. The missing face
accounts for the missing shield
(Figure~\ref{fig:seam-ket}). This works with arbitrary extra
factors and with one turn of the physical edge.

Both computations can be used locally. A matrix on the far
rim of a good collar is first realized on that collar, by
zero on the orthogonal complement. Its action on a larger
passing region follows by inserting the seam at the near
rim. In particular the full outer matrix actions used below
can be read off on actual spins of bounded transverse width.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=0.84cm,y=0.84cm,font=\small,line cap=round]
\begin{scope}
 \fill[sea!7] (0,0) circle (2.18);
 \fill[orange!13] (0,0) circle (1.26);
 \draw[ink,thick] (0,0) circle (2.18);
 \draw[sea,very thick,densely dashed] (0,0) circle (1.26);
 \foreach \a in {0,36,...,324}{
    \draw[ink] (\a:1.06)--(\a:1.49);
    \fill[ink] (\a:1.49) circle(1.4pt);
    \fill[ink] (\a:1.06) circle(1.4pt);}
 \draw[rust,thick,fill=white] (-.53,-.24)circle(.24) (.53,-.24)circle(.24);
 \draw[rust,thick](-.53,0)--(0,.39)--(.53,0) (0,.39)--(0,1.7);
 \node[right,rust] at (.03,.75){$t$};
 \node[sea] at (1.82,.28){$b$};
 \node at (0,-2.6){closed rim};
\end{scope}
\begin{scope}[shift={(6.12,-1.75)}]
 \fill[sea!7] (-2.72,0) rectangle (2.72,3.5);
 \fill[orange!13] (-1.53,0)rectangle (1.53,2.03);
 \draw[ink,thick](-2.72,0)--(-2.72,3.5)--(2.72,3.5)--(2.72,0);
 \draw[ink,very thick](-2.94,0)--(2.94,0);
 \draw[sea,very thick,densely dashed](-1.53,0)--(-1.53,2.03)--(1.53,2.03)--(1.53,0);
 \foreach \y in {.38,1,1.62}{
   \foreach \x in {-1.53,1.53}{
    \draw[ink] (\x-.21,\y)--(\x+.21,\y);
    \fill[ink] (\x-.21,\y)circle(1.4pt) (\x+.21,\y)circle(1.4pt);}}
 \foreach \x in {-1.11,-.37,.37,1.11}{
    \draw[ink] (\x,1.82)--(\x,2.24);
    \fill[ink] (\x,1.82)circle(1.4pt) (\x,2.24)circle(1.4pt);}
 \draw[rust,thick] (0,.53)--(0,2.66);
 \node[right,rust] at (0,1.41){$c$};
 \node[right,sea] at (1.55,2.12){$b$};
 \node at (0,.30){$B$};
 \node at (0,3.05){$O$};
 \node at (0,-.85){interval on a physical edge};
\end{scope}
\end{tikzpicture}
\caption{Each dashed cut meets ten bonds. The circular cut
passes through ten faces and the open cut through nine.
The extra shield on the closed rim compensates for that
one face. The inserted pair has the same weights in the
two calculations.}\label{fig:seam-ket}
\end{figure}
\subsection{The ordinary sectors and the closed code}

\begin{lemma}\label{b:l:range}
For every unitary fusion category $\F$, the model $K(\F)$ satisfies the square hypotheses and has
$\rank P_L=|\Irr Z(\F)|$ on every sufficiently large square
torus. In the positive orientation both its finite marked
category and its full finite-statistics cone category are
unitarily braided equivalent to $Z(\F)$.
\end{lemma}

\begin{proof}
By \eqref{eq:spin-sew} the entire finite band on every
resolved torus identifies with the same space $S_{\F}(T^2)$
of diagrams modulo disk relations. In particular it is finite
dimensional, by any one finite cellulation.

\paragraph{The two rims of a cylinder.}\label{uc:closed-trace}
Divide the torus into two wide parallel cylinders.
Before either join, each cylinder has just
\[
             \bigoplus_t W_t(B_-)\otimes W_{\bar t}(B_+)
\]
by \eqref{eq:two-rims}, using the unit column $\widehat{1_t}$.
Orient both cylinders in the same transverse direction, so
that the first join pairs $B_+$ of cylinder 1 with $B_-$ of
cylinder 2. Imposing just its bonds and faces gives one longer
cylinder. Thus \eqref{eq:physical-seam} requires $t_1=t_2=t$
and the specified seam line on these two factors, with the
other two factors free. Repeat the calculation with only the
\emph{second} join imposed. It gives the same equality of labels
and fixes the line on the complementary pair of factors. In
each common block the intersection is therefore
\[
   \CC\Omega_t^{(1+,2-)}\otimes\CC\Omega_t^{(2+,1-)} .
\]
These two conditions together impose every remaining check
of the torus. In particular
\begin{equation}\label{uc:healed-rank}
       \rank P_L=\dim S_\F(T^2)=|\Irr Z(\F)|.
\end{equation}

Equivalently, annular diagrams with the same word on both
rims close onto $S_\F(T^2)$ by cutting at a regular level.
Moving the cut past a coupon identifies the two orders of
a rectangular product, the gluing relation in
\cite[(3.2)--(3.5)]{RSTexcision}. These relations suffice. Indeed every word
resolves through the freely summed one-port word $\chi$ by
splitting its tensor product into simples. Insert that
resolution and cycle the rectangles. The quotient is thus
spanned by the one-port tube modulo commutators, of dimension
$|\Irr Z(\F)|$ by \cite[Prop.~3.4]{BKI}. Equality follows
from the rank just proved. In the vacuum block this gives the
usual capped-disk functional. Take the trace of the annulus
acting on the disk space. Its value on the empty diagram is one.

For the open square apply \eqref{eq:two-rims} with no holes.
Only $W_{\one}(B_0)$ remains. Its full matrix algebra acts
on the outer collar, so the compression of any observable
clear of that collar is scalar. This is the buffered
relation of \cite[Theorem 4.8]{JNPW}. With the nonzero closed band,
Lemma~\ref{lem:erase} gives both square conditions, the unique
pure plane state and its torus limit. Pure filling spins away from a
sparse ordinary lattice preserve these statements with a
fixed larger collar.

\paragraph{Two boundary actions.}
We identify the actual charge matrices on finite disks. Use two
choices of omission $S$. For an \emph{edge hole} omit one edge
match and its two neighboring faces, retaining all spins. This
exposes two ports. Allow any fixed number of well-separated edge
holes. For a \emph{site hole} take one rectangle of sites and
omit every check touching it. Its spins are completely free, and
the remaining square lattice between the rectangle and a large
outer square is an annulus with open ports at both rims.

We have exactly \eqref{eq:two-rims}, with $M_t$ further
tensored by the free spins in the site case. Indeed in the
edge case the two adjacent faces open into one hole with two
ports \cite[Sec.~5.2]{BKI}. In the site case the inner word
consists of all the cut bonds.

We claim that
\begin{equation}\label{eq:outer-upper}
                      L_S=\bigoplus_t B(M_t).
\end{equation}
For one inclusion take the finite section of
Proposition~\ref{pr:def} and put the outer rim beyond its
support. The action on \eqref{eq:two-rims} is faithful, since
vanishing there gives a finite witness. It commutes by disjoint
support with the outer tube, whose commutant is precisely the
right side of \eqref{eq:outer-upper}, acting as the identity
on each $W_{\bar t}$.

For the reverse inclusion take any such matrix on a fixed
square around the holes, extended by zero off its open space.
By \eqref{eq:physical-seam} it and its adjoint give the
prescribed action in every larger passing square with a collar.
Sandwich the operator by all retained checks touching its
support. This produces an invariant with the same action.
If its class were zero, a sufficiently large square would
contain the vanishing witness. All $t$ with nonzero $M_t$
still occur there, so the matrix itself would vanish.

This proves \eqref{eq:outer-upper} for a site hole, one
edge hole and several separated edge holes. A finite list
of types fits inside a single site hole by enlarging the
omissions. Hence by Proposition~\ref{pr:def} there are at most
$|\Irr Z(\F)|$ types in all. One edge hole attains that bound
since every $W_t$ at its two free ports is nonzero.

\paragraph{Several edge holes.}
Fix a minimal tube projection $p_z$ in each block. Take
$p_{\one}$ to restore the two faces, hence also the omitted
match \cite[Lemmas~5.3--5.4]{BKI}. For words $U,V$ of inner
labels, padded with these vacancies, a rectangular center coupon
$\gamma:U\to V$ gives a physical Drinfeld insertion. Between
the chosen rows its action is
\[
 D(\gamma)(\alpha,w_0)=(\gamma\alpha,w_0),\qquad
 \alpha:t\to U,\quad w_0\in W_{\bar t}(B_0).
\]
It vanishes on the other input rows and has adjoint
$D(\gamma^*)$. These are the insertions of
\cite[(43)--(45), Lemmas~6.2--6.5 and~6.7]{BKI}. Here both the rule
on larger squares and its version with other holes present
follow at once from \eqref{eq:physical-seam}, using a tree
that first groups the given holes. The coupon gives all
matrices between these rows independently for each $t$, by
semisimplicity. Restoring every hole but one identifies
the total $t$ with the single-hole
type $t$, independently of its position. In particular an
isometry resolving a simple summand of $U$ acts as a true
splitting column, and the sum of its range projections over a
complete resolution is the full word projection.

Inclusions of contiguous subdisks extend a coupon by identities
on the other labels, by the same inclusion formula. Using a
common tree for the two nested inclusions gives the ordinary
associator. The identity coupon transports a singleton to a
vacancy. These transports agree under subdivision and around
empty plaquettes by disk isotopy with healed holes. Equivalently
one may use the definite-syndrome markers of Part I. A matrix
unit of the single-hole algebra changes the chosen line to such
a marker with a finite witness. The two normalized transports
on an isolated line differ at most by endpoint phases, since
their empty plaquettes have trivial holonomy on the simply
connected position lattice. The same comparison with spectators
follows from the finite witnesses.

For orientation put $x,y$ on the lower row from left to right.
Move $x$ up to a vacant port, $y$ to the left and $x$ across
and down on the right. The vector from $y$ to $x$ turns from
left through up to right, clockwise. In the three-hole
calculation of \cite[pp.~35--37, Fig.~7, (50)--(51)]{BKII}
the two choices of tree put the moving $x$ strand below $y$
on return. On the complete splitting columns one gets
\[
  \gamma:t\to x\otimes y,\qquad
  (\gamma,w_0)\longmapsto(\beta_{y,x}^*\,\gamma,w_0).
\]
Thus the inverse path on $y\otimes x$ is the positive exchange
$\beta_{y,x}$. This identifies the exchange on every
multiplicity row and hence on sums and summands.
For example in $Z(\VecCat_{\Z/3})$ take a charge of degree
zero with half-braiding $j\mapsto e^{2\pi i j/3}$ and a flux of
degree one with trivial half-braiding. A positive circuit of the
charge about the flux multiplies the state by $e^{2\pi i/3}$,
and the opposite circuit by $e^{-2\pi i/3}$. The three-port
identity fixes even the individual exchange.

Here $\beta$ denotes the ordinary center braiding.
The outside label is the stationary dual of the mobile label,
exactly as in \eqref{eq:retnew}. Part I thus gives the
stated equivalence on all selected sectors of finite statistics,
with every Hilbert-space arrow.
\end{proof}

\section{Transferring a decoder between physical disks}\label{b:s:marks}

Write $\C_H$ for the marked category of the unknown model $H$.
Fix the unitary braided identification $E:\C_H\to Z(\F)$ we
want to realize. We must first match a \emph{local} Hilbert
space at every hole. Then the matches must agree under two
independent lattice translations and under inclusion of disks.

On the auxiliary graph each hole has a single free port
$X=\chi=\bigoplus_{a\in\Irr\F}a$. By \eqref{eq:two-rims} a
charge $z$ uses the whole space
\[
 \Hom_{\F}(\operatorname{For}(Ez),X)
          \simeq\Hom_{Z(\F)}(Ez,I(X)).
\]
Thus the required number of rows at each position is
\[
        n_z=\sum_{a\in\Irr\F}
              \dim\Hom_\F(\For(Ez),a)>0,\qquad n_\one=1.
\]
Every copy counts. The object at the hole is therefore
$E^{-1}I(X)$ on the input and $I(X)$ on the receiver. For
$\F=\C_A$ and $E=B$ of Section~\ref{uc:screened} the comparison
\eqref{uc:marked-center} identifies the input object with $GX$,
with counit the actual right action. For a second bulk with a
different equivalence $E$ we pull back the \emph{same} $I(X)$
by this new $E$. This requires no relation between the two
independently measured algebras of endpoint preparations.

\paragraph{Selecting rows on the unknown spins.}
At a single slot omit a finite set $S$ of checks large enough
to hold all the simple lines. By Proposition~\ref{pr:def}
the algebra on the finite-defect spaces is
$\bigoplus_z\End(K_{z,S})$. Release a bounded bank of pure
spins. By \eqref{uc:joint-puncture-product}, a line of
\eqref{eq:reference} tensored with this bank can supply $n_z$
orthogonal rows in block $z$. In the vacuum block take the
completely healed line with its bank still pure.

We will place the selection projections together on one
sufficiently sparse periodic grid, choosing its pitch below.
By separation and retained-check invariance they commute.
Call the selection tests and the retained checks $Q$.
Restoring every distinguished vacuum line must recover the
entire original code with its pins.

To be explicit, use the finite section including the product
$c$ of omitted passing flags and all the original bank pins of
that slot. The selected vacuum projector is $c$ itself. Lift
the other orthogonal line projections in $1-c$ and add them to
$c$ for the selection test. Each commutes with the retained
checks. On restoration $c$ implies selection even on the raw
spins, and imposing all these $c$ imposes every original omitted
check. This choice avoids using any unknown degeneracy of a
multiple-hole space.

\subsection{Making the physical translations compatible}\label{ss:calibrated-axes}
Periodicity of the stationary projectors by itself does not
fix bases in a fusion space. We first compare one period to
the moving bases, independently for the two axes. The residual
obstruction to using both choices together will be a character
on the finite set of labels.

Take coarse axial steps $u$ fixing the types. Choose unitary
implementers $D_u^a$ of $\alpha_u$ in $\pi_a$, using the
vacuum-preserving one for the unit. For an isolated line at $p$
phase its actual hop $H_u^a(p)$ to agree there with $D_u^a$.
Keep the flat hops $S_{pq}$ of Section~\ref{s:statistics} for
the motion of a marked label along a path. For each elementary
edge,
\begin{equation}\label{eq:translation-square}
       \alpha_u(S_{pq})H_u^a(p)=H_u^a(q)S_{pq}
\end{equation}
on the line, simply by implementation. The uniform certificate
with the input flags gives this equality with remote spectators
even though the phases may depend on $p$.

For a separated word $X$ let $H_X(u)$ be the product of these
individual steps. On a rectangular matrix form the return
\[
                 \Psi_u(f)=H_Y(u)^*\alpha_u(f)H_X(u),
                     \qquad f:X\to Y .
\]
By \eqref{eq:translation-square} this operation is unchanged
under the ordered moves to other positions. It fixes their
path matrices and the braid matrices since one can apply the
square successively to each strand. Take the paths separated
also from the one-step translated spectators, widening the
layouts first. On separated representatives of $f,g$ the
products of steps split between their two footprints. Hence
$\Psi_u(f\otimes g)=\Psi_u(f)\otimes\Psi_u(g)$ by the definition
of the marked tensor. Composition and adjoints are preserved
by the return formula. The $n$th power uses the $n$ consecutive
steps at their successive positions, agreeing on a single line
with $(D_u^a)^n$. No commutation between the two directions has
been assumed.

\paragraph{Fixing the action on fusion spaces.}

We first record a fact about averaging, also needed at an
ordinary boundary. For a faithful unital completely positive
projection $P$ and $P(F)=F$, Schwarz gives
\[
      A=P(F^*F)-F^*F\ge0,\qquad P(A)=0 .
\]
Thus $F^*F$ is fixed too. In particular, if one component of
$P$ is faithful on positives, a fixed family vanishing at that
component has $F^*F=0$. By subtraction that component determines
every fixed family.

Fix $X$ and average natural families $J(Y)\in\End(XY)$ by
\[
 (P J)(Y)=D^{-1}\sum_i d_i\operatorname{ptr}_i J(Yi),
                  \qquad D=\sum_i d_i^2 ,
\]
using the unnormalized right trace. The cup formula gives
complete positivity and $\operatorname{ptr}_i(1)=d_i1$ gives
unitality. The component at $Y=\one$ is faithful on positive
inputs since partial traces are faithful and a natural family
is determined by its values on simples. For idempotence resolve
$ij$ into simples in the iterated trace. Rigidity gives
$\sum_j d_j N_{ij}^k=d_i d_k$, whence
\[
 (P^2J)(Y)=D^{-2}\sum_{i,j,k} d_i d_j N_{ij}^k
                         \operatorname{ptr}_k J(Yk)=(PJ)(Y).
\]
The family $F(\one)\otimes1_Y$ is fixed for any
$F(\one)\in\End(X)$, hence exhausts the possible fixed families.
Applying this to $F=PJ$ and displaying $X$ again gives
\begin{equation}\label{b:eq:physical-weighted-trace}
 \sum_i d_i\operatorname{ptr}_i J(X,Yi)
  =\left(\sum_jd_j\operatorname{ptr}_j J(X,j)\right)\otimes1_Y .
\end{equation}

For either translation $\Psi$ define $U_{a,b}\in\End(ab)$
on simple pairs by $U_{a,b}v=\Psi(v)$ for every splitting
column $v:t\to ab$. These matrices are unitary by preservation
of adjoints and completeness of the columns. Extend $U$ to
arbitrary pairs by natural sums on simple summands. For example
on a tree $(v\otimes1)w$ the action first changes $w$ at the
root and then $v$ at the left vertex. Resolving instead through
the right pair gives the same return on each column. Thus
\[
 (U_{X,Y}\otimes1)U_{XY,Z}=(1\otimes U_{Y,Z})U_{X,YZ}.
\]
Naturality with respect to the endomorphism $U_{X,Y}$ of $XY$
makes the factors on the left commute, and likewise on the
right. We need no commutation between the two sides.

Choose one power $n>0$ for this axis. List all eigenvalues of
the finitely many simple-pair unitaries, diagonalizing each in
its \emph{own} basis. Two powers of this list lie in the same
product of arcs of length less than $\pi/4$, by pigeonholing.
Take their positive difference for $n$. Since $\Psi$ acts on
each splitting space by $U_{a,b}$, its $n$th power acts by
$U_{a,b}^n$. All eigenangles are now in $(-\pi/4,\pi/4)$,
also on natural sums. The logarithm of either commuting product
is the sum of its logarithms, since no sum crosses the branch cut.
Thus $K(X,Y)=\log(U_{X,Y}^n)$ satisfies
\[
 K(X,Y)\otimes1_Z+K(XY,Z)
        =1_X\otimes K(Y,Z)+K(X,YZ).
\]
Set $Z=i$ and take $D^{-1}\sum_i d_i\operatorname{ptr}_i$.
The four terms become $K(X,Y),H(XY),1_X\otimes H(Y)$ and,
by \eqref{b:eq:physical-weighted-trace}, $H(X)\otimes1_Y$.
Rearranging gives
\[
 K(X,Y)=H(X)\otimes1+1\otimes H(Y)-H(XY),\qquad
 H(X)=D^{-1}\sum_i d_i\operatorname{ptr}_i K(X,i).
\]
The actual unit marker normalizes $U_{\one,X}=U_{X,\one}=1$.
Since the family is natural and skew-adjoint,
$H(a)=h_a1_a$ for a simple $a$, with $h_a$ purely imaginary
and $h_\one=0$. Thus on the \emph{entire} $t$ multiplicity
$U_{a,b}^n$ is the phase $\exp(h_a+h_b-h_t)$.
Multiply the long-step \emph{forward} matrix unit of label
$a$ and the corresponding implementer by $\exp(h_a)$. On
$v:t\to ab$ this changes the return by the inverse phase,
\[
           H_{ab}^*\alpha(v)H_t
       \longmapsto e^{h_t-h_a-h_b}H_{ab}^*\alpha(v)H_t=v .
\]
Thus the returns are the identity on every fusion
tree, since internal phases cancel between adjacent vertices.
The splitting columns and their adjoints generate all matrices.
Do this for both directions and denote the new periods by $x,y$
and the rephased implementers again by $D_x^a,D_y^a$.

Schur's lemma gives $D_x^aD_y^a=\omega_a D_y^aD_x^a$ and
$\omega_{\one}=1$. Compare the two translations of a nonzero
column $v:t\to ab$ in the two orders. The translated matrix
$\alpha_x\alpha_y(v)=\alpha_y\alpha_x(v)$ is the same. On a
single letter the two transports differ by its implementer
phase, also with distant spectators. Hence the two returned
columns differ by the product of the input phase and the
inverse output phases. Both returns fix $v$, so
\[
          v=\overline{\omega_a\omega_b}\,\omega_t v,
          \qquad \omega_a\omega_b=\omega_t .
\]
Every product has a constituent, so the finite set of phases
is closed under multiplication. Each $\omega_a$ has finite
order. Replacing $x$ by a common multiple kills all
commutators while preserving the calibrated splitting
columns. Further multiples of either axis are harmless.

Choose the isolated vectors on representatives of the enlarged
period cells and propagate them by the commuting implementers.
With these vector phases the flat steps give exactly the
calibrated axial transport across a cell, on each line. One
can follow the original short steps in parallel, without a
long hop through another marker. For each fine edge $p q$,
both $\alpha_x(S_{pq})$ and $S_{p+x,q+x}$ now carry the
chosen source vector to the chosen target vector, likewise
for $y$. The calibrated return on a whole splitting space is still
the identity, independently of the basis of that space.
Changing isolated vectors by phases $\lambda_a(p)$ multiplies
a motion on its marked columns by the product of the final
phases divided by the product of the initial ones. The factors
cancel at each intermediate configuration. The same witnesses
therefore apply. Thus literal period translates of the gates
and splitting columns give the same transported matrices.
For multiple copies of a label, first
use matrix units from a chosen line and restore the copy by
the translated units. This transports its whole copy matrix.

In particular the calibration can precede the choice of $E$.
It uses neither the receiving category nor a basis specified
by an equivalence. For a prescribed equivalence of physical
categories, use the equivalence $\mathscr S$ of Part I with
these final phases to express it on marked words. On the
receiver use the identity coupons of Lemma~\ref{b:l:range}
in the same way. This fixes $E$ on all arrows, including
the tensor comparison, before any disk matrix is transferred.

One can also deduce the phase conclusion from the finiteness of
tensor functors up to tensor isomorphism \cite[Thm.~2.31]{ENO}.
For each axial return some positive power admits a monoidal
isomorphism from the identity. Its components on simple letters
are scalars, and naturality on $v:t\to ab$ gives the same
vertex ratios. Their absolute values cancel since the returns
are unitary. The calculation above obtains the phases directly
from the measured translations.

\subsection{Disk identities in the presence of other holes}
We describe the scale choices, since the circuit will use a
positive density of holes. The native lattice carries the
rectangular arrows of Section~\ref{s:statistics}. The orientation
of a disk fixes a cyclic order and an anchor for its slots.
For a slot $v$ use its charge object $Y_v$, including its copy
indices. A change of basis is made only once for each local
choice of a fusion basis. The disk algebra is
\begin{equation}\label{b:e:disk}
 \mathcal A(V)=
 \bigoplus_t\End\Hom_{\C_H}\!\left(t,\bigotimes_{v\in V}Y_v\right).
\end{equation}
Here and below $\C_H$ denotes the marked realization of $\C_\omega$,
so $t$ is the moving label. Use the analogous notation on the
ordinary side, with the unitary tensorator of $E$ on the chosen
tree. Changing the anchor inserts the actual braid and associativity
matrices. Fix the framing of each marked disk throughout, so the
comparison has no implicit twist.

\begin{lemma}[Placed matrices]\label{lem:placed}
On a sufficiently sparse periodic mesh, each fixed finite family
of disk operations, their products and their adjoints in common
larger disks have local representatives on the selected native
spins. The following assertions hold on inputs passing the selected
checks $Q$ in a fixed enlargement of the tested disk.
\begin{enumerate}[(i)]
\item The representatives implement the full matrix operations of
\eqref{b:e:disk} there. Every isolated disk identity used in the
family holds with arbitrary exterior references.
\item Local unitaries can be extended to physical unitaries on
the full local spins commuting with the retained checks and
selection projections. This includes operations controlled on,
or acting on, additional full spin registers.
\end{enumerate}
The sizes of the enlargements and gates may depend on the finite
family. The mesh pitch is chosen before the final open witnesses.
\end{lemma}
\begin{proof}
Use mesh rectangles with sides halfway between slots. Enclose a
given disk in one of them, taking identity on all additional
letters with the indicated paths and anchor. It suffices to
implement rectangles compatibly with inclusion.

The order of choices matters. First fix the slot supports, the
clearances of the elementary moves and the padding $h$ of
\eqref{eq:rectincl}, which absorbs $c_0$ from
Theorem~\ref{th:tree}. Choose a pitch in the calibrated periods
so that even the $2h$-padding of a mesh rectangle misses all
outside slots, with room for those moves. This is one choice
for \emph{all} rectangles. The final test may contain many
slots, but will use this same padding.

\emph{One rectangle.}
Omit just its slots. In the isolated algebra the product of
the selection flags cuts out \eqref{b:e:disk}. Indeed resolve
the individual copy rows by \eqref{eq:reference}, then move
the separated markers to the reference row in the stated
order. This gives all the summands, with no restriction on
the total. Treat the released bank spins at these slots as
full matrix factors, using ordinary matrix entries in them.

Theorem~\ref{th:tree}(i) gives a surjection of the invariant
algebra in the padded rectangle onto the isolated algebra.
Include the actual selection flags $q_v$ in this local algebra
before taking a section $\sigma$. Extend a matrix $a$ of the
selected corner by zero on the complement. By
\eqref{eq:finite-flag} we have
$q_v\sigma(a)=\sigma(a)q_v=\sigma(a)$. Thus
\[
          u\ \longmapsto\ \sigma(u)+1-\sigma(1_{\rm sel})
\]
lifts a unitary $u$ of that corner, where $1_{\rm sel}$ is
its unit. All lifts commute with the retained checks, and
miss every outside slot. The same construction applies with
any full matrix factors for the fresh spins.

\emph{Inclusion.}
Equation~\eqref{eq:rectincl} already gives consistent
inclusions, entry by entry in the released registers.
To identify their coordinates it suffices to add one row
or column at a time. Reduce copy indices to their designated
lines by the slot matrix units, restoring them at the end.
Slide the new row along its side past one end of the old
rectangle and into a distant horizontal interval to the right.
A column can likewise slide past one end and turn there.
Use the clear half-plane beyond the side to keep the letters
ordered. These moves miss the old rectangle and its padding.
Bring its own letters into a horizontal row, keeping the
added ones farther out. This last motion can always be made
by taking the top row out first and continuing row by row,
using vacant space above. We now have precisely the interval
inclusion of Section~\ref{s:statistics}. Undoing the moves
gives the required inclusion in the larger tree. A different
tree or motion acts by the corresponding braid. The period
calculation allows literal translates of the lifts with the
same matrix entries.

\emph{Arbitrary exterior.}
For a product or identity choose a common mesh rectangle
$D$, adding a row of cells if needed to contain the lifts
and their flags. Include \emph{all} slots of $D$. Let $X$
be the difference of the two lifted words, $q_D$ the product
of selection flags in $D$ and $S_D$ the omissions there.
By inclusion and then Theorem~\ref{th:tree}(ii),
\[
     Xq_D K_{t,S_D}=0\ \text{for all }t
     \quad\Longrightarrow\quad X q_D P_{\rm ret}=0 ,
\]
where $P_{\rm ret}$ imposes the retained checks in the padded
rectangle. This is applied entrywise in the released bank
and fresh spins. The collar contains no further slots, so
$q_D P_{\rm ret}$ is exactly the required open test, valid
with arbitrary exterior references. All gates preserve its
flags throughout a product. The final rectangles needed to test
a circuit can therefore be chosen after fixing its schedule.
\end{proof}

\subsection{One tail on the ordinary graph}
The slot on the ordinary side has a particularly useful basis.
Cut a disk out of each square face, with a single free port on
its rim, and join the port to the lower-left vertex of the face.
The port allows $X=\bigoplus_{j\in\Irr\F}j$. A transverse cut
between neighboring holes crosses exactly one edge. Cutting along
all such arcs leaves one disk at each vertex, including across
the torus seams. Resolving the object across each arc into simples
gives the following \emph{unfilled} graph space on the torus,
\begin{equation}\label{eq:legal}
 \mathcal W_L=\bigoplus_{\boldsymbol a}\bigotimes_v
 V_v(\boldsymbol a),\qquad
 V_v(\boldsymbol a)=\bigoplus_{j\in\Irr\F}
                   \Hom_\F(j,W_v(\boldsymbol a)).
\end{equation}
Here $\boldsymbol a$ labels every edge $e$ by a simple $a_e$.
$W_v$ is the cyclic word of the four incident labels, with
duals for reversed orientations. The tail removes a possible
obstruction to changing an edge. For \emph{every} tuple of
incident labels the tensor product $W_v$ has a simple
constituent $j$, hence $V_v\ne0$. In each space number the
basis rows starting at $0$. A legal word is an edge word
together with allowed row numbers. For the all-unit tuple
there is just the empty unit coupon.

Use trace-orthonormal bases in $V_v$. By the reflected
pairing in Section~\ref{ss:sew}, a unit word is the bare
graph multiplied by $\prod_e\sqrt{d_{a_e}}$. A replacement
of edge $a$ by $b$ thus acts on bare graphs with coefficient
$\sqrt{d_b/d_a}$. A tail ends on a rim and has no second
coupon, so its dimension is already accounted for by the
trace at its vertex. With unit tail a trace-unit coupon
$f$ becomes $(d_a d_b d_c d_d)^{1/4}f$ in the physical
metric \eqref{eq:metric}. Each internal edge has two ends.
This gives exactly the same normalization on the whole graph.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.72cm,y=.72cm,>=Latex,thick]
\foreach \x in {0,2,4}{\draw (\x,0)--(\x,4);}
\foreach \y in {0,2,4}{\draw (0,\y)--(4,\y);}
\foreach \x in {0,2}{\foreach \y in {0,2}{
 \draw[teal!70!black](\x,\y)--(\x+.77,\y+.77);
 \draw[fill=teal!12](\x+1,\y+1)circle(.31);
 \fill(\x,\y)circle(.075);}}
\draw[orange!80!black,dashed](1.32,1)--(2.68,1);
\draw[orange!80!black,dashed](1,1.32)--(1,2.68);
\node[anchor=west] at (5.15,3.12){one marked hole per face};
\draw[->,teal!75!black](5.06,3.14)--(3.4,3.02);
\node[anchor=west] at (5.15,1.95){four edge ports and one tail};
\draw[->](5.06,1.93)--(2.14,2.04);
\node[anchor=west] at (5.15,.72){cut transverse to an edge};
\draw[->,orange!80!black](5.02,.75)--(2.31,1.0);
\end{tikzpicture}
\caption{An edge replacement changes its two endpoint rows.
The free tail supplies a distinguished allowed row on both sides
of every such replacement.}\label{b:f:grid}
\end{figure}

\begin{lemma}[All totals on a finite graph]\label{lem:alltotals}
A rectangle of the unfilled graph represents the entire
algebra \eqref{b:e:disk} of its holes, under $E$. Its action
is faithful, also with arbitrary fresh matrix factors.
Enlarging the rectangle gives the tensor inclusion. Interior
edge and row matrices in the legal coordinates and the single
healing projections belong to this algebra.
\end{lemma}
\begin{proof}
Take $w$ by $h$ faces and \emph{all} $(w+1)(h+1)$ vertices,
with the unused bonds cut. The $wh$ tails corresponding to
these faces end at inner rims, the remaining $w+h+1$ tails
at the outer rim. Thus every vertex still has a row for every
tuple. In \eqref{eq:two-rims} the interior multiplicity is
\[
                  M_t\simeq
           \Hom_{Z(\F)}(t,\bigotimes_v I(X)).
\]
Indeed each copy factor is
$W_z=\Hom_\F(\For z,X)$, with a fixed unitary identification
with the simple multiplicity space of $I(X)$. The product is
over the $wh$ holes. Each $W_{\bar t}$ at the outside is
nonzero, and the annular algebra acts there by the full
matrix block. Thus the representation of the disk algebra is
\[
       (a_t)_t\longmapsto\bigoplus_t 1_{W_{\bar t}}\otimes a_t ,
\]
both faithful and equal in image to the outer commutant.

An interior edge operation includes both endpoint vertices
and their incident controls. Keep a further untouched collar
before the boundary. The outer tube acts on the boundary
coupons by adjoining an annulus and resolving its strands
there. In the transverse cuts all strands on the inner side
of that collar are unchanged. The edge operation fixes the
labels across this separation and changes only the interior
rows and edge. Hence it commutes with this tube, even with
changes of the outer labels. The same argument applies to
a vertex operation with its incident controls.

Conversely a member of the commutant preserves each tuple
of exposed labels since their projections are in the outer
algebra. It acts with those controls on the finite legal
words. Add a strip on one side. Cut the new bonds across
the joining interval, and also any old exterior tails now
reaching new holes. Every larger word is obtained by gluing. A tail
continues by the identity with no new vertex. No face is filled.
Only bonds $a$ becoming internal add factors $\sqrt{d_a}$, identical
on input and output at each fixed seam word. Thus acting on the original
words with all new coordinates unchanged is exactly the
tensor inclusion by \eqref{eq:sew-columns}. This proves
consistency on any common rectangle, including overlaps.

In the unit block $\Hom_\F(\one,X)$ is one line. Its tube
projection fixes the unit tail and inserts the normalized
loop around the hole, by the unit matrix of
\cite[(13)]{BKI}. This is the shielding projection.
Restoring every hole therefore gives the full four-leg
ground space, also across the seams of a torus.

For use on the torus, a legal word of this rectangle always
extends. Choose the remaining edge labels arbitrarily and
a row at each added vertex. An old tail that now ends at
a hole retains its old value. Thus all the matrix tests
above remain faithful on sufficiently large tori, block by
block in the exposed labels. A fresh factor preserves this
faithfulness.
\end{proof}

\paragraph{Realizing the legal space by spins.}
Give each edge a register and each vertex a register large enough
for the maximum number of rows. Test legality by the diagonal
incidence projections of \eqref{eq:legal}. To put the healed
outputs on actual ordinary sites, reversibly copy each edge to the
two corresponding vertex ports and subtract its value in the
old edge register using one of the copies. For each tuple send
the rows with tail label $\one$ to the actual spin as in \eqref{eq:metric},
with pure spare spins. Orthogonally embed the remaining rows
after bounded padding. Extend these isometries to full unitaries,
with a fixed conflict coloring for overlapping supports. This
is an exact registration of the legal words. In its healed
subspace the spare spins are all in their product states.

\section{Transferring the entire graph to fresh spins}\label{b:s:split}

Write $\mathcal Q$ for the common range of the selected checks
$Q$, with the holes still open. The preceding section identifies
its \emph{local} matrices with those of the graph. A global
tensor factor $\mathcal W_L$ in $\mathcal Q_L$ has yet to be
proved. We will test both a circuit and its inverse on disks.
The inverse test will say that every legal graph word can be
combined with every passing state of the spins left behind.

\subsection{Two conditional exchanges}\label{uc:local-protected-test}
Use a fresh edge register with blank label $\one$ and a fresh
row register at each vertex with blank number $0$. A prime on a
coordinate will mean the fresh register. In the old disk algebra let
$p_e^a$ test label $a$ at edge $e$, and $z_v$ test row $0$ in
the current tuple at vertex $v$. There are two permutations of
the orthonormal local bases.

\begin{enumerate}[(i)]
\item At $v$ exchange the two row numbers if the fresh one
is allowed by the \emph{old} incident labels. Otherwise act
as the identity. Call this involution $S_v$.
\item On $e=uv$ exchange the labels of $e,e'$ if $z_uz_v=1$.
Keep the old row numbers at zero in the new tuples. Act as
the identity off this corner. Call this involution $T_e$.
\end{enumerate}
The edge exchange takes row $0$ to row $0$ at each endpoint.
It works even when the dimensions of the old and new row
spaces differ.
Both rules belong to the local algebras of
Lemma~\ref{lem:alltotals} with the fresh factors included.
Lift them by Lemma~\ref{lem:placed}, scheduling first all $S_v$
and then all $T_e$. A fixed periodic coloring within each stage
separates the supports in both realizations. Write $U$ for
this circuit before the change to ordinary four-leg spins.
The first stage empties every old row into a fresh register.
Each edge can now be cleared without changing that property.

On the ordinary graph these permutations give exactly
\begin{equation}\label{b:e:copy}
 U(|w\rangle\otimes|0\rangle)
                 =|\star\rangle\otimes|w\rangle
                 \qquad(w\text{ legal}),
\end{equation}
where $\star$ has all unit edges and first rows. On the native
layer choose physical projection lifts $d_i$ of $z_v,p_e^\one$
commuting with $Q$. They commute with one another on the passing
windows. Use the guards $C_i$ of Section~\ref{uc:common-guard}
to define the residual parent $R$ by $Q$ and all $C_i d_i$.
Its projections commute on the entire spin space. All these
choices use just finitely many templates per period.

\begin{proposition}[The whole unfilled graph]\label{b:p:split}
For every sufficiently large square torus of the chosen common
period,
\begin{align}
 U(\mathcal Q_L\otimes|0\rangle)
       &=\G_{R,L}\otimes\mathcal W_L ,\label{uc:unfilled-graph}\\
 U(\G_{H,L}\otimes|0\rangle)
       &=\G_{R,L}\otimes\G_{K,L} .\label{eq:healed}
\end{align}
In the second line use the final ordinary registration and
include all the pins on their indicated sides. The physical
inputs of each inclusion can be tested on a fixed local
enlargement, also when the input has no global passing extension.
On the plane the image of the specified state is a product
$\omega_R\otimes\omega_K$ of pure vacua. The residual $R$
satisfies the microscopic hypotheses and has just one finite
defect type.
\end{proposition}
\begin{proof}
All the comparisons, including the reverse ones, will use the
same test on a rectangle. In the ordinary realization of the
\emph{old} disk matrices let $\bar U$ denote the two stages of
exchanges with the fresh spins. In this realization the input
and output subspaces are
\[
  \mathcal I=\mathcal W_L\otimes|0\rangle,\qquad
  \mathcal O=|\star\rangle\otimes\mathcal W_L .
\]
By \eqref{b:e:copy} they are mapped onto each other, with the
whole legal matrix action transferred from old to fresh.

\emph{Which local vectors can be tested this way?}
On a rectangle let $F_{\rm in}$ impose fresh blanks. Let
$F_{\rm out}$ impose first rows and unit edges on the old
word, and legality on the fresh word. Include the incident
edges crossing the rectangle boundary as controls, in
particular requiring their old unit values on output.

On the ordinary graph \emph{every} local basis word passing
the appropriate flags extends to $\mathcal I$ or $\mathcal O$.
On input extend the old legal word by
Lemma~\ref{lem:alltotals} and use blanks elsewhere. On output
continue the old word by $\star$ and extend the fresh legal
word by the same lemma. We have used this extension only in
the ordinary coordinates.

\emph{The two directions.}
Let $e_{\rm in},e_{\rm out}$ each denote a single required
flag and $a$ a placed disk matrix. Write $a^{\rm n}$ for its
native lift and $a^{\rm f}$ for its fresh action, extended
locally in legal coordinates at fixed exterior labels.
Rectangular matrices use both endpoint flags. In each row
we will test $XF$ for each of the two entries $X$.
\[
\begin{array}{@{}lll@{}}
 \text{right factor }F&\text{flag test }X&\text{matrix test }X\\[2pt]
 F_{\rm in}& U^*(1-e_{\rm out})U
     & U^*(1\otimes a^{\rm f})U-a^{\rm n}\otimes1\\[2pt]
 F_{\rm out}& U(1-e_{\rm in})U^*
     & U(a^{\rm n}\otimes1)U^*-1\otimes a^{\rm f}
\end{array}
\]
For example, the second flag test asks whether a state in
the proposed output space returns the fresh blank. In ordinary
coordinates, with $\bar U$ and the old legal action, the entries
$X$ vanish on $\mathcal I$ and $\mathcal O$, respectively.

To localize an entry $X$, keep the union of the causal gates
in the two realizations, tracing through the layers on both
footprints. On ordinary registers extend each permutation by
identity on inadmissible local tuples. For an edge exchange
test both endpoint rows and their incident labels. On native
spins use $d_i$ for the flags on the $Q$ space.

Enclose the calculation in an inner rectangle. Multiply $X$
on the right by the corresponding $F=F_{\rm in}$ or $F_{\rm out}$
for this rectangle. Choose a larger rectangle to contain the
added flags with a spare collar. In ordinary coordinates $XF$
annihilates every old legal word with \emph{arbitrary} fresh
registers. Indeed $F$ kills a failing word, and on a passing
one the entry is the same as on its extension from the inner
rectangle. We can now pass through two exact implications,
\[
 \begin{aligned}
 (XF)_{\rm graph}=0
 &\ \xRightarrow{\ \text{Lemma~\ref{lem:alltotals}}\ }\
       XF=0\quad\text{in the disk algebra with fresh factors}\\
 &\ \xRightarrow{\ \text{Lemma~\ref{lem:placed}}\ }\
       (XF)_{\rm native}P_{Q,\rm loc}=0 .
 \end{aligned}
\]
Here $P_{Q,\rm loc}$ imposes $Q$ in a fixed enlargement,
including the checks in the guards $C_i$. Thus on this input
$C_i d_i=d_i$. All lifts preserve $Q$, and the native input
may have an arbitrary exterior.

Intersecting the flag tests gives the two inclusions
\[
   U(\mathcal Q_L\otimes|0\rangle)
       \subseteq\G_{R,L}\otimes\mathcal W_L,\qquad
   U^*(\G_{R,L}\otimes\mathcal W_L)
       \subseteq\mathcal Q_L\otimes|0\rangle .
\]
Together they prove \eqref{uc:unfilled-graph}. The matrix tests give
on $\mathcal Q\otimes|0\rangle$, with a local test in both
directions,
\begin{equation}\label{b:e:reverse}
        U(a^{\rm n}\otimes1)=(1\otimes a^{\rm f})U .
\end{equation}
In particular each native healing projection corresponds to
the unit tail with its normalized face loop. The former restore
precisely the original checks and pins, and the latter the full
ordinary band by Lemma~\ref{lem:alltotals}. This gives
\eqref{eq:healed} after the final change of spin coordinates.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.85cm,y=.69cm,font=\small,>=Stealth]
\definecolor{nativeink}{HTML}{215977}
\definecolor{chargeink}{HTML}{A43D22}
\begin{scope}[shift={(-2.02,-.93)},x=1.08cm,y=.89cm]
 \draw[nativeink,dashed,rounded corners] (-.35,-.32) rectangle (3.35,2.32);
 \foreach \x in {0,1,2,3}{\draw[ink] (\x,-.32)--(\x,2.32);}
 \foreach \y in {0,1,2}{\draw[ink] (-.35,\y)--(3.35,\y);}
 \foreach \x in {0,1,2}{
   \foreach \y in {0,1}{
       \draw[sea,line width=.85pt] (\x,\y)--(\x+.5,\y+.5);
       \filldraw[sea,fill=sea!12] (\x+.5,\y+.5) circle (.14);
   }
   \draw[chargeink,line width=.85pt] (\x,2)--(\x+.31,2.32);
 }
 \foreach \y in {0,1,2}{
   \draw[chargeink,line width=.85pt] (3,\y)--(3.35,\y+.26);}
 \foreach \x in {0,1,2,3}{\foreach \y in {0,1,2}{\fill (\x,\y)circle(1.25pt);}}
 \node[font=\scriptsize,nativeink] at (1.5,2.63) {all totals at the outer rim};
 \node[font=\scriptsize] at (1.5,-.69)
    {\textcolor{sea}{six hole tails}\quad\textcolor{chargeink}{six rim tails}};
\end{scope}
\begin{scope}[shift={(7.35,0)}]
 \node[font=\small] (raw) at (.30,.86) {$Q,\ {\rm blanks}$};
 \node[font=\small] (out) at (.30,-.68) {$R,\ {\rm legal\ word}$};
 \draw[nativeink,->] (raw.south west) to[bend right=28]
   node[left=1.0mm,font=\scriptsize,align=right] {first rows\\then edges} (out.north west);
 \draw[chargeink,->] (out.north east) to[bend right=28]
   node[right=1.0mm,font=\scriptsize,align=left] {edges\\then rows} (raw.south east);
 \node[font=\scriptsize] at (.29,-1.78) {both tests have fixed causal collars};
\end{scope}
\end{tikzpicture}

\caption{A $3$ by $2$ test rectangle. Its outer ports
include the six tails ending outside its faces.
The two exchanges at right give the entire unfilled graph on
the fresh registers. The reverse order restores every blank
by the same local identities.}\label{uc:unhealed-physical-figure}
\end{figure}

\paragraph{The residual is again a microscopic model.}
Keep the chosen periodic cell for $R$. If necessary retain a
pinned product coordinate distinguishing the origin of that cell
so it has precisely this period. Equation~\eqref{eq:healed}
gives nonzero complete rank on every sufficiently large such
side, bounded by $g$ of \eqref{b:p1:rank}.

Let $\widetilde U$ include the last registration in
\eqref{eq:healed}. For a matrix $O$ on a residual square $D$
take the enlargement $D^{+b'}$ obtained by adding the causal
range of $\widetilde U$, the source erasure buffer and the
radius of the reverse tests, all in common lattice units.
Embed this patch in a sufficiently large compatible torus.
Let $\xi$ satisfy just the residual checks in $D^{+b'}$,
with an arbitrary exterior. Take a unit vector $k$ in the
ordinary code, including its pins. Put
\[
  \zeta=\widetilde U^*(\xi\otimes k),\qquad
  O'=\widetilde U^*(O\otimes1)\widetilde U .
\]
The reverse flag test restores the blanks and the reverse
matrix test restores the healing projections. Hence $\zeta$
passes the source checks throughout the erasure buffer of
$O'$. By Lemma~\ref{lem:erase},
\[
  \langle\xi,O\xi\rangle=\langle\zeta,O'\zeta\rangle
          =(\omega_H\otimes\text{pins})(O')\,\|\xi\|^2 .
\]
The right side uses only the plane patch. Polarization gives scalar compression on
the whole open residual space with $b'$ independent of $D$.
With the nonzero closed bands Lemma~\ref{lem:erase} now gives
both square conditions.

The pure plane image has ordinary marginal $\omega_K$ by the
forward tests. This marginal is pure, so the image factors.
Indeed conditioning it on an effect of the other layer gives
a positive functional dominated by the pure state and hence
proportional to it. The residual factor is itself pure. Its
local expectations agree with the closed residual bands by
the open calculation, making it the specified torus limit.

\paragraph{Counting genuine remaining charges.}
Let $s_H,s_K,s_R$ denote the numbers of irreducible finite-defect
types. The two local implications transport the corresponding
filtrations cofinally in any representation, as in
\eqref{uc:local-defect-transport}. Each restored layer now
satisfies the hypotheses independently. Thus
\begin{equation}\label{b:e:simples}
 s_Rs_K=s_{R\otimes K}=s_H=s_K .
\end{equation}
The first equality is \eqref{uc:joint-puncture-product}, the
second is the circuit comparison with pure spins, and the last
follows from $E$, Part I and Lemma~\ref{b:l:range}. Since
$s_K>0$, $s_R=1$. At this stage the ground rank of $R$ is
still unknown. Determining it and preparing the state are
the tasks of the next section.
\end{proof}

\section{Rigidity when only the vacuum remains}\label{b:s:fiber}
By Part I the model of Theorem~\ref{b:p:fiber} has only one
finite-defect type. Each box of omitted checks therefore gives a
full matrix algebra with a distinguished line that heals the box.
We will open many boxes. Resolving the strips between them will
give a unitary from a vertex array tensored with the unknown
logical space onto a face array. Surjectivity will force that
logical space to be a line.

A second issue remains even at rank one. The unitary relating
the two arrays need not come with a circuit decomposition.
For preparation it suffices to find \emph{one} vector that is
easy to make in both coordinates. We isolate this step first,
using support algebras on strips as in the study of
locality-preserving automorphisms \cite[Lemmas~2.1--2.5, Sec.~3]{FH},
\cite[App.~A]{haah}.

\begin{lemma}[Preparation on two arrays]\label{lem:common-line}
On a sufficiently large rectangular torus let
$Y:\bigotimes_v S_v\to\bigotimes_f F_f$ be a unitary from a
vertex array to a face array of uniformly bounded cell dimensions.
Suppose that $Y B(S_v)Y^*$ acts on the four faces incident to $v$.
There is a unit vector $\psi$ such that $\psi$ and $Y\psi$ both
admit bounded-depth preparations from products, with gates on
bounded horizontal intervals of their respective arrays.
\end{lemma}

\begin{proof}
\emph{When two inputs share at most one output.}
Consider a unitary $V$ sending each input cell algebra to its
neighboring output cells in an incidence graph with this
property. For an edge $ij$ let $A_{ij}$ be the algebra generated
on output $j$ by coefficients of the image of input $i$.
At $j$ the incoming algebras commute. Indeed the remaining
outputs of two neighbors are disjoint, so expansion there
separates every pair of coefficients in their commutator.
The incoming algebras generate the entire cell algebra, since
all the images generate the output array. Their centers are
therefore scalar. Multiplication from their tensor product is
injective by simplicity, so they are complementary matrix factors.

Every $A_{ij}$ commutes with all images except possibly that
of $i$, hence pulls back to $i$ alone. Together with the
coefficient expansion this gives, for the input cell space $H_i$,
\[
                 V B(H_i)V^*=\bigotimes_{j\sim i} A_{ij}.
\]
One minimal projection in each edge factor therefore selects
a line which is a product over cells on both sides.

\emph{From rows to blocks.}
Adjacent vertices can share two faces. Take whole rows as
cells instead. A vertex row meets only the two neighboring
face rows, so the preceding argument applies. The cells are
now too long for preparation. We cut them down while ensuring
that two inputs still share at most one output. We will use that a matrix on
one face pulls back to its four corners, by commutation with
every other vertex image.

Use the same horizontal division on every row. Alternate
blocks of three faces with gaps of one to four faces. For
length $4k+j$, $0\le j<4$, add the extra $j$ to a single gap.
Number a block of faces $1,2,3$, with vertices $0,1,2,3$
from west to east. The four-vertex blocks are still disjoint.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.35cm,y=1.02cm,font=\small,
  line cap=round,line join=round]
  \foreach \b in {0,5}{
    \begin{scope}[shift={(\b,0)}]
      \fill[sea!5,rounded corners=4pt] (-.24,-1.53) rectangle (3.24,1.53);
      \foreach \h in {-1,1}{
        \foreach \a in {1,2}{
          \draw[sea!80!black] (\a,0)--(\a-.5,\h) (\a,0)--(\a+.5,\h);
        }
        \foreach \c in {1,2,3}{
          \pgfmathtruncatemacro{\tone}{\c==2 ? 20 : 3}
          \draw[draw=sea,fill=sea!\tone,rounded corners=1.1pt]
            (\c-.73,\h-.23) rectangle (\c-.27,\h+.23);
          \node[ink] at (\c-.5,\h){$\c$};
        }
      }
      \draw[ink] (0,0)--(3,0);
      \foreach \a in {0,1,2,3}{
        \pgfmathtruncatemacro{\tone}{\a==0 || \a==3 ? 0 : 20}
        \node[draw=ink,fill=sea!\tone,minimum size=5.5mm,circle,
          inner sep=0pt] at (\a,0){$\a$};
      }
      \node[above,sea!80!black] at (1.5,1.53){three-face block};
    \end{scope}}
  \draw[ink] (3.22,0)--(4.78,0);
  \node[draw=rust,fill=orange!13,minimum size=5.5mm,circle,inner sep=0pt]
    at (4,0){};
  \foreach \h in {-1,1}{
     \foreach \c in {3.5,4.5}{
        \draw[draw=rust,fill=orange!13,rounded corners=1.1pt]
          (\c-.23,\h-.23) rectangle (\c+.23,\h+.23);}
  }
  \node[anchor=east,ink] at (-.39,1){faces $r_+$};
  \node[anchor=east,ink] at (-.39,0){vertices $y$};
  \node[anchor=east,ink] at (-.39,-1){faces $r_-$};
  \node[above,rust] at (4,1.53){$a=2$};
  \draw[rust,densely dashed,rounded corners=4pt] (2.72,-.41) rectangle (5.28,.41);
  \foreach \h in {-1,1}{
     \draw[rust,densely dashed,rounded corners=4pt]
       (2.15,\h-.38) rectangle (5.85,\h+.38);}
\end{tikzpicture}
\caption{In each block the two interior vertices generate
coefficients on face pairs $1,2$ and $2,3$. The dashed boxes
show the cells at a gap of two faces. The vertex cell uses
three sites and each neighboring face cell uses four. Only
the surviving end factors of a block enter a gap cell.}
\label{fig:row-support}
\end{figure}

For a vertex row $y$ and incident face row $r$ let
$B_{yr}\subset A_{yr}$ be generated, in one block, by coefficients
from vertices $1$ and $2$, expanded \emph{separately}.
Each generator acts on faces $1,2$ or $2,3$ of $r$
(Figure~\ref{fig:row-support}). It pulls back to row $y$
alone since it belongs to $A_{yr}$, and the four-corner
observation confines it there to vertices $0,1,2$ or $1,2,3$.
Choose a minimal projection in each $B_{yr}$, over all edges
of the row graph and all blocks. Distinct row edges give
commuting factors, and different blocks on the same edge
have disjoint supports. Resolving every identity into minimal
projections gives a choice with nonzero joint range.

Consider the two projections arriving at one block and the
algebra generated by their two $B$'s.
\begin{itemize}
\item On the output this algebra contains the whole middle
face algebra. Its pullback uses just four interior vertices,
whose images have their coefficients here.
\item On the input the corresponding algebra from the two
neighboring face rows contains both interior vertex algebras,
by the coefficient expansion of their images.
\end{itemize}
\emph{What remains at the ends.}
On either array let $G$ be the algebra generated by the two
$B$'s on a block, pulling back by $Y$ on the vertex array.
It contains all interior matrices, so its commutant acts on
the two ends. Moreover each generator misses one end. Expand
a candidate in the commutant in independent coefficients on
the right. Each coefficient on the left must commute with
every generator missing the right end. These impose only
left-end conditions, and conversely for the other set. Thus
\[
    G'=E_{\rm L}\otimes E_{\rm R},
\]
suppressing the identity on the interior.

Let $e=e_1e_2$ be the product of the two chosen projections.
Since the two algebras commute, each product of generators
compresses to a scalar multiple of $e$. Thus $eGe=\CC e$.
This is minimality \emph{in $G$}. The physical space $eH$
of the block may still have dimension greater than one.
In the selected simple summand $G$ acts by full matrices
tensored with an identity, and $e$ selects one row. Hence
\[
                 G'|_{eH}=B(eH).
\]
Thus $eH\simeq H_{\rm L}\otimes H_{\rm R}$ with the two end
algebras acting as complementary matrix factors. In particular
$B(H_{\rm L})$ is a simple quotient of $E_{\rm L}$. Since
$E_{\rm L}$ acts faithfully on the left end site, every simple
module occurs there, so $H_{\rm L}$ embeds in that site.
The right end is analogous.

\emph{Bounded cells.}
Restrict $Y$ to the joint range. On both arrays the constraints
now separate by block, leaving the free sites between blocks
and the two end factors of each block. Form one cell per row
and gap by adjoining to its free sites the two end factors
facing it. For a gap of $a$ faces there are $a-1$ free
vertices. Including the two ends gives $a+1$ consecutive
representing vertices and $a+2$ consecutive representing faces.

Every input cell matrix has a representative on those
vertices preserving the projections. Their incident faces
lie in the two neighboring cells of the \emph{same gap}.
Thus its image commutes with the representatives of all
other cells. Any two input cells now share at most one output,
so the first argument gives a common product line over gap cells.
On either array prepare these cells in parallel using the end
embeddings, with the block interiors in fixed product states.
On each block encode the two factors into $eH$. This isometry
between subspaces of the same block extends to a unitary by
completing orthonormal bases. Both layers use bounded row intervals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{b:p:fiber}]
Omit the checks touching square vertex boxes, freeing all
their spins. We will identify the algebra on an arm joining
two boxes by taking matrix elements at opposite ends.

\paragraph{One box and four strips.}
Let $p$ be the least common multiple of the two original
axial periods. Take all centers in the same period class.
Choose $w>4(r+1)$ and a box of half-side $b>4w$, both integral. With only
the vacuum type, the one-box algebra is $M_m$ by
Proposition~\ref{pr:def}. Take matrix units $e_{ij}$ with
$e_{00}$ the healing line, and use the basis $e_{i0}\Omega$.
Include a finite witness equating $e_{00}$ to the product of
the omitted checks on the open passing space. Choose $W$ so
the box, omitted checks, units
and witnesses lie within sup distance $W-r$ of the center.

Run a strip outwards from each side, starting just outside
the box, of half-width $w$ up to axial distance $4W$ from the
center and $W$ thereafter. Let $D_\epsilon\subset M_m$ be
the image of the finitely supported matrices on strip
$\epsilon$ commuting with the retained one-box checks.
These unital algebras commute since the strips are disjoint.
Fix a finite prefix of each strip representing a basis of
its image.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.87cm,y=.71cm,font=\small]
\fill[linkblue!5] (0.98,-.4)--(3.4,-.4)--(3.4,-1.65)--(14.24,-1.65)--(14.24,1.65)--(3.4,1.65)--(3.4,.4)--(.98,.4)--cycle;
\draw[linkblue!80!black,densely dashed] (9.25,1.65)--(14.24,1.65);
\draw[linkblue!80!black,densely dashed] (9.25,-1.65)--(14.24,-1.65);
\filldraw[fill=linkblue!19,draw=linkblue!85!black,thick]
 (.98,-.4)--(3.4,-.4)--(3.4,-1.65)--(9.25,-1.65)--(9.25,-.4)--(11.68,-.4)
 --(11.68,.4)--(9.25,.4)--(9.25,1.65)--(3.4,1.65)--(3.4,.4)--(.98,.4)--cycle;
\foreach \x/\n in {0/v,12.66/{v'}}{
 \filldraw[fill=sea!9,draw=sea] (\x-.98,-.98) rectangle (\x+.98,.98);
 \node at (\x,.28) {$\n$};
 \node at (\x,-.36) {$M_m$};}
\draw[rust,thick,dashed,rounded corners=1.2pt] (11.4,-1.31) rectangle (13.92,1.31);
\node[rust,above] at (12.65,1.78) {$e^{v'}_{0i},\ e^{v'}_{j0}$};
\node[linkblue!80!black,above] at (6.33,1.78) {strip from $v$};
\node at(6.33,.44){physical arm};
\node at(6.33,-.42){$O$};
\node[above] at(2.19,.47){$D_+$};
\node[above] at(10.45,.47){$D_-$};
\end{tikzpicture}
\caption{The arm is the intersection of two facing strips.
The strip starting at $v$ continues to the right between the
dashed blue lines. It contains the full test at $v'$ (red),
so taking a matrix element there leaves an operator in the
one-box algebra at $v$.}\label{fig:arms}
\end{figure}

\paragraph{A mesh on every original size.}
Choose $T$ divisible by $p$ and much larger than $W$ and
all prefixes. On either axis write the originally compatible
side as
\[
     L=nT+jp=(n-j)T+j(T+p),\qquad 0\le j<T/p .
\]
Since $j$ is bounded, $j\le n$ for all large $L$. The $n-j$
gaps of length $T$ and $j$ of length $T+p$ keep the centers
in one period class. Each arm, the intersection of facing
strips in Figure~\ref{fig:arms}, contains both prefixes.

Write $Q$ for the product of retained checks on this torus.
The box matrices and their witnesses miss every other
omission. They therefore act as commuting full matrix
factors on $Q\HH_L$. The product of the $e^v_{00}$ there
is $P_L$. In particular
\[
 \bigotimes_v\CC^m\otimes\G_L \ \xrightarrow{\ \simeq\ }\ Q\HH_L ,
 \qquad
 |\boldsymbol i\rangle\otimes g
           \longmapsto \Big(\prod_v e^v_{i_v0}\Big)g .
\]
Indeed the columns have orthogonal ranges whose projections
sum to $\prod_v\sum_i e^v_{ii}=1$ on $Q\HH_L$.
For local $O$ let $F$ index the boxes whose units meet its
support. All other units commute with $O$ and reduce $Q$, so
$QOQ$ acts trivially on their slots. Its entry on $F$ at
$(\boldsymbol i,\boldsymbol j)$ is the operator on $\G_L$
\begin{equation}\label{b:e:local-slot-coefficient}
 P_L\Big(\prod_{v\in F} e^v_{0i_v}\Big)
             O\Big(\prod_{v\in F} e^v_{j_v0}\Big)P_L .
\end{equation}
Here the indices off $F$ are zero. Both columns take $\G_L$
into $Q\HH_L$, so the two $Q$'s drop out. If the displayed
word fits in a detecting square, \eqref{eq:tqo1} makes its
compression scalar even if $O$ fails to preserve $Q\HH_L$.
For a fixed square Lemma~\ref{lem:erase} identifies that
scalar with the plane expectation.

\paragraph{Taking a matrix element at the opposite end.}
The algebra of physical arm matrices commuting with the
retained checks acts on $Q\HH_L$ as exactly
\begin{equation}\label{eq:arm}
                         D_+\otimes D_-
\end{equation}
on its two endpoint slots $v,v'$. The two prefixes realize the right side by
\eqref{b:e:local-slot-coefficient}.

Conversely let $O$ be any such arm matrix. By
\eqref{b:e:local-slot-coefficient} it acts on just these
two slots. For its $(i,j)$ entry $a_{ij}$ at $v'$ we have
\[
 \langle k|a_{ij}|l\rangle
  =\omega\!\left(e^v_{0k}\,
        \big(e^{v'}_{0i} O e^{v'}_{j0}\big)\,
                              e^v_{l0}\right).
\]
Lift the patch to the plane. The parenthesized matrix
$B_{ij}$ lies in the strip from $v$. Of the one-box checks
retained at $v$, only those omitted at $v'$ can fail to
commute with it. Pinch in this list by \eqref{eq:pinch}.
The entries are unchanged because $e^v_{l0}\Omega$ and
$e^v_{k0}\Omega$ pass the list. The added support near
$v'$ stays in the broad strip, so the pinched $B_{ij}$
represents $a_{ij}$ in $D_+$. Taking entries at $v$ gives
the second constraint. In the same slot coordinates,
\[
         (D_+\otimes M_m)\cap(M_m\otimes D_-)=D_+\otimes D_- ,
\]
by extending bases in both factors. This proves \eqref{eq:arm}.

\paragraph{Exposing the complete output array.}
At each vertex choose a minimal projection in each of the four
commuting end algebras so that their product has nonzero range
$S_v$. This is possible by resolving each identity into minimal
projections. The two choices on an arm form a minimal projection
of \eqref{eq:arm}. We describe its effect on the physical spins.

Every retained check crossing from the arm into its complement
meets only the face on one of its sides. The minimum width
separates the two sides, and the free boxes separate different
arms. This remains true at a change of width. The coefficient
algebras on the arm from the positive and negative sides commute.
Expand a pair of commuting checks on the mutually disjoint
outside factors and compare coefficients. Internal arm checks
commute with both coefficient algebras by the same argument.
Decompose the two commuting algebras on the arm spins,
\[
 h_e=\bigoplus_{a,c} U_a^+\otimes U_c^-\otimes M_{ac}.
\]
Here the first two spaces are their defining simple modules.
The internal checks act only on the last factors, with passing
projections $p_{ac}$ there. All pair projections and all matrices
on $p_{ac}M_{ac}$, extended by zero on the other blocks, are
invariants. Conversely an arm invariant must commute with both
side coefficient algebras and preserve the passing last factors.
Thus the represented arm algebra is
\[
      \bigoplus_{(a,c)\ \mathrm{occupied}} B(p_{ac}M_{ac}) .
\]
A pair is occupied if its projection is nonzero on $Q\HH_L$.
On it the remaining checks are independent of $p_{ac}M_{ac}$,
so the entire matrix block acts faithfully. A selected minimum
therefore fixes one pair and a single middle vector. Both side
modules remain available to the checks of their respective faces.

Use disjoint padded arm unitaries to assign those two modules
to the two faces, with the middle vector and all unused spins
pinned. The other checks now separate by face, and the box
spins remain free. Every vector of the tensor product of the
full face kernels $K_f$ and free box spaces $h_v$ gives a passing
selected vector after reversing the arm unitaries. A second
bounded layer exposes these finite-dimensional factors with pure
padding. Attach each face to its lower-left vertex and let
$F_w=K_{f(w)}\otimes h_w$. The two physical layers restrict to
a unitary between the following subspaces,
\begin{equation}\label{eq:array}
 W:\Big(\bigotimes_v S_v\Big)\otimes\G_L
                 \xrightarrow{\ \simeq\ }\bigotimes_w F_w .
\end{equation}
To realize each local isometry, fix the complementary
registers at their pins and complete orthonormal bases
on the unused space.

\paragraph{Eliminating the logical factor.}
Take an arbitrary one-cell matrix on $F_w$ and extend it to a
local matrix preserving the exposed subspace. Pull it back
through the physical layers and compress auxiliary inputs to
their pins. Its support and all meeting box units fit in one
detecting square for every large $L$. Thus
\eqref{b:e:local-slot-coefficient}, compressed to the $S_v$,
gives
\[
  W^* B(F_w) W\ \subseteq\
    B\Big(\bigotimes_v S_v\Big)\otimes1_{\G_L}
                           \qquad\text{for every }w .
\]
Because \eqref{eq:array} is \emph{onto}, the algebras on the
left together generate all matrices on the domain. Their
commutant is scalar and contains $1\otimes B(\G_L)$. Hence
$\dim\G_L=1$. This is where having all products of the face
kernels matters. A compression to a proper output subspace
need not preserve products of cell matrices.

For the rank, any arm minima with nonzero joint range
would suffice. By \eqref{b:e:local-slot-coefficient} their
range still factors off $\G_L$. Equation~\eqref{eq:arm}
also makes the slot space a \emph{vertex product}, as
needed for preparation.

\paragraph{Preparation on this torus.}\label{loc:preparation}
Suppressing the ground line in \eqref{eq:array} gives a unitary
$Y:\bigotimes_v S_v\to\bigotimes_w F_w$. Extend a matrix on
$S_v$ by zero in $M_m$. At either pitch its box representative
meets only that box and the four incident arms and faces. Each
arm contributes only to its two neighboring faces, and the box
to one of the four. Conjugating by the exposing layers and
compressing the output pins therefore puts $Y B(S_v)Y^*$ on
these four faces.

Prepare $Y\psi$ by Lemma~\ref{lem:common-line} on the exposed
registers and undo both layers. This leaves $\psi$ in the
selected box slots and the unique original ground line as the
other factor in the coordinates of $Q\HH_L$. Apply the inverse
preparation of $\psi$ on the slots. Each gate extends by the
identity to a unitary on the corresponding tensor product of
$M_m$ slots, then lifts to a physical unitary by
\eqref{eq:finite-flag} on the disjoint box neighborhoods. Indeed
the tensor product of the local sections is a section with
central support in their product algebra. Fill its complement
with the identity. Finally rotate the product in the slots
to the healed $0$ lines. The resulting vector spans the whole
original ground space, with all auxiliary factors returned to
their pins.

The gap pattern and the choices of projections above were
allowed to depend on $L$. This proves the first assertion
on the original sizes, with uniform depth and range.
For the periodic assertion fix \emph{one} base larger than all
causal margins. Repeat its layers and product input. Each
failure, including each pin failure, has the same causal
patch and zero expectation on the plane and all covers.
Buffered erasure identifies the specified plane state.
The rank-one result on the original sizes gives the entire
projector on every sufficiently large cover.
\end{proof}

\clearpage
\part{Classification and its limits}
\section{The common representative}\label{b:s:conclude}
\begin{proof}[Sufficiency in Theorem~\ref{b:t:main}]
Apply Theorem~\ref{b:p:fiber} to $R$ in
Proposition~\ref{b:p:split}. Its ranks and pure plane vacuum
satisfy the hypotheses, and Part I identifies its category with
$\VecCat$. Undo the product preparation on those spins. This
leaves the complete ordinary projector on every sufficiently
large cover and the designated ordinary vacuum on the plane.

Given $D:\C_1\to\C_2$, use the unitary fusion category $\F$
obtained by cutting the first model. With $B_1$ its positive
central equivalence, use
\[
 E_1=B_1,\qquad E_2=B_1D^{-1},\qquad
          \C_1\xrightarrow{\ E_1\ } Z(\F)
                       \xleftarrow{\ E_2\ }\C_2 .
\]
Choose the preliminary clearances and periods for both inputs
before fixing a common sparse ordinary mesh. Compose the first
circuit with the inverse of the second using the two finite
banks together. A common multiple of their final base periods
works on \emph{every} sufficiently large compatible side, with
one depth and range bound. The same construction with the
unit-pitch ordinary model as second input compares any sparse
receiver to the ordinary presentation. Lemma~\ref{b:l:range}
realizes every allowed center. The full projector equality and
\eqref{uc:healed-rank} give the stated rank. We next prove
the transport assertion for these circuits and necessity for
arbitrary comparisons.
\end{proof}

\subsection{What a closed witness implies on the plane}\label{short:plane}
A bounded-distortion registration need not send individual
straight cones to straight cones. But the positive joint
comparison includes actual periodic tori. The following argument
uses just one sufficiently large witness, including its pins
and all its gate layers.

\begin{lemma}\label{lem:lift}
Take a positively registered stabilized circuit on one
compatible square torus larger than the uniform step, inverse,
gate and checking margins below. The following are equivalent.
\begin{enumerate}[(i)]
\item For each target check, pins included, some normalized
source code vector has image passing that check. The vectors
may depend on the check.
\item The image of the source band has nonzero intersection
with the target band.
\item The entire stabilized projectors are conjugate by the circuit.
\end{enumerate}
In this case the periodic lift identifies the plane vacua and
conjugates the full projectors on all square covers of the base.
The lifted registration differs from an orientation-preserving
linear map by bounded displacement.
\end{lemma}
\begin{proof}
Write $L$ for the side in registered cells. Lift the increments
of the forward and reverse anchor maps on nearest neighbors
by their short displacements. For $L$ greater than four times
the step bound the sum around an elementary square is a deck
vector shorter than $L$, hence zero. Integrating from a
basepoint gives plane maps $f,g$ with
\[
    f(x+Lv)=f(x)+LAv,\qquad
    g(y+Lv)=g(y)+LBv,\qquad v\in\Z^2 ,
\]
for integral matrices $A,B$. If the inverse error on the torus
is at most $b$, then $g(f(x))-x$ lies within $b$ of $Lk(x)$.
Take $L$ larger than $2b$ plus the step bound for this error.
Then $k(x)$ is constant on neighbors. A single deck adjustment
makes the error bounded on the whole plane. But its increment
under $Lv$ is $L(BA-1)v$, so $BA=1$. Orientation gives
$\det A=1$, and $f(x)-Ax$ is bounded and periodic.
Each matched register has a unique lift close to its lifted
anchor. This gives an actual bijection on the plane. Indeed
each register class is matched once on the base, and its deck
translates are matched by $v\mapsto Av$, a bijection of
$\Z^2$. To bound the inverse locally, note that
after a deck adjustment the lifted reverse map composed with
the forward map is within the original inverse error of the
identity. A bounded offset from the forward anchor therefore
only adds the reverse step bound times that offset. The
lifted registration descends to the matched factors on each
square cover since $A(k\Z^2)=k\Z^2$.

Lift every layer of disjoint gates with its translates, using
the short representatives of its support, and lift the pins.
Take $L$ large enough that each forward and inverse causal
footprint of a check fits within an embedded square to which
the buffered scalar test applies. This size condition is
uniform by bounded distortion and bounded depth.

Under (i) let $a=U^*(1-p'_j)U$ be the pullback of one
failure and let $\xi_j$ be its passing witness. For the
source buffered test $P$ covering its causal footprint,
including the pins, Lemma~\ref{lem:erase} gives
\[
           PaP=\langle \xi_j,a\xi_j\rangle P=0,
                         \qquad a^{1/2}P=0 .
\]
For the pins simply take the matrix element in the product
vector. Consequently every source code vector passes this
target check. Intersection over $j$ gives inclusion of the
whole source band and hence (ii). The common vector of (ii)
gives the same argument in both directions, proving (iii),
which implies (i). This works also for a tile failure
$1-\prod_j p'_j$ whose causal footprint fits such a square.

All these local implications lift unchanged, giving both
inclusions on every cover. The plane image passes all target
checks and is the designated vacuum by Lemma~\ref{lem:erase}.
\end{proof}

This step proves existence on a fixed common enlargement.
It does not identify the charge action of an independently
prescribed, possibly nonaffine, map of the infinite plane.

\subsection{Necessity on actual cone sectors}\label{lp:strict-sector}
We record why the physical product and exchange compare, including
on intertwiners between different choices of localized representatives.
Proposition~\ref{pr:spread} holds on the bare spins. It holds
also after adjoining product banks, either by applying the
same proof or by splitting their incomplete tensor products
over the two regions. In particular the comparison below is
independent of the construction of a common representative.

Let $\beta$ be a two-way bounded-spread isomorphism in a
positive affine registration up to bounded displacement,
carrying the pure plane states. Its GNS unitary is
$T\pi_0(a)\Omega_0=\pi_1(\beta(a))\Omega_1$. For any target
cone $D$ choose a narrower straight cone $C$ inside its affine
preimage and shift the apex far enough inward to absorb the
displacement and propagation bounds. Then
\[
      \beta^{-1}\big(\A(D^c)\big)\subseteq\A(C^c)
\]
first on local matrices and then by norm closure. The unitary
implementing the exterior criterion for $C$ restricts to the
displayed algebra. Reversing the argument covers all apices
and openings. A bounded Hilbert-space intertwiner satisfies
the same equations after precomposition by $\beta^{-1}$,
and conversely by surjectivity.

Conjugation by $T$ identifies the two norm closures of the
directed weak cone algebras, since finite propagation collars
give cofinal families after the affine change of direction.
It carries local normality, composition and the arrow formula
$S\widehat\rho(T')$. An intertwiner between two localized
realizations in a common cone commutes with the common exterior.
By \eqref{eq:enlarged-duality} it belongs to a slightly larger
allowed cone algebra. Hence the transported representatives can
be compared to the chosen scans by actual arrows there. In
particular conjugation carries the ordered transporter expression
$V^*\widehat\rho(V)$ to its counterpart. The positive determinant
preserves the order. Both snake identities and the norms of their
solutions are preserved. By Section~\ref{uc:native-product} the
pure banks add only their vacuum factor, with the same physical
composition and exchange.

\begin{proof}[Conclusion of Theorem~\ref{b:t:main}]
The constructed comparisons therefore have the required plane
action. Conversely apply Lemma~\ref{lem:lift} to a sufficiently
large closed witness of any given joint comparison. The preceding
argument gives a unitary braided equivalence of the complete
physical categories on the bare spins. This proves
\eqref{eq:classification}.
\end{proof}

\subsection{Which equivalence the circuit realizes}\label{ss:mark}
The statement of classification only asks whether an
equivalence exists. The matrix calculation gives more.
\begin{theorem}[Choosing the comparison]\label{th:mark}
Every unitary braided equivalence in \eqref{eq:classification}
is induced, up to unitary braided monoidal natural isomorphism,
by a periodic comparison with the stated stabilization, range
and full-projector properties.
\end{theorem}
\begin{proof}
It suffices to realize the chosen $E:\C_H\to Z(\F)$ in the
construction of Section~\ref{b:s:marks}. For two inputs use
this with the same receiver as in Section~\ref{b:s:conclude},
then invert the second comparison. We work on words, using
the unit and tensor maps of $E$ to write $E X$ as the word
of the individual images. Choose the corresponding standard
duality solutions on the receiver. Unitarity preserves the
snakes and their standard norms. In the trivial category
the assertion already follows from the unit and direct sums.

\paragraph{Matching the two physical markers.}
Pick one installed copy per simple at a slot, using the
original one-line marker with its bank in the pinned state.
On the receiver this gives one trace-unit row of the
corresponding one-port hole. We can make this row into the ordinary
edge-hole marker in a fixed disk. Indeed leave the outer
collar healed and use the same open rim in both descriptions.
With all other holes filled, each chosen row cuts out exactly
$W_{\bar t}$ at total $t$ by \eqref{eq:two-rims}. This is
true both for a one-port row and for an edge-hole row of
that type. Use the final vertex registration, including its
spare registers, on the former. Only the occupied patch can
have nonunit tails. The two descriptions use identical
four-leg coordinates throughout the collar.

Use the same framed path to the patch and identify the two
copies of $W_{\bar t}$ by the identity. For $t=\one$ this
identification fixes every healed vector, including its phase. The unit one-port coupon
contributes $\mathscr D$ and restoring its face divides
by $\mathscr D$. For an edge vacancy \cite[(39)]{BKI} the
cup coefficients, including the hole factor, are $\sqrt{d_i}$.
Matching the two ports, filling the two faces by
\eqref{eq:spin-sew}, and closing the cup give the total
\[
     \sum_i\sqrt{d_i}\,\big(\mathscr D^{-2}\sqrt{d_i}\big)d_i
                 =D_\F/\mathscr D^2=1 .
\]
These identifications
extend simultaneously to a unitary of the disk since their
domains, and their images, are separately orthogonal.
Equation~\eqref{eq:physical-seam} shows that they act only on
the specified rows with arbitrary spectators outside.
The chosen edge rows can be taken in definite joint syndromes
by diagonalizing the omitted checks in each block.

Append these unitaries on a fixed disjoint sublattice of
such disks. They act identically on every locally healed
disk, so the vacuum and the complete ordinary band are
unchanged. Take all further marked positions on this sublattice.

\paragraph{Vacuum columns determine the action.}
Let $T$ be the GNS unitary of the resulting comparison,
including removal of the residual state by its own circuit.
Suppose $f:\one\to X$ is placed at any finite separated
list of these positions, with a chosen tree. Write $[f]_H$
for its vector in the vacuum representation, with all other
checks restored. Then
\begin{equation}\label{eq:column-transport}
                  T[f]_H=[Ef]_{K}
\end{equation}
with the pure factors understood on both sides.

\emph{Why finitely many gates suffice for all columns.}
In Lemma~\ref{lem:placed} include the templates on adjacent
slots for the copy matrices, splitting a line into two or
fusing back, and moving a line to a vacancy. Include splitting
the unit. Equations~\eqref{eq:sew-columns} and
\eqref{eq:physical-seam} identify their fresh graph matrices
with the corresponding marked matrices under $E$. To see
this, take a rectangle containing the finite calculation. Filling each
unused one-port hole sets its column to the unit, with the
normalization just checked. The fixed outer collar can be
joined to any further disk by \eqref{eq:physical-seam}.
With all other holes restored, the vacuum outer total
therefore reads exactly the vacuum column. This works with
every occupied spectator still present. Any finite fusion tree can be formed from
these moves on an otherwise empty grid. For instance, split
successively along a row, sliding the later letters out to
vacancies, then move to the required positions. Moving around
occupied positions gives the chosen braid. The fusion columns
span, so this suffices for every $f$. More explicitly, on
a large torus let $\Omega$ be any ground vector of the old
model, including its pins, and $a_1,\ldots,a_m$ the successive
matrices for a column. Then
\[
 U\big((a_m^{\rm n}\cdots a_1^{\rm n}\Omega)\otimes|0\rangle\big)
     =(1\otimes a_m^{\rm f}\cdots a_1^{\rm f})
                      U(\Omega\otimes|0\rangle).
\]
This is repeated application of \eqref{b:e:reverse}. Each
old prefix preserves $Q$, so the input blanks are the
\emph{same} throughout. For each finite sequence the identity passes
to the plane by taking matrix elements against local
excitations of the output vacuum. Indeed pulling such a test
back through the periodic circuit gives a fixed local observable
on all large tori. These excitations span a dense subspace in the
GNS representation. The residual state is untouched and the
last row changes have the effect just described. This proves
\eqref{eq:column-transport}.

Use parallel scans in the two systems and sample their
prefixes $V_{X,n},V'_{EX,n}$ at corresponding marked levels.
Choose the spacing after the circuit range is known.
Choose the horizontal gap and the sampling interval to
be common multiples of the marker spacings and periods,
with enough room for all separate lanes. Between sampled
levels on the true lines the scans use precisely the
calibrated motions. Ordinary hops on the
receiver are the identity coupons, in the same frames.
For a stationary reference $t$ on the left take
$f:\one\to t X$ and let $f_n$ denote its continuation by
these motions. The returned vector
$\xi_{t,f}=V_{X,n}^*[f_n]_H$ is independent of all sufficiently
large $n$, and likewise for $\xi'_{Et,Ef}$. We claim that
\begin{equation}\label{eq:converted}
       u_X=\mathop{\rm s^*\!-\!lim}_{n\to\infty}
                  (V'_{EX,n})^* T V_{X,n}T^*
\end{equation}
exists and is unitary. Indeed the approximants $u_{X,n}$
satisfy, by \eqref{eq:column-transport},
\[
   u_{X,n}T\xi_{t,f}=(V'_{EX,n})^*T[f_n]_H
                      =(V'_{EX,n})^*[Ef_n]_K=\xi'_{Et,Ef}.
\]
Every target reference is obtained in this way, by the
equivalence $E$. Write $\beta$ for the spin isomorphism
implemented by $T$. For every local $d$ and all large $n$,
\[
 u_{X,n}\,T\rho_X(d)T^*
       =\rho'_{EX}(\beta(d))\,u_{X,n}.
\]
Indeed $V_{X,n}\rho_X(d)=dV_{X,n}$ and
$(V'_{EX,n})^*\beta(d)=\rho'_{EX}(\beta(d))(V'_{EX,n})^*$.
These equations transport the eventual equality to every
local translate of a reference by the returned spin action.
The adjoint equations do so in reverse. Both spans are dense
by the reference decomposition of Section~\ref{ss:scan},
as in \eqref{eq:retarrow}, including the extra pure factors.
Uniform boundedness gives strong convergence in both directions.
The limits are mutual inverses since the approximants are unitary.

On references a word arrow $a:X\to Y$ acts by
$f\mapsto(1_t\otimes a)f$. Thus
\[
      u_Y\,T\mathscr S(a)T^*=\mathscr S'(Ea)\,u_X
\]
on the references and then on the dense spin orbits by
intertwining. The same computation applies to ordered
displacements. For lanes separated even after circuit
propagation, the approximants in \eqref{eq:converted} factor.
Each limit lies in its own weak tube algebra and is fixed by
the other scan. Their product is therefore the physical tensor.
Using the displacement defining $J_{X,Y}$ gives, back at the
original positions,
\[
       u_{XY}\,T J_{X,Y}T^*
           =J'_{EX,EY}(u_X\boxtimes u_Y)
\]
in the word coordinates fixed by the tensor maps of $E$.
The empty word gives the unit. Positive exchange is already
identified on all word arrows. Passing to sums and summands
proves the assertion.
\end{proof}

\section{Why an original torus size can fail}\label{b:gl:native}
Take two spin-\(\tfrac12\) degrees of freedom at \(v\), on the directed
edges \(h_v=(v,v+u)\), \(e_v=(v,v+t)\), where \(u=(2,0)\) and
\(t=(0,1)\). Impose the positive projections onto the \(+1\)
eigenspaces of the star and face signs
\[
 X_{h_v}X_{h_{v-u}}X_{e_v}X_{e_{v-t}},\qquad
 Z_{h_v}Z_{e_{v+u}}Z_{h_{v+t}}Z_{e_v}.
\]
Over \(\mathbb Z/L\mathbb Z\) the subgroup generated by the
horizontal step has \(\gcd(2,L)\) cosets. Each component is a
closed rectangular toric lattice. For $n$ vertices it has
$2n$ spins and $n$ stars and $n$ faces. A product of stars
can be the identity only for constant vertex choices by
connectivity. The dual statement holds for faces. Thus the
two families have $2n-2$ independent signs in all, giving
rank four. Distinct components use disjoint spins. For
every $L\ge7$
\[
             \operatorname{rank}P_L=4^{\gcd(2,L)} .
\]
On the plane a charge is an ordered pair of toric labels
\((a,b)\), one on each of the two registered sheets. One primitive
horizontal translation interchanges the sheets and a vertical
translation preserves them. Thus the two deck translations
by $L$ along the original axes fix
only the four diagonal pairs on an odd square and all sixteen
pairs on an even square. In this model the independent component
calculation above shows that these are the actual full ranks.
The mechanism is the odd folding of a pair of toric codes
discussed by Haah~\cite[App.~D]{foldreference}. For the outgoing-edge convention
one has the following sharp statement for every translate of an
\(s\)-by-\(s\) physical square, including a square meeting a seam,
\begin{align}
 \operatorname{Tr}_{K^c}(P_L/\operatorname{Tr}P_L)
   &= P_K/\operatorname{Tr}P_K,\label{shared:eq:flat}\\
 P_L O P_L\text{ is scalar on the code for all }O\in\mathfrak A(K)
   &\quad\Longleftrightarrow\quad s\le L-\gcd(2,L).
 \label{shared:eq:sharp}
\end{align}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.51cm,y=.45cm, line width=.7pt]
\definecolor{bluea}{HTML}{1D6093}\definecolor{orangea}{HTML}{A94913}
\begin{scope}
\foreach \y in {0,2,4}{
  \foreach \x in {0,2}{\draw[bluea] (\x,\y)--(\x+2,\y);}
  \foreach \x in {1,3}{\draw[orangea,dashed] (\x,\y+.28)--(\x+2,\y+.28);}
}
\foreach \x in {0,2,4}{\draw[bluea] (\x,0)--(\x,4);
  \foreach \y in {0,2,4}{\fill[bluea] (\x,\y) circle(2pt);}}
\foreach \x in {1,3,5}{\draw[orangea,dashed] (\x,.28)--(\x,4.28);
  \foreach \y in {0,2,4}{\fill[orangea] (\x,\y+.28) circle(2pt);}}
\node[anchor=north] at (2.5,-.65) {\small plane sheets};
\end{scope}
\begin{scope}[shift={(8,0)}]
\draw[bluea] (0,3.1)--(3.5,3.1);
\draw[orangea,dashed] (0,1.1)--(3.5,1.1);
\foreach \x in {0,3.5}{\fill[bluea] (\x,3.1) circle(2pt);\fill[orangea] (\x,1.1) circle(2pt);}
\draw[bluea,->] (3.5,3.1) to[out=65,in=115] (0,3.1);
\draw[orangea,->,dashed] (3.5,1.1) to[out=-65,in=-115] (0,1.1);
\node[anchor=north] at (1.75,-.65) {\small even $L$};
\end{scope}
\begin{scope}[shift={(15.5,0)}]
\draw[bluea] (0,3.1)--(3.5,3.1);
\draw[orangea,dashed] (0,1.1)--(3.5,1.1);
\foreach \x in {0,3.5}{\fill[bluea] (\x,3.1) circle(2pt);\fill[orangea] (\x,1.1) circle(2pt);}
\draw[->] (3.5,3.1) .. controls (5.2,4.8) and (-1.7,-.8) .. (0,1.1);
\draw[->] (3.5,1.1) .. controls (5.2,-.6) and (-1.7,4.5) .. (0,3.1);
\node[anchor=north] at (1.75,-.65) {\small odd $L$};
\end{scope}
\end{tikzpicture}
\caption{The horizontal step has physical length two. The vertical displacement between the two colors in the plane drawing is for visibility. Under period identification in the horizontal direction, an even circumference preserves the sheet labels and an odd circumference exchanges them.}
\label{shared:two-sheets}
\end{figure}
\paragraph{Cycles in a physical square.}
In one rectangular sheet let $h_{ij}$ and $e_{ij}$ be
the east and north edges anchored at $(i,j)$, with cyclic
coordinates enumerating that sheet. Any proper physical square
$K$ selects both qubits at every anchor in $I\times J$. Here
$J$ is a nonempty proper cyclic interval of rows. The columns
$I$ are read in steps of two physical sites. They may form
several components, no component, or the whole horizontal
orbit. The description includes squares crossing a seam.

\begin{lemma}\label{shared:lem:sweep}
Every binary cycle on the primal edges anchored in \(I\times J\) is a sum of wholly supported face boundaries and, if \(I\) is the full orbit, possibly one horizontal circle. The same statement on the dual edges uses wholly supported stars and one dual horizontal circle.
\end{lemma}
\begin{proof}
An east edge ending in an unselected column ends in a leaf.
So does a north edge leaving the last selected row. A cycle
avoids all such edges. What remains is the induced horizontal
graph on $I$ times the vertical path on $J$. With $n$ columns,
$a$ horizontal adjacencies, $b$ connected components in that
horizontal graph and $h=|J|$, its binary cycle dimension is
\[
          ah+n(h-1)-nh+b=a(h-1)+(a-n+b).
\]
The $a(h-1)$ elementary squares are independent by reading
their top edges successively downwards. These are exactly the
wholly supported faces. The last parenthesis is one for a
complete horizontal circle and zero otherwise. In the first
case the circle on the bottom row is independent by its odd
winding.

The dual edges point west and south from the face at the
same base. Reflect both coordinates and apply this count to
$(-I)\times(-J)$. The elementary boundaries are exactly the
wholly supported stars.
\end{proof}

\paragraph{Supported stabilizers and erasure.}
A Pauli word commutes with every check precisely if its \(Z\)-edges are a primal cycle and its \(X\)-edges are a dual cycle. A surviving horizontal primal circle is \(Z\) on all \(h_{ij}\) at one row. It anticommutes with \(X\) on all \(h_{ij}\) at one column, a perpendicular dual loop commuting with every check. For a horizontal dual circle use \(X\) on \(e_{ij}\) at one row and test it by \(Z\) on \(e_{ij}\) at one column. Each test detects only its own sheet and its opposite Pauli type.

The same two comparisons will also distinguish the failures
in Section~\ref{s:aper}. For a finite commuting Pauli code
write $S$ for its stabilizer group, $S_D$ for the subgroup
generated by checks wholly in $D$ and $V_K$ for the Pauli
labels supported in $K$, modulo phases. With $K\subseteq D$
compare
\begin{equation}\label{late:two-Pauli-quotients}
       S_D\cap V_K\ \subseteq\ S\cap V_K\ \subseteq\ S^\perp\cap V_K ,
\end{equation}
where orthogonality means commutation. A nonzero code fixes
the Hermitian sign for each stabilizer label. For a realized
sign character $\chi:S\to\{\pm1\}$ the normalized projector
onto that eigenspace reduces on $n_K$ qubits to
\begin{equation}\label{late:signed-reduction}
       \rho_{\chi,K}=2^{-n_K}\sum_{s\in S,\ \supp(s)\subseteq K}\chi(s)\,s|_K .
\end{equation}
Indeed partial trace of the signed group average retains exactly
these labels. Two different questions can now be read off
\eqref{late:two-Pauli-quotients}.
\begin{itemize}
\item \emph{Reduced support.} Replace $S$ by $S_D$ and restrict
the character. If the first inclusion has codimension $d$, the
global reduction imposes $d$ additional independent signs.
Its support has relative rank $2^{-d}$ inside the local support,
since a subgroup of rank $k$ fixes $2^{n_K-k}$ dimensions.
This is the stabilizer test of \cite[Lemma~2.1]{BHM}.
\item \emph{Scalar compression.} An anticommuting Pauli
compresses to zero. A commuting Pauli acts unitarily, with
trace zero unless it is a stabilizer up to phase, by the
same group average. Thus equality in the second inclusion
is equivalent to scalar compression of every supported
matrix, with the expectation of \eqref{late:signed-reduction}
as scalar. This permits arbitrary spectator multiplicity.
\end{itemize}

For the two sheets each residual horizontal circle has a
perpendicular test on its own sheet. Thus a supported global
stabilizer has no such circle and is generated wholly in $K$
by Lemma~\ref{shared:lem:sweep}. For $s=L$ this is true by
definition. Taking $D=K$ proves \eqref{shared:eq:flat}.

Scalar compression on a proper square holds exactly when \emph{each} sheet misses a column. Otherwise
a surviving circle is a nonscalar logical. This test fails
also on the full torus. The $L-s$ consecutive missing physical
columns meet all $\gcd(2,L)$ orbits exactly when
$L-s\ge\gcd(2,L)$, proving \eqref{shared:eq:sharp}.
In particular at even $L$ and $s=L-1$ a logical survives
despite exact agreement of the two reduced densities.

\paragraph{The plane state.}
For every fixed square $K$, all sufficiently large tori miss a column of each sheet there. Thus every torus ground state has the same marginal $P_K/\Tr P_K$ by~\eqref{late:signed-reduction} at $\chi=1$. These compatible marginals give a frustration-free plane state. The local scalar test has exactly the same finite witnesses in its plane chart, given by a touching check that anticommutes with the word or by the wholly supported product in the sweep. Consequently every passing plane state has these marginals. Uniqueness on this face implies purity.

\paragraph{Two plane presentations with different original ranks.}
For precision, compare also to an ordinary pair of toric codes
without the step of length two. On the plane, blocking adjacent
horizontal columns displays the two separate sheets. Each is the
ordinary pointed model for $\mathbb Z/2$ up to a local change of
coordinates. Apply Hadamards to all the edges. Vertex parity is
now even, and a face averages the identity and the flip of its
boundary. Copy edge coordinates to their two ends, clearing the
original registers by subtraction. On the even tuples map each
basis vector to the unique unit four-leg coupon, extending by
pure padding to an on-site unitary. Edge equality and the face
averages on this subspace are exactly the ordinary checks.
Conversely any matching legal assignment decodes to one of
these even tuples, and the face flips decode to the original
flips. This comparison works on the plane and for the
$L/2$ by $L$ sheets of even covers.

In plane coordinates $(2i+j,y)\mapsto(i,y)$ in sheet $j$,
the registration is positive affine up to bounded offsets.
Hence Section~\ref{lp:strict-sector} and the tensor product
calculation in Section~\ref{uc:native-product} give exactly
the same complete physical category as two uninterleaved
copies. It has sixteen simples, since for $\mathbb Z/2$
a simple central object has one grade and one character
(the half-braidings are a representation on each grade).
The uninterleaved pair has rank sixteen on every sufficiently
large original square. A product bank has rank one
and unitary conjugation preserves rank. Thus these two periodic
presentations cannot be compared on \emph{all} their original
sizes. By \eqref{uc:healed-rank} neither can a single untwisted
ordinary lattice have both forced values four and sixteen.

\paragraph{The role of periodicity.}
The two sheets give the same plane category at both parities.
The next example retains the square tests while dropping the
period lattice. There the plane category itself fails the
center conclusion.

\section{A fixed magnetic slit without a lattice period}\label{s:aper}
In the fixed-ray construction we keep the observable algebra of the entire
plane, including both sides of the slit. Group the two outgoing
edge qubits at their common base site. A square of side $k$ has
$k$ consecutive site coordinates on each axis. A buffer adds
site layers in the sup metric. We test selection on the same
ambient cones as in Theorem~\ref{th:main},
\begin{equation}
 \pi|_{\A(\Lambda^c)}\simeq\pi_0|_{\A(\Lambda^c)}
 \quad\text{for every translated ambient cone }\Lambda .
 \label{r:e:selection}
\end{equation}
\begin{theorem}\label{r:t:main}
There is a range-one commuting-projector interaction with site dimension four on \(\ZZ^2\), obtained by fixing one end of a magnetic-flux-condensing slit, with the following properties.
\begin{enumerate}
\item Its square-torus regularizations \(L=4n\ge40\) agree eventually on every fixed buffered plane chart. Each has rank-four ground projector. Equations \eqref{eq:tqo1} and \eqref{eq:tqo2} hold for every coordinate square of side at most \(L/10\) with a three-site buffer.
\item All choices of torus ground states have the same local limit, the unique frustration-free plane state, which is pure. The selected representations are the nonzero at most countable Hilbert sums of the vacuum and one inequivalent irreducible \(e\). The latter has a localized involutive automorphism in every cone.
\item The full finite-statistics fusion category is the category of finite-dimensional \(\ZZ/2\)-graded Hilbert spaces under the graded tensor product. Its Frobenius--Perron dimension is two. It has no object of dimension \(\sqrt2\) and cannot be the ordinary Drinfeld center of any fusion category. Electric strings have ordered self-exchange \(+1\) above the slit. In any localization-independent braiding agreeing with these physical exchanges, \(e\) is transparent.
\item A cone has exact Haag duality precisely when it
contains a tail of exactly one bank. The criterion with
any finite spread is \eqref{eq:slit-criterion}. In particular
for a westward cone of opening $\pi/2$ no finite spread works.
\end{enumerate}
\end{theorem}

The scale $L/10$ and the three-site buffer put the example
within the two uniform square estimates of the bulk question.
For these regulators the sharp all-position scale is $L/2$.
Through this size the normalized reduction of $P_L$ equals
$P_K/\Tr P_K$ even with no buffer. At side $L/2+1$ two
different squares separate the failures of the two tests
(Corollaries~\ref{r:c:reduction} and~\ref{r:c:sharp}).

Without homogeneity the center conclusion can fail already
at the level of fusion. Assigning a Witt class would require
a nondegenerate braiding. The physical distinction is that
removing a single flux requires reaching the slit, which
may be arbitrarily far away.
Haah observed that a gapped boundary can change the dimension
of the logical algebra seen by an annulus and thereby obstruct
a homogeneity-free deduction of modularity
\cite[Secs.~II and V]{Haah}.

Surface codes with boundaries go back to Bravyi and Kitaev
\cite{BK}. The finite slit is the magnetic version of a
Cheshire string \cite[Sec.~I and App.~A]{TC}. Zhao and Chen
discuss both versions and study endpoints and their fusion
in detail for the electric string
\cite[Secs.~2.1--2.3 and 3.1]{ZC}. For a half-plane, Wallick
obtains two simple sectors using cones along the boundary
\cite[Defs.~5.2--5.3, Prop.~8.2, Thm.~12.9]{Wal}. For the
uncut toric-code plane Naaijkens obtains four
\cite[Thm.~4.9]{Nindex}. Here the observables on both banks
remain at neighboring sites in the full plane. We can test
the uniform finite-volume conditions and determine all
representations passing \eqref{r:e:selection} in the limit.

\subsection{One boundary vertex and two sign classes}\label{r:s:model}

Put $m=L/2$ on $T_L$. Index a face by its lower left site.
Delete the faces $(i,0)$ for $0\le i<m$ and the vertical
edges based at $(i,0)$ for $1\le i<m$ from the active lattice.
The horizontal banks at heights zero and one, the vertical
cap edges at $0,m$ and all vertices remain.

Keep every qubit. The commuting involutions are
\[
  A_v=\prod_{e\ni v,\ e\ \mathrm{active}}X_e,\qquad
  B_f=\prod_{e\in\partial f}Z_e\quad(f\ \mathrm{surviving}),
       \qquad Z_q\quad(q\ \mathrm{inactive}).
\]
For each involution $s$ impose $(1+s)/2$. Stars and surviving
faces have zero or two edges in common, and the pins act on
separate factors. Each check has site diameter at most one.
An unpinned site meets at most three stars and three faces.
A pinned site meets two stars, one face and its pin.

On the plane delete faces for $i\ge0$ and vertical edges for
$i\ge1$. The cap at $0$ stays fixed. The omitted row has a
unique finite endpoint, so the interaction has no nonzero
translation period. In centered charts the second cap and the
periodic seams escape every fixed square and its buffer.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.60cm,y=.53cm,>=Stealth,font=\small]
\fill[orange!14] (0,0) rectangle (7,1);
\foreach \i in {-3,-2,...,7}{\draw[gray!55] (\i,-2)--(\i,0) (\i,1)--(\i,3);}
\foreach \i in {-3,-2,-1,0}{\draw[gray!55] (\i,0)--(\i,1);}
\foreach \j in {-2,-1,0,1,2,3}{\draw[gray!55] (-3,\j)--(7,\j);}
\draw[orange!75!black,very thick] (7,0)--(0,0)--(0,1)--(7,1);
\foreach \x in {1,2,3,4,5,6}{\draw[orange!80!black,dotted] (\x,.11)--(\x,.89);}
\draw[blue!65!black,very thick,->] (-1.5,2.5)--(.5,2.5)--(.5,.68);
\fill[blue!65!black] (-1.5,2.5) circle (2pt);
\node[above=2.2pt,inner sep=1.2pt,fill=white,text=linkblue] at (-1.5,2.5) {flux};
\draw[teal!65!black,very thick,->] (2,-1)--(4,-1)--(4,-2)--(6.7,-2);
\fill[teal!65!black] (2,-1) circle (2pt);
\node[below=2.5pt,inner sep=1.2pt,fill=white,text=sea] at (2,-1) {\(e\)};
\node[anchor=west,rust] at (7.12,.52) {slit to infinity};
\end{tikzpicture}
\caption{The active banks meet at the fixed left cap. An \(X\)-string on dual edges can leave one magnetic flux by ending at a bank. An electric \(Z\)-string follows active edges and must end at vertices or run to infinity. Dotted edges carry pinned qubits.}\label{r:f:slit}
\end{figure}

A \emph{syndrome} is a set of checks with sign \(-1\). We compute how a finite Pauli changes it, in finite and infinite volume at once. Let \(G\) be the graph of active edges. In the full dual grid contract all the missing faces to a single vertex \(*\) and discard the joins between consecutive missing faces. Call the resulting graph \(G^*\). Both graphs are connected. The horizontal rows of \(G\) are joined along an intact column. In \(G^*\) the contracted row was connected in the full dual graph, and every discarded join became a loop. Each active edge has one dual edge, including the edges incident to the banks or caps.

In a connected graph the boundaries of finite $\FF$-chains
are exactly the finite even sets of vertices. Pair the vertices
and join each pair by a path. If one vertex is ignored, an
odd set can be completed by adding that vertex. Thus, writing
$Z(c)$ and $X(c^*)$ for Paulis on active chains, we have
\[
 \begin{array}{c|c|c}
  \text{operation} & \text{signs changed} & \text{possible changes}\\ \hline
  Z(c)   & \text{stars in }\partial_G c & \text{finite, even}\\
  X(c^*) & \text{faces in }\partial_{G^*}c^*\setminus\{*\}
                                            & \text{any finite set}\\
  X_q    & \text{pin at }q & \text{independent at each pin}.
 \end{array}
\]
A single flux can therefore be removed by a finite string to
$*$. A single electric charge cannot be removed by any finite
Pauli.

On the torus \(V=L^2\), \(E=2L^2-(m-1)\), \(F=L^2-m\) and there are \(m-1\) pins. The product of all stars is the identity, so every joint eigenspace has even star parity. The preceding calculation permutes all \(2^{V-1+F+m-1}\) allowed sign patterns transitively by unitaries. Commutativity gives at least one nonzero eigenspace, hence all are nonzero with the same dimension. Dividing the full dimension \(2^{2L^2}\) by their number gives ground dimension four. Equivalently, the star and face incidence ranks on the active edges are \(V-1\) and \(F\), so its first homology has dimension \(E-(V-1)-F=2\). Bridgeman \emph{et al.} also exhibit a four-dimensional
ground space for two adjacent missing-qubit defects on a
torus \cite[Fig.~1(b) and accompanying text]{BHOW}.

\subsection{Two tests on a rectangle}\label{r:s:local}

Use \eqref{late:two-Pauli-quotients} and \eqref{late:signed-reduction}
for these two-qubit sites. The missing active edges only contribute
their one-site pin factors.

Let $K=I\times J$ for nonempty proper cyclic intervals $I,J$.
Lift each to a list of consecutive integers, even across the seam.
With $i_0$ the first entry of $I$, form the column list
\[
 Q=
 \begin{cases}
  (i_0-1,I)& 0\in J,\\
  I&0\notin J,\ 1\in J,\\
  \varnothing&\text{otherwise}.
 \end{cases}
\]
Coordinates are read modulo $L$. In the dual lattice an edge
based at $(x,y)$ runs from that face either west or south.
Thus row zero can supply a missing endpoint at column $x-1$
as well as at $x$, which explains the extra column at the
west end. Row one can reach row zero only at $x$.
Mark the entries of $Q$ equal to $0,\ldots,m-1$ modulo $L$.
Count runs in this ordered list \emph{without} joining its ends.
There are at most two.

\begin{lemma}[Which local test fails]\label{r:l:local}
For $K\subseteq D\subsetneq T_L$ the two inclusions in
\eqref{late:two-Pauli-quotients} have the following codimensions
over $\FF$.
\begin{enumerate}[(i)]
\item The first has codimension one if $I$ contains $[0,m]$
and $J$ contains $0,1$. Otherwise it is an equality.
\item The second has codimension one if $Q$ has two marked
runs. Otherwise it is an equality.
\end{enumerate}
For every square of side at most $m$, every commuting Pauli
is therefore a product, up to phase, of checks' involutions
wholly supported in that square.
\end{lemma}
\begin{proof}
First restore all edges and faces of the uncut lattice.
By Lemma~\ref{shared:lem:sweep} the primal and dual
cycles based in $K$ are generated by wholly supported faces
and stars respectively, with no extra circles.

A commuting Pauli uses only pin factors on the inactive edges.
Its active $Z$-chain is a cycle also in the uncut lattice.
Express it in the full face boundaries inside $K$ and give
every other face coefficient zero. Along each deleted vertical
edge the two coefficients must agree. Thus the $m$ missing
faces have a single common coefficient. It can be one precisely
when all $m$ boundaries fit, the condition in (i). The extra
product is the loop around the slit. It is a global stabilizer,
the product of all surviving faces. This expression in surviving
faces is unique by the independence of their signs. Every site
meets some surviving face, so a proper $D$ misses at least one
of these generators. Stars and pins cannot change the active
$Z$-component.

On the uncontracted dual lattice the active $X$-chain has
boundary only at missing faces, in even total number. All these
ends occur among the marked entries of $Q$ by the base convention.
Pairing consecutive ends within a run reduces to pairing adjacent
marked entries $x-1,x$, by summing the intervening steps.
If $0\in J$, add the deleted join, which disappears on
restriction to active edges. If $0\notin J$, we must have
$1\in J$ and both columns in $I$. Use the three active
edges of the star at $(x,1)$. The missing fourth edge is
the deleted join, so the active star lies in $K$ and
changes just these two ends. Thus even parity on each
run reduces to an uncut
dual cycle in $K$. Its full stars restrict to active stars
in $K$.

If there are two runs, the list crosses the intact stretch
from $m-1$ through $m$ to $2m\equiv0$. An odd pair is realized
by the horizontal dual path from $m-1$ to $2m$ in row zero
when $0\in J$. Otherwise use row one and the two steps down
at the ends. All its edge bases belong to $K$. This $X$-word
anticommutes with the intact vertical $Z$-circle at $m$, so
cannot be a stabilizer. Adding it to any other chain with odd
parity on each run leaves even parities, already treated above.
This proves (ii) and shows that the $X$-component contributes
no defect in (i). Two runs would require at least the $m+2$
entries $m-1,\ldots,2m$ in the lifted list. For a square of
side at most $m$ we have $|Q|\le m+1$ and $|I|\le m$, excluding
both exceptions.
\end{proof}

\begin{corollary}\label{r:c:reduction}
For every square $K$ of side at most $m$ and every $K\subseteq D\subseteq T_L$,
\[
 \frac{\Tr_{D\setminus K}P_D}{\Tr P_D}
 =\frac{P_K}{\Tr P_K}
 =\frac{\Tr_{T_L\setminus K}P_L}{\Tr P_L}.
\]
The standard buffer of three sites and the zero-buffer assertion both follow.
\end{corollary}
\begin{proof}
Lemma~\ref{r:l:local} with $D=K$ gives equality in both inclusions
of \eqref{late:two-Pauli-quotients}. This persists for all $D$ since $S_K\subseteq S_D\subseteq S$.
Equality in the first inclusion gives identical normalized group sums
for all three reductions. Equality in the second inclusion gives \eqref{eq:tqo1}.
\end{proof}

\begin{corollary}\label{r:c:sharp}
At side \(m+1\), uniform local indistinguishability fails. The support condition also fails at this side, even with the prescribed three-site buffer. Each witness satisfies the other condition.
\end{corollary}
\begin{proof}
At $K=[m,2m]\times[0,m]$ modulo $2m$, the two marked runs
are the singletons $m-1$ and $2m$. The $X$-arc crosses both
caps and acts nonscalarly. The lower bank is incomplete in this
square, so even the unbuffered supports agree.

At $K=[0,m]\times[0,m]$ there is only one marked run, giving
scalar compression. Now the full $Z$-loop around the slit is
present. The global support has relative rank $1/2$ in the
local support even with three extra layers, since the enlarged
square is still proper. See Figure~\ref{r:f:sharp}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.83cm,y=.53cm,>=Stealth,font=\small]
\fill[orange!14] (0,0) rectangle (4,1);
\fill[orange!14] (8,0) rectangle (8.75,1);
\foreach \i in {4,5,6,7,8}{\draw[gray!50] (\i,0)--(\i,1);}
\foreach \j in {0,1}{\draw[gray!50] (4,\j)--(8,\j);}
\foreach \i in {1,2,3}{\draw[orange!75!black,dotted] (\i,.08)--(\i,.92);}
\draw[orange!80!black,line width=1.5pt] (0,0) rectangle (4,1);
\draw[orange!80!black,line width=1.5pt] (8.75,0)--(8,0)--(8,1)--(8.75,1);
\draw[teal!70!black,line width=1.5pt,densely dashed] (3.5,.5)--(8.5,.5);
\foreach \i in {3.5,8.5}{\fill[teal!70!black] (\i,.5) circle (2.2pt);}
\node[below] at (0,-.06) {\(0\)};
\node[below] at (4,-.06) {\(m\)};
\node[below] at (8,-.06) {\(2m\equiv0\)};
\node[above,orange!80!black] at (1.9,1.08) {primal \(Z\)-loop};
\node[above,teal!70!black] at (6.22,1.08) {dual \(X\)-arc};
\end{tikzpicture}
\caption{One lifted period of the slit row, drawn schematically. The retained cap at \(2m\) repeats the cap at zero. The solid loop encloses the entire slit. The dashed arc crosses both caps by going the other way around the torus. Each fits in a square with \(m+1\) sites per side. The intact vertical circle at column \(m\) detects the arc by a single crossing.}\label{r:f:sharp}
\end{figure}

\subsection{Syndrome multiplicities in the plane}\label{r:s:reps}

On a plane square $K$ the dephasing of \eqref{eq:pinch} maps
$\A(K)$ onto the algebra of stabilizers generated wholly in $K$.
Indeed a Pauli anticommuting with a touching check averages to
zero. Lemma~\ref{r:l:local} in a matching torus chart identifies
every survivor with a phased product of these checks. A one-range
collar contains all the tests.

For any plane signs $r$, including infinitely many negative ones,
prescribe them in growing centered torus windows and complete
the star parity at one unassigned exterior star.
Section~\ref{r:s:model} gives true eigenspaces, so $r$ determines
a consistent character $\chi_r$ on every such local group.
By \eqref{late:signed-reduction} every matching regulator state has
the same reduction on $K$. On the exact space $M_r$ of any plane
representation, dephasing gives the compression
\[
       P_{M_r}\pi(a)|_{M_r}
         =\chi_r(\mathscr P(a))\,1_{M_r}
         =\operatorname{Tr}(\rho_{\chi_r,K}a)\,1_{M_r},
                        \qquad a\in\A(K).
\]
The compatible regulator readings therefore define the unique
state $\omega_r$ with these signs, including the limit of every
choice of torus ground states at positive signs. Write
$(\pi_r,\HH_r,\Omega_r)$ for its cyclic triple.

A finite Pauli sends
$M_r$ unitarily onto the space with its changed signs. The cyclic
span of $M_r$ is precisely the orthogonal sum of these translates.
Thus \eqref{eq:cyclic-columns} identifies the whole orbit with
$\pi_r\otimes1_{M_r}$. Projecting the dense local vectors in the state
representation gives just its reference line $\CC\Omega_r$.
An intertwiner preserves the exact reference, so all arrows on
this orbit are precisely the identity on the cyclic factor
times arbitrary bounded maps of multiplicities. In particular
the state is pure also with infinitely many negative signs.

For every reached $s$ choose one finite Pauli $U_s$ taking $r$
to $s$, with $U_r=1$. For local Pauli $P$ the operator
$U_{Ps}^* P U_s$ preserves all signs, so it has an actual
stabilizer phase $\lambda_r(P,s)$ on $M_r$. Thus the physical
action in these coordinates is
\begin{equation}\label{r:e:phase}
  \pi(P)\,\pi(U_s)\xi=\lambda_r(P,s)\,\pi(U_{Ps})\xi ,
        \qquad \xi\in M_r .
\end{equation}
Write $\omega_+$ and $(\pi_0,\HH_0,\Omega_0)$ for the all-positive state and its vacuum triple.
For an
active simple edge ray $\gamma$ from $v$ to infinity put
\[
 \alpha_\gamma(O)=\lim_N Z(\gamma_{[0,N]})\,O\,Z(\gamma_{[0,N]}).
\]
The conjugation is eventually constant on each local matrix and gives
an involutive automorphism. The state $\omega_+\circ\alpha_\gamma$
has just the negative star at $v$. Uniqueness identifies the states of
all rays from $v$. A finite $Z$-path changes their starting vertex by
inner conjugation. The cyclic triple
$(\pi_0\alpha_\gamma,\HH_0,\Omega_0)$ realizes their irreducible
class $e$.
Vrana and Farkas describe the equivalence and localization of string
states homologically \cite[Props.~8.2 and 8.7]{VF}. In any cone of
\eqref{r:e:selection} choose an interior direction with nonzero
vertical component. A staircase starting sufficiently far along it
stays on one side of the slit with all its edge bases in the cone.
Its string fixes the exterior, proving selection for $e$.

\begin{lemma}\label{r:l:sum}
Take $r_0=\varnothing$ and $r_1=\{A_v\}$, with cyclic triples
$(\pi_a,\HH_a,\Omega_a)$ given by the vacuum and the string. They are
inequivalent. In a selected $\pi$, let $M_a$ be its exact space at
$r_a$. These spaces are separable and either may vanish. In the
coordinates of \eqref{r:e:phase} one has
\begin{equation}\label{r:e:sum}
  \pi\simeq\bigoplus_{a=0,1}\pi_a\otimes1_{M_a},\qquad
  \Hom(\pi,\pi')=\bigoplus_{a=0,1}1_{\HH_a}\otimes B(M_a,M'_a).
\end{equation}
\end{lemma}
\begin{proof}
By the graph boundaries of Section~\ref{r:s:model} the finite
syndromes form precisely two orbits, distinguished by star parity.
This separates the two cyclic representations. The
\hyperref[pr:tails]{two-exterior argument} uses only finite range and
the exterior equivalences. Resolving the finitely many omitted signs
shows that the finite-syndrome spaces span densely in every
selected representation. The two orbit actions therefore exhaust
$\pi$, with the reference lines of $\pi_a$ replaced by $M_a$.
One exterior equivalence gives separability. In particular, for all
local $p,q$ and $\xi,\eta\in M_a$, \eqref{eq:cyclic-columns} gives the
stabilizer Gram formula
\begin{equation}\label{r:e:gram}
 \langle\pi(p)\xi,\pi(q)\eta\rangle
  =\langle\pi_a(p)\Omega_a,\pi_a(q)\Omega_a\rangle
       \langle\xi,\eta\rangle .
\end{equation}
\end{proof}

\begin{lemma}\label{r:l:amplification}
Every nonempty finite or countable sum in \eqref{r:e:sum} satisfies \eqref{r:e:selection}. Its multiplicities can be realized by isometries in any specified cone algebra.
\end{lemma}
\begin{proof}
Every cone contains infinitely many separated ordinary surviving faces
on one side of the slit, along a staircase strictly inside the cone.
Their satisfied plaquette checks are identical proper projections on
equal finite footprints. The \hyperref[pr:spare]{subcone matrix units} of Section~\ref{ss:returnedbraid}
therefore give isometries $s_i$ in this cone with
$s_i^*s_j=\delta_{ij}1$ and $\sum_i s_i s_i^*=1$ strongly.
Since each simple can be realized in this cone, its restriction to the
exterior agrees with the vacuum there. The isometries then identify
the direct sum of these exterior representations with the single
vacuum exterior, for each cone separately.
\end{proof}

\subsection{Which cones admit Haag duality}\label{r:s:duality}
Write $\mathcal R$ for the weak algebras of the slit vacuum.
A region contains a \emph{tail} of a bank if it contains
$(x,j)$ for all sufficiently large $x$, with $j=0$ or $1$.
For a straight cone let $b(C)\in\{0,1,2\}$ count these tails.
Membership is eventually constant on each bank.

\begin{proposition}\label{pr:slitduality}
For every translated straight cone $C$ and $s\ge0$,
\begin{equation}\label{eq:slit-criterion}
 \mathcal R(C^c)'\subseteq\mathcal R(C[s])
       \quad\Longleftrightarrow\quad b(C)\le1\le b(C[s]).
\end{equation}
Thus exact duality holds precisely for $b(C)=1$.
If no finite spread works, a single unitary witnesses the
failure for all finite $s$.
\end{proposition}

\begin{proof}
\emph{One bank on each side.}
Suppose $b(C)=1$. For $D=C,C^c$ form the two graphs using
only active bonds based in $D$, keeping all vertices and
using the same contracted vertex $*$ on the dual side.
We need just two facts. The primal graph has at most one
infinite component. Every infinite dual component contains $*$.

Indeed a side of the angular sector must point due east.
All sufficiently distant lattice sites in $D$ can be joined
in $D$ by lattice paths staying outside any prescribed fixed
disk. To see this, first take a few coordinate steps inward
near a bounding ray, choosing a direction with inward normal
component at least $1/\sqrt2$. Away from a large disk only one of two nonparallel
lines can need this adjustment. For a reflex angle use
either half-plane containing the point, and for a straight
angle use the single half-plane. Now join the points in the
sector inset by four units, using radial and circular arcs
about its shifted apex. Round to a nearest-neighbor path,
staying within two units. The original points can be taken
far enough to absorb all these fixed margins.

On these paths no missing vertical bond is needed, since
far to the east only one bank belongs to $D$. The same
paths of base coordinates on the dual grid still connect after identification
of the missing faces. Deleted joins there have identical
endpoints. Each active bond in either graph has an endpoint
at its base coordinate, with the dual contraction understood.
The distant dual sites meet $*$, directly at the lower bank
or by crossing an upper bank bond. This proves the two facts.

For $U\in\mathcal R(D^c)'$ consider a syndrome occurring
in $U\Omega_0$. On each finite primal component it has even
star parity. Indeed the product of those stars is supported
in $D^c$, because every bond based in $D$ cancels. The
same argument gives even face parity on every finite dual
component missing $*$. By total even star parity the one
possible infinite primal component has even parity too.
We can therefore realize this syndrome by a \emph{finite}
Pauli in $D$, pairing within components and sending any
unpaired flux to $*$. Failed pins are changed on their
own sites.

Consequently for $U\in\mathcal R(C^c)'$, $V\in\mathcal R(C)'$
the two vectors have orthogonal syndrome expansions
\[
       U\Omega_0=\sum_a u_a P_a\Omega_0,\qquad
       V\Omega_0=\sum_b v_b Q_b\Omega_0
\]
using Paulis based in $C,C^c$ respectively. Let $E_r$ be the
projection onto one vacuum syndrome $r$. Applying $U$ to the
second expansion and commuting through $Q_b$ gives
\[
 E_r UV\Omega_0
       =\sum_{a+b=r}u_a v_b Q_b P_a\Omega_0,\qquad
 \sum_a|u_a v_{r+a}|\le\|U\Omega_0\|\,\|V\Omega_0\|,
\]
where missing coefficients are set to zero. Absolute convergence
is used only at fixed $r$. Reversing $U,V$ gives the same vector
because the two Paulis commute. The syndrome projections sum
strongly to one in this vacuum. Replacing $U,V$ by $Ux,Vy$ for
local $x,y$ in $C,C^c$ respectively proves $[U,V]xy\Omega_0=0$.
Density gives exact duality.

If $b(C)\le1\le b(C[s])$, some $C[t]$, $0\le t\le s$,
contains exactly one tail. Indeed only an eastward bounding
ray can change the count. Its line moves continuously past
the two distinct heights. This also works with either
boundary convention. By exact duality on $C[t]$,
\[
       \mathcal R(C^c)'\subseteq\mathcal R(C[t]^c)'
         =\mathcal R(C[t])\subseteq\mathcal R(C[s]).
\]

\emph{Both banks on one side.}
If the criterion fails, one of $C,C[s]^c$ contains both
tails. In it start two eastward $Z$-rays at $(M,0),(M,1)$,
$M>2$, with joint automorphism $\gamma$. In the other region
take an infinite dual $X$-ray starting at a face $f$, with
automorphism $\beta$. Choose an interior direction with
nonzero vertical component. Start sufficiently far out
that all its bond bases lie in this region, entirely above
row one or entirely below row zero.

Let $Q$ join the two electric starts through the cap along
the banks. Let $P$ go from $f$ horizontally on the dual
grid to column one and then vertically to $*$. They are
finite words with the same respective sign changes as
$\gamma,\beta$. Uniqueness at fixed signs gives
$\omega_Q=\omega_+\circ\gamma$ and
$\omega_P=\omega_+\circ\beta$, writing $\omega_Q,\omega_P$
for the states of $Q\Omega_0,P\Omega_0$. As both automorphisms
are involutions, the following maps preserve inner products.
Their ranges are dense by cyclicity, giving unitaries
\[
      V a\Omega_0=\gamma(a)Q\Omega_0,\qquad
      U a\Omega_0=\beta(a)P\Omega_0 .
\]
Each commutes with the spins outside its infinite rays.
The rays miss the opposite finite words, but $P$ crosses
$Q$ once at a bank (Figure~\ref{fig:bank-obstruction}). Hence
\[
       UV\Omega_0=QP\Omega_0=-PQ\Omega_0=-VU\Omega_0 .
\]
If $b(C)=2$ then $V\in\mathcal R(C^c)'$ and
$U\in\mathcal R(C[s])'$. If $b(C[s])=0$ the roles are
reversed. In either case the proposed inclusion would force
commutation. In the first case the electric rays can be fixed
for every $s$. When $b(C[s])=0$ for all finite $s$, fix the
dual ray in $C$ once and move only the electric rays.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.77cm,y=.67cm,>=Stealth,font=\small]
 \fill[orange!12] (0,0)rectangle(11,1);
 \foreach \i in {-2,-1,0,1,...,10}{
  \draw[gray!48] (\i,1)--(\i,4) (\i,-.67)--(\i,0);}
 \foreach \j in {0,1,...,4}{\draw[gray!48](-2.75,\j)--(11,\j);}
 \foreach \i in {-2,-1,0}{\draw[gray!48](\i,0)--(\i,1);}
 \draw[sea,line width=1.35pt] (6,0)--(0,0)--(0,1)--(6,1);
 \draw[rust,line width=1.2pt,preaction={draw=white,line width=3pt}]
   (-1.5,3.5)--(1.5,3.5)--(1.5,.5);
 \fill[rust](-1.5,3.5)circle(2.2pt) (1.5,.5)circle(2.1pt);
 \node[above,rust] at (-1.5,3.5){$f$};
 \node[right,rust] at (1.5,.52){$*$};
 \node[right,rust] at (1.52,2.54){$P$};
 \node[above,sea] at (4.5,1.03){$Q$};
 \draw[rust,very thick,dashed,->](-1.5,3.5)--(-3.85,3.5);
 \node[left,rust]at (-3.85,3.5){$\beta$};
 \foreach \j in {0,1}{
  \fill[sea](6,\j)circle(2.4pt);
  \draw[sea,very thick,dashed,->](6,\j)--(10.85,\j);}
 \node at (6,.51){$M$};
 \node[sea] at (10.04,.51){$\gamma$};
\end{tikzpicture}
\caption{A test for failure of cone duality. The dashed
rays can be chosen in the two specified regions. The solid
finite replacements need no support restriction. They
cross on the upper bank once. The lower side gives the
reflected test.}\label{fig:bank-obstruction}
\end{figure}
\subsection{One quadrant for physical fusion}\label{r:s:physical}
All the selected representations can be localized in
$B=\{(x,y):x\ge1,\ y\ge1\}$. This quadrant contains the
upper tail only. Thus $\mathcal R(B^c)'=\mathcal R(B)$.
Compare \cite[Theorem~10.1]{Wal} for cones along an actual
boundary. Here the exterior includes the entire other bank
and the spins across the cap.

A selected representative fixing the exterior of $B$ extends
normally on $\mathcal R(B)$ by selection in a disjoint cone.
It maps this algebra into itself by Proposition~\ref{pr:slitduality}.
Every bounded arrow between two such representatives belongs
to the same algebra. Compose the extensions there, acting by
the identity on exterior spins, and use the arrow formula of
Section~\ref{ss:returnedbraid}. The actions define a representation
on the full spin algebra by the finite tensor products.

Choose $\alpha_0=\id$ and $\alpha_1=\alpha_\gamma$ with
the ray in $B$. Then $\alpha_a\alpha_b=\alpha_{a+b}$ exactly.
The full arrows are scalar on each simple and vanish between
them. For sums use Lemma~\ref{r:l:amplification} and the
\hyperref[pr:sums]{sum formula}. Products are the corresponding
sums of simple products, hence are selected. This also proves
closure and independence under arbitrary changes of representatives
in $B$, by tensoring the changing unitaries. In particular one
may use disjoint cones there. Two disjoint electric strings give
two negative stars and the even class, as expected.
The identity solves both snakes for $\alpha_1$. Finite sums
have conjugates by summing the simple solutions.

The \hyperref[pr:cutoff]{two-snake bound} of Section~\ref{ss:returnedbraid} depends only
on the simple unit and full bounded endomorphism projections. Every
infinite multiplicity in \eqref{r:e:sum} admits arbitrarily many
orthogonal nonzero such projections. The simple conjugacies above therefore leave precisely the
finite sums.

To compute the physical exchange, use two staircase rays
$\gamma,\gamma'$ bounding a wedge of surviving faces with a
bottom path $b$. For instance at row $Y+j$, $j\ge0$, take
the faces with $2+j\le x<2+d+2j$. For large $Y,d$ the rays
lie in disjoint cones with disjoint angular closures within
$B$. Write $\mathcal W$ for these faces. In the vacuum representation put
\begin{equation}
 W=\pi_0 Z(b)\prod_{f\in\mathcal W}\pi_0(B_f)
\ \in\ \mathcal R(B) . \label{r:e:wedge}
\end{equation}
This is the \(Z\)-string specialization of the locally finite filling transporter of Vrana--Farkas \cite[Fig.~9 and Prop.~9.1]{VF}. On a vacuum orbit vector $\pi_0(P)\Omega_0$ for a finite Pauli
$P$, the face product in a finite approximant is eventually the
sign of the finitely many negative faces in the wedge.
These vectors span densely. The commuting self-adjoint unitaries
therefore converge strongly with their adjoints along every
exhaustion, to a unitary in the indicated cone. For each fixed
edge only its incident faces enter the eventual boundary of
the product. The factor $\pi_0 Z(b)$ cancels the bottom path,
so conjugation by $W$ on every local Pauli is
$\pi_0(\alpha_{\gamma'}\alpha_\gamma(P))$. Thus $W$ intertwines
the two physical localizations.

The normal extension of $\alpha_\gamma$ to $\mathcal R(B)$
fixes every finite approximant in \eqref{r:e:wedge}, since all
are of $Z$ type. Hence it fixes $W$. The ordered exchange is
\[
               W^*\widehat\alpha_\gamma(W)=1
\]
as in the transport formula before \cite[Lemma~4.8]{Naa}.
Interchange the rays and use $W^*$ for the opposite order,
again obtaining one. In any localization-independent physical
braiding these exchanges give trivial self-exchange and, by
additivity and the unit law, trivial monodromy of $e$ with
every finite object. In fact the hexagon of any abstract
braiding on this strict two-simple skeleton already forces
$c_{e,e}^2=c_{e,e^2}=1$. The physical calculation determines
the sign of $c_{e,e}$ itself.

\paragraph{The distance obstruction.}
Finally, the sites nearest across a bank need not be close in the active graph. Any active path from \((N,0)\) to \((N,1)\), \(N\ge1\), must visit a column \(x\le0\). Its shortest possible length is \(2N+1\), attained by going along the two banks through the cap. A finite Pauli flipping just those two stars must contain such a path in its \(Z\)-component. In the dual graph one isolated flux at \(f\) requires a finite chain with odd endpoints \(f,*\), hence a path from \(f\) to a bank or cap. In particular its support diameter is at least the lattice distance from the face to the slit minus two sites for the endpoint convention. A local operator with a nonzero matrix element between two prescribed exact syndromes has a Pauli component with that sign difference. These distance bounds hold for arbitrary local operations with such a matrix element, although each single flux belongs to the vacuum sector.

\paragraph{The obstruction at the level of fusion.}
Every finite object has integral Frobenius--Perron dimension and the
total dimension is $1^2+1^2=2$. In particular there is no object of
dimension $\sqrt{2}$ that could be a Lagrangian algebra.
Suppose this were the ordinary center of a fusion category
$\mathcal E$ over $\CC$. Use the ordinary adjunction
$U\dashv I$ of \eqref{eq:ordinary-induction}, which did not
use translation symmetry. For a central simple $z$, invertibility
makes $Uz$ invertible, so
\[
 [I(\one):z]=\dim\Hom_{\mathcal E}(Uz,\one)\le1,\qquad
 \sum_i\FPdim(i)^2=\FPdim(UI(\one))\le2.
\]
If $\mathcal E$ is nontrivial, equality is forced since every
simple has dimension at least one. Both central simples then
occur in $I(\one)$ and both forget to $\one$. This is impossible
since each simple $i$ is a summand of $UI(i)$, from the unit
term of \eqref{eq:ordinary-induction}. The trivial category
has only the trivial center. This proves the fusion obstruction
in Theorem~\ref{r:t:main} without requiring a choice of braiding
on a general nonperiodic model.

\paragraph{Why a finite exterior correction can coexist with odd parity.}
On the plane a product of the stars in a growing box reads
the enclosed star parity. Its support eventually misses any
fixed finite correction. Now fix one cone and
put the start $v'$ of a new electric ray far enough inside it
that the whole remaining ray stays inside. Join the original
endpoint $v$ to $v'$ by a finite path $\delta$ in the active
graph. The odd state at $v$ is the state at $v'$ conjugated
by $Z(\delta)$, by uniqueness for those signs. On the exterior
the latter odd state before conjugation agrees with the vacuum,
and $Z(\delta)$ preserves the support of each matrix under
conjugation. Thus on this entire exterior the reference at
$v$ is the vacuum conjugated by that one finite string.
The correction can depend on the cone. It cannot erase the
global odd parity.

\clearpage
\part{Consequences on physical spins}
\section{Terminating a given bulk}\label{b:bd:section}
We construct a commuting boundary for a prescribed bulk. There are
two tasks. The ordinary model has a boundary with a complete
description in terms of its free ports. A clipped circuit pulls it
back, but also changes the interior Hamiltonian. A second, local
operation restores the literal bulk checks while preserving the
whole disk state and commutation on all spins.

\begin{theorem}[A common boundary on four sides]\label{b:bd:regular}
For every input of Theorem~\ref{b:t:main}, every sufficiently large
original coordinate square at every placement admits the following
termination. Outside a collar of fixed width the spins and individual
bulk terms are the original ones. Additional spins in the collar
have bounded dimension and density. All terms are complements of
orthogonal projections commuting on the whole physical space. The
zero space is a line, the gap is at least one and the deep local
marginals, with fixed buffers, are those of the specified vacuum.

Along one cofinal sequence the four straight limits and four
two-arm corner limits exist simultaneously. Each side is a tangent
of both incident corners. In a single oriented physical marking
$E:\C_\omega\to Z(\F)$ all four straight categories are $\F$,
with central incidence $\For E$. This includes every selected
finite-statistics object and every bounded Hilbert intertwiner.
The right adjoint at the unit gives the same Lagrangian algebra,
including its product, on every side. Each corner realizes the
regular bimodule, with its occupied generator and reversed order
on the incoming arm. A separately given positively registered
periodic stable circuit to an ordinary vacuum can be used with
its own induced marking.
\end{theorem}

There are two size statements here. We construct the finite
termination at every large size and placement. Only the
simultaneous choice of eight infinite charts uses a subsequence.
The limits are of both local interactions and states. A side is
a tangent to a corner when translating the root out along that
arm recovers the same side chart, in the chosen period class.

On a straight side use all wedges with apex on the boundary,
one ray along either tangent and inward opening in $(0,\pi)$.
Include the tangential boundary sites in the wedge. At a
corner use outward wedges translated along either arm with
all sufficiently small openings and their enlargements.
Selection means unitary equivalence on the \emph{full}
complementary spin algebra for every such test. The corner
carries two actions.

\subsection{Replacing the checks on one side of a square or line}
\label{b:bd:seam}
On the same stabilized physical spins call the existing
passing projections $k_j$ and the ones to be installed $h_i$.
Each list commutes internally. Take $S$ to be a square in
the homogeneous interior of a finite disk, or the inward
half-plane bounded by a line parallel to a physical edge.
Keep all $h_i$ anchored in $S$. In the common bulk portion
we assume local implications on the whole spin space,
\begin{equation}
 \prod_{j\in J(i)}k_j\leq h_i,\qquad
 \prod_{i\in I(j)}h_i\leq k_j. \label{b:bd:passes}
\end{equation}
The first is needed for every retained $h_i$. The second is
needed on the deep side with all its witnesses retained.
Take an integer $w\ge1$ larger than the witness radii and twice the term
diameters, counting anchors in supports. Spin and interaction
densities are bounded.

\begin{wittbdlem}\label{b:bd:splice}
One can add uniformly local projections at $\partial S$ to
the retained $h_i$ and the $k_j$ anchored more than $2w$
outside $S$, so that the new list commutes and has the
same complete passing space as the $k$'s. In each direction every local failure
projection is dominated by a sum of failures of the
other list in a fixed neighborhood, with bounded incidence.
These operator statements hold with external references and
in every representation of the local spin algebra.
\end{wittbdlem}

\begin{proof}
Call a $k_j$ deep or far when its anchor is more than $2w$
inside or outside $S$, respectively. A deep $k_j$ follows from
retained $h$'s. Keep the far $k$'s literally. Call the remaining
$k$'s transitional and assign their anchors to nearest points on
the perimeter, breaking ties by the ordered sides. Use coordinate
projection on a line and clamp to each side on a square.

Fix $c=20w$, $\delta>4c$ and $t>8\delta$. For a square of
perimeter less than $2t$ take $I_1=\partial S$. All transitional
terms then lie in one bounded patch, so \eqref{b:bd:meet} gives
a single local meet. Otherwise divide the line or perimeter into intervals
of length in $[t,2t]$ and extend each end by $\delta$. The arcs
$I_e$ cover, with all endpoints more than $c$ apart even across corners.

For each retained $h_i$ let $T_i$ collect the transitional $k$'s
touching it or belonging to $J(i)$. No far term belongs to $J(i)$.
When comparing distinct arcs, the anchors in $T_i$ have diameter at most $2w$
and move at most $2w$ each under projection. Their images thus
have diameter at most $6w$. On a square of side at least $t/2$
they span at most $12w$ along one side or two adjacent sides.
Hence on a line or square they fit in an arc of length $c$
meeting at most one endpoint.

Let $P_e$ be the product of transitional $k$'s in $I_e$.
Let $C_e$ be the product of the retained $h$'s anchored
within $3w$ of their anchors. Set
\begin{equation}\label{b:bd:meet}
        D_e=C_eP_eC_e,\qquad F_e=\mathbf1_{\{1\}}(D_e)=C_e\wedge P_e .
\end{equation}
The meet projects onto the intersection of the ranges.
Each $D_e$ commutes with every retained $h_i$. If $h_i$
touches a term of $P_e$, it is imposed on both sides by
$C_e$. Otherwise it commutes with both factors. Far terms
commute with $P_e$ and miss every retained check.

\emph{Why the two ends of an arc suffice.}
For $e\ne f$ write $C=C_e C_f$. We claim that each factor
$h_i$ of $C$ satisfies at least one of
\[
            h_i P_e C=P_e C,\qquad h_i P_f C=P_f C .
\]
For the first identity there is nothing to check if $P_e$
misses $h_i$. If they touch and $I_e$ contains all the
projected points of $T_i$, then $P_e$ imposes the transitional
members of $J(i)$. For a deep member $k_j$ every witness
in $I(j)$ is included in $C_e$. Indeed we can go from a
touching term of $P_e$ to $h_i$, then to $k_j$, then to an
$h$ witnessing $k_j$, at cost at most $3w$. Hence $k_j C=C$
and $k_jP_e C=P_e C$ by commutation within the old list.
Equation~\eqref{b:bd:passes} now gives the first identity.
Thus its failure requires an endpoint of $I_e$ inside the
short arc for $T_i$. The two identities cannot both fail,
by the endpoint separation in Figure~\ref{b:bd:fig}.

Assign the factors of $C$ to successful sides and write
$C=H_e H_f$. Then $CP_e H_e=CP_e$ by the adjoint of the
first identity, and $H_f P_f C=P_f C$ by the second.
Since $D_e$ commutes with $C_f$ and conversely, we obtain
\begin{equation}\label{b:bd:endpoints}
        D_eD_f=CP_eCP_fC=CP_eP_fC=D_fD_e .
\end{equation}
This proves commutation of the spectral projections on all
spins. Each support lies in a fixed thickening of a bounded arc.

Every vector passing the $k$'s passes the retained $h$'s
and every meet. Conversely the retained $h$'s imply all
deep $k$'s, every meet implies each $k_j$ in its arc and
the far terms remain. For the local bounds, if $A_e$ indexes
the terms of $P_e$ and $B_e$ those of $C_e$, put
$J_e=A_e\cup\bigcup_{i\in B_e}J(i)$. Then
\[
    \prod_{j\in J_e}k_j\le F_e,\qquad
          1-F_e\le\sum_{j\in J_e}(1-k_j).
\]
The other bounds follow from \eqref{b:bd:passes} or $F_e\le P_e$.
The neighborhoods have bounded overlap. Even on a half-plane
all inequalities are finite local ones.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.80cm,y=.39cm,font=\small]
 \fill[black!6] (0,-2.7) rectangle (11,0);
 \draw[black!65] (0,0)--(11,0);
 \draw[line width=1.3pt,blue!70!black] (.7,.20)--(6.5,.20);
 \draw[line width=1.3pt,teal!80!black] (4.6,.62)--(10.2,.62);
 \foreach \x in {.7,6.5} {\filldraw[fill=blue!14,draw=blue!65!black] (\x-.19,-.32) rectangle (\x+.19,-1.16);}
 \foreach \x in {4.6,10.2} {\filldraw[fill=teal!18,draw=teal!80!black] (\x-.19,-.32) rectangle (\x+.19,-1.16);}
 \node at (5.5,1.46){products of reference checks};
 \node at (5.5,-2.0){retained original checks};
\end{tikzpicture}
\caption{Two arc products overlap. On a passing guard their only possible new failures occur at their four distinct ends. These are locations of failed checks. The spins in a check may be entangled across the line.}
\label{b:bd:fig}
\end{figure}

\subsection{What one exposed ordinary port measures}\label{uc:regular-ports}
We give the physical edge calculation before using the clipped
circuit. Its input is the same ordinary four-leg spin model as in
Lemma~\ref{b:l:range}. On the physical square, pin each missing
half-edge to \(\one\), including both halves at a corner. Each pin
is an exterior leg of every incident retained face. All projections
still commute. The finite disk isometry identifies the common range
with \(\Hom(\one,\one)=\mathbb C\). Add one independent pure pinned
qubit per boundary site. This harmless register retains the full
unitary exterior criterion even when the original bulk spins have
dimension one.

\paragraph{Replacing the interior without changing the exterior.}
Take a finite boundary-touching core and one larger disk surrounding
it, with all checks on the strip between them good. At a corner the
strip turns through both arms. Its two real end intervals have unit
ports, and its two artificial cuts have free words \(I,O\). Separate
the physical collars at both cuts by more than their ranges. Put
\(V^J_c=\Hom_{\F}(c,J)\). The actual disk-to-skein isometry gives
\[
 \mathcal H_{\rm strip}^{\rm good}=\Hom_{\F}(I,O)
      =\bigoplus_c V^O_c\otimes \Hom_{\F}(I,c).
\]
In this display a vector $v:c\to O$ on the left uses the
isometry convention $v^*v'=(v,v')1_c$, and $f:I\to c$ on
the right uses the spherical trace. Composition is unitary
since
\[
        \Tr_I((vf)^*v'f')=(v,v')\Tr_I(f^*f')
\]
in one block and different simple blocks are orthogonal.
The spin identification includes $d_a^{-1/4}$ per exposed
port and a normalized loop for each filled face~\cite[\S4]{BKI}.
The inner and outer collars act by full commuting matrix
algebras on the respective factors.

For precision take nested simple dual arcs ending on the
real edge. Use collars thin compared with their separation.
Apply the interval case of \eqref{eq:physical-seam} with
the core free. A matrix in $\End_\F(O)$ acts on the last
collar by postcomposition and is unchanged on joining at
its first arc. On the opposite collar use precomposition by
$\End_\F(I)$, with the order reversed. The two supports are
disjoint. Each word of free ports contains every simple and
its full multiplicities. These are the interval actions of
\cite[(24)--(27), Prop.~4.4]{BKI}, also computed on a straight
cut in \cite[Lemma~4.5, Def.~4.6, Thm.~4.8]{JNPW}.

\paragraph{From a strip to all compact defects.}
With the core spins left free the second factor is
$W_c=\Hom_\F(I,c)\otimes\mathcal H_{\rm core}$. The factors of
the pinned qubits are understood. For the omission $S$ of
\emph{all} checks touching this core,
\begin{equation}\label{eq:side-algebra}
                         L_S=\bigoplus_c B(W_c).
\end{equation}
To see both inclusions, use the inner interval and core spins
to realize every matrix on $W_c$, independently for each $c$.
A collar representative and its adjoint have this action on
every larger passing disk by the interval seam. Sandwich by
the retained checks touching its support to get an invariant.
No block vanishes in the quotient, since $V^O_c\ne0$ on every
larger arc. Conversely put the outer collar beyond the support
of a local invariant. It commutes with all outer matrices on
that disk, so agrees there with one of the inner matrices.
This disk witnesses equality in the quotient, as in
\eqref{eq:outer-upper}. Every smaller omission is a corner
of one of these algebras, also in a quadrant.

A completion by checks near the core has range
$\bigoplus_c V^O_c\otimes j_c(E_c)$ for isometries
$j_c:E_c\to W_c$. A single port $c$ on the physical boundary,
all other checks restored, occupies one line in $W_c$ by
disk evaluation. Call this change of prescribed label a
\emph{tag}. Between two completions the matrix of $L:E_c\to E'_c$
is $1\otimes j'_c L j_c^*$ in block $c$ and zero elsewhere.
Thus the operation fixes the entire outer factor.

For example let $\tau_c$ be a unit tag vector and let
$\xi_{ci}$ be an orthonormal basis of $W_c$. On the passing
strip the Kraus matrices
\[
      K_{ci}=1_{V^O_c}\otimes|\tau_c\rangle\langle\xi_{ci}|,
        \qquad \sum_{c,i}K_{ci}^*K_{ci}=1
\]
complete any core to one tag. Extend by zero off the strip
space and add its complementary projection as one more Kraus
matrix. The inner action misses the outer cut and the strip
projection commutes with checks crossing it. Every exterior
test already passing stays good, even with an entangled
reference. For a fixed $c$ the exchange between tag lines at
two different locations extends to a local unitary.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[scale=.78,>=Latex,font=\small]
\begin{scope}
\fill[ink!5] (0,0) rectangle (7,4.5);
\fill[sea!13] (.56,0)--(.56,3.65)--(6.44,3.65)--(6.44,0)--(5.36,0)--(5.36,2.57)--(1.64,2.57)--(1.64,0)--cycle;
\draw[thick,sea] (.56,0)--(.56,3.65)--(6.44,3.65)--(6.44,0);
\draw[thick,rust] (1.64,0)--(1.64,2.57)--(5.36,2.57)--(5.36,0);
\draw[thick] (0,0)--(7,0);
\fill[rust] (3.5,0) circle (.10);
\node[below] at (3.5,-.02){physical port $c$};
\node at (3.5,1.07){raw core};
\node[sea] at (3.5,3.12){passing strip};
\node[sea] at (3.5,4.08){outer word $O$};
\node[rust] at (3.5,2.10){inner word $I$};
\end{scope}
\begin{scope}[xshift=8cm]
\fill[ink!5] (0,0) rectangle (7,4.5);
\draw[thick] (0,0)--(7,0);
\draw[thick,->,sea] (.54,3.58)--(5.98,3.58);
\draw[thick,->,rust] (.54,1.85)--(3.35,1.85);
\draw[sea,thick,densely dashed] (6.05,3.58)--(6.05,0);
\draw[rust,thick,densely dashed] (3.42,1.85)--(3.42,0);
\fill[sea] (6.05,3.58) circle (.10);
\fill[rust] (3.42,1.85) circle (.10);
\node[sea] at (3.1,4.02){$X$ farther along};
\node[rust] at (1.9,2.30){$Y$};
\draw[rust,->] (3.42,.85)--(3.42,.15);
\draw[sea,->] (6.05,.85)--(6.05,.15);
\node[below] at (3.42,0){$\For(\bar Y)$};
\node[below] at (6.05,0){$\For(\bar X)$};
\end{scope}
\end{tikzpicture}
\caption{At left a replacement of the core acts on the inner
multiplicity and fixes the entire outer factor. At right the deeper
charge travels farther. The two contacts can be read on disjoint
disks. Their order along the boundary is reversed before bending.}
\label{fig:portpair}
\end{figure}

\paragraph{Cyclic and full restrictions.}\label{lp:full-corners}
A calculation of cyclic marginals must still give the full
unitary exterior criterion. In a cyclic representation of
complementary spin algebras $B,C$ let $D=\pi(B)''$ and let
$e$ project onto $\overline{\pi(B)\Omega}$. Restriction to
$e\HH$ is a faithful normal isomorphism onto the cyclic weak
algebra. Indeed $e\in D'$ and $\pi(C)e\HH$ spans densely, so
$xe=0$ for $x\in D$ implies $x=0$. Thus identical cyclic
marginals identify the weak algebras over $B$ normally.

For the full Hilbert spaces we use an extra fact. If $D'$
contains a unital copy of $B(\ell^2)$, the full restriction
is unitarily equivalent to countably many copies of its
cyclic part. For one embedding it suffices that $D'e\HH$
span densely. Choose countably many contractions $c_j\in D'$
with the $c_j e\HH$ still spanning densely. Then
\[
            h\longmapsto (2^{-j}e c_j^* h)_{j\ge1}
\]
is an injective intertwiner. Its polar part embeds the full
space into the amplified cyclic space. For the reverse
embedding use isometries of $B(\ell^2)$ with disjoint ranges
on the cyclic copies. These isometric
intertwiners yield a unitary one. Indeed for embeddings $a:H\to K$,
$b:K\to H$, take the orthogonal sum of $(ba)^j(H\ominus bK)$,
$j\ge0$. Use $a$ there and $b^*$ on its complement. This proves
the full comparison without an assumption on the type of $D$.

\paragraph{All selected representations on the two real arms.}
Use every straight wedge based on the edge, with either tangential
orientation and inward opening between zero and \(\pi\). At a real
corner use both arms, every translated sufficiently narrow outward
wedge and its enlargements. Restriction is tested on the entire
complement with all its physical spins. The unique state with one
tag \(c\) defines a pure representation \(\pi_c\). Indeed on any disk with
free outer arc its marked good space is \(V^O_c\), so a compact
observable inside compresses to a scalar by the outer matrix action.
A distant dual tag closes the disk with a nonzero cup. Enlarging the
disk preserves all these scalars, and states in a convex decomposition
must obey every good check. This proves existence, uniqueness and
purity. A one-tag completion in the same representation has a
one-dimensional grounded subspace by cyclicity and irreducibility.

First put a vector of the given tag far inside a thinner
wedge on the prescribed arm. For each fixed exterior test
move this tag farther along the arm by the above unitaries,
using only disks inside the wedge. Translate a single short
move after leaving any corner. The exterior expectation
does not change. The test now fits well inside a disk with
neutral physical ports that misses the final tag. At the
corner its physical interval may turn once. Compression is
therefore the vacuum scalar by the outer matrix action. This
proves equality of the two exterior vector states.

The pinned qubits inside the wedge give a copy of
$B(\ell^2)$ in each exterior commutant. Indeed the finite
changes of their product vector span the incomplete tensor
factor. The \hyperref[lp:full-corners]{two embeddings} thus
upgrade the cyclic equivalence to a unitary on the whole
exterior. To distinguish $c$ from $d\ne c$, take the central
$c$-projection on semicircular strips escaping to infinity.
It acts eventually as $\delta_{ca}$ on every fixed local
seed in $\pi_a$, by the strip decomposition. Its strong
limits are therefore $1$ in $\pi_c$ and $0$ in $\pi_d$.
This rules out any nonzero intertwiner.

For arbitrary selected representations the two exteriors of
widely separated narrow wedges again give a dense union of
finite-defect spaces, by the two tail projections of
Section~\ref{s:charges}. In \eqref{eq:side-algebra} a tag
line is a minimal reference in its block, and the real tag
moves identify such references on nested disks. Thus
\eqref{eq:reference} and \eqref{eq:cyclic-columns} give precisely
\[
             \bigoplus_c\pi_c\otimes 1_{K_c},
       \qquad K_c=\text{the fully passing space with tag }c
                   \text{ at its reference position}.
\]
Indeed the rectangular matrices out of that line span every
$W_c$. This gives all bounded arrows, the matrices on like
multiplicities. Conversely the spare isometries in each omitted
wedge realize the full exterior equivalence for any nonzero
separable sum. The conjugate bound of
Section~\ref{ss:returnedbraid} applies once we construct the
edge tensor.

\paragraph{Localization at a straight edge.}
In the upper half-plane take either wedge $C$ with inclined
ray at angle $\theta$ to the edge. Both inclusions of
\eqref{eq:enlarged-duality} hold, moving the apex along
the edge by $s/\sin\theta$ for the second.

Indeed let the lattice rows of $B$ be right rays
$x\ge f(y)$, $y\ge0$. Any finite list of contacts in $B$
fits in a core
\[
        0\le y\le m,\qquad f(y)\le x\le M
\]
by taking $m$ sufficiently large and $M$ beyond all the
thresholds and contacts. Its cut is a simple staircase with
two ends on the edge. The rows share a right endpoint, so
there is no hole and no face with alternating inside and
outside corners. Enlarge by a fixed number of steps in the
sup metric within the sample. The result has the same row
form. Thus we have nested simple cuts with any required
fixed separation. By \eqref{eq:side-algebra} and the interval
seam, the full matrices for omission of all checks touching
the core are realized in this enlargement. Use the free core
and the inner strip matrices, allowing one more range for the
touching retained checks. Left rays work identically.

Consequently for $X\in\mathcal R(B^c)'$ each finite-defect
truncation of $X\Omega$ can be made in $N_k(B)$ for a fixed
$k$. Take one contact in $B$ per possible failed check and
use the vacuum column of the resulting core matrix. Apply
this to $C$ and $E=N_{5k}(C)^c$, in the sample. Their rows
are opposite rays since horizontal shifts towards the interior
preserve the wedge inclusion and its thickening. As in
Proposition~\ref{pr:spread}, check insertion gives product
expectations on the separated neighborhoods since there is
one passing line. The product isometry and double commutant
argument give $\mathcal R(C^c)'\subseteq\mathcal R(E^c)$,
uniformly in the opening. Thus bounded arrows between
localizations in a common right wedge lie in an enlarged
right wedge algebra. A disjoint left wedge gives normal
extensions for composition on the directed right wedges
as in Sections~\ref{ss:scan}--\ref{ss:returnedbraid}.

\subsection{The incident bulk as a central functor}\label{edge:action}
For a finite word of physical ports $B$ the completely passing
multiplicity in $\pi_a$ is $\Hom_\F(B,a)$. In fact the disk with
free outer arc has space $\Hom_\F(B,O)$. A remote strip selects
precisely its $a$-summand in $\pi_a$. The rectangular rows to and
from the single grounded $a$-line identify every multiplicity there,
since both products are the corresponding matrix units. This
argument applies with additional interior marks.

Orient the bottom side to the right. Put a bulk primitive
$p_z$ in the disk. In \cite[(32)]{BKI} an outer label $u$
occurs with multiplicity $\Hom_{Z(\F)}(u^\vee,z)$, so the
extra input of the physical interval is $\For(\bar z)$.
For a packet $Z=z_1\cdots z_m$ use all the columns of one
tree. The extra inputs now occur in reverse order,
$\For(\bar Z)=\For(\bar z_m\cdots\bar z_1)$, giving
\begin{equation}\label{eq:porttag}
                \Hom_\F(B\otimes\For(\bar Z),a).
\end{equation}
This is complex linear in the state. The simple $z$ names the
\emph{moving} marker in Section~\ref{ss:scan}. Its stationary
partner in the plane is already $\bar z$.

\paragraph{The metric on contacts.}
For this calculation put the trace convention on the
\emph{outer} factor. Take a trace-unit $v:a\to O$, so
$v^*v=1_a/d_a$, and trace-unit vectors $w_i$ in the chosen
inner tube rows. For $f$ in \eqref{eq:porttag} and a complete
resolution by isometries $u:t\to Z$ set
\[
  l_u=\For((u^\vee)^*):\For(\bar t)\to\For(\bar Z),\qquad
                      f_u=f(1_B\otimes l_u).
\]
Here $\vee$ is the linear rigid dual. The disk vector in
\eqref{eq:two-rims}, up to ordering its Hilbert factors, is
\begin{equation}\label{eq:disk-scale}
 \sum_{t,u}\frac{u}{\sqrt{d_t}}\otimes
             \operatorname{bend}(v f_u)\otimes\bigotimes_i w_i .
\end{equation}
Bending the interval $B$ to the outer word preserves the
unnormalized spherical inner product. The first factors are
orthonormal and $\sum_u l_u l_u^*=1$. Thus the squared norm is
\[
   \sum_{t,u}\Tr\big(f_u^* v^*v f_u\big)
     =\frac1{d_a}\sum_{t,u}\Tr(f_u^*f_u)
     =\frac1{d_a}\Tr(f^*f).
\]
Relative to the strip formula the scalar $d_a$ has just
passed from the inner to the outer factor. The reference tag
$1_a$ has norm one, and at $B=a=\one$ the vacuum contact has
its spherical inner product. For $B=c$ simple let $\widetilde f$
be the bend of $f$ with source $c$. If the target Hom space
uses the isometry convention, then
$\|\widetilde f\|_{\rm iso}^2=\Tr(f^*f)/d_c$. The unitary
identification is therefore $f\mapsto\sqrt{d_c/d_a}\,\widetilde f$.

\paragraph{Deep transport on a half-plane.}
Every state with one boundary tag agrees with the ordinary bulk
vacuum on all spins at sufficient fixed depth. Any finite set of
such sites fits in a square with the same lower margin, so this
is the scalar disk test of Lemma~\ref{b:l:range}. In a quadrant
keep both lower margins. By the cyclic restriction argument
all deep weak algebras thus have their same normal realization,
including their operators obtained as bounded strong-$*$
limits. Normal isomorphisms preserve such limits on bounded
sets, as is seen by testing the two squares of the difference
against normal positive functionals.

Run the actual scans of Section~\ref{ss:scan} to the right
on a track at sufficient fixed depth. Write
$R_Z\pi_a=\pi_a\circ\rho_Z$ for the action. On deep spins
this notation uses the normal identification just proved.
The scan fixes all spins outside its track. In particular
on a local matrix the formula is just the stabilized prefix
conjugation in $\pi_a$. The old arrows and displacements
are realized on deep tracks.
For any finite calculation take the depth larger than its finite
widths. Different depths compare by the deep transverse moves.
To compare right and left tracks go through an inward one.
Consecutive tracks fit in a translated quadrant whose spread
enlargement still lies in the deep half-plane. By
Proposition~\ref{pr:spread} each comparing unitary belongs to
that deep algebra. Its normal identification above intertwines
the restrictions of the scans there, and the unused spins
commute with it. Thus these representations can be moved into
any prescribed wedge by first choosing a track in it, using
intermediate quadrants or narrower cones with the same margin.
They are selected since the one-tag representation was selected.
On every right wedge weak
algebra the opposite localization gives a normal extension.
The extensions agree on inclusions. On the directed union of
right wedges of opening less than $\pi$, each scan sends
the weak algebra of every wedge containing all its gates into
itself, by the prefix formula and normality. For arbitrary
localizations we use the enlarged wedge as above. This gives the physical
tensor of the localized words by composition, with the arrow
formula of Section~\ref{ss:returnedbraid}. In particular the
deep tensorators, cups and shifts retain all their equations.

\paragraph{Reading the whole contact space.}
Evaluation on the cyclic tag vector identifies
$\Hom(\pi_c,R_Z\pi_a)$ with the entire space of grounded
$c$-vectors in $R_Z\pi_a$. Indeed each unit vector there has
the unique tag state and hence defines an isometric
intertwiner by cyclicity.

With the tip still at level $n$ write $K_n(c;Z)$ for the
space with the $c$-tag and the moving markers, all other
checks passing. Its coordinates are \eqref{eq:porttag} for
$B=c$. The hops identify the whole space with $K_{n+1}(c;Z)$
at the next clear level. As in \eqref{eq:retnew} the returned
spaces $V_{Z,n}^*K_n(c;Z)$ are stationary and closed. On a
local seed at the $a$-tag there are only finitely many
possible syndromes beyond the last disturbed ball. A fresh
step imposes the moving markers on all lanes. Testing the
stationary $c$-checks now removes exactly the remaining
failures. This computes the grounded projection on a dense
set, so the stationary space exhausts its range. Consequently
\begin{equation}\label{eq:incident}
 \Hom(\pi_c,R_Z\pi_a)
 \simeq \Hom_\F(c\otimes\For(\bar Z),a)
 \simeq \Hom_\F(c,a\otimes\For Z).
\end{equation}
The second map inserts the cup
$\one\to\For(\bar Z)\For Z$ on the right, with the metric
factor just computed if we use isometry bases. For $a=\one$
every simple $c$ occurs since the $i=\one$ term of
$\For I(c)=\bigoplus_i ic\bar i$ contains $c$.

\paragraph{Products on the physical Hilbert space.}
For the remainder of this section write $FZ=R_Z\pi_\one$
for the physical edge object. On vacuum contacts we have
the unitary
\[
 \theta_Z:\Hom(\pi_\one,FZ)\longrightarrow
                   \Hom_\F(\one,\For Z)
\]
from \eqref{eq:incident}. A bulk coupon $f:Z\to W$ acts
before bending by precomposition with the linear rigid
dual of $\For f$, by the full columns of
Lemma~\ref{b:l:range}. This makes $\theta$ natural since
bending moves that dual to postcomposition by $\For f$.
For $f=i\,1_Z$ both operations multiply a ket by $i$.

A vacuum contact is represented at a distant tip by a bounded
physical matrix $L_n$ joining its port to the boundary in a
translated disk. Use the rectangular rows of the strip to
insert its ket from the vacuum row. The norm is fixed by the
finite disk. Use the same anchored tree at each translate,
with the identity coupon for continuation. Thus $V_n^* L_n$
takes the vacuum to the returned ket. On a local seed it
eventually gives the corresponding arrow, by \eqref{eq:retarrow}.
Its bounded strong limit belongs to the right wedge containing
the track and final disks. The contact matrices may act as the
identity on the independent qubits.

For contacts $s,t$ put $X$ on a deeper track than $Y$, the
rotation of left and right in Section~\ref{ss:returnedbraid}.
Their tensor on the unit is the product of the two arrows.
On the vacuum put $X$ farther along by a fixed amount larger
than the contact diameters. Its contact misses the whole
$Y$ prefix, and the $Y$ contact misses the $X$ track. The
product returns the disjoint disks of Figure~\ref{fig:portpair}
with an identity continuation between them. The incoming cut
reads $\bar Y,\bar X$ in that order. Bending them by the
two nested cups gives, in coherent word coordinates,
\[
       \theta_{XY}(s\otimes t)=\theta_X(s)\otimes\theta_Y(t).
\]
For the normalization take columns $u:t'\to X$, $v:s'\to Y$
as in \eqref{eq:disk-scale}. Formula~\eqref{eq:sew-columns}
gives the unit columns for $(u\otimes v)\lambda:r\to XY$.
These are a complete resolution. The outer contractions on
$\bar s^{\prime}\bar t^{\prime}$ precompose by $\For((\lambda^\vee)^*)$,
precisely the coefficient of the two ordered kets in
\eqref{eq:disk-scale}. The contacts fix their entire outer
arc factors. Thus the physical seam factors cancel on each
label, including when the joining projections are imposed.
Vacant edge holes can be kept on both sides by the
calculation in Section~\ref{ss:mark}. This
proves ordered multiplicativity with the empty diagram for
the unit.

\paragraph{The crossing and all word arrows.}
The vacuum contact data also determine all other arrows.
For $s:FX\to FY$ bend the source by the old cup,
\[
       b_F(s)=(s\otimes1_{F\bar X})F(\bar R_X)
                         \in\Hom(\one,F(Y\bar X)).
\]
Bending back with the old cap realizes the arrow in a common
weak wedge. To tensor such an arrow on the left by a word
we need the physical crossing. Transport $FX$ by
$u:FX\to X'$ into an inward cone disjoint from a wedge for
a second localized word $T$. Then
\[
                      c^F_{X,T}=\widehat T(u^*)u.
\]
Indeed first move $FX$ away, identify $X'T=TX'$ there,
then return by $1_T\otimes u^*$. Here $X'$ fixes the wedge
containing $T$ and its word arrows. The extension $\widehat T$
is normal on a larger wedge containing the comparison.
If another choice in the same inward region is $v u$, the
deep comparison $v$ is fixed by $\widehat T$, so the expression
is unchanged. Overlapping targets compare successive choices.
Moving an arrow of $T$ past $X'$ proves naturality. Successive
displacements give the two half-braiding identities. On two
bulk words this is the positive exchange. Moving the deeper strand
inward is the rotation of moving the left strand to the left
in Section~\ref{ss:returnedbraid}. It leaves the right strand
fixed and restores the same reversed order.

In coherent word coordinates define
\[
        K(s)=b_{\For}^{-1}\theta_{Y\bar X} b_F(s).
\]
This is bijective by the two snakes and sends old coupons
to the forgotten ones. For $r:FW\to FX$ the ket of a
composite is given by an old middle cap,
\[
 b_F(sr)=(1_{FY}\otimes F(R_X^*)\otimes1_{F\bar W})
                         \big(b_F(s)\otimes b_F(r)\big).
\]
Thus naturality and ordered multiplicativity of $\theta$
give $K(sr)=K(s)K(r)$. Inserting the old cup of $W$ between
$Y$ and $\bar X$ similarly gives
$K(s\otimes1)=K(s)\otimes1$.
For an arbitrary $t:FW\to FV$ use the physical crossing
\[
     1_{FX}\otimes t
       =(c^F_{X,FV})^{-1}(t\otimes1_{FX})c^F_{X,FW}.
\]
Both crossings are old coupons, so $K$ respects this operation
as well. This proves the tensor law including its associator,
since all coordinates were compared with the original
tensorators.

The same comparison preserves the dagger. By
\eqref{eq:disk-scale} and spherical bending, $\theta$ is
unitary on vacuum contacts. For $s:FX\to FY$, $r:FW\to FX$
and $q:FW\to FY$,
\[
        \langle b_F(sr),b_F(q)\rangle
              =\langle b_F(r),b_F(s^*q)\rangle .
\]
Transport this equality by $\theta$ and use composition.
At $W=Y$ and $q=1_{FY}$ the two inner products become
\[
  \langle b_{\For}(K(r)),b_{\For}(K(s)^*)\rangle
       =\langle b_{\For}(K(r)),b_{\For}(K(s^*))\rangle .
\]
Varying $r$ gives $K(s)^*=K(s^*)$ by bijectivity of the
bent coordinates. Thus $K$ is unitary on word objects.

The weak algebra $D$ of a straight wedge is a factor. Its center
commutes with all spins, so this follows from purity.
For any nonzero word projection $p\in D$, the span $D p\HH$
is dense since its closure reduces both $D$ and $D'$.
The same column of contractions, now in $D$ and with $e=p$,
embeds $\HH$ in countably many copies of $p\HH$ over $D'$.
The independent qubits along the boundary ray supply isometries
with orthogonal ranges commuting with $p$. Indeed $p$ is a word
arrow. Both the scans and the contact representatives act trivially
on that tensor factor, so the bent-arrow formula does too.
Thus we can embed the copies in $p\HH$ over the commutant
of a wedge containing the ray and the word arrows. With the reverse inclusion, the
two-embedding argument gives an isometry onto $p\HH$
in the wider wedge itself. Sums and splits therefore give all selected finite
multiplicities on the actual spins, and the conjugate bound in
Section~\ref{ss:returnedbraid} excludes the infinite ones.
By dominance on both sides $K$ extends to a unitary tensor
equivalence with $\F$. Naturality on summand arrows extends
the same central comparison to all objects.

\subsection{The two actions at an actual corner}\label{ss:corner}
Keep the edge oriented with the sample on its left.
For the lower left corner the outgoing arm points east.
On the incoming arm we move outwards to the north. We will
identify the two actions by a physical turn of a whole packet.
The order of two nested turns explains why the incoming
composition reverses.

Choose two disjoint narrow wedges going out along the arms,
starting away from the corner. Use the ordinary edge words
just constructed in the outgoing wedge. In the other one
use the bulk scans going out along that arm. The starts may
always be taken sufficiently far out for the specified depths
and widths. All the old displacements and contacts on one arm
can be kept in its wedge. In particular a word arrow is there,
by bending it to a contact and bending back.

We spell out the representation of these operations. Write $o$
for the corner vacuum. Every tag representation of the quadrant
is normal on each such wedge in the coordinates of its straight
side. Put its tag at the corner. A finite test in the wedge fits
in a neutral rectangle based on that side, missing the corner
and the tag, with room for the outer arc matrices. Its expectation
is the same as on the straight side. Now use the cyclic restriction
argument and take sums. Old scans act by precomposition on
these representations. An arrow in an arm acts by this normal
identification, and a corner intertwiner continues to intertwine
after precomposition. These rules respect products. Indeed the
scan maps its own wedge algebra into itself by the prefix formula,
fixes the other one and is normal on both. Thus the two actions
commute, including their arrows. They give selected objects.
On local seeds in any $\pi_c$ the proof of \eqref{eq:retnew}
applies along that arm, giving dense finite defects. The disk
calculation gives finite multiplicity. For example with $X$
on the incoming and $Y$ on the outgoing arm the initial
multiplicity at tag $d$ is
\[
 \Hom_\F(\For(\bar X)\otimes d\otimes\For(\bar Y),c)
       \simeq\Hom_\F(d,\For X\otimes c\otimes\For Y).
\]
The two extra arguments are at opposite ends of the
physical interval by \eqref{eq:two-rims} and
\eqref{eq:disk-scale}. Bending the left one to the left
of $c$ and the right one to its right gives the displayed
order. The arm isometries extend the calculation to sums
and summands.

\paragraph{Changing arms.}
First do the same construction on a straight edge, with the
two tracks pointing east and west. Write $R_X,L_X$ for the
outgoing and incoming scans of an old word and $V^R,V^L$
for their prefixes. Place the moving ends at distance $n$
along the arms. Join them by actual hops $b_n$ round the
other sides of a large rectangle, inside the sample. Use the
same construction in the quadrant with a right and a top
segment (Figure~\ref{fig:real-turn}). For a packet take
nested turns, the first letter on the innermost turn.
At each end use the specified physical rim vector and the
tree approaching the packet from behind. Use the identity
insertion along the connecting strip with precisely these
end frames. Equivalently, compose the hops following the
strip, adjusting an end phase if its attachment has turned
about the rim \cite[Lemma~3.7]{BKI}. This prescription on a
letter is the same in every word by the inclusion formula.

To check the order put successive turns at sup radii $n+h_i$
about a common point on the edge or at the corner. The fixed
$h_i$ increase by more than the clearances. Let $d_i^R$ and
$d_i^L$ denote the respective transverse depths at the two
ends, decreasing on the outgoing arm and increasing on the
incoming arm. The tip angles measured from the outgoing arm are
\[
     \arctan\frac{d_i^R}{n+h_i},\qquad
     \phi-\arctan\frac{d_i^L}{n+h_i},
        \qquad
     \phi=\begin{cases}
       \pi&\text{on the straight edge},\\
       \pi/2&\text{at the corner}.
     \end{cases}
\]
Both lists are strictly decreasing for large $n$. The offsets
affect the angles at order $n^{-2}$ while the depth gaps
contribute at order $n^{-1}$. Interpolate the angles in this
order on the respective rectangles. The radial gaps keep the
paths clear. Equivalently, move one tip at a time on the
disjoint segments. Thus the trees with spokes to the tips
continue without exchange. Varying the offsets gives the same
comparison using axial hops at the ends.

The limit
\[
       U_X=\lim_n (V^L_{X,n})^* b_n V^R_{X,n}
\]
is a unitary from $o R_X$ to $o L_X$, where $o$ denotes the
vacuum of the respective region. Indeed on any stationary
finite reference, the region between successive turns is
clear once $n$ is large. The two routes are equal there by
plaquette deformation and ordered motion, for the adjoints
as well. Equation~\eqref{eq:retarrow} gives the strong-$*$
limit. Turns for packets can be compared after widening, by
the same displacements as on the plane.

This comparison carries the old coupons to the same coupons.
For two words its tensor law, suppressing the ordered position
identifications, is
\begin{equation}\label{eq:turn-product}
                 U_{XY}= U_Y U_X:
              o R_X R_Y\longrightarrow o L_Y L_X.
\end{equation}
Put $X$ deeper on the outgoing side and shallower on the
incoming side. Put the $Y$ turn farther out by more than
the buffers. Suppressing the offsets and $n$, the product
of the two approximants becomes
\begin{align*}
   &(V_Y^L)^* b_Y V_Y^R (V_X^L)^* b_X V_X^R\\
   &\qquad=(V_Y^L)^* (V_X^L)^* b_Y b_X V_Y^R V_X^R .
\end{align*}
Indeed $V_Y^R$ misses the incoming $X$ prefix and the $X$
turn, and $b_Y$ misses the incoming $X$ prefix. The supports of
$(V_Y^L)^*$ and $b_X$ can intersect. We keep $(V_Y^L)^*$
on the left so that it acts \emph{after} the $X$ turn,
as in Figure~\ref{fig:real-turn}.
The result is exactly the packet turn. Taking the bounded
strong limits proves \eqref{eq:turn-product}. Three nested
turns give the same law with either bracketing.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.81cm,y=.67cm,>=Stealth,thick,font=\small]
\begin{scope}
\fill[sea!5] (-3.47,0) rectangle (3.47,3.5);
\draw[ink](-3.47,0)--(3.47,0);
\foreach \c/\x/\y/\h/\d in {sea/2.25/.93/2.37/.38,rust/2.92/.38/3.06/.93}{
 \draw[\c,->] (.6,\y)--(\x,\y)--(\x,\h)--(0,\h);
 \draw[\c] (0,\h)--(-\x,\h)--(-\x,\d);
 \draw[\c,->,dashed,preaction={draw=sea!5,solid,-,line width=3.2pt}] (-\x,\d)--(-.6,\d);}
\node[sea] at (1.32,1.43){$X$};
\node[rust] at (-3.21,1.72){$Y$};
\node at (0,-.49){straight comparison};
\end{scope}
\begin{scope}[shift={(5.05,0)}]
\fill[sea!5] (0,0) rectangle (4.76,3.5);
\draw[ink](0,3.5)--(0,0)--(4.76,0);
\draw[sea](1.88,.93)--(3.54,.93)--(3.54,2.38)--(0.55,2.38);
\draw[rust](1.88,.38)--(4.12,.38)--(4.12,3.06)--(1.15,3.06);
\draw[sea,->,dashed](.55,2.38)--(.55,1.35);
\draw[rust,->,dashed,preaction={draw=sea!5,solid,-,line width=3.2pt}](1.15,3.06)--(1.15,1.35);
\node[sea] at (2.65,1.45){$X$};
\node[rust] at (4.44,1.72){$Y$};
\node at (2.36,-.49){corner comparison};
\end{scope}
\end{tikzpicture}
\caption{Follow the outgoing prefixes, turn on the cleared
outer segments, then undo the incoming prefixes (dashed).
The outer return runs last where it crosses the inner turn.}\label{fig:real-turn}
\end{figure}

\paragraph{Why the turns compare every arrow.}
On the straight edge transport $s:R_X\to R_Y$ to
$j(s)=U_YsU_X^*$. This intertwines the two incoming
localizations and hence lies in a slightly wider incoming
wedge by the left wedge inclusion. Allow that margin when
choosing the starts. To see the reversed tensor order, let
$s:R_X\to R_{X'}$ and $t:R_Y\to R_{Y'}$. Then
\[
 \begin{aligned}
   j(1_X\otimes t)&=U_{Y'}\big(U_X\widehat R_X(t)U_X^*\big)U_Y^*
                                             =j(t),\\
   j(s\otimes1_Y)&=U_Y j(s) U_Y^*
                                             =\widehat L_Y(j(s)).
 \end{aligned}
\]
The first equality on the right uses that $L_X$ fixes the
outgoing wedge. The second uses that $R_Y$ fixes the
incoming wedge. Both intertwining equations extend from
wedge spins by normality. Thus $j(s\otimes t)$ in the
incoming coordinates is $j(t)\otimes j(s)$.

The quadrant turn intertwines these same two realizations.
For a vacuum contact $s$ use its finite representative
$L_n$ on the outgoing side. Acting by the turn replaces
$V_{X,n}^{R*}L_n\Omega$ by $V_{X,n}^{L*} b_n L_n\Omega$.
In one disk containing the turn the latter contact has
exactly the original ket on the incoming side. In fact
\eqref{eq:sew-columns} extends the contact with the outer
arc unchanged, the identity hops carry every column $u$
of \eqref{eq:disk-scale} in order, and the interval between
the two contact locations has only unit physical labels.
The same computation applies to the straight turn. Thus
$j(s)$ for these contacts is represented by the very same
incoming contact on both geometries. Since a general arrow
is recovered from such a contact using old cups and caps,
\eqref{eq:turn-product} gives the assertion for every $s$.

Finally the functor $B\mapsto o\triangleleft B$ from the
outgoing side to the corner is fully faithful. On arrows out
of the unit this follows from the identical contact spaces
\eqref{eq:incident}. Bend any other source to the right by
the old duality to reduce to this case. Every simple occurs,
again by \eqref{eq:incident}. The turns identify
$o\triangleleft A$ with $A\triangleright o$, naturally on
every arrow. Applying the commuting right action gives
\[
      A\triangleright(o\triangleleft B)
         \simeq(A\triangleright o)\triangleleft B
         \simeq o\triangleleft(AB).
\]
Equation~\eqref{eq:turn-product} supplies the left associator
and disjointness supplies the mixed one. Passing to the
actual summand arrows gives the regular bimodule with $o$
corresponding to $\one$.

\subsection{The density of an actual free boundary port}\label{uc:weighted-port}
For the charge count in Lemma~\ref{b:l:range} we used the
commutant of a physical outer tube. We can also leave both
boundaries of a finite comparison
annulus free. Surround it on the inside and outside by one more good
annulus, select an occupied central type at the inner end of this
larger region, and retain the matching dual type at its outer end.
Now cut at both seams. At a fixed inner type the
simple through channel has just its identity column.
By \eqref{eq:physical-seam} the two cuts insert independent
pairs, regardless of the state on the remaining endpoints.
Tracing out the two extra layers leaves a fixed density on
the entire comparison annulus, with the squared weights of
\eqref{eq:physical-seam} on each of its rims. Thus any two
such exterior states agree there. This recovers the mixed
boundary law in this case \cite[Def.~4.6, Lemmas~4.9, 4.11]{BKI}.

\paragraph{The regular action on a finite set of measured types.}\label{uc:regular-kernel}
We use the following calculation for the port density.

Let a fusion category \(\mathcal A\) act on a finite nonempty set of
simple types by its multiplicity matrices \(N_a\), with column the
input and row the output. The argument uses only the fusion laws,
\(N_{\bar a}=N_a^{\mathsf T}\), and connectivity of the combined
action. Right actions use the reversed product, with the same formulas.
Write \(d_a=\operatorname{FPdim}(a)\), \(D_{\mathcal A}=\sum_a d_a^2\).
For positive weights \(w_a\) define
\[
 T_w=\sum_a w_aN_a,\qquad \mathsf K=T_d,\qquad
 \Lambda_w=\sum_a w_a d_a.
\]
For any two types a path between them can be traversed in either
direction by duality. Compose its labels and split into simples.
Some \(N_a\) therefore has positive entry on this ordered pair, so
\(T_w\) has strictly positive entries even if no individual \(N_a\)
is irreducible. In the fusion ring the regular element
\(R=\sum_a d_a[a]\) satisfies \([b]R=R[b]=d_bR\) since rigidity moves
\(b\) across each multiplicity and the dimension character evaluates
the resulting tensor product. Thus
\(\mathsf K^2=D_{\mathcal A}\mathsf K\), and \(\mathsf K^{\mathsf T}=\mathsf K\) by duality.
Normalize a column of $\mathsf K$ to a positive unit vector
$v$. Then $N_a v=N_a^{\mathsf T}v=d_a v$ by the same fusion
identity. Conjugate $\mathsf K/D_{\mathcal A}$ by the diagonal
change $f\mapsto(v_i f_i)_i$ to obtain a unital positive
projection on functions. Every row is faithful, so a fixed
function is constant by the averaging argument above
\eqref{b:eq:physical-weighted-trace} (Schwarz here is just
weighted Cauchy--Schwarz). By symmetry this gives
\begin{equation}\label{uc:regular-projection}
 \mathsf K=D_{\mathcal A}vv^{\mathsf T},\qquad
 N_av=N_a^{\mathsf T}v=d_av,\qquad
 \Lambda_w^{-n}T_w^n\longrightarrow vv^{\mathsf T}.
\end{equation}
For the limit take $P=vv^{\mathsf T}$ and
$\epsilon=(D_{\mathcal A}/\Lambda_w)\min_a(w_a/d_a)>0$.
Then $T_w/\Lambda_w\ge\epsilon P$ entrywise. For the
nonnegative remainder $B=T_w/\Lambda_w-\epsilon P$ we have
$Bv=B^{\mathsf T}v=(1-\epsilon)v$. The row sums of
$\operatorname{diag}(v)^{-1}B^{\mathsf T}B\operatorname{diag}(v)$
are $(1-\epsilon)^2$, bounding the spectral radius.
As $B$ commutes with $P$,
\[
   \|\Lambda_w^{-n}T_w^n-P\|_{2\to2}
           =\|B^n(1-P)\|_{2\to2}\le (1-\epsilon)^n .
\]
For the action of $\mathcal A$ on itself,
$v_i=d_i/\sqrt{D_{\mathcal A}}$ by rigidity and normalization.

In the vacuum block retain $n$ free ports. On an actual
seam with more ports one may condition all the extra labels
to be units, a positive-probability event by
\eqref{eq:physical-seam}. This also realizes odd $n$ on the
square array. The rows of $\Hom_\F(\one,\chi^{\otimes n})$
are the simple words $u$ with all their orthonormal fusion
paths to $\one$. Each such row has relative weight
$d_u=\prod_{i\in u}d_i$ by that formula. Thus the measured
density and the normalized trace on this same block are
\[
 \rho_n=\frac{\operatorname{diag}(d_u)}{Z_n(1)},\qquad
 \tau_n=\frac{1}{Z_n(0)}1,\qquad Z_n(t)=\sum_{\rm rows}d_u^t.
\]
Even at two ports there is one row \((i,\bar i)\) for each simple,
with weight \(d_i^2\). Ordinary conjugation fixes the density for
every port count exactly when all \(d_i=1\), that is, precisely for
pointed \(\F\).

For completeness, order the row weights as \(s_1\le\cdots\le s_N\).
The largest half trace distance to a unitary conjugate on this actual
block is
\begin{equation}\label{uc:port-distance}
 \max_U\tfrac12\|\rho_n-U\rho_nU^*\|_1
 =\frac1{2Z_n(1)}\sum_{j=1}^N|s_j-s_{N+1-j}| .
\end{equation}
The variational test for trace distance is a projection onto the
positive spectral subspace of the difference. A rank-\(k\) test
cannot distinguish by more than the sum of the \(k\) largest
probabilities minus the sum of the \(k\) smallest. The greatest
possible value is reached for \(k=\lfloor N/2\rfloor\), and reversing
the actual rows attains it. The sum of matrix units that implements
this reversal extends by the identity on the other blocks and on the
unused part of the native Hilbert space. In Fibonacci theory the two weights are
\(1,\varphi^2\), so this distance is \(1/\sqrt5\) even for the regular
edge.

The number of paths has the following asymptotic consequence.

Ordered paths to the unit give
\(Z_n(t)=(T_{d^t}^{\,n})_{\one,\one}\) for the regular action of
\(\F\) on itself. By \eqref{uc:regular-projection},
\(Z_n(t)/(\sum_i d_i^{t+1})^n\to1/\operatorname{FPdim}(\F)\).
Therefore the fidelity amplitude of the two displayed diagonal
densities is
\[
 \frac{Z_n(1/2)}{\sqrt{Z_n(0)Z_n(1)}}=
 \left(\frac{\sum_i d_i^{3/2}}
 {\sqrt{(\sum_i d_i)(\sum_i d_i^2)}}\right)^n(1+o(1)).
\]
Cauchy--Schwarz makes the base strictly less than one when
$\F$ is nonpointed. Write $p_j,q_j$ for the diagonals of
$\rho_n,\tau_n$. Averaging the row permutations of $\rho_n$
gives $\tau_n$, so by convexity
\[
     1-\max_U\tfrac12\|\rho_n-U\rho_n U^*\|_1
       \le 1-\tfrac12\|\rho_n-\tau_n\|_1
       =\sum_j\min(p_j,q_j)\le\sum_j\sqrt{p_jq_j}.
\]
The last sum is exactly the displayed amplitude. Thus
\eqref{uc:port-distance} tends to one in the nonpointed case.
The matrix count in \eqref{eq:outer-upper} uses only the rim
action and needs no tracial invariance of this density.

One nonabelian example checks the many-port count directly on a finite
group. In \(\F=\operatorname{Rep}(A_4)\) the three linear characters
factor through \(A_4/V_4\). The remaining character is the
four-letter permutation character minus the constant line. For the
weighted character \(\sum_i d_i^t\chi_i\) their sum is
\(3+3^{t+1}\) at the identity, \(3-3^t\) at the three double
transpositions, and zero at the eight three-cycles. Averaging its
\(n\)-th power projects the ordered word onto its invariant rows.
Consequently, for \(n\ge1\),
\[
 Z_n(t)=\frac{(3+3^{t+1})^n+3(3-3^t)^n}{12}.
\]
At two ports the weights are \(1,1,1,9\). The distance from the flat
density is \(1/2\), while the maximum distance to a row conjugate
is \(2/3\). Both are distinct from the fidelity amplitude
\(\sqrt3/2\) between the weighted and flat densities.

\subsection{The finite physical family and its limits}
\label{b:bd:physical}
\paragraph{The local domain of an infinite-volume Hamiltonian.}
To extend a gap inequality from local vectors to the GNS
Hamiltonian, we show that these vectors form a core. For a stationary
state of a finite-range interaction of bounded incidence and
strength, put $\delta a=\sum_Z[h_Z,a]$ on the local algebra.
Invariance gives $\omega(\delta a)=0$. In particular
$a\Omega\mapsto(\delta a)\Omega$ is well defined and symmetric,
since $\langle b\Omega,(\delta a)\Omega\rangle
=\langle(\delta b)\Omega,a\Omega\rangle$.
Every local vector is analytic for this operator. Indeed if a
term has at most $k$ sites and the sum of term norms at a site
is at most $J$, then
\[
 \|\delta^n a\|\le (2J)^n\|a\|
           \prod_{j=0}^{n-1}(|\supp a|+jk).
\]
Each new term of a nonzero nested commutator must meet
the preceding union. After dividing the bound by $n!$ the
ratio of successive majorants tends to $2Jk$. Hence for
the symmetric operator $D$ on local vectors the series
for $\exp(itD)$ converges on a common open interval about
zero, independent of the initial support. Its norm on each
vector is constant by differentiating the absolutely
convergent inner product series and using symmetry.
If $D^*h=\pm i h$, the adjoint of this isometry sends $h$
to $e^{\pm t}h$ by the same series. Taking both signs of time
forces $h=0$. Both ranges $D\pm i$ are therefore dense, proving
essential self-adjointness. A gap inequality on local vectors
passes to the closure. The states used in these applications
minimize each term separately and hence are stationary.

\begin{proof}[Proof of Theorem~\ref{b:bd:regular}]
Let $U$ take the input vacuum to the four-leg $\F$
vacuum, including all pure registers. Choose the sparse
square mesh in the original axes. For a general input use
Section~\ref{b:s:conclude}. If a positively registered periodic
comparison $U_0$ to an ordinary vacuum is supplied, take
its induced $E$ by Section~\ref{lp:strict-sector} and use
Theorem~\ref{th:mark} for that $E$ on this square mesh.
Equivalently postcompose $U_0$ with the comparison $U U_0^{-1}$
between the two ordinary arrays, adding the same spare
factors. It acts as the identity on their center labels
and all their arrows up to unitary tensor isomorphism.
Thus even for a tilted supplied mesh we retain its physical
marking. Periodic matching of registers at bounded offsets
can be implemented using fresh pinned destinations and swaps,
leaving the old registers blank.

For an original disk, complete partly occupied cells by
extra registers in its collar. Inside it choose the first
complete southwest cell beyond a fixed clearance. Make an
ordinary square $D_0$ using the smaller number of complete
cells available along the two axes with that clearance.
The two counts differ by a bounded amount since the mesh has
equal axial pitches. Thus all four margins are uniformly
bounded, at every original placement.

On $D_0$ keep the ordinary tests and pin every missing leg
to the unit, independently on the two legs at a corner.
These are external labels of the remaining face loops.
All tests commute, with common range
$\Hom_\F(\one,\one)=\CC$ by Section~\ref{uc:regular-ports}.
Pin the unused output registers. Include the independent
pure qubit chain on each physical boundary, untouched by
the circuit. In each layer of $U$ keep just the gates
supported in the padded disk. Call the resulting circuit $U_D$.
Conjugating the ordinary checks and pins by $U_D^*$ gives
commuting checks $k$ whose common line is spanned by
\[
        \Psi_D=U_D^*(\phi_{\mathrm{ord},D_0}\otimes|0\rangle_{\rm pad}).
\]
Beyond the causal collar they agree term by term with the
full-plane conjugated parent. Put $h$ equal to the original
checks together with the independent input pins.

The two homogeneous stabilized parents have the same
vacuum, so Lemma~\ref{b:gl:positive} at the identity gives
\eqref{b:bd:passes} in both directions. Inset the square $S$
by a further fixed integer distance to accommodate all these
witnesses. Lemma~\ref{b:bd:splice} changes the interior to $h$
while preserving the entire disk line. Deep input pins are
now disjoint from the splice and occur only as independent
terms. Remove them with their spins. All remaining extra
spins lie in a bounded collar. The commuting penalties have
integral spectrum, and buffered erasure gives the specified
deep marginals.

\paragraph{Taking the eight limits together.}
Choose $t$ in the arc construction divisible by all axial
periods. On a side of length $L'$ use $\lfloor L'/t\rfloor$
intervals of length $t$, adding any remainder to a middle
one. Extend their ends by $\delta$ also through the corners.
Choose a cofinal sequence with $L'$ a multiple of $2t$.
This is possible since the inset is fixed and all large
integer side lengths occur. Keep the remaining finitely many
cell and rounding offsets fixed along a subsequence.

The midpoint of each side is now an integral multiple of
$t$ from either end, so the period and arc positions agree
with both end tangents. The nearest-side tie rule affects
only bounded corner neighborhoods. In any fixed window at
one of the eight marks the gates, guards and spectral
projections therefore eventually agree exactly.

For the states, push a fixed local test through $U_D$.
Enclose its ordinary support in a disk with a free outer
arc, allowing the physical side to turn once. The neutral
scalar test on this disk makes its expectation independent
of the remaining boundary. Thus the marginals also
stabilize and each side is a tangent of both incident corners.
For a local $X$, the finite gap on $X\Psi_D$ now gives
\[
    \omega(X^*[H,X])\ge\omega(X^*X)-|\omega(X)|^2
\]
in the limit, since only a fixed neighborhood contributes
to the commutator. By the local core argument this gives a
ground line and gap at least one in every chart.

Section~\ref{uc:regular-ports} computes the full ordinary
edge and corner representations. The clipped circuit
transports the exterior tests in both directions by
narrowing the wedges and translating their apices along
the relevant arm. It also transports the products and
actions on localized arrows, by normality on the wedge
algebras as in Section~\ref{lp:strict-sector}.

Here is why removing the deep pins preserves even unitary
exterior equivalence. The two exterior tails give dense
finite-defect spaces in each selected representation. This
remains true on either side of the replacement by
Lemma~\ref{b:bd:splice}. Hence each independent family of
pins splits off in its product representation, by the
matrix units between finite strings. On restricting to the
remaining exterior spins we therefore obtain equivalence
after a separable amplification. In both representations
the unremoved qubits in the omitted half-wedge still give
the \hyperref[pr:spare]{spare matrix units}. Their isometries
with ranges summing to one identify each restriction with
its amplification. Conversely an exterior unitary on the
remaining spins tensors with the identity on all pins.
On full representations every intertwiner is tensored with
the same identity by irreducibility of the pin factor.
The localized compositions and comparisons can be tensored
this way as well.

Every charge sufficiently far inside the sample uses the
same full circuit $U$. Hence all four sides use its physical
marking $E$, including the normal Hilbert-space arrows and
oriented exchange. By adjunction the termination spaces are
\begin{equation}\label{b:bd:termination}
 \bdHom_{\bdF}(\bdFor(Ez),\bdOne)
   \ \simeq\ \bdHom_{\bdC}(z,A),\qquad
           A=E^{-1}I_{\bdF}(\bdOne),
\end{equation}
where $I_\F$ is the right adjoint of $\For$. The empty and
ordered contractions determine the unit and product on $A$.
Their adjoints are the preparations.

Here is an explicit verification of the module interpretation
even when $E$ is supplied independently. Set $T=\For E$.
The spaces $\Hom_\F(\one,TX)$ have the isometric product of
two kets. It is braided commutative by naturality of the
central structure against the second ket. The mixed square
commutes by contraction of the first ket and insertion of
the last one. Thus Proposition~\ref{pr:etale} gives the algebra
on their representing object $A$ in \eqref{b:bd:termination}.
Explicitly, if $p:\one\to TA$ represents $1_A$ in the ket
coordinates, the adjunction in these coordinates sends a
map $f:z\to A$ to $p^*T(f)$. The two generator tests are
\[
          p^*T(\eta)=1,\qquad p^*T(m)=p^*\otimes p^* ,
\]
with the tensor maps of $T$ understood. Indeed they are the
adjoints of the empty ket and the product of $p$ with itself.
Thus transposing the counit identifies the \emph{multiplication}
as well as the object. The algebra is Lagrangian since
$d_{I(\one)}=\sum_i d_i^2$ by \eqref{eq:ordinary-induction}
and $T$ is dominant by the same formula. The dimension
argument of Section~\ref{ss:free} gives
$\FPdim\C_\omega=d_A\FPdim\F=d_A^2$.

In the free right-module category the corresponding ket is
\[
     k_u=(u\otimes1_A)m^*:A\to XA,\qquad u:A\to X .
\]
It is right linear by Frobenius, and $u\mapsto k_u$ is
isometric in the normalized trace metric by the product
Gram identity. For surjectivity bend the generator
$\one\to XA$ of a module ket to a map $f^*:\bar X\to A$.
The ket is $B_f^*$ of \eqref{eq:local-adjoint}, with target
$XA$, so $u=J_{\bar X}f$ works. Moreover
\[
       q_{X,Y}(k_u\otimes k_v)m^*
                        =k_{(u\otimes v)m^*}.
\]
Indeed the balanced quotient crosses the middle legs of
the iterated comultiplication, which is braid invariant, and
contracts the last two by $mm^*=1$. The argument of
Section~\ref{edge:action}
using bent arrows now identifies $T$ unitarily with the free
functor. Both are dominant, for $T$ by
\eqref{eq:ordinary-induction}, and their crossings on words
are the same old coupons. This also identifies the regular
corner with its occupied generator, in reversed order on the
incoming arm.
\end{proof}

\section{Interfaces and paths from the bulk comparison}
\subsection{Folding and a transparent interface}
On an aligned interface reflect the lower lattice across
the line and pair the layers, using bounded groups and pure
registers at unequal cells. A wedge on the folded half-plane
corresponds to the union of a wedge on the upper side and
its reflected partner on the lower side. We call this union
a \emph{paired wedge}. Folding identifies the full exterior
spin algebras for these tests and preserves the spectra on
finite sets. By the independent-layer calculation of
Section~\ref{uc:native-product} the folded bulk category is
\[
      \C_+\boxtimes\C_-^{\rm rev},\qquad
            c^{\rm rev}_{x,y}=c_{y,x}^{-1}
\]
on the reflected factor, since the order of exchange reverses.
Apply Theorem~\ref{b:bd:regular} to the product and unfold
its terms. All couplings between the two layers lie in a
fixed collar, so their diameters remain bounded after
unfolding. This gives a commuting gapped interface with
the prescribed deep parents for any compatible pair.

For equivalent bulks there is a direct construction that specifies
transmission. Use a common registration for the periodic circuit
$W$ of Theorem~\ref{b:t:main} from the lower to the upper bulk,
including the product pins. On one homogeneous lower model
apply just the gates of each layer supported in the upper
half-plane. Denote the resulting circuit by $W_+$. Below a fixed
collar the conjugated checks are unchanged. Above it they
coincide with the full conjugate. Install the literal upper
parent farther in, by Lemmas~\ref{b:gl:positive} and
\ref{b:bd:splice} on a straight line. Remove the decoupled
deep pins. This preserves the transported state and the whole
passing space in each representation, with the removed registers
understood in their pure states. The resulting seam has a
unique passing state and GNS gap at least one. Indeed the
homogeneous model had a unique passing state, and the commuting
failure sum dominates the complement of the passing projection
on every finite set.

\paragraph{Transmission of a physical charge.}
Conjugate a path of actual hops and all its coupons by $W_+$.
Below the strip this has no effect and above it the conjugation
is that of $W$. The two local failure bounds of the splice
confine all temporary violations to a bounded neighborhood
of the moving and stationary marks. Thus the charge emerges
as its image under $W$ with the same fusion matrices. No
extra mark remains at the seam. To justify this statement
on the bare spins we must locate the switch to the new
hops before discarding the deep pins.

Use the comparison of Theorem~\ref{th:mark} through a common
ordinary array, with one sparse sublattice for the final
marker changes. In the homogeneous plane
\eqref{eq:column-transport} on each side identifies the bare
marked vectors with all extra pins restored. This also matches
each hop or splitting matrix. To test any total $t$ include a
distant dual in the vacuum column. For example
\[
        v:t\to X\quad\longmapsto\quad
            (1_{\bar t}\otimes v)R_t/\sqrt{d_t}
                           \quad\text{in }\Hom(\one,\bar t X)
\]
embeds the whole isometry multiplicity space. These tests
are faithful on arbitrary superpositions there.

Keep a wide collar in which both banks are still present.
Finish the conjugated passage on a row of the chosen
positions inside this collar but above the replacement
region, far enough for every local comparison with $W$.
At the receiving positions both the marker tests and
the pins thus pass exactly as for the homogeneous $W$.
Indeed the inverse images under $W$ and $W_+$ of tests
in this neighborhood coincide. For the same reason the
difference of the two implementations of a coupon there
has zero squared norm on the arriving vectors, including
with remote spectators. The path may now continue by
bare upper hops. Below the collar it already used bare
lower hops. All switches take place with the pins still
available, so the discarded registers stay in their pure
states throughout.

For the paired-wedge test there are no additional
simple charges confined to this interface. Undo the clipping,
using narrower wedges for the two propagation collars. In
the homogeneous plane the two opposed tangential wedges already
give the two exterior tails of Section~\ref{s:charges}. Hence
all selected representations are sums of the bulk simples.
Each of those simples passes every paired-wedge test since
the omitted region contains a thinner bulk cone. The arrows
are the same Hilbert arrows. One may keep an independent
pinned qubit row along the interface, giving all countable
multiplicities by the spare isometries. As at the straight edge,
the pin factors split off on finite defects, so removing them
cannot introduce new simple sectors.

One can cancel a pair of oppositely oriented copies. Clip $W$
to a strip wider than twice the gate and splicing margins,
making both replacements well inside this strip. The two rims
then have exactly the two separate local constructions and the
state is obtained by this one strip circuit from the homogeneous
state. Its inverse removes the pair, returning the full passing
constraints up to the same two-way local implications. This
gives a physical inverse with product stabilization for a
fixed-width intermediate layer.

\subsection{A path with the complete passing band}
For the same two bulk models there is a periodic, uniformly
finite-range, piecewise smooth path after stabilization in the
common coordinates. It has a gap at least one on all sufficiently
large compatible tori of the final period and in the specified
plane representations. First conjugate the lower interaction one
layer at a time, interpolating each gate by a self-adjoint logarithm
of norm at most $\pi$. Each intermediate parent is commuting with
its entire passing space carried unitarily. Next take the convex
interpolation of the final conjugate $H'$ and the upper
parent $H_+$. For their common stabilized ground projector
$P$ on such a torus,
\[
   H(s)=(1-s)H'+sH_+\ge (1-s)(1-P)+s(1-P)=1-P,\qquad
   H(s)P=0 .
\]
This only uses commutation within each parent.

In the plane use the conjugated vacuum on the first segment and
the common vacuum on the last. For each commuting endpoint the
union of finite-defect spaces is dense. The decreasing products of
passing projections tend to the ground line, by uniqueness and
purity. For every local $a$ the ground-state inequality therefore is
\[
       \omega(a^*[H,a])\ge
       \omega(a^*a)-|\omega(a)|^2.
\]
At fixed state this is linear in the interaction and hence
passes to the convex segment. The core argument of
Section~\ref{b:bd:physical} gives the assertion for the
GNS generators. On each finite torus spectral transport
follows the full projectors \cite[Prop.~2.4]{BMNS}, applied
piecewise. The limiting state is fixed without choosing a
basis in this band. Along the first segment each local matrix
pulls back to one fixed enlargement, so all transported code
states have the prescribed conjugated marginals for large
$L$. On the last segment the passing space itself is constant.

\section{A stability test on the original sizes}\label{uc:original-band-width}
The exact classification compares complete ground spaces. A
perturbation need not preserve an exact degeneracy. We give the
finite-volume estimate appropriate to these quantifiers. The
argument uses the spectral flow of \cite{BMNS} and the relative
bound strategy of \cite{BHM,bhShort,MZstable,NSYstable}. Exact
square erasure allows a direct comparison of ordered eigenvalues
in the original energy units, including on tori which do not
descend from the normalizing period.

\filbreak
\begin{proposition}\label{pr:bands}
Write $H_0=\sum_i(1-P_i)$ on a sufficiently large originally
compatible torus. Let $H_t=H_0+t V$ for $0\le t\le1$, with
$V=\sum_{x,r}V_{x,r}$ a sum of self-adjoint matrices in periodic
squares of side $r$ anchored at $x$ and
$\|V_{x,r}\|\le J e^{-\mu r}$, $\mu>0$ fixed. There is one
aggregate per anchor and positive length. A square wrapping
around both directions may include the whole torus.
Put
$\ell(u)=u/\log^2(e^2+u)$. There are uniform $J_0,C,\kappa>0$
such that for $J\le J_0$ the lowest $\rank P_L$ levels form an
isolated band with gap at least $1/2$ above it. If $b(t)$ is
its midpoint and $\lambda_j$ denotes ordered eigenvalues counted
with multiplicities, then
\begin{equation}\label{eq:allbands}
 \left|\lambda_j(H_t)-b(t)-\lambda_j(H_0)\right|
       \le CJt\,\lambda_j(H_0)+CJt\,e^{-\kappa\ell(L)} .
\end{equation}
For each fixed $m$, the first $m$ distinct occupied energies
give separate clusters of unchanged ranks for sufficiently
small $J$ depending on $m$. On a one-dimensional Hilbert space
there is just one cluster and the gap to an empty complement
is infinite.
\end{proposition}

\begin{proof}
On a one-dimensional space the left side of
\eqref{eq:allbands} vanishes. Otherwise $P_L\ne1$ by
\eqref{eq:tqo1} applied at a nonscalar site.

\emph{Transporting the band.}
Work on an interval starting at zero on which the external
gap stays at least $1/2$. The constants below depend on the
microscopic bounds and $\mu$, uniformly in the side, the
placement and $0\le t\le1$ in this interval. We take $J\le1$.
Put $P=P_L$ and let $P_t$ be the continued band projection.
Use a real even nonnegative filter $w$ of integral one and
Fourier support in $[-1/4,1/4]$, as in
\cite[Lemma~2.3]{BMNS}. Its tails are bounded by
$Ce^{-c\ell(|u|)}$, also with any fixed polynomial weight
after decreasing $c$. For instance normalize
$\prod_{k\ge1}(\sin(a_ku)/(a_ku))^2$ to integral one, with
$a_k=\epsilon/(k\log^2(k+2))$ and $2\sum a_k<1/4$.
Before normalization the product is the characteristic
function of a sum of pairs of independent uniform variables
on $[-a_k,a_k]$, giving the Fourier support. For
$k\le c_0\ell(|u|)$ one has $a_k|u|\ge2$ at large $|u|$
if $c_0$ is small. Each of these factors is then at most
$1/4$, giving the claimed tail. With
$\tau_u^t(T)=e^{iuH_t}T e^{-iuH_t}$ use the spectral flow
$P_t=U_t P U_t^*$ of \cite[Prop.~2.4]{BMNS},
\[
 U_0=1,\qquad U_t'=iD_t U_t,\qquad
 D_t=\int w(u)\int_0^u\tau_v^t(V)\,dv\,du .
\]
To see the sign, take an energy $E_a$ outside and $E_b$
inside the band, $\Delta=E_a-E_b$. Since $|\Delta|\ge1/2$,
\[
  (D_t)_{ab}=V_{ab}\int w(u)
            \frac{e^{iu\Delta}-1}{i\Delta}\,du
           =\frac{iV_{ab}}{\Delta},
  \qquad (i[D_t,P_t])_{ab}=-\frac{V_{ab}}{\Delta}.
\]
Differentiating $[H_t,P_t]=0$ and $P_t^2=P_t$ gives exactly
these off-diagonal entries of $P_t'$ and zero diagonal
blocks. No estimate on the internal width was used.

Write $v_x=\sum_r V_{x,r}$. In the moving coordinates the
unfiltered perturbation cancels,
\[
    V+i[H_t,D_t]
       = V+\int w(u)\big(\tau_u^t(V)-V\big)\,du .
\]
Thus
\begin{equation}\label{eq:filtered-derivative}
 \frac{d}{dt}(U_t^*H_tU_t)=\sum_x X_x(t),\qquad
 X_x(t)=U_t^*\left(\int w(u)\tau_u^t(v_x)\,du\right)U_t .
\end{equation}
Each $X_x$ separately commutes with $P$. Indeed its matrix
elements between the moving band and the rest vanish before
conjugation by the Fourier support. This works through arbitrary
crossings inside the cluster.

\emph{A summable localization bound.}
We need local approximants to the individual $X_x$ with
errors summable over the positions meeting a given check.
Write
$\partial_y a=\sup_{u_y}\|[a,u_y]\|$ over on-site unitaries.
Averaging these unitaries one site at a time removes dependence
on a set $S$ with error at most $\sum_{y\in S}\partial_y a$.
In particular for $A$ on $S$ we have
$\|[a,A]\|\le 2\|A\|\sum_{y\in S}\partial_y a$.

For $\dot a=i[\sum_S\Phi_s(S),a]$ take $g$ increasing
and subadditive, and $d$ the periodic sup distance. Put
\[
 m_x(a)=\max_y e^{g(d(x,y))}\partial_y a,\qquad
 B_g=4\sup_{s,y}\sum_{S\ni y}|S|e^{g(\operatorname{diam} S)}
                                   \|\Phi_s(S)\|.
\]
Then $m_x(a(s))\le e^{B_g |s|}m_x(a(0))$.
Indeed $[a,u_y]$ evolves by the same isometric conjugation
with extra terms, up to sign, $i[a,[\Phi_s(S),u_y]]$
for $S\ni y$. The preceding bound, multiplied by the weight
at $y$ and summed over $S$, bounds their norm by $B_g m_x(a)$.
Integrate and use Gronwall. This is the finite propagation
estimate needed here, cf.~\cite[Thm.~4.6]{BMNS}.

For $H_t$ take $g(r)=\mu' r$ with $0<\mu'<\mu$. A given
site belongs to at most $C r^2$ squares of side $r$, each
with at most $r^2$ sites, even for wrapping terms. Thus
$B_g\le C+CJ\sum_{r\ge1}r^4 e^{-(\mu-\mu')r}\le C'$
and $m_x(v_x)\le CJ$. It follows that
\[
 \partial_y\tau_u^t(v_x)\le CJ
           \min\{1,\exp(C|u|-\mu'd(x,y))\}.
\]
For the $x$-term of $D_t$ and the filtered $v_x$, split the
integral at $|u|=\mu' d(x,y)/(2C)$. Below this scale the last
bound is exponentially small in $d(x,y)$. Above it integrate
$(1+|u|)w(u)$, allowing for the inner time integral. Both
terms have norm at most $CJ$ and one-site bounds
$CJ\exp(-c\ell(d(x,y)))$.

Averaging outside radius $n$ therefore costs at most
$CJ\exp(-c'\ell(n))$, absorbing the polynomial shell count.
Take differences of successive averages of the $x$-terms of
$D_t$, starting with radius zero. They have diameter at most
$2n$ and the same norm bound with adjusted constants. Since
$\ell$ increases and $\ell(r)/r$ decreases, $g=\epsilon\ell$
is subadditive. For small enough $\epsilon>0$ this interaction
satisfies
\[
   B_g\le CJ\sum_{n\ge0}(1+n)^4
                 \exp\big(2\epsilon\ell(n)-c'\ell(n)\big)<\infty .
\]
Apply the propagation bound to the filtered $v_x$ for the
inverse evolution, generated by $-D_{t-s}$ for $0\le s\le t$.
Its endpoint $X_x(t)$ has the same one-site estimate with a
smaller exponent. In particular there are self-adjoint
radius-$n$ approximants $X_x^{(n)}$ with error
$\delta_n=CJ e^{-c\ell(n)}$ for some $c>0$.

\emph{From the global band to an open test.}
Fix $t$. Set $a_x=\Tr(PX_x)/\Tr P$ and $Y_x=X_x-a_x$.
Let $P_{x,n}$ impose all checks in the radius $n+b$ square,
where $b$ is the erasure buffer. For $1\le n\le N=\lfloor
\epsilon L\rfloor$ with small fixed $\epsilon$, we have
\begin{equation}\label{eq:small-on-pass}
              \|Y_x P_{x,n}\|\le CJ e^{-c\ell(n)} .
\end{equation}
Indeed put $Z=X_x^{(n)}-a_x1$. Scalar compression of the
approximant gives $\|P ZP\|\le\delta_n$ by the definition
of $a_x$. Since $[P,X_x]=0$, $\|Y_xP\|=\|PY_xP\|\le2\delta_n$.
Apply Lemma~\ref{lem:erase} to $Z^*Z$ on the same square,
which is within the proportional size restriction. The
open and closed compressions have the same scalar, hence
\[
     \|Y_xP_{x,n}\|\le\delta_n+\|ZP_{x,n}\|
       =\delta_n+\|ZP\|\le4\delta_n .
\]
It is important here that $X_x$ commutes with $P$ separately.
Small compression alone would leave its off-diagonal block
uncontrolled.

\emph{Relative form bound.}
For each $x$ put $Q_n=1-P_{x,n}$, $Q_0=0$. Telescope
$Q_NY_xQ_N$ using
\[
  A_{x,n}=Q_nY_xQ_n-Q_{n-1}Y_xQ_{n-1}
        =(Q_n-Q_{n-1})Y_x Q_n+Q_{n-1}Y_x(Q_n-Q_{n-1}).
\]
Nesting gives $A_{x,n}=Q_n A_{x,n}Q_n$ and
$\|A_{x,n}\|\le2\|Y_x(1-Q_{n-1})\|$, which is at most
$CJ e^{-c\ell(n-1)}$ by \eqref{eq:small-on-pass}, using
$\|Y_x\|\le CJ$ for $n=1$. The remainder
$Y_x-Q_NY_xQ_N$ has norm at most $2\|Y_xP_{x,N}\|$.
For each $n$, the sum over $x$ of the $Q_n$ is bounded by
$C(1+n)^2 H_0$ by the commuting union bound. Thus as
quadratic forms
\[
 \begin{aligned}
   \pm\sum_xY_x(t)
   &\le CJ\sum_{n=1}^{N}(1+n)^2e^{-c\ell(n-1)}H_0
                        +CJ L^2e^{-c\ell(N)}1\\
   &\le C'J H_0+C'J e^{-\kappa\ell(L)}1 .
 \end{aligned}
\]
The series converges independently of $L$, and
$N=\lfloor\epsilon L\rfloor$ with fixed $\epsilon>0$
allows absorption of $L^2$ by decreasing $\kappa$. Only the
compression by $Q_n$ was used for $A_{x,n}$.

\emph{Closing the gap estimate.}
Integrate \eqref{eq:filtered-derivative}. Put
$b_0(t)=\int_0^t\sum_x a_x(s)\,ds$ and
$\delta(t)=CJt\,e^{-\kappa\ell(L)}$. Min--max gives
\[
   (1-CJt)\lambda_j(H_0)-\delta(t)
     \le\lambda_j(H_t)-b_0(t)
     \le(1+CJt)\lambda_j(H_0)+\delta(t) .
\]
For $j\le\rank P$ this puts both band edges within
$\delta(t)$ of $b_0(t)$. Hence replacing $b_0(t)$ by the
midpoint $b(t)$ costs at most one more $\delta(t)$, proving
\eqref{eq:allbands} with a changed constant. The first
positive energy of $H_0$ is at least one. For small uniform
$J_0$ the gap is therefore at least
$1-CJt-2\delta(t)\ge3/4$ on the entire interval where
we assumed $1/2$. Continuity excludes a first loss of the
assumed gap.

Integer spacing now separates any fixed finite energy window
for small $J$. To bound the first $m$ occupied energies
uniformly, choose $m$ widely separated
translates of a site with spin dimension greater than one.
At each apply a cyclic shift in an eigenbasis of the single-site
marginal. Its compression is zero by erasure. Project the result
onto a nonzero joint syndrome of the touching checks with positive
probability. This gives a local operator $B_i$ making between
one and a bounded number of failures. The product of the first
$j$ such operations is nonzero on the ground space. Indeed the
compression of $\prod_{i\le j}B_i^*B_i$ factors into strictly
positive scalars by separated check insertion. The resulting
energies increase strictly by bounded steps. This proves the
claim for every fixed $m$ and all sufficiently large original
sizes, with $J$ chosen for that $m$.
\end{proof}

For a toric code the perturbation $-h\sum_e(X_e+Z_e)$ at small
$h>0$ keeps an isolated four-level band. Its single-spin flips
connect the computational basis and have strictly negative
off-diagonal entries. All other off-diagonal entries are
nonpositive. Taking absolute values of the components of a
lowest vector cannot raise its energy. A zero component of this
nonnegative eigenvector would propagate along every flip, which
is impossible. Thus the lowest eigenspace is one-dimensional,
since a larger one contains a vector vanishing at a chosen
entry. One may take $h$ to be a small smooth bump along a
path. Thus spectral stability controls the complete low band
even when the bottom eigenspace changes dimension.

\section*{Declaration of generative AI use}
The author directed the research. Generative AI contributed to the
development of the mathematical arguments and the preparation of
the manuscript.

\end{document}